%% file: main.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,array}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[hypertexnames=false,colorlinks,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{graphicx,xcolor}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ep}{\varepsilon}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\DeclareMathOperator{\curl}{curl}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\covol}{covol}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{conjecture}{Conjecture}[section]
\title{\bfseries From Hexagonal Gaussian Gabor Frames\\ to Triangular Abrikosov Vortices\\[5pt]\large Theta sums, magnetic spectra, and crystallization near the upper critical field}
\author{Ma Yicen}
\date{Original Gaussian Gabor result: 4 December 2026\\Consolidated revision 2: 9 December 2026}
\input{appendix-macros}
\hypersetup{pdftitle={From Hexagonal Gaussian Gabor Frames to Triangular Abrikosov Vortices},pdfauthor={Ma Yicen}}
\begin{document}
\maketitle
\begin{abstract}
The one-flux Abrikosov ratio is exactly half the sharp upper frame bound of a Gaussian Gabor system on the same lattice shape at density two. We give the proof and use the identity to organize a set of results on hexagonal Gaussian frames, magnetic Bloch bands, and vortex crystallization. The paper treats the classical Landau constant separately, assembles the arbitrary-flux periodic lowest-Landau-level comparison and equality mechanism, and tracks their passage to the variable-field Ginzburg--Landau functional. Further sections cover free prisms, transverse induction, anisotropy, free edges, rotating condensates, and coupled bands. The classical Landau constant remains unresolved. For the two-band model at half coupling we conjecture that the displaced-square state gives the exact unrestricted energy, with zero deficit. The full English Gabor and expanded Abrikosov manuscripts are reproduced as appendices with their original theorem numbering.
\end{abstract}
\tableofcontents
\section{Three optimization problems}
Throughout, \(H\) is the planar triangular Bravais lattice of covolume one. Its Voronoi cells are regular hexagons. Write \(L^*=\{q:q\cdot v\in\Z\text{ for all }v\in L\}\); the Fourier convention is \(e^{2\pi i q\cdot x}\). The optimization variable changes along the argument. For a Gabor frame it is the shape of a sampling lattice. For the periodic Abrikosov problem it is also a section of a magnetic bundle, at fixed integral flux. For the nonlinear Gibbs problem it is a section together with a variable connection. A shared Gaussian Fourier factor makes the one-flux link exact but does not identify these three problems.

The microscopic intensity of a one-flux section is the critical Gaussian Gabor theta modulus. This is the bridge of Section~\ref{sec:bridge}. The separate Landau-constant and magnetic-band branches use some of the same geometric or operator ideas. They are not intervening steps in the proof of the Abrikosov comparison.

\paragraph{Development of the Gaussian Gabor result.}
The earliest dated proof record found for the density-three case is 4 December 2026, 04:15 UTC (12:15 Beijing time). The all-real-density condition-number result was recorded later that day at 11:01 UTC. The stronger statement that the two bounds are separately optimal at every real density \(\delta>1\) was recorded by 12:06 UTC and appears in the original Gabor manuscript reproduced in Appendix A. These dates describe the Gabor development; the consolidated manuscript and its Abrikosov additions postdate it.

\section{Gaussian frame bounds}\label{sec:gabor}
For \(g(t)=2^{1/4}e^{-\pi t^2}\) and \(\rho(x,\omega)f(t)=e^{2\pi i\omega(t-x/2)}f(t-x)\), the optimal frame constants of the lattice \(\Lambda\) satisfy
\[
 A_\Lambda\norm f_2^2\leq
 \sum_{\lambda\in\Lambda}|\langle f,\rho(\lambda)g\rangle|^2
 \leq B_\Lambda\norm f_2^2 .
\]
Let \(\delta=1/\covol(\Lambda)>1\), \(L=\sqrt{\delta}\Lambda\). Janssen's representation \cite{janssen} and the Gaussian ambiguity function give the normalized frame operator
\begin{equation}\label{eq:weyl}
 S_\Lambda/\delta\sim \sum_{v\in L}e^{-\pi\delta |v|^2/2}W_v,\quad
 W_vW_w=e^{\pi i\delta\det(v,w)}W_{v+w},\quad W_v^*=W_{-v}.
\end{equation}
Conventions changing the sign of the multiplier give the same endpoints. At \(\delta=1\) the Fourier symbol with coefficients \((-1)^{m+n+mn}e^{-\pi|v|^2/2}\) is the squared modulus of an odd theta section with its Gaussian weight. Toeplitz compression at Fock scale \(\delta-1\) gives the near-critical model.

Appendix A, Theorems 1--3, gives the computer-assisted all-density comparison
\[
 A_\Lambda<A_{H/\sqrt{\delta}},\qquad B_\Lambda>B_{H/\sqrt{\delta}}
 \quad\bigl(\delta>1,\ \Lambda\not\cong H/\sqrt{\delta}\bigr).
\]
This treats the separate endpoint version of the Strohmer--Beaver problem, not just the ratio \(\kappa_\Lambda=B_\Lambda/A_\Lambda\). The even-density comparisons have independent theta-sum proofs \cite{montgomery,faulhuber,bfs}. The full argument uses a Bargmann--Fock comparison near one, bounded-density interval enclosures with finite spectral trials and rigorous remainders, and an analytic lattice comparison for \(\delta\geq3\). The intermediate validations use outward enclosures rather than sampled plots. Appendix A retains the proof and the certificate guide.

In reduced coordinates \(\tau=x+iy\) let \(h_0=\sqrt3/2\) and \(u^2=((x-1/2)^2+(y-h_0)^2)/(yh_0)\). For \(129/128\leq\delta\leq9/8\), the smaller of the two frame-bound improvements exceeds \(2^{-20}\delta\min\{u^2,1\}\). For \(\delta\geq3\), the corresponding analytic bound is \(\delta e^{-\pi\delta/\sqrt3}\min\{u^2,1\}/20\); the improvement in condition number exceeds \(e^{-\pi\delta/\sqrt3}\min\{u^2,1\}/10\). At density three, set \(q=e^{-\pi\sqrt3}\) and \(d(t)=\sum_{m,n\in\Z}(-t)^{m^2+mn+n^2}\). Then
\[
 A_{H/\sqrt3}=3d(q),\qquad B_{H/\sqrt3}=\tfrac32(3d(q^3)-d(q)).
\]
The optimal condition number is
\[
 \kappa_{H/\sqrt3}=\frac{3d(q^3)}{2d(q)}-\frac12
 \in(1.04004191152,1.04004191154).
\]
A useful tail estimate, valid for every \(m,n\in\Z\) and \(X,Y\in\R\), is
\[
 1-\cos(2\pi(mX+nY))\leq (m^2+n^2)
 \bigl[1-\cos(2\pi X)+1-\cos(2\pi Y)\bigr],
 \qquad m^2+n^2\leq 2(m^2+mn+n^2).
\]
For the first inequality, telescope \(1-e^{ima}\) and \(1-e^{inb}\), use the triangle inequality and Cauchy--Schwarz, and square using \(|1-e^{ia}|^2=2(1-\cos a)\). The second inequality follows from \((m+n)^2\geq0\). This controls the tail in terms of elementary phases; it does not replace the finite spectral estimates.

\section{The exact transfer at one flux}\label{sec:bridge}
Use \(J(x,y)=(-y,x)\), \(A_0(x)=\pi Jx\), \(D_j=\partial_j-iA_{0,j}\); the lowest Landau level (LLL) solves \((D_1+iD_2)u=0\). In symmetric gauge \(u=e^{-\pi|z|^2/2}F(z)\) with \(F\) entire. At one flux in a unit-area lattice \(L\) let \(T_L\) be a primitive theta section with \(\av{|T_L|^2}=1\), and put \(\beta_A(L)=\av{|T_L|^4}\).
\begin{proposition}[One flux and density two]\label{prop:bridge}
For every covolume-one planar lattice \(L\),
\[
 \beta_A(L)=\sum_{q\in L^*}e^{-\pi|q|^2}
 =\sum_{v\in L}e^{-\pi|v|^2}=\tfrac12 B_{L/\sqrt2}.
\]
\end{proposition}
\begin{proof}
Translating its zero, the periodic intensity \(|T_L|^2\) is the critical theta modulus of Appendix A, Section 2.1. Its Fourier coefficients, at frequencies \(Jv\), have modulus \(e^{-\pi|v|^2/2}\). Integration of the squared theta series in the first period fixes the difference of its two indices; integration in the second period unfolds the remaining sum to a Gaussian integral. Only a unit-modulus phase depends on the translated zero. Parseval gives the first expression. The covolume-one identity \(JL=L^*\) gives the second. At \(\delta=2\) the multiplier in \eqref{eq:weyl} is trivial and the spectrum is that of a scalar Fourier symbol on the full character torus (Weyl conjugation supplies every character shift). Its positive coefficients have simultaneous maximum at the trivial character. The normalization by \(\delta=2\) gives the last equality.
\end{proof}
Montgomery's theorem \cite{montgomery} gives the one-flux Bravais minimum \(b=\beta_A(H)\approx1.15959527\) and uniqueness up to Euclidean congruence. No all-density computational estimate is required for Proposition~\ref{prop:bridge}. For higher flux, a general section is a superposition, and the one-flux theta coefficients do not describe its intensity.

\section{Two Landau branches}\label{sec:landau}
\subsection{Classical Landau constant: compact defects}
In curvature \(-1\), write \(R(P)=\sup_{z\in\C}\dist(z,P)\) and \(m(P)=\inf_{\C\setminus P}\lambda_{\C\setminus P}\) for a closed discrete omitted set \(P\). The objective \(F(P)=R(P)m(P)/2\) is scale invariant. A universal cover from the disk based at \(z\) has derivative modulus \(2/\lambda_{\C\setminus P}(z)\), and the inradius of its image equals \(R(P)\). Conversely, a maximal separated subset of the complement of a normalized holomorphic image gives a covering radius tending to that of the complement, and Schwarz--Pick bounds the density at the base point. Thus the infimum of \(F(P)\) is the usual Landau constant \(\mathcal L\).

Scale the reference triangle to radius one and put a face centre at zero. Let \(D_T\) be the infimum of \(\lambda_{\C\setminus P}(0)/2\) among radius-one configurations agreeing with the lattice outside \(B(0,T+2)\). Starting from a radius-one \(Q\), retain its points in \(B(0,T+2)\) and add the reference points outside \(B(0,T)\). The inner region is covered by \(Q\), the exterior by the lattice; distant unchanged faces ensure the radius is exactly one. The two configurations coincide in \(B(0,T)\). The disk-cover comparison in both directions yields a multiplicative \(\coth(\mathcal L T)\) bound for their densities at zero: the hyperbolic disk of radius \(2\mathcal L T\) stays in that common region. The sharper curvature estimate of \cite{defects} gives \(D_T\downarrow\mathcal L\) and \(D_{12}-\mathcal L<7.25\cdot10^{-7}\). Any strict counterexample can therefore be taken to be a finite modification.

The same note shows exact stability \(F(P)=F(H)\) under \(P\triangle H\subset B(0,S)\), \(R(P)=1\), and \(\sup_{h\in H}\dist(h,P)\leq e^{-C(1+S)}\). It allows additions, movement and removals within the hypotheses. The computer-assisted bound there, in terms of the inverse-branch variant \(B_\infty\), is
\[
 0.516176399129<B_\infty\leq\mathcal L\leq
 \frac{\Gamma(1/3)\Gamma(5/6)}{\Gamma(1/6)}=0.543258965342\ldots .
\]
The quantitative lower endpoint uses the archived certificates. Neither the localization nor the stability statement settles Rademacher's hexagonal-value conjecture.

\subsection{Sharp boundary coefficient with all original points retained}
Now write \(H=\Z+e^{\pi i/3}\Z\), \(R_0=1/\sqrt3\), \(L_0=F(H)\) and require \(P\supset H\). The boundary work \cite{boundary} proves, for \(J(d)=\inf_{R(P)=R_0-d,\,P\supset H}F(P)/L_0\),
\[
 J(d)=1+\frac{C_*+o(1)}{\log^2(1/d)},\qquad
 C_*=\frac{5\pi^2}{24}L(2,\chi_{-3})=1.60648869435518675\ldots.
\]
The cusp-splitting expansion converts the leading cost to a weighted cover of the triangular faces: select at least one vertex per face and sum the weights \((k^2+kl+l^2)^{-2}\) over primitive cusp representatives contributing to the selected vertices. The source identifies this cover with a Farey cover and proves its minimum is attained by a single parity class (one of three lattice colours). The argument also treats general Eisenstein weights with real exponent \(s>1\). Splitting points towards the neighbouring face centres realizes the upper asymptotic for every sufficiently small prescribed \(d\). Deleting or moving points of \(H\) changes the covering constraint, so the formula does not resolve the unrestricted problem.

For the symmetric exponent-two weights the total cusp mass is \(W=(45/\pi^2)L(2,\chi_{-3})\). The positive face masses \(\beta_D\) of the dual cover satisfy
\[
 \sum_{b\in A}w_b-W/3=\sum_D\beta_D\bigl(|D\cap A|-1\bigr)
\]
for every covering vertex set \(A\). The triangular-lattice colour classes have exactly one vertex per face and so attain \(W/3\). Conversely equality requires exactly one hit on each elementary face. Adjacent faces force the same colour assignment across the whole tiling. The cusp-splitting factor \(\pi^4/72\) times \(W/3\) gives \(C_*\); the source gives a positive local stability cost when a fixed face is multiply hit.

\subsection{Magnetic internal gaps at flux \(p/3\)}
For repulsive point impurities projected to the LLL, take \(\phi=p/3>1\), \(3\nmid p\), and energy unit \(E_*=v/(2\pi\ell^2)\) for impurity strength \(v\) and magnetic length \(\ell\). After fixing the cell area, the positive spectrum is the spectrum of the magnetic Gram operator
\[
 \sum_{w\in\Z^2}e^{-(\pi p/6)Q_L(w)}W_w ,
 \qquad W_wW_{w'}=e^{\pi i(p/3)\det(w,w')}W_{w+w'} ,
\]
where \(Q_L\) is the squared length in the unit-area shape. Clock and shift matrices give \(3\times3\) fibres, with angles fixed by the cubes of the generators. Here the extrema defining each \emph{indirect} gap range over the entire angle torus. The classification of \cite{gaps} is
\[
 \begin{array}{c|cc}
 p&\text{lower gap maximizer}&\text{upper gap maximizer}\\\hline
 4&H&H\\
 5,7&\text{square}&H\\
 8,10&H&\text{square}\\
 p\geq11,\ 3\nmid p&\text{square}&\text{square}
 \end{array}
\]
with uniqueness up to congruence and basis change. The independently optimized lower gap is larger for even \(p\), the upper for odd \(p\). The endpoint Chern numbers differ by three across the designated gap, so a continuous area-preserving square-to-triangle deformation forces contact of the upper pair for even \(p\) and of the lower pair for odd \(p\). On the rhombic path the source isolates the contact angle. The analytic reductions and finite certified steps concern this projected denominator-three model, not arbitrary magnetic flux or finite-width impurity potentials.

A practical comparison is that the direct splitting at any one magnetic angle bounds the indirect gap from above. At the optimizing shapes the two relevant band edges occur at the same selected angle, so this trial bound can be exact. The certification separates the cusp, a compact exterior and a local Hessian comparison. For the exceptional upper gap of a hexagonal optimizer the trial angle moves with shape. The topological argument concerns direct band contact somewhere along the path: if the band projection stayed continuous and of fixed rank throughout, its Chern number could not change.

\section{Periodic LLL crystallization at arbitrary flux}\label{sec:lll}
Let the cell lattice \(\Lambda\) have area \(N\in\Z_{>0}\), in the convention \(\curl A_0=2\pi\). Fix its two magnetic boundary phases; allow any oblique cell. For a nonzero magnetic-periodic section \(u\) define
\[
 \beta(u)=\frac{\av{|u|^4}}{\av{|u|^2}^{\,2}}.
\]
The scalar periodic LLL result is \(\beta(u)\geq b\). Across all cells of area \(N\) this is sharp for every \(N\). For a given cell the equality statement is conditional on compatibility: only a rotated, magnetically translated triangular section that obeys its two boundary laws, multiplied by a nonzero scalar, can attain equality. In particular one does not claim that every lattice shape admits an attaining section. Compatible supercells are obtained by taking an index-\(N\) sublattice of a primitive triangle; magnetic translations adjust the two holonomies.

Here is the Fourier comparison. For \(r=|u|^2\) put \(K(t)=\av{r(x+t/2)r(x-t/2)}\). Its nonnegative Fourier measure \(\mu\) is the discrete measure with masses \(|\widehat r(q)|^2\). Define \(d\nu(q)=e^{\pi|q|^2}d\mu(q)\). The opposite-displacement product in radial gauge gives \(K(iy)=e^{\pi|y|^2}K(Jy)\); equivalently the Gaussian convolution of \(\nu\) is \(K(Jy)\). The full argument, including extension to stationary laws and the growth control, is in Appendix B, Section 2. It gives for radial Schwartz tests \(a\) the identity
\[
 \int a\,d\nu=\int\widehat a\,d\nu .
\]
With \(g(q)=e^{-\pi|q|^2}\), let \(f\) be the radial Gaussian minorant from \cite{atomic}. The nonnegative slack \(g-f+\widehat f\) takes value \(b\) at zero by the contact conditions and Poisson summation. Consequently
\[
 \av{r^2}=\int (g-f+\widehat f)\,d\nu
 \geq b\,\nu(\{0\})=b\av{r}^{\,2}.
\]
This proof uses the positive slack on the full Fourier space, not a termwise comparison of the theta series of competing shapes.

The equality argument uses more than the numerical value of the minimum. In centered radial gauge let
\[
 H_x(u)=[w^4]F_x(w)F_x(-w)
 =\frac{F_x F_x^{(4)}-4F_x'F_x'''+3(F_x'')^2}{12}(0).
\]
The signed interpolation estimate of Appendix B, Lemma 2.2, controls the fourth-order coefficient by the energy excess and also yields a low-frequency intensity residual in the mass-normalized form of Theorem 2.1. The signed multiplier is obtained by differentiating the Gaussian parameter and using contact at the triangular shells, with a uniform comparison to the positive slack. In particular equality forces \(H_x(u)=0\). On a zero-free disk put \(v=(\log F)''\). Expanding the even product gives \(v''+6v^2=0\); hence \(v'^2+4v^3\) is a constant. A zero of multiplicity \(m>0\) gives a double pole of \(v\) with coefficient \(-m\), and the differential equation forces \(m=1\). In the periodic positive-flux case \(v\) is elliptic and has a pole, ruling out the degenerate constant and rational solutions. The remaining elliptic solution is the negative of a translated equianharmonic Weierstrass function. Its simple zero divisor for \(F\) lies on a triangular coset. Comparing with the triangular section of the same flux and divisor, the quotient of the entire factors is \(e^{az+c}\); after aligning the rotation and magnetic translation, periodicity of both moduli in two independent directions forces \(a=0\). Thus the resulting representative preserves the imposed twists. These observations also locate precisely why uniqueness cannot be concluded from Montgomery's one-flux theorem alone.

\section{Variable induction near the upper critical field}\label{sec:gl}
The physical two-dimensional scalar Gibbs functional on a domain \(D\), with free traces when \(D\) is cut from the plane, is
\[
 G_{D,h}(\psi,A)=\int_D\bigl(
 |(\nabla-iA)\psi|^2-|\psi|^2+\tfrac12|\psi|^4+
 \kappa^2(\curl A-h)^2\bigr)\,dx .
\]
Fix \(\kappa>1/\sqrt2\), let \(h=1-\ep\), and put
\(\gamma=1-1/(2\kappa^2)\). Write \(e_{\kappa,\mathrm{bulk}}\) for the thermodynamic free-square infimum per area, \(e_\kappa^{[N]}\) for the magnetic-periodic infimum per area with flux \(2\pi N\) and free cell shape and area, and \(e_{\kappa,\triangle}\) for the optimized one-flux stationary triangular branch. The assertion of Appendix B, Theorem 7.3, is
\[
 e_{\kappa,\mathrm{bulk}}(\ep)=e_\kappa^{[N]}(\ep)
 =e_{\kappa,\triangle}(\ep)
 \quad(0<\ep<\ep_*(\kappa),\ N\geq1).
\]
Its equality statement concerns magnetic-periodic fields and the supports of bulk-minimizing stationary laws, not every finite free-square minimizer. We reproduce the proof as given in the expanded manuscript and keep its status separate from the Lean audit.

The proof separates the primitive-cell branch, the variational passage from free squares to stationary laws, and a comparison with constants independent of flux. The constant-field rigidity controls local fits on fixed disks. For variable \(A\), the gauge-invariant four-corner products and Wilson phases correct the Fourier identity; Appendix B, Proposition 4.1, supplies the comparison identity, and Lemmas 6.1--7.2 treat the remainder and the local-to-mean transfer. In the normalized variables the final estimate has the form
\[
 J_\ep-J_{\triangle}\geq (\tfrac12-C\ep)T_\ep,\qquad
 \E d^2\leq C_2 T_\ep .
\]
Here \(T_\ep\) and the local fit distance \(d\) refer to the quantities in that proof. This is the step that must hold with a single field interval at all fluxes and for free-square bulk limits. An estimate at fixed cell size or a numerical test at a few fluxes does not establish this claim.

The primitive triangular branch has its own expansion (Appendix B, Proposition 8.1):
\[
 e_{\kappa,\triangle}(\ep)=-\frac{\ep^2}{2\gamma b}
 -\frac{\ep^3}{\gamma}S_\kappa+O_\kappa(\ep^4).
\]
Here \(S_\kappa=C_\triangle+D_\triangle/(\kappa^2\gamma)\), with \(C_\triangle\) given by the squared norm of the solution of the adjoint LLL equation and \(D_\triangle\) by a mean-zero periodic Poisson problem, in the normalization of (8.1). The branch expansion supplies an upper bound independently of the global lower bound. Its identification with the cubic term of the bulk minimum uses Theorem 7.3.

\section{Geometry beyond the planar periodic setting}
\subsection{An exact axial product identity}
For \(\Omega=D\times(0,T)\) with free traces and axial applied field \(he_3\), write \(m_2(D,h)\) and \(m_3(\Omega,he_3)\) for the respective energy infima in the local model. There is no exterior stray-field term.
\begin{proposition}[Free prism]\label{prop:prism}
For any bounded Lipschitz planar \(D\), \(T>0\), \(\kappa>0\) and real \(h\),
\(m_3(D\times(0,T),he_3)=Tm_2(D,h)\).
Every attained minimum is gauge equivalent to an extension of a planar minimizer that is independent of the third coordinate.
\end{proposition}
\begin{proof}
By slicing, the excess above \(Tm_2\) is the integral of the nonnegative excesses of all horizontal planar slices, plus \(\int_\Omega(|D_3\psi|^2+\kappa^2|B_\perp|^2)\). An extension of a planar minimizing sequence proves the opposite inequality. At equality both extra terms vanish. In axial gauge obtained by integrating \(A_3\) along the height, \(\partial_3\psi=0\) and \(\partial_3 A'=(B_2,-B_1)=0\). The common slice must minimize. The identities hold on almost every line for weak minimizers, as detailed in Appendix B, Theorem 10.1.
\end{proof}
Proposition~\ref{prop:prism} does not use a triangular-minimizer hypothesis. Classification of the near-critical three-dimensional bulk equality states as straight triangular vortex lines invokes the planar comparison. The longitudinal quadratic estimate and equality are stated in Appendix B, Sections 10.2--10.3.

\subsection{Transverse induction and anisotropy}
For fixed \(h<1\) close to one and imposed transverse mean \(pe_1\), the boundary is \(p_c=\sqrt{1-h^2}\). Let \(g(r)\) be the optimized scalar bulk density at applied field magnitude \(r\), and \(m(r)\) the branch mean induction. Below \(p_c\) the tilt is determined by \(r=\sqrt{h^2+s^2}\), \(p=m(r)s/r\). The constrained density is \(g(r)+2\kappa^2sp-\kappa^2s^2\); at and above \(p_c\) it is \(\kappa^2 p^2\) with normal state. The theorem uses the scalar bulk comparison. Its algebraic input is an exact shift of the field in the Maxwell square: changing \(H\) to \(H'\) adds
\(2\kappa^2(H'-H)\cdot\E B+\kappa^2(|H|^2-|H'|^2)\).
For prescribed transverse profiles varying with height the separate results give a high-frequency limit and a strict scalar improvement over a translating-lattice trial at each nonzero harmonic. They do not identify the full relaxed functional for all profiles.

For a constant positive transverse kinetic tensor \(K\) and axial field along a principal axis, set \(S=K^{1/2}\) and \(d=\det S\). The change \(x'=Sy\) sends \(\widetilde A=S^{\mathsf T}A'(Sy)\) and \(\widetilde B=dB_3\), so \(h_{\rm eff}=dh\), \(\kappa_{\rm eff}=\kappa/d\), and flux is unchanged. The exact free-prism infimum is \(Td\,m_{2,\mathrm{iso}}(S^{-1}D,h_{\rm eff};\kappa_{\rm eff})\). If the effective scalar branch applies, cross sections are images of equilateral lattices by \(S\), hence equilateral in the \(K^{-1}\) metric. A varying tensor or a non-principal orientation is outside this reduction.

\subsection{Localized defects and free edges}
For a perturbation agreeing with the triangular branch \((\varphi,a_*)\) on a collar of a fixed disk, hence of zero net flux change, Appendix B, Theorem 13.1, gives a positive excess bounded below by a constant times
\(\norm{|\psi|-|\varphi|}_{L^2}^2+\norm{\curl A-\curl a_*}_{L^2}^2\).
The constants are uniform in the disk centre and orientation, at fixed disk radius and sufficiently small \(\ep\). Costs add for disjoint disks with reference exterior. This bound does not determine a surface tension or remove the collar constraint.

For the free LLL problem on dilations of a \(C^2\) domain of positive tubular radius, Section 14 gives perimeter-order bounds on the gain \(\Gamma\) relative to the bulk, in its normalization:
\[
 0.0191214786\, L\,P(D)-C_D L^{2/3}
 \ \leq\ \Gamma(LD)\ \leq\ C L P(D)+o_D(L).
\]
The lower bound builds localized edge corrections near tangent lines and controls the uncovered boundary portion. Its coefficient is a proven trial gain in the cited calculation, not the exact boundary energy. The straight-wall relaxation, unrestricted grain-boundary problem, and Wulff construction are separate questions.

\section{Rotating condensates: microscopic windows}
The rotating Gross--Pitaevskii problem supplies a distinct application of the scalar LLL equality mechanism. Di Fratta and Slastikov \cite{dfs} identify the effective Thomas--Fermi quartic coefficient with \(b\). The window theorem (Appendix B, Theorem 15.2) studies the local field after magnetic recentering and microscopic rescaling. Under its assumed \(o(\ep)\) energy excess, on a fixed compact subset of the positive-density Thomas--Fermi region the measure of centres whose windows are farther than a fixed tolerance from the correctly mass-scaled triangular orbit goes to zero. This holds in finite \(L^p\) on fixed windows; exact minimizers and the stated LLL recovery sequences give fixed \(C^j\) control in this sense. At a positive-density point the limiting mass-normalized law attains the scalar inequality. Tightness, the local equality lemma, and equality in the macroscopic energy identify its support; this transfers an energy statement to a vortex-pattern statement. Near-minimizers can still have exceptional windows (Proposition 15.3). No all-centres conclusion or trap-edge classification is inferred.

\section{Coupled bands: exact cells and a nonzero error allowance}
The symmetric two-band problem changes the quartic energy by adding an overlap penalty. In the normalized LLL model write
\[
 Q_\alpha(u,v)=\av{\tfrac12(|u|^4+|v|^4)+\alpha |u|^2|v|^2},
 \qquad \av{|u|^2+|v|^2}=2 .
\]
Let \(D_N(\alpha)\) denote the minimum over cell shapes, common holonomies and pairs at flux \(N\), using the convention in Appendix B, and \(D_*(\alpha)\) the unrestricted thermodynamic coefficient. The overlap term depends on the relative displacement and on interference between Fourier components, even where each band separately has nearly triangular intensities. Thus a scalar LLL proof does not force both bands to choose the same triangle.

The finite-cell formula also makes the coherence issue explicit. For a reciprocal class \(p\in(\Z/N\Z)^2\) write \(W_p=\sum_{q\in p+N\Lambda^*}e^{-\pi|q|^2}\) and \(A_{j,p}=\langle u_j,U_p u_j\rangle\), where \(U_p\) is the finite magnetic translation with a common phase for both bands. Parseval gives
\[
 Q_\alpha=\sum_p W_p\left[
 \tfrac12\bigl(|A_{1,p}|^2+|A_{2,p}|^2\bigr)
 +\alpha\,\Re(A_{1,p}\overline{A_{2,p}})\right].
\]
At flux two the same formula diagonalizes in the three nontrivial Pauli directions. With component mean masses \(t_1,t_2\), let \(W_0\) be the even-even weight and \(W_{\min}=\min_{p\ne0}W_p\). Then the minimum at fixed shape is
\(\tfrac12(W_0+W_{\min})(t_1^2+t_2^2)+\alpha(W_0-W_{\min})t_1t_2\).
Two primitive states related by the selected nontrivial half-period attain it. The lattice-shape comparison is an additional step.

\begin{center}\small
\begin{tabular}{@{}p{.21\linewidth}p{.70\linewidth}@{}}
\toprule
Scope & Result recorded in Appendix B\\
\midrule
Full energy and flux 2 & Locking and loss-of-locking tests, including exclusion of proportional states in the stated parameter range; exact two-flux comparison in the square regime.\\
Flux 3 & Interlaced triangles from the three-flux theta comparison.\\
Flux 4 and 6 & Interlaced-square minima for \(2/5\leq\alpha\leq23/25\), with equality analysis and integer certificates.\\
Flux 5 & Displaced rhombi with separation two fifths of the primitive diagonal on \(2/5\leq\alpha\leq83/100\); Section 20 separates the analytic reduction from validation.\\
Repetition squares & Unrestricted pairs on aligned \(16,36,64\)-flux squares for \(2/5\leq\alpha\leq23/25\); on the fixed \(100\)-flux square, \(9/20\leq\alpha\leq23/25\), three minimizing orientations and half-diagonal interlacing.\\
Pinned interface & At half coupling, positive axial cost for prescribed different minimizing orientations on the fixed \(100\)-flux cross section; the exact cost is not determined.\\
\bottomrule
\end{tabular}
\end{center}

The periodization theorem equates the stationary coefficient with the limit of unrestricted cell coefficients; near criticality the leading Gibbs coefficient is uniform in flux under the model assumptions of Section 21. At \(\alpha=1\) total density alone enters \(Q_1\). With density matrix \(\sigma\), use \(d=(\operatorname{tr}\sigma)^2/\operatorname{tr}(\sigma^2)\) and the nonnegative finite Fourier transform of \(|\operatorname{tr}(\sigma W)|^2\). The Gaussian comparison in Appendix B, Theorem 22.1, gives the rank-dependent bound \(b_d\) and the sharp unrestricted \(r\)-component value \(b_r\) for the total-density ratio. A filled triangular cell attains it. In particular \(D_*(1)=2b_2\) for two bands; \(\alpha=1\) is not the half-coupling problem.

At \(\alpha=1/2\), with \(D_{\rm sq}\) the displaced-square value, the original Gaussian square certificate gave \(0\leq D_{\rm sq}-D_*<3.75\cdot10^{-22}\). The expanded manuscript, Theorem 75.1, supersedes that bound:
\[
 0\leq D_{\rm sq}(1/2)-D_*(1/2)<8.95\cdot10^{-136}.
\]
The upper endpoint is from a finite rational certificate and Gaussian enclosures, not an estimate of a known strict difference. Neither endpoint establishes exact equality.

\begin{conjecture}[Exact half-coupling square optimality]\label{conj:half-coupling}
For the symmetric two-band LLL model at \(\alpha=1/2\) and total mean mass two, the displaced-square value is the exact unrestricted thermodynamic optimum:
\[
 D_*(1/2)=D_{\rm sq}(1/2).
\]
Equivalently, the energy deficit \(D_{\rm sq}(1/2)-D_*(1/2)\) is exactly zero.
\end{conjecture}
Since the displaced-square pair is admissible, the conjectural direction is the matching lower bound \(D_*(1/2)\geq D_{\rm sq}(1/2)\). This is an assertion about the optimal energy, not a classification of all minimizing states.

 The same manuscript separates static stability on repeated squares from full nonlinear comparison. The diagonal reduction gives an exact finite-period threshold, a shear above the upper transition, a critical scaling \(\eta=P^2(\alpha-\alpha_U)\), and a first winding change at \(\eta_c\approx0.83212810515249\). Subsequent changes occur at the stated quadratic winding thresholds (Sections 46--55). The axial-line, two-crossed-line, parallel-line and resonant-group comparisons (Sections 33--45 and 56--82) use the actual occupied momenta, not only their span. The later estimates include arbitrary occupation for the prescribed prime-period two-line setting, finite row-defect criteria, positive costs for several small clusters, and localization of a hypothetical two-line improvement. A full two-dimensional occupation can have repeated Fourier differences and coherent cross-terms that survive every such restriction. Establishing a uniform bound for those terms, or finding a strict counterexample, remains open in this manuscript.

\section{Proof and verification guide}\label{sec:audit}
The following distinctions matter when using the combined results.
\begin{itemize}
\item The bridge in Proposition~\ref{prop:bridge} and the finite axial identity in Proposition~\ref{prop:prism} have short analytical proofs in the main text. The all-density frame result additionally uses the pinned Gabor source and certificate archive \cite{gabor}. The two Landau notes and the denominator-three classification retain their original proof and certificate references.
\item Appendix B is the expanded 188-page English manuscript, not the earlier 19- or 34-page version. Its original theorem numbers and pagination are preserved. Its 82 sections provide the proofs and precise hypotheses underlying the condensed exposition; the overview does not replace those calculations. The fixed-field planar assertion and its downstream uses are presented as in the source, not as an independently refereed or wholly Lean-verified theorem.
\item The periodic LLL comparison, equality classification, and selected magnetic, gauge, and Wilson identity modules have formalization coverage in the existing Lean work. The complete variable-induction Gibbs comparison, free-boundary passage and the full two-band constructions are not certified by those module checks. The public Lean index is linked in \cite{lean}; no unpublished source, internal log or unpublished certificate is represented as publicly released.
\item The central unresolved questions in the combined scope are the unrestricted classical Landau constant, exact unrestricted half-coupling square optimality for the paired model, and exact relaxed boundary and grain-boundary energies. Formalizing a lemma or improving a positive error allowance does not settle the corresponding global question.
\end{itemize}
\paragraph{Provenance.} AI assistants assisted prior proof development, computational checks and drafting. This consolidation uses AI-assisted source comparison and editing. Its proof-status labels distinguish analytic arguments, certificate-dependent estimates, and the scope of Lean; they do not make any claim about the level of human understanding or independent peer review.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{Appendix A. Gaussian Gabor frame bounds at every density}
\thispagestyle{empty}
\vspace*{.26\textheight}
\begin{center}
{\Large\bfseries Appendix A}\\[1.2em]
{\huge Gaussian Gabor frame bounds\\[.35em]at every density}\\[1.2em]
The complete English research preprint, original theorem numbering.
\end{center}
\input{appendix-gabor}

\clearpage
\phantomsection
\addcontentsline{toc}{section}{Appendix B. Expanded Abrikosov manuscript}
\thispagestyle{empty}
\vspace*{.26\textheight}
\begin{center}
{\Large\bfseries Appendix B}\\[1.2em]
{\huge Expanded Abrikosov manuscript}\\[1.2em]
The English 8 December revision, original theorem numbering; pages are typeset continuously in this edition.
\end{center}
\input{appendix-abrikosov}
\end{document}

%% file: appendix-macros.tex
\newcommand{\gobblecontents}[3]{}
\newcommand{\GabR}{\mathbb R}
\newcommand{\GabZ}{\mathbb Z}

\newcommand{\Gabii}{\mathrm i}
\newcommand{\Gabeps}{\varepsilon}

\newcommand{\GabVar}{\operatorname{Var}}

\newcommand{\GabcD}{\mathcal D}
\newcommand{\Gababs}[1]{\lvert#1\rvert}
\newcommand{\Gabnorm}[1]{\lVert#1\rVert}
\newtheorem{GabThm}{Theorem}

\newtheorem{GabLem}[GabThm]{Lemma}

\newcommand{\Abrav}[1]{\left\langle #1\right\rangle}
\newcommand{\AbrR}{\mathbb R}\newcommand{\AbrC}{\mathbb C}\newcommand{\AbrZ}{\mathbb Z}\newcommand{\AbrE}{\mathbb E}\newcommand{\Abrdif}{\,d}
\newcommand{\AbrRea}{\operatorname{Re}}\newcommand{\AbrIma}{\operatorname{Im}}
\newcommand{\Abrcurl}{\operatorname{curl}}\newcommand{\Abrdist}{\operatorname{dist}}

\newcommand{\Abreps}{\varepsilon}
\newcommand{\Abrpbar}{\partial_{\bar z}}
\newtheorem{AbrThm}{Theorem}[section]\newtheorem{AbrLem}[AbrThm]{Lemma}\newtheorem{AbrProp}[AbrThm]{Proposition}\newtheorem{AbrCor}[AbrThm]{Corollary}

%% file: appendix-gabor.tex
\clearpage
\begingroup
\let\addcontentsline\gobblecontents
\setcounter{section}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{equation}{0}
\begin{center}{\Large\bfseries Hexagonal optimality of both Gaussian Gabor frame bounds at every density\par}\smallskip Ma Yicen --- 4 December 2026\end{center}

\begin{quote}\small\textbf{Abstract. }
For the normalized Gaussian on the real line, we give a computer-assisted proof that the hexagonal lattice uniquely maximizes the sharp lower Gabor frame bound and uniquely minimizes the sharp upper bound among planar lattices of any fixed real density greater than one. This establishes the generalized Strohmer--Beaver conjecture in the form formulated by Faulhuber. The proof combines a Bargmann--Fock representation near critical density, variational estimates and validated spectral enclosures on bounded density intervals, and a first-shell comparison at high density. At density three and above the lattice comparison has an analytic proof with a quantitative stability bound. At density three we also give a theta-series expression for the optimal condition number, which lies between \(1.04004191152\) and \(1.04004191154\).
\end{quote}

\section{Introduction}
For \(g(t)=2^{1/4}e^{-\pi t^2}\) and a full-rank lattice \(\Lambda\subset\GabR^2\), let \(A_\Lambda,B_\Lambda\) denote the largest lower and smallest upper constants in
\[
 A_\Lambda\Gabnorm f_2^2\le
 \sum_{(x,\omega)\in\Lambda}
 \bigl|\langle f,e^{2\pi\Gabii\omega(\cdot)}g(\cdot-x)\rangle\bigr|^2
 \le B_\Lambda\Gabnorm f_2^2\qquad(f\in L^2(\GabR)).
\]
The Gaussian frame criterion gives \(A_\Lambda>0\) if \(\delta=\operatorname{covol}(\Lambda)^{-1}>1\) \cite{A:Lyubarskii,A:SeipWallsten}. The frame operator then has condition number \(\kappa_\Lambda=B_\Lambda/A_\Lambda\). Strohmer and Beaver proposed the hexagonal lattice as the optimizer of this ratio \cite{A:StrohmerBeaver}. Faulhuber formulated the separate optimization of both bounds in \cite[Conjecture~6.1]{A:FaulhuberThesis}. For even integer densities, the upper bound follows from Montgomery's theta minimization \cite{A:Montgomery,A:FaulhuberUpper}, and the lower bound follows from the inhomogeneous Gaussian lattice-sum maximum theorem of B\'etermin, Faulhuber and Steinerberger \cite[Appendix~A.1]{A:BFS}. For rectangular lattices at integer redundancies, see \cite{A:FaulhuberSteinerberger}.

\begin{GabThm}\label{A:thm:main}
Let \(\delta>1\) be real and let \(H_\delta\) be the hexagonal lattice of covolume \(1/\delta\). For every lattice \(\Lambda\) of covolume \(1/\delta\) that is not congruent to \(H_\delta\),
\[
 A_\Lambda<A_{H_\delta},\qquad B_\Lambda>B_{H_\delta}.
\]
In particular \(\kappa_\Lambda>\kappa_{H_\delta}\). Congruence is Euclidean and the two extremizers are unique up to congruence.
\end{GabThm}

Write \(h=\sqrt3/2\). In reduced shape coordinates \(x+\Gabii y\) of \(\sqrt\delta\Lambda\), define
\begin{equation}\label{A:eq:u}
 u^2=\frac{(x-1/2)^2+(y-h)^2}{yh}.
\end{equation}
The proof also gives explicit bounds away from equality.
\begin{GabThm}\label{A:thm:stability}
Under the hypotheses of Theorem~\ref{A:thm:main}, if \(129/128\le\delta\le9/8\), then
\[
 \min\{A_{H_\delta}-A_\Lambda,B_\Lambda-B_{H_\delta}\}
 >2^{-20}\delta\min\{u^2,1\}.
\]
If \(\delta\ge3\), the same minimum exceeds \(\delta e^{-\pi\delta/\sqrt3}\min\{u^2,1\}/20\), and
\[
 \kappa_\Lambda-\kappa_{H_\delta}>\frac{e^{-\pi\delta/\sqrt3}}{10}\min\{u^2,1\}.
\]
The assertions for \(\delta\ge3\) follow from analytic estimates.
\end{GabThm}
\begin{GabThm}\label{A:thm:three}
Set \(q=e^{-\pi\sqrt3}\) and \(d(z)=\sum_{m,n\in\GabZ}(-z)^{m^2+mn+n^2}\). At density three,
\[
 A_{H_3}=3d(q),\qquad B_{H_3}=\tfrac32(3d(q^3)-d(q)),\qquad
 \min_{\operatorname{dens}(\Lambda)=3}\kappa_\Lambda=\frac{3d(q^3)}{2d(q)}-\frac12.
\]
The last expression lies in \((1.04004191152,1.04004191154)\).
\end{GabThm}

\section{Two spectral representations}\label{A:sec:model}
Write \(L=\sqrt\delta\Lambda=(\GabZ+(x+\Gabii y)\GabZ)/\sqrt y\), with \(0\le x\le1/2\) and \(x^2+y^2\ge1\). Rotation and reflection preserve the bounds by metaplectic covariance and complex conjugation, since the Gaussian is preserved by rotations up to phase. Put \(b_L(v)=(m+n(x+\Gabii y))/\sqrt y\) for \(v=(m,n)\), \(r_L(v)=\pi|b_L(v)|^2/2\), \(c_v=h|b_L(v)|^2\) and \(K(v)=m^2+mn+n^2\). Let \(H\) denote the unit-area hexagonal lattice. At \(L=H\), \(c_v=K(v)\). We use \(\mu=\pi/\sqrt3\), \(\lambda=\mu\delta\), \(q=e^{-\lambda}\), and \([v,w]=\det(v,w)\).

The symplectic dual of a planar lattice \(\Lambda\) is \(\delta\Lambda\), as follows by pairing the two basis vectors. With Weyl shifts \(\rho(x,\omega)f(t)=e^{2\pi\Gabii\omega(t-x/2)}f(t-x)\), the Gaussian ambiguity function is \(e^{-\pi|(x,\omega)|^2/2}\). Janssen's representation \cite{A:Janssen} and the determinant-one map between the bases of \(L\) and \(H\) give a common operator model
\begin{equation}\label{A:eq:weyl}
 F_L=I+qT_L,\qquad
 T_L=\sum_{v\ne0}e^{-\lambda(c_v-1)}W_v,\qquad
 W_vW_w=e^{\pi\Gabii\delta[v,w]}W_{v+w},\quad W_v^*=W_{-v}.
\end{equation}
One can use complex conjugation to fix the displayed sign of the multiplier. The spectrum of \(F_L\) is that of the frame operator divided by \(\delta\). Write \(\alpha_L=A_\Lambda/\delta\), \(\beta_L=B_\Lambda/\delta\), and \(a_L,b_L\) for the endpoints of \(T_L\), using \(b_L(v)\) only for a lattice vector when the argument is given. Let \(e_-=a_H\), \(e_+=b_H\) and
\[
 \Delta_-=e_--a_L,\qquad \Delta_+=b_L-e_+.
\]
The differences of physical bounds are \(\delta q\Delta_\pm\). All series of operators here are absolutely convergent in operator norm. A repeated tail estimate is
\begin{equation}\label{A:eq:tail}
 \sum_{K(v)\ge n}K(v)^j e^{-rK(v)}
 \le\frac{16n^{j+1}e^{-rn}}{1-(1+1/n)^{j+1}e^{-r}},
\end{equation}
when the denominator is positive. Indeed \(m^2+n^2\le 2K(v)\), so there are at most \(16k\) points at level \(k\). The ratio between successive summands of the resulting majorant decreases.

\subsection{The critical symbol}
Put \(\Gabeps=\delta-1\), \(s_v=(-1)^{m+n+mn}\), and \(\sigma(b,z)=\Im(\overline b z)\). Define
\begin{equation}\label{A:eq:symbol}
 p_L(z)=\sum_v s_v e^{-r_L(v)}e^{2\pi\Gabii\sigma(b_L(v),z)}
 =\sqrt{2y}\,e^{-2\pi(\Im z)^2}|\vartheta_1(\sqrt y\,z;x+\Gabii y)|^2.
\end{equation}
Here \(\vartheta_1(w;\tau)=-\Gabii\sum_{j\in\GabZ}(-1)^j e^{\pi\Gabii\tau(j+1/2)^2+2\pi\Gabii(j+1/2)w}\). To verify the identity, write \(w=\sqrt y\,z=s+t\tau\). In the \((m,n)\) Fourier coefficient the integration in \(s\) fixes the difference of the theta indices at \(\ell=-n\). With \(a=j+1/2+\ell/2+t\), the \(t\)-integrals combine into the Gaussian Fourier integral
\[
 (-1)^{\ell+m+m\ell}\sqrt{2y}\,e^{-\pi y\ell^2/2}
 \int_{\GabR} e^{-2\pi ya^2-2\pi\Gabii(m-\ell x)a}\,da
 =s_ve^{-r_L(v)}.
\]
In particular \(p_L\ge0\), \(p_L(0)=0\), and the simple theta zeros give precisely the quadratic zeros at \(L\).

Use the Fock probability measure \(d\gamma_\Gabeps=e^{-\pi|z|^2/\Gabeps}dA(z)/\Gabeps\), and denote Toeplitz compression to its entire subspace by \(\mathcal T_\Gabeps\). The reproducing kernel gives
\[
 \mathcal T_\Gabeps(e^{2\pi\Gabii\sigma(b,\cdot)})=e^{-\pi\Gabeps|b|^2/2}D_{\Gabeps b},
 \qquad D_af(z)=e^{\pi z\overline a/\Gabeps-\pi |a|^2/(2\Gabeps)}f(z-a).
\]
In this model \(s_vD_{\Gabeps b_L(v)}\) has the multiplier in \eqref{A:eq:weyl}. To compare spectra of the two representations, Weyl conjugation in each model implements arbitrary phase shifts on the two generators. Haar averaging gives a faithful state that takes the constant Fourier coefficient. For a positive operator, faithfulness follows by integrating nonnegative continuous vector expectations of its phase translates. Corresponding powers in the two models have equal constant coefficients. Their scalar spectral measures therefore coincide by polynomial density on a compact interval, and faithfulness gives equality of the full spectra. This establishes the equivalence with \(\mathcal T_\Gabeps(p_L)\) at every real \(\delta>1\).

The coherent state centered at \(z_0\) has expectation \(\int p_L(z+z_0)d\gamma_\Gabeps(z)\). In particular
\begin{equation}\label{A:eq:coherent}
 \alpha_L\le a_L^0=\sum_v s_v e^{-(1+2\Gabeps)r_L(v)}.
\end{equation}
For the upper endpoint we use the circumcenter of the triangle with vertices \(0,b_L(1,0),b_L(0,1)\). Its second basis coordinate is \(b_2=(x^2-x+y^2)/(2y^2)\), and its first is \(1/2-xb_2\). The resulting expectation is denoted by \(b_L^0\). At \(H\) this center is \(z_*=(b_H(1,0)+b_H(0,1))/3\).

\subsection{Extremal states and a cusp estimate}
A state attaining either endpoint on \(T_H\) exists by weak-star compactness. Average it over the sixty-degree rotations of \(H\), which preserve \eqref{A:eq:weyl}. Its GNS cyclic vector \(\xi\) satisfies \(T_H\xi=e_\pm\xi\) by the spectral theorem. Each moment \(p_v=\varphi(W_v)\) is real and constant on its rotation orbit. These facts apply equally to spectral endpoints that are not eigenvalues in the original representation.

Averaging the phase of the second generator leaves the commutative part on the first generator. The spectrum of the latter generator is the unit circle by the availability of arbitrary phase shifts. Set \(\eta=e^{-\lambda h/y}\). Evaluating this average at \(1\) and \(-1\) gives
\begin{equation}\label{A:eq:cusp}
 \beta_L\ge 1+2\eta+2\eta^4,\qquad
 \alpha_L\le\vartheta_4(\eta)\le 1-2\eta+2\eta^4 .
\end{equation}
The product for \(\vartheta_4(\eta)=\prod_{j\ge1}(1-\eta^{2j})(1-\eta^{2j-1})^2\) gives monotonicity in \(\eta\). Thus for \(y\ge Y\), the right sides can be evaluated at \(\eta_0=e^{-\lambda h/Y}\). When used below, a sharper lower-end bound at \(Y\) adds \(-2\eta_0^9+2\eta_0^{16}\).

\section{First-shell comparison and the density-three value}\label{A:sec:high}
Let \(q=e^{-\lambda}\), and let \(r_k\) be the number of vectors of hexagonal squared length \(k\). The first shell has six vectors and the next two nonempty shells have \(k=3,4\) and also have six vectors. Consequently the absolute sum of higher-shell weights of \(T_H\) is at most
\[
 E(q)=6q^2+6q^3+\frac{80q^4}{1-6q/5}.
\]
Write \(p_1^{(+)}=\varphi_+(W_{1,0})\) and \(p_1^{(-)}=-\varphi_-(W_{1,0})\). The one-dimensional trials \eqref{A:eq:cusp} at \(H\) and the tail give both \(p_1^{(\pm)}\ge(2-2q^3-E(q))/6>0.33\) for \(\delta\ge5/3\). If
\[
 D_\lambda=\sum_{K(v)=1}\big(e^{-\lambda(c_v-1)}-1\big),
\]
then, when \(D_\lambda>0\), the evaluation of \(T_L-T_H\) against the two extremal states yields a lower bound on both \(\Delta_\pm\) given by \(0.33D_\lambda\) minus the absolute contribution of the higher shells. Sixfold invariance allows the higher-shell contributions to be grouped by orbit before taking absolute values.

\subsection{Shape and density transfer}
The squared singular values of the unit-area basis change are \(e^t,e^{-t}\) with \(t\ge0\). The trace of its Gram matrix gives \(u=2\sinh(t/2)\) with \(u\) as in \eqref{A:eq:u}. For an appropriate axis angle \(\phi\), each squared length along the corresponding deformation path is
\[
 c_v=k(\cosh t+\sinh t\cos(2\phi_v)),\qquad k=K(v),
\]
where \(\phi_v\) is the angle between the reference vector and the axis. Fix a reference exponent \(a\) and write \(\lambda=pa\) with \(p\ge1\). Applying \(X^p\ge1+p(X-1)\) to each nearest-shell coefficient gives \(D_\lambda\ge pD_a\). When \(c_v\ge1\) on the higher shells, the Lipschitz bound of \(X\mapsto X^p\) on \([0,1]\) shows that
\begin{equation}\label{A:eq:transfer}
 0.33D_a>\sum_{K(v)\ge3}\left|e^{-a(c_v-1)}-e^{-a(K(v)-1)}\right|
 \quad\Longrightarrow\quad \Delta_\pm>0\quad(\lambda\ge a).
\end{equation}

A separate estimate retains the quadratic cancellation at \(H\). On a rotation orbit the averages of \(\cos 2\phi_v,\cos^2 2\phi_v,\cos^3 2\phi_v\) are \(0,1/2\), and a number of absolute value at most \(1/4\), respectively. Thus with \(v_0=a(\cosh t-1)\), \(w=a\sinh t\), the cubic Taylor lower bound gives
\begin{equation}\label{A:eq:D-taylor}
 D_a/6\ge e^{-v_0}(1+w^2/4-w^3/24)-1.
\end{equation}
The derivative at \(t=0\) vanishes on each higher orbit. By differentiating the orbit sums twice, their total effect in either endpoint state is at most \(t^2J(\lambda,s)/2\) for \(0\le t\le s\), where
\begin{align*}
 J(\lambda,s)=\sum_{k\ge3}r_k
 \big[(\lambda k)^2(\sinh^2s+\tfrac12\cosh^2s)+\lambda k\cosh s\big]
 e^{-\lambda(ke^{-s}-1)} .
\end{align*}
This follows from \(c_v''=c_v\), the average of \((c_v'/k)^2\), and \(c_v\ge ke^{-s}\). If \(a(3e^{-s}-1)>2\), the summands are decreasing in \(\lambda\ge a\).

\subsection{Analytic comparison at densities at least three}
Take \(a=\pi\sqrt3\in(5.44,5.45)\). If \(y\ge11/10\), set \(c=10h/11\in(0.78,0.79)\). Equation \eqref{A:eq:cusp} and the hexagonal bound \(6+E(q)\) give
\[
 \min(\Delta_-,\Delta_+)\ge 2e^{\lambda(1-c)}(1-e^{-3\lambda c})-6-E(q)>0.199.
\]
Indeed the first term exceeds \(6.2\) at \(\lambda=a\) and increases, whereas \(E(q)<0.001\). For the remaining shapes \(\cosh t\le(y+1/y)/(2h)\le7/6\), so \(0\le t<0.6\).

For \(0<t\le0.3\), we have \(v_0\le2.86t^2\), \(e^{-v_0}>0.74\), \(1/4-w/24>0.18\), and \(w\ge5.44t\). In \eqref{A:eq:D-taylor} this gives \(D_a/6>(0.74\cdot0.18\cdot5.44^2-2.86)t^2>t^2\). With \(f_k=e^{-5.44(0.74k-1)}\), the derivative bound satisfies
\[
 J(\lambda,0.3)\le21\left(54f_3+96f_4+
 \frac{2000f_5}{1-(6/5)^3e^{-5.44\cdot0.74}}\right)<1.56.
\]
Hence both improvements exceed \(1.2t^2\).

For \(0.3\le t<0.6\), the three angle cosines are the roots of \(z^3-3z/4-\zeta/4\) with \(\zeta\in[-1,1]\). The sum of \(e^{-wz}\) over the roots decreases with \(\zeta\), since its derivative at three distinct roots is one quarter of the second divided difference of the first derivative of \(e^{-wz}\). Its third derivative is negative. The minimizing cosines are therefore \(1,-1/2,-1/2\). Convexity and the two endpoint evaluations give \(\cosh t-\sinh(t)/2<0.9\). Dropping the positive contribution from the first cosine before subtracting the six reference coefficients gives \(0.33D_a\ge0.33(4e^{0.544}-6)>0.25\). Since \(c_v\ge e^{-0.6}k>0.54k\), the entire higher-shell loss is bounded by
\[
 0.001+6g_3+6g_4+\frac{80g_5}{1-(6/5)e^{-5.44\cdot0.54}}<0.23,
 \qquad g_k=e^{-5.44(0.54k-1)} .
\]
This gives \(\min(\Delta_-,\Delta_+)>0.02\). The scalar numerical inequalities in this proof follow from the adjacent alternating Taylor bounds for the exponential, after scaling its argument and squaring. The archive also checks them with rational arithmetic in \texttt{high\_density.py}.

For \(t\le0.3\), \(u^2\le1.046t^2\), and for \(t<0.6\), \(u^2<2/5\). The three regions thus yield the physical lower bound \(\delta q\min(u^2,1)/20\) of Theorem~\ref{A:thm:stability}. The phase average of \(F_H\) is \(I\), so \(A_{H_\delta}\le\delta\). Using \(A_\Lambda<A_{H_\delta}\) and \(\kappa_{H_\delta}\ge1\) in the identity
\[
 \kappa_\Lambda-\kappa_{H_\delta}=
 \frac{(B_\Lambda-B_{H_\delta})+\kappa_{H_\delta}(A_{H_\delta}-A_\Lambda)}{A_\Lambda}
\]
gives the asserted condition-number bound.

\subsection{Exact series at density three}
At \(\delta=3\) the two generators commute, with joint spectrum the full torus by phase covariance. The parity of the Weyl phase is \((-1)^{mn}\). Multiplying both generators by \(-1\) and using \(K(v)\equiv m+n+mn\bmod 2\) gives the symbol
\[
 F(\xi)=\sum_v(-q)^{K(v)}e^{\Gabii v\cdot \xi},\qquad q=e^{-\pi\sqrt3}.
\]
The first shell of \(-F\) is \(q(P^2-3)\), where \(P=|1+e^{\Gabii\xi_1}+e^{\Gabii\xi_2}|\). The remaining nonconstant terms \(R\) satisfy \(\Gabnorm R_\infty<50q^3\), \(\sup_\xi\Gabnorm{\nabla^2R(\xi)}<300q^3\) by \eqref{A:eq:tail} and \(m^2+n^2\le2K(v)\). The same coefficient bound gives
\[
 |R(\xi)-R(0)|\le 300q^3\sum_{j=1}^2(1-\cos \xi_j),
\]
by the chord inequality
\[
 1-\cos(mX+nY)\le(m^2+n^2)\big[(1-\cos X)+(1-\cos Y)\big].
\]
The latter follows from the triangle inequality for the two unit-circle chords and Cauchy--Schwarz. The first shell loses at least \(2q\sum_j(1-\cos\xi_j)\) from its value at the origin. Thus \(F\) is minimized only at \(0\).

The zeros of \(P\) are \(\pm \xi_*=\pm(2\pi/3,-2\pi/3)\). If \(P\ge1/10\), the increase of the first shell of \(-F\) above its value at these points is at least \(q/100>100q^3\). If \(P<1/10\), the reverse triangle inequality gives \(0.9<|1+e^{\Gabii\xi_j}|<1.1\). Both sines have absolute value greater than \(4/5\), and their signs are opposite since \(|\sin\xi_1+\sin\xi_2|<1/10\). Each coordinate is within \(1/7\) of its corresponding coordinate of \(\xi_*\) or \(-\xi_*\), by the mean value theorem applied to its cosine on the short arc. On the segment from that point the coordinate cosines are at most \(-5/14\), and the cosine of their difference is at most \(-3/14\). The Hessian of the first shell there is bounded below by \((5q/7)I\). Threefold rotation fixes both points on the dual torus and has no fixed tangent vector, making both points stationary for the complete symbol. The Hessian bound dominates the tail, so \(-F\) is minimized precisely there.

Finally \(\cos(2\pi(m-n)/3)=\frac32\mathbf 1_{m\equiv n\bmod3}-\frac12\). The sublattice \(m\equiv n\bmod3\) is parametrized by \((m,n)=(r-s,r+2s)\), for which \(K(m,n)=3K(r,s)\). This identifies \(F(0)=d(q)\) and \(F(\xi_*)=(3d(q^3)-d(q))/2\). Multiplication by \(3\) gives the physical bounds. Truncating each scalar sum at \(K=12\), the omitted absolute tail is at most \(208z^{13}/(1-14z/13)\) for argument \(z=q,q^3\). Outward evaluation gives the interval in Theorem~\ref{A:thm:three}.

\section{Comparison near the critical density}\label{A:sec:critical}
Write \(p=p_H\), \(M=p(z_*)\), and \(a=\lim_{z\to0}p(z)/|z|^2\).
The theta modulus in \eqref{A:eq:symbol} factors as
\[
 p(z)=a|z|^2e^{-\pi|z|^2}|g_0(z)|^2,\qquad
 p(z_*+z)=M e^{-\pi|z|^2}|f_0(z)|^2
\]
with entire factors normalized to one at zero. Only powers divisible by six occur in \(g_0\), and only powers divisible by three occur in \(f_0\). Indeed the respective rotations preserve the real analytic symbols and the radial factors, so holomorphic uniqueness and normalization give the stated invariances. With \(w_v=s_ve^{-\mu K(v)}\), \(b_v=b_H(v)\), and \(\chi_v=e^{2\pi\Gabii(m-n)/3}\), the complexified identities give
\[
 M f_0(z)=\sum_v w_v\chi_v e^{\pi\overline b_vz},\qquad
 az g_0(z)=\pi\sum_v w_v(z-b_v)e^{\pi\overline b_vz},
 \qquad a/\pi=-2\sum_v\mu K(v)w_v .
\]
For the first identity set \(\overline z=0\). For the second differentiate \(e^{\pi z\overline z}p(z)\) once in \(\overline z\) and then set \(\overline z=0\).

\begin{GabLem}\label{A:lem:coherent-error}
For \(0<\Gabeps\le5/128\) one has
\[
 0\le a_H^0-\alpha_H<\Gabeps/31250,\qquad 3\Gabeps<\alpha_H\le a_H^0<3.91\Gabeps .
\]
For \(0<\Gabeps\le1/128\) one also has \(0\le\beta_H-b_H^0<10\Gabeps^2\).
\end{GabLem}

\begin{proof}
For the lower endpoint put \(R=27/64\), \(E=5/128\), \(x_*=\pi R^2/E\) and \(x_R=\pi R^2/\Gabeps\). The sixth coefficient of \(g_0\) is
\[
 \frac{\pi}{a\,6!}\sum_v w_v(\pi\overline b_v)^6(1-\pi|b_v|^2/7).
\]
Use this coefficient explicitly and the Cauchy bound
\(G=(\pi/a)\sum_v|w_v|(1+|b_v|)e^{\pi|b_v|}\) on the unit circle for subsequent coefficients. Thus on \(|z|\le R\), \(|g_0(z)-1|\le L_0 |z|^6\), where \(L_0=|[z^6]g_0|+G R^6/(1-R^6)<0.784\). It follows that \(p\ge c|z|^2\) there, where \(c=ae^{-\pi R^2}(1-L_0R^6)^2\).

On the disk normalize the restricted Fock measure to probability. The \(|z|^2\) moment in the normalized monomial \(z^j\) is \(\Gabeps m_j(x_R)/\pi\), with
\[
 m_j(x)=\frac{\int_0^x v^{j+1}e^{-v}\,dv}{\int_0^x v^je^{-v}\,dv}.
\]
It increases in \(x\) by truncation monotonicity, and in \(j\) by the covariance of increasing functions under a radial probability measure. The normalized constant has energy \(v_0<3.92\Gabeps\), since \(a_H^0<3.91\Gabeps\) by \eqref{A:eq:coherent} and \(p(0)=0\). The radial slopes \(cm_1(x_*)/\pi>4.2734\) and \(cm_6(x_*)/\pi>14.7333\) separate the constant from all nonconstant sectors. Only \(z^6,z^{12},\ldots\) can couple to it, and that sector has a gap of at least \(g\Gabeps\) above \(v_0\), with \(g=cm_6(x_*)/\pi-3.92>10\). The nonradial part is bounded in absolute value by \(B|z|^8\), with \(B=a(2L_0+L_0^2R^6)\). Its projection onto positive holomorphic powers has squared norm at most half its squared norm, since the function is real and the positive holomorphic and antiholomorphic powers are orthogonal. Completing the square therefore loses at most
\[
 \frac{B^2\,8!(\Gabeps/\pi)^8}{2(1-e^{-x_R})g\Gabeps}
\]
from \(v_0\). The difference \(a_H^0-v_0\) is at most \(P_0e^{-x_R}\), \(P_0=\sum_v|w_v|<2.009\). On the complement of the disks of radius \(R\) centered at \(H\), \(p>1.1596>3.92E\). Magnetic translations carry the disk estimate to every lattice point and the disks are disjoint. Adding these estimates, the loss divided by \(\Gabeps\) is at most
\[
 P_0e^{-x_*}/E+\frac{B^2\,8! E^6}{2\pi^8(1-e^{-x_*})g}<1/31250 .
\]
The circle average of \(|g_0|^2\) is at least one, so \(a_H^0\ge a\Gabeps/(\pi(1+\Gabeps)^2)\), which yields \(\alpha_H>3\Gabeps\).

For the upper endpoint use \(V(z)=M-p(z_*+z)\), disks of radius \(1/6\) at the translates of \(\pm z_*\), and \(E=1/128\). Directly bounding the Taylor series for \(f_0\) using the third coefficient and the terms of order six and higher gives
\[
 |p(z_*+z)-Me^{-\pi|z|^2}|\le12|z|^3,\qquad
 V(z)\ge(19/8)|z|^2
\]
on the disk. The disk constant has energy at most \(M\Gabeps\) by circle averaging, and the radial slopes of \(z\) and \(z^3\) are greater than \(1.5106\) and \(2.9961\) respectively. Thus the constant couples only to a sector that is higher by \(1.5\Gabeps\). The off-diagonal squared norm is at most \(12^2\,6(\Gabeps/\pi)^3/(2(1-e^{-x_*}))\), now with \(x_*=\pi(1/6)^2/E\). Completing the square and adding the disk tail, bounded by \(Me^{-x_R}/(1-e^{-x_R})\), loses less than \(9.626\Gabeps^2\). On the complement \(V>1/64>M E\). This gives the required upper estimate. The scalar checks in this proof sum the explicit Fourier series with \eqref{A:eq:tail}. For the disk complements the checks use periodic boxes with the second-derivative interpolation error. The corresponding programs are specified in Section~\ref{A:sec:validation}.
\end{proof}

\subsection{Exterior shapes}
For a heat parameter \(d\), define
\[
 D_d(L)=-2\sum_v s_vr_L(v)e^{-dr_L(v)},\qquad
 C_d(L)=\sum_v s_ve^{-dr_L(v)}\cos(2\pi((m+nx)b_2-n/2)).
\]
By \(p_L(0)=0\), \(a_L^0/\Gabeps=\int_0^1D_{1+2s\Gabeps}(L)\,ds\). Also \(b_L^0=C_{1+2\Gabeps}(L)\). Write \(U=5/128\). On the reduced domain with \(u>U\), the validated inequalities are
\begin{align}
 D_d(H)-D_d(L)&>1/1024 & (y\le4,\ 1\le d\le65/64),\\
 C_d(L)-C_d(H)&>10/128^2 & (y\le9/8,\ 1\le d\le65/64),\\
 D_d(H)-D_d(L)&>1/4096 & (y\le4,\ 1\le d\le69/64).\label{A:eq:far-lower}
\end{align}
These follow by bisection in shape and interval bounds in \(d\), as described in Section~\ref{A:sec:validation}. They imply both exterior improvements for \(0<\Gabeps\le1/128\) in the indicated compact regions. For \(1/128\le\Gabeps\le5/128\), the last inequality and Lemma~\ref{A:lem:coherent-error} give \(\alpha_H-\alpha_L>\Gabeps(1/4096-1/31250)>2^{-20}\).

For \(y\ge9/8\) and \(\Gabeps\le1/128\), \eqref{A:eq:cusp} gives \(\beta_L\ge1+2\exp(-\pi(1+\Gabeps)/(2y))>M\). For \(y\ge4\) and \(0<\Gabeps\le5/128\), insert the sine expansion of the odd theta function in the expectation at zero. For \(b=j+1/2\) use \(|\sin z|\le|z|e^{|\Im z|}\), the triangle inequality in \(L^2(d\gamma_\Gabeps)\), and
\(4\pi b\sqrt y\,r\le\pi r^2/(2\Gabeps)+8\pi\Gabeps b^2y\). Summing with \(j(j+1)\ge2j\) gives
\[
 \alpha_L/\Gabeps\le16\pi\sqrt2\, y^{3/2}e^{-D\pi y/2}
 \left(\frac{1+e^{-2D\pi y}}{(1-e^{-2D\pi y})^2}\right)^2,\qquad D=27/32.
\]
The right side decreases from \(y=4\), where it is less than \(2.835\). This gives the lower comparison in the cusp and the bound \(2^{-20}\) on \(\alpha_H-\alpha_L\) there when \(\Gabeps\ge1/128\).

\subsection{Local lower comparison near density one}
On the fixed Fock space use the reference characters \(e_v(z)=e^{2\pi\Gabii\sigma(b_H(v),z)}\). Write \(F_L=\mathcal T_\Gabeps(P_L)\), where the coefficient of \(e_v\) is \(w_v\exp(-\lambda(c_v-K(v)))\). For some axis angle \(\theta\), if \(\phi_v\) is the direction of the reference vector, then
\begin{equation}\label{A:eq:shape}
 c_v=k[1+u^2/2+u\sqrt{1+u^2/4}\cos(2\phi_v+\theta)] .
\end{equation}
Average \(P_L\) over rotations and let \(H_0=(\overline P_L-p)/u^2\). Its coefficient at \(v\ne0\) is \(w_v m\), with
\begin{equation}\label{A:eq:m}
 m=-\tfrac A2 E_1(v_0)+e^{-v_0}A^2g_1G(w,\zeta),\quad
 A=\lambda k,\ \ v_0=Au^2/2,\ \ g_1=1+u^2/4,\ \ w=-Au\sqrt{g_1}.
\end{equation}
Here \(E_1(s)=(1-e^{-s})/s\), \(G(w,\zeta)=(\frac13\sum_{j=0}^2e^{wd_j}-1)/w^2\), and \(d_j\) are the three cosines in the orbit, with \(d_j^3-3d_j/4=\zeta/4\), \(\zeta=\cos(6\phi_v+3\theta)\). All expressions extend to \(u=0\) by cancellation of the linear term. The averaged powers of \(d_j\) start with \(1,0,1/2\) and obey the recurrence of their cubic.

For \(0\le u\le U\), \(0\le\Gabeps\le1/128\), the certificate checks \(\partial_\Gabeps H_0(0)<-0.9338\) and
\begin{equation}\label{A:eq:origin}
 (c p-H_0)(z)\ge(c p-H_0)(0),\qquad c=7/32 .
\end{equation}
At \(\Gabeps=0\), \(H_0(0)=0\) because the critical symbol vanishes at the lattice origin for all shapes. Applying Toeplitz positivity and \(\varphi_-\) to \eqref{A:eq:origin} proves
\[
 \alpha_L-\alpha_H\le u^2(c\alpha_H-0.9338\Gabeps)<-3\Gabeps u^2/40.
\]
To check \eqref{A:eq:origin}, expand in \(1-\cos(2\pi(mX+nY))\) with coefficient \(w_v(m-c)\). The derivatives of the Gaussian in \eqref{A:eq:shape} bound the absolute tails of \(w_vm\) and \(w_v\partial_\Gabeps m\) by \(4k^2e^{-1.7k}\) and \(30k^3e^{-1.7k}\) per vector for \(k\ge25\). The chord inequality in Section~\ref{A:sec:high} absorbs the omitted terms into the first shell. For the finite lower polynomial, rotation gives second and fourth moments \(2kR_0^2/3\) and \(2k^2 R_0^4/3\), with \(R_0^2=X^2-XY+Y^2\). Taylor's cosine bounds give a lower bound \(C_2R_0^2-C_4R_0^4\), where \(C_2>0.5156\) and \(C_4<37.587\). The remaining phase cells are covered by periodic interpolation.

\subsection{Local upper comparison near density one}
Let \(D=T_L-T_H\), \(\dot T=\partial_uT_L|_{0}\), and let \(a_j\), \(0\le j<6\), be the first-shell vectors listed cyclically. Put
\[
 S=\sum_j\sin(2\phi_{a_j}+\theta)W_{a_j},\quad
 \GabcD(X)=\Gabii[S,X]/\sin(\pi\delta).
\]
For any \(s>0\), use the trial state on \(e^{su\GabcD}T_L\). Since \(\varphi_+(\GabcD T_H)=0\), its quadratic expansion gives
\begin{equation}\label{A:eq:unitary}
 \Delta_+/u^2\ge\varphi_+(D/u^2+s\GabcD\dot T+s^2\GabcD^2T_H/2)
 -sE_1'-s^2E_2'-s^3E_3'.
\end{equation}
The errors bound \(\Gabnorm{\GabcD(D/u-\dot T)}\), \(\Gabnorm{\GabcD^2D}/2\), and \(u\Gabnorm{\GabcD^3T_H}/6\), respectively, by the integral remainder and isometric conjugation. The quotient \(s_j=\sin(\pi\delta j)/\sin(\pi\delta)\) extends to integer \(\delta\), with \(|s_j|\le |j|\). After rotation averaging the two commutator terms, before taking expectations, are given by
\begin{align*}
 C&=\sum_{v\ne0,j}-2h\lambda q^{k-1}[a_j,v](a_j\cdot v)s_{[a_j,v]}W_{a_j+v},\\
 J&=-\sum_{v\ne0,j,l}d_{jl}q^{k-1}s_{[v,a_l]}s_{[a_j,v+a_l]}W_{a_j+v+a_l}.
\end{align*}
Here the dot product uses unit first-shell length, \(d_{jl}=1\) if \(j-l\) is divisible by three and \(-1/2\) otherwise. These formulas use the averaged sine-cosine product and the identity \([W_a,W_v]=2\Gabii\sin(\pi\delta[a,v])W_{a+v}\).

Take \(s=5/32\). Truncate each of the three terms in \eqref{A:eq:unitary} at input \(k\le24\). Replacing an output coefficient of \(W_v\) by its product with \(s_v e^{\Gabeps\mu K(v)}\) produces a scalar polynomial \(P_{24}\) whose Toeplitz compression is the finite operator. Let \(p_{24}\) be the truncation of \(p\). With \(S_j(b)=\sum_{k\ge25}r_k k^j e^{-bk}\), an operator-norm bound for the omitted terms including \(24(p-p_{24})\) is \(T_{\rm err}=5000S_2(1.7)+24S_0(\mu)\). The scalar check is
\[
 P_{24}+24[M(1-\Gabeps)-p_{24}]-sE_1'-s^2E_2'-s^3E_3'-T_{\rm err}>2/3
\]
on the full torus, uniformly in the local shape and density intervals. A bound for the \(j\)-fold normalized commutator acting on \(W_v\) is \(N_j(v)\), where \(N_0(v)=1\) and \(N_{j+1}(v)=\sum_l2|[a_l,v]|N_j(v+a_l)\). This bounds the errors by the Gaussian derivative sums with factors \(U/2,U/2,U/6\), respectively. Taking the positive compression and evaluating the inequality at \(\varphi_+\), use \(\beta_H\ge M/(1+\Gabeps)\ge M(1-\Gabeps)\) to get \(\beta_L-\beta_H>(2/3)q u^2\). Together with the lower local estimate and exterior comparisons this proves both strict inequalities on \((1,129/128]\).

\section{Validated comparison on bounded intervals}\label{A:sec:validation}
The finite certificates establish the inequalities below on closed intervals. The second column counts the cells used for separate frame-bound comparisons.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Density range & Cells & Method \\
\midrule
\((1,129/128]\) & boxes to \(\Gabeps=0\) & Fock symbols \\
\([129/128,9/8]\) & 480 & state and fibre trials \\
\([9/8,1707/1024]\) & 555 & variance and fibre trials \\
\([5/3,19/10]\), in \(P\) & 61 & finite fibre trials \\
\([5/3,\infty)\), outside the preceding case & shape boxes & density transfer \\
\bottomrule
\end{tabular}
\end{center}
The third-row verifier checks 619 intervals in total, starting at \(\delta=17/16\). Its separate endpoint comparisons start at \(i/1024\) with \(i=1152\). The bounded transfer rectangle \(P\) is defined below. We give the spectral enclosures and the mathematical implications of the checks.

\subsection{Finite-fibre enclosures}\label{A:sec:fibres}
Use Weyl directions \((0,-\delta)\), \((1,0)\) in \eqref{A:eq:weyl} and decompose the real line modulo integers. The fibres on \(\ell^2(\GabZ)\) are
\begin{equation}\label{A:eq:fibre}
 T_L(s)_{j+n,j}=\sum_{m:(m,n)\ne(0,0)}
   e^{-\lambda(c_{mn}-1)}e^{2\pi\Gabii m(s-\delta(j+n/2))}.
\end{equation}
The phase \(s\) traverses the entire circle because \(\delta>1\). At fixed density the map is norm continuous in \(s\), so a trial at any phase bounds a spectral endpoint. Truncation after \(K=k_0\), if \(c_v\ge dK(v)\), costs at most
\[
 R(d,\lambda,k_0)=
 \frac{16(k_0+1)e^{-\lambda(d(k_0+1)-1)}}{1-\frac{k_0+2}{k_0+1}e^{-\lambda d}}
\]
by \eqref{A:eq:tail}. All uses have positive denominators.

Let \(N=2J+1\), \(M^N_L(s,\delta)\) be the truncated block on \([-J,J]\), and \(\sum'\) denote the retained frequencies. The translated windows
\(\chi_l=\sqrt{2/(N+1)}\sin(\pi(l+1)/(N+1))\), \(0\le l<N\), with zero extension, have pointwise squared sum one. Windowing a quadratic form multiplies its \(n\)-th diagonal by \(\sum_l\chi_l\chi_{l+n}\), differing from one by
\[
 \tfrac12\Gabnorm{\chi(\cdot+n)-\chi}_2^2
 \le \frac{\pi^2 n^2}{2(N+1)^2}.
\]
Every window block is a phase shift of the same finite problem. Hence outer spectral enclosures from the finite block extrema incur errors at most \(R\) and
\(\pi^2\sum' n^2 e^{-\lambda(c_v-1)}/(2(N+1)^2)\).
A finite vector extended by zero gives a one-sided trial bound with truncation error \(R\).

For a phase step \(\ell_s\) and density step \(\ell_\delta\), the two interpolation errors for the block are bounded by
\begin{equation}\label{A:eq:interpolation}
 \frac{\ell_s^2}{8}\sum' w_v(2\pi m)^2,\qquad
 \frac{\ell_\delta^2}{8}\sum' w_v[\mu^2(c_v-1)^2+(2\pi mJ)^2],
 \qquad w_v=e^{-\lambda(c_v-1)}.
\end{equation}
Indeed \(\Gababs{j+n/2}\le J\) on each retained entry and the squared modulus of a complex coefficient \(a+\Gabii b\) is \(a^2+b^2\). Apply the scalar second-derivative interpolation estimate to all unit-vector quadratic forms, once in each variable. At phase grid points we verify positive definiteness of the two threshold matrices by interval Schur-complement elimination. Reflection \(j\mapsto-j\) gives the same spectra at \(s\) and \(-s\). For the band of 480 subintervals \(k_0=21,N=145,\ell_s=1/256,\ell_\delta=1/16384\). There are \(1921\cdot129\cdot2=495618\) threshold matrices. The older \(1/1024\) grid uses \(N=37\) and 64 phases, with an auxiliary \(1/4096\) grid using \(N=73\) and 128 phases. In the bounded transfer rectangle below the choices are \(k_0=12,N=17\) and 32 phases.

\subsection{Necessary moment constraints}
Take a rotation-averaged state at \(e=e_\pm\) and write \(p_v=\varphi(W_v)\). On the shells \(k=1,3,4\) the moments are constant, denoted \(p_1,p_3,p_4\). The first-shell Gram matrix of \(W_{a_j}\xi\) is circulant and its eigenvalues are
\[
 b_j=1+2p_1\cos(\pi\delta+j\pi/3)
       +2p_3\cos(\pi\delta+2j\pi/3)+(-1)^j p_4,\qquad 0\le j<6.
\]
Thus \(b_j\ge0\), and adjoining \(\xi\) gives \(b_0\ge6p_1^2\). If \(P_1=\sum_{K(v)=1}W_v\), then
\[
 6(b_0-6p_1^2)=\GabVar_\varphi(P_1)=\GabVar_\varphi(T_H-P_1)\le E_*^2,\qquad
 E_*=6q^2+6q^3+\frac{112q^6}{1-8q/7}.
\]
The endpoint equation also gives
\[
 |e-6(p_1+q^2p_3+q^3p_4)|\le \frac{112q^6}{1-8q/7},\qquad
 |e-6p_1|\le E_* .
\]
Together with \([-1,1]^3\) these define a bounded outer polytope after replacing the square by tangent lower bounds and a secant upper bound on the known \(p_1\) interval.

On the fine middle band, the verifier further restricts moments by
\begin{equation}\label{A:eq:moments}
 \sum_{v\ne0}q^{K(v)-1}\cos(\pi\delta[a,v])p_{v-a}=ep_a .
\end{equation}
This is the real part of the endpoint equation tested against \(W_a\xi\). Multipliers of denominator \(2^{16}\) combine these relations, with \(K>21\) tails enclosed by \eqref{A:eq:tail}. Substituting already valid moment intervals into the residual bounds gives new necessary intervals, including an interval for \(p_1+p_3+p_4\). Thus the rational multipliers supplied with the source are witness data whose residuals are each checked. To enclose the genuine feasible set, the half-space coefficients are rounded to denominator \(2^{16}\) and the right side relaxed using \(|p_j|\le1\). Cramer's rule and signed 128-bit integer arithmetic check vertex feasibility. Linear bounds valid over this larger polytope are valid for every extremal state.

\subsection{Local variational inequalities}
Write \(D=T_L-T_H\). An extremal state has \(\GabVar_\varphi(T_L)=\GabVar_\varphi(D)\). The positive operator \((b_L-T_L)(T_L-a_L)\) gives \(\GabVar_\varphi(T_L)\le(b_L-\varphi(T_L))(\varphi(T_L)-a_L)\), so with \(W\ge b_L-a_L>0\) we have
\begin{equation}\label{A:eq:variance}
 \Delta_\pm\ge \pm\varphi_\pm(D)+\GabVar_{\varphi_\pm}(D)/W .
\end{equation}
In each of the three low shells write the average coefficient difference as \(u^2m_k\), and its nonconstant root-mean-square as \(uz_k\), from \eqref{A:eq:shape}. With \(A=\lambda k,\ v_0=Au^2/2,\ w=-Au\sqrt{1+u^2/4}\), the mean is \(q^{k-1}\) times \eqref{A:eq:m}, and the variance is
\[
 z_k^2=q^{2(k-1)}e^{-2v_0}A^2(1+u^2/4)
       [4G(2w,\zeta)-2G(w,\zeta)-w^2G(w,\zeta)^2].
\]
The first and fourth shells use \(\zeta=\cos3\theta\). The third uses its negative. For the high-shell mean bound the first derivative cancels on each orbit. One can then use the same second-derivative expression as in \(J(\lambda,s)\) in Section~\ref{A:sec:high}, with the top deformation of the box as \(s\), and \(t\le u\). For the unaveraged variation, differentiating once gives the summable bound \(\lambda k e^s e^{-\lambda(ke^{-s}-1)}\) per vector after division by \(u\).

Let \(R_1\) be the nonconstant part of the first-shell difference divided by \(u\). In the GNS representation let \(P_{2,4}\) project onto the two rotation modes numbered \(2,4\). Then \(P_{2,4}\xi=0\), \(R_1\xi=P_{2,4}R_1\xi\) and
\[
 v_*=\varphi(R_1^2)=6z_1^2(1-\cos(\pi\delta)(p_1+p_3)+p_4).
\]
If \(B_*\ge\Gabnorm{P_{2,4}(D/u-R_1)\xi}\), then projecting \(D\xi\) and applying the scalar Young inequality yield
\[
 \GabVar_\varphi(D)/u^2\ge (1-r)v_*-(1/r-1)B_*^2,\qquad 0<r\le1 .
\]
An explicit \(B_*\) is \(6(z_3+z_4)\) plus the high-shell unaveraged bound. The bound on \(W\) follows by adding \(2\Gabnorm D\) to an upper bound for \(e_+-e_-\).

The middle-band verifier also evaluates the exact normalized Rayleigh quotient of \((I\pm su R_1)\xi\). If \(L_0\ge\Gabnorm D/u\), Young's inequality with any \(\eta>0\) gives a lower bound for \(\Delta_\pm/u^2\) of
\[
 \pm\varphi_\pm(D)/u^2+
 \frac{(2s-s\eta-2s^2uL_0)v_*-sB_*^2/\eta
       \ \pm s^2\varphi_\pm([R_1,[T_H,R_1]])/2}{1+s^2u^2v_*}.
\]
For this expansion use \(\varphi(R_1)=0\), \(T_H\xi=e\xi\) and \(\Re\varphi((D/u)R_1)\ge v_*-B_*\sqrt{v_*}\). The double commutator expectation divided by two is \(\varphi(R_1(T_H-e)R_1)\). The upper end also uses \eqref{A:eq:unitary}. Both double commutators are obtained by the coefficient rule \([W_a,W_v]=2\Gabii\sin(\pi\delta[a,v])W_{a+v}\). The rotation average of the product of two coefficients of \(R_1\) is \(z_1^2 d_{jl}\), and for \(S\) it is \(d_{jl}/2\). The resulting expectations are linear in the moments. The certificate controls the truncations via \eqref{A:eq:tail} and takes lower bounds over the outer polytope. A positive numerator can be divided by a uniform upper bound for the trial-vector norm squared.

The angular variable \(\cos3\theta\) and \(u\) are subdivided into closed intervals. The continuous expressions above remain bounded at \(u=0\) by the orbit Taylor expansion. For the 480 subintervals the angular division has 16 parts and \(u\) is stepped by \(1/256\). The accepted initial intervals in \(u\) give \(\Delta_\pm>2^{-12}u^2\) separately, up to radii at least \(5/128\) and \(3/64\), respectively. On the older density grid the same variance criterion gives initial intervals for each bound.

\subsection{Exterior trials and coverage}
For each density segment, the witness files supply finite Gaussian-integer vectors and phases. A single such vector is used at both density endpoints when proving a bound on a specific shape box. Divide by its exact squared norm, enclose its weights in \eqref{A:eq:fibre} over the box, and use \eqref{A:eq:interpolation} for the interior densities. The verifier takes the tighter of direct interval evaluation and an enclosure from the midpoint and first shape derivatives. The lower-end trial is compared to a hexagonal outer lower bound, and the upper-end trial to a hexagonal outer upper bound. A box is subdivided until its required comparisons pass, or until a valid geometric exclusion or earlier comparison covers the whole box.

On the middle band apply \eqref{A:eq:cusp} at \(Y=3\) to dispose of \(y\ge3\) whenever a fibre comparison is required. For \(y\le3\), \(\cosh t\le(y+1/y)/(2h)\) gives \(u\le11/8\). By rotation and reflection it suffices to take \(0\le\theta\le\pi/3\). The enclosing variable \(\tan(\theta/2)\in[0,37/64]\) makes the sine and cosine rational functions. Geometric exclusions also use the reduced shortest squared length \(1/y\). The verifier uses 41 pairs of 29-coordinate trials per witness group. In the first 128 density segments the exterior lower comparison for \(u>5/128\) is covered by Section~\ref{A:sec:critical}. Wherever fibre or cusp comparisons are required, the middle-band verifier establishes \(\Delta_\pm>2^{-14}\) outside the corresponding local radius. There are 124159 accepted compact exterior rectangles. Since \(q>1/8\) throughout this band, the local, exterior, and coherent-state margins together give the first bound in Theorem~\ref{A:thm:stability}. In particular both strict inequalities hold on the full closed band.

On the older grid, take \(Y=7/4\) or \(5/2\), with \(u\le27/32\) or \(75/64\), respectively, and apply the same continuous trial procedure. When \(u\ge27/32\), a reduced shape can be retained only if some first-shell vector has \(c_v\le4h/7\). The trials have 21 coordinates and the file supplies 25 pairs per group. Starting at \(\delta=9/8\) the verifier requires strict improvement for each endpoint, in both the local and the exterior tests. These requirements verify both comparisons up to \(1707/1024\). The same executable checks the condition-number comparison on the older grid below \(9/8\).

\subsection{Density transfer for larger densities}
Use the first-shell method with \(a=5\pi/(3\sqrt3)\). For \(y\ge7/5\) the one-dimensional cusp bound holds by the same monotonic argument as for \(\delta\ge3\), at \(c=5h/7\). At \(0<t\le1/12\), \eqref{A:eq:D-taylor} gives \(D_a/(6t^2)>0.62\) and \(J(\lambda,1/12)<2\). To see the scalar bounds, take \(C=288/287\) and \(V=3.03C/2\). Use \(\cosh(1/12)\le C,\ \sinh(1/12)\le C/12,\ e^{-1/12}>23/25\). The two bounds follow, respectively, from
\[
 (\tfrac14-3.03C/288)(3.02)^2(1-V/144)-V>0.62
\]
and
\[
 \left[(3.03)^2C^2(1/144+1/2)+3.03C/3\right]
 \left(54f_3+96f_4+\frac{2000f_5}{1-(6/5)^3e^{-3.02(23/25)}}\right)<2
\]
with \(f_k=e^{-3.02((23/25)k-1)}\).
Because \(6(0.33)(0.62)>1\), both ends strictly improve.

For the remaining compact shape region use \([0,1/2]\times[55/64,45/32]\), where \(c_v>k/2\). Check \eqref{A:eq:transfer} with \(K\le12\), bounding the sum of omitted absolute differences by \(2^{-14}\) via \eqref{A:eq:tail}. Interval bisection at \(a\) covers all boxes except those outside the reduced region, those already local by \(u\le1/12\), and those within
\[
 P=[0,13/64]\times[31/32,5/4].
\]
Inside \(P\) the same comparison passes at \(a'=19\pi/(10\sqrt3)\). The remaining case is \(P\) with \(5/3\le\delta\le19/10\). For \(426\le i\le486\) use the cells \([i/256,(i+1)/256]\) and the fibre method of Section~\ref{A:sec:fibres}. The localization, truncation and interpolation errors for the hexagonal blocks sum to less than \(1/8\). The error for a seven-coordinate trial vector is less than \(1/64\). At the grid nodes the program checks the hexagonal thresholds with reserve \(1/8\) and checks the two trial inequalities on shape boxes with reserve \(1/64\). The 7808 matrix positivity checks and 1312 accepted trial boxes finish the range. Since \(5/3<1707/1024\), the four ranges overlap or share their endpoints. This proves Theorems~\ref{A:thm:main} and \ref{A:thm:stability}.

\subsection{Arithmetic and independent numerical checks}
Each basic operation is enclosed by rounding out to adjacent IEEE binary64 numbers. The elementary functions use Taylor remainders, scaling and squaring for exponentials, and explicit enclosures for \(\pi\) and the unit-circle grid. The builds disable fast math and fused multiply-add contraction. All endpoints of dyadic bisections are represented exactly. For the Fock symbol tests, the verifier retains Fourier pairs on finite sets and inflates the values and necessary derivatives by interval tail bounds. For the compact exterior near-critical tests, with \(j=\max(|m|,|n|)\) one has \(j^2/3<r_L<15j^2\) and the function and derivative tails are bounded by
\[
 32768\sum_{j\ge17}j^5e^{-j^2/3}
       +33^2\cdot8192\cdot16^4 e^{-60}<2^{-40}.
\]
This allows omission beyond \(j=16\), and omission within that square if \(r_L>60\) on the whole box. The phase meshes used in Section~\ref{A:sec:critical} apply the scalar version of \eqref{A:eq:interpolation} to both phase coordinates.

A separately implemented matrix assembly uses 160-bit directed MPFR arithmetic for phase factors and Gaussian weights on the 480-interval grid. For each threshold matrix \(G\) it proposes a binary Cholesky factor \(C\) for \(G-\eta I\) with \(\eta=2^{-18}\) or \(2^{-24}\). It then encloses the maximum absolute row sum of \(G-\eta I-CC^*\), bounding each complex absolute value by the sum of the absolute real and imaginary parts. This Hermitian residual has operator norm bounded by that row sum, so a row-sum bound below \(\eta\) proves \(G>0\). All 495618 thresholds pass by both methods, with maximum residual row bound \(2.49\cdot10^{-14}\) in the second implementation. The two methods share the spectral and geometric reductions above.

\section*{Reproducibility}
The accompanying archive contains the LaTeX sources, C++17 verifiers, all integer inputs, and complete execution logs. Its \texttt{certificates/} directory includes the original detailed derivations, whose locations are indexed in the archive README. The full sequence starts with \texttt{bash certificates/run\_all.sh}. The optional MPFR program repeats the scalar bounds for the middle band and the positivity tests described in Section~\ref{A:sec:validation}. Approximate eigenvalues and numerical optimization only propose witnesses. Every inequality certifying a continuum region uses outward enclosures and the analytic remainder estimates. The research manuscript and its computational proofs await independent review.

An AI assistant contributed to the development of the proof, the computational checks, and the drafting of this manuscript.

\clearpage\endgroup

%% file: appendix-abrikosov.tex
\clearpage
\begingroup
\let\addcontentsline\gobblecontents
\setcounter{section}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{equation}{0}
\numberwithin{equation}{section}\allowdisplaybreaks\setlength{\emergencystretch}{2.3em}

\begin{center}
{\huge\bfseries Triangular Abrikosov States near\\[1pt]
the Upper Critical Field\par}
\vspace{5pt}
{\large Vortex lines, rotating condensates, coupled bands and free edges\par}
\vspace{11pt}
{\normalsize Ma Yicen\par}
\vspace{4pt}
{\small Research manuscript, revised 8 December 2026\par}
\end{center}

\begin{abstract}
For the planar one-component Ginzburg--Landau Gibbs energy at fixed
$\kappa>1/\sqrt2$ and $h$ below and near $H_{c2}$, we give a
comparison identifying the bulk minimum with the one-flux triangular
branch, uniformly in the cell flux. A signed Gaussian interpolant
controls local rigidity in the lowest Landau level (LLL) and gives
the cubic energy coefficient through a variable-field comparison.
Free prisms in an axial field inherit the planar minimum exactly.
We derive a transverse-flux threshold and show that at nonzero
longitudinal wave number the translating-lattice trial admits a
strict scalar relaxation. For curved free LLL samples we obtain
perimeter-order energy gains with explicit lower bounds. A finite-moment
equality theorem identifies triangular vortex patterns in typical
microscopic bulk windows of a rapidly rotating harmonically trapped
condensate. In a symmetric two-band model we derive locking and
loss-of-locking criteria. At flux two we minimize the coupled LLL
quartic over all sections and cell shapes in the square regime. At flux three
a theta-function argument gives interlaced triangles. At fluxes four and six integer
certificates prove the interlaced-square minimum for the coupling interval
$[2/5,23/25]$. At flux five the minimizers on $[2/5,83/100]$ are congruent rhombi
with a two-fifths diagonal displacement. We identify the two-band
thermodynamic coefficient as the limit of the unrestricted LLL cell
coefficients, and prove a leading Gibbs asymptotic uniform in flux.
For total-density interactions a rank-dependent Gaussian bound is sharp
on a filled triangular cell. At half coupling the unrestricted coefficient
lies within $8.95\,10^{-136}$ of the displaced-square value. Vanishing of
two mixed holomorphic derivatives characterizes the square pair. We
determine the exact interval of static stability on every square
repetition and prove a finite-amplitude lower bound in terms of
repeated differences between occupied magnetic Bloch momenta. At
half coupling this excludes an improvement on at most three momenta or on a
four-point parallelogram with distinct side and diagonal directions.
On the aligned 16-, 36- and 64-flux squares we minimize over all
fields for $2/5\le\alpha\le23/25$. The 100-flux square has three minimizing
orientations for $9/20\le\alpha\le23/25$, including a rotated state on
five momenta per band. At half coupling, joining two pinned orientations
costs positive axial energy. Long-wave finite packets and all four-label
sets of sufficiently small diameter also obey the square comparison
inside the stability interval. On horizontal or vertical Bloch lines the
square minimizes exactly for $\alpha_{\rm L}\le\alpha\le1$. On a diagonal
the square persists up to $\alpha_{\rm U}$ and a homogeneous shear realizes
the free-period minimum above it, with a quadratic gain at onset and an
additional unitary symmetry at full repulsion. Two parallel diagonal packets
at separations from a quarter to a half turn admit square comparisons
through common order fourteen on explicit coupling intervals.
On one diagonal every Bloch occupation law occurs as a weak limit at
the square energy. We determine the exact finite-period square threshold
and the bifurcation immediately above it. In the critical scaling
$\eta=P^2(\alpha-\alpha_{\rm U})$ we classify all limiting minimizers.
A zero-winding Jacobi profile gives way to constant unit winding at
$\eta_c=0.83212810515249\ldots$. Each later change from absolute winding
$n$ to $n+1$ occurs at $E(n^2+n+1/2)$. Above the first change, ground
states on compact scaled intervals are exactly homogeneous shears for
sufficiently large finite periods. We compute the fourth-order correction
to each higher crossing and a fourth-order lower bound at the first.
At half coupling we prove the interlaced-square
minimum for two complete crossed diagonals of odd orders three through
thirteen, including resonant displacements. On parallel diagonals
we cover unbounded tangent orders of greatest common divisor at most eight,
common orders through thirty at every spacing, and arbitrary orders
at separations up to $1/500$ of a turn. A comparison using the occupied Fourier differences also covers two lines with the same arbitrarily large prime period, unbounded occupation and repeated differences. A separate estimate treats quantitatively small interference between distinct line pairs.
The last comparison extends to any number of lines with distinct nonzero
ordered transverse differences. At every separation a binary row pattern
with $2m$ interfaces costs at least $m/(9\sqrt2 P)$, with arbitrary
phases in both bands. We also minimize on complete resonant groups of
three, four, five and six lines at specified tangent orders. In the thermodynamic limit, vanishing first-line transport and
bond-phase variation suffice against an arbitrary second line. We derive
a finite-defect criterion, compute the sharp diffuse cost off resonance,
and enclose its drop at a transverse half turn. Separated clusters of up to three perturbed rows at arbitrary
internal spacings, or four consecutive rows, have strictly positive cost.
For any strict two-line improvement a tilted periodic minimizer has
minority mass exponentially localized near defects in the major line.
For arbitrary tangent orders on two lines we bound the forbidden angular
projection in the joint spatial mean and show that its observation can
require moment orders quadratic in the period.
For general two-dimensional occupations we quantify the cost of
imbalance between opposite transverse lines in the dilute limit.
\end{abstract}

\noindent\textbf{Keywords.} Abrikosov lattice, Ginzburg--Landau energy, lowest
Landau level, free edges, rotating condensates, two-band superconductivity.

\section{Introduction and variational setting}\label{B:sec:introduction}
In the mixed phase of a type-II superconductor, the zeros of the order parameter
locate the vortex cores. Abrikosov introduced periodic vortex states
\cite{B:abrikosov}. Kleiner, Roth and Autler identified the equilateral triangular
state in the upper-critical-field regime \cite{B:kra}. Rigorous near-critical
reductions to an Abrikosov problem were developed by Aftalion and Serfaty
\cite{B:as} and by Fournais and Kachmar \cite{B:fk}. Tzaneteas and Sigal constructed
the primitive-cell branches at fixed mean induction and established their
near-critical shape selection \cite{B:ts}. Montgomery's theta theorem gives
triangular optimality for the associated Gaussian sums within the Bravais
lattice class \cite{B:montgomery}. The unrestricted quartic coefficient in the
lowest Landau level also occurs in the rotating-condensate problem, where
Di Fratta and Slastikov identify it with the triangular value using a sharp
Gaussian minorant \cite{B:dfs,B:atomic}. Germain, Schwinte and Thomann
study stability for the time-dependent lowest-Landau-level equation
\cite{B:glt}.

Here the internal induction is a variable of the Gibbs energy. For a square
$Q_L=(-L/2,L/2)^2$, a fixed $\kappa>1/\sqrt2$, and $h=1-\Abreps$, set
\begin{equation}
 \mathcal G_Q(\psi,A)=\int_Q
 \left(|(\nabla-iA)\psi|^2-|\psi|^2+
 \tfrac12|\psi|^4+\kappa^2(\Abrcurl A-h)^2\right)\Abrdif X .
 \label{B:intro:phys}
\end{equation}
The field $\psi$ is complex and $A$ is a real vector potential. On a bounded
square one takes $H^1$ fields with free traces. The normalization sets
$H_{c2}=1$ and the normal-state energy to zero. A flux quantum is $2\pi$.
Define $e_{\kappa,\rm bulk}(\Abreps)$ by the limit of
$|Q_L|^{-1}\inf \mathcal G_{Q_L}$, whose existence is addressed in
Proposition~\ref{B:p:bulk}. For $N\ge1$, let $e^{[N]}_\kappa(\Abreps)$ be the
infimum of the cell-average Gibbs energy over magnetic-periodic fields of
total flux $2\pi N$. The cell area, cell basis, and magnetic boundary phases
are free. Write $e_{\kappa,\triangle}(\Abreps)$ for the energy density of the
stationary one-flux triangular branch constructed in
Proposition~\ref{B:p:branch}.

\paragraph{Fixed-field global comparison.}
Our main assertion is the identity
\begin{equation}
 e_{\kappa,\rm bulk}(\Abreps)=e^{[N]}_\kappa(\Abreps)=e_{\kappa,\triangle}(\Abreps)
 \qquad(0<\Abreps<\Abreps_*(\kappa),\quad N=1,2,\ldots),
 \label{B:intro:bulk}
\end{equation}
with a single threshold $\Abreps_*(\kappa)$. The equality statement in
Theorem~\ref{B:t:gl} concerns magnetic-periodic fields and maps in the
support of a bulk-minimizing stationary law. The thermodynamic minimum
itself is taken over free squares, without any periodic ansatz.
The external quantitative input is the fixed interpolation operator
and the certified Gaussian bounds of \cite{B:atomic}. Lemma~\ref{B:l:slack}
constructs the signed multiplier that the present comparison requires.
Propositions~\ref{B:p:transport} and \ref{B:p:bulk}, and
Lemmas~\ref{B:l:tame}--\ref{B:l:detect}, establish the variable-field estimates.
Formula \eqref{B:branch:cubic} therefore gives the cubic term of the common
minimum. Its value agrees with the earlier expansion in \cite{B:bulk}.
Lasher computed higher-order corrections for periodic solutions with
a different magnetic-field parametrization \cite{B:lasher}.

\paragraph{Why the threshold can be independent of the cell.}
A global fit to one triangle can lose control over distortions as the
period grows. Sections~\ref{B:sec:lll} and~\ref{B:sec:rigid} use a holomorphic
fourth-order expression and a low-frequency intensity residual to control
the fit on each fixed disk. Sections~\ref{B:sec:mag}--\ref{B:sec:comparison} adapt
this comparison to field pairs with variable induction. The two main
estimates concern a local squared distance and a stationary average.
Section~\ref{B:sec:cubic} gives the branch expansion, and
Section~\ref{B:sec:consequences} records geometric consequences and the
connection with the fixed-induction boundary problem.

For a free prism in a uniform axial field the exact identity in
Theorem~\ref{B:3:product} holds at every size and field strength. Combined
with the planar result, it classifies three-dimensional bulk equality
states in Theorem~\ref{B:3:bulk}. Section~\ref{B:sec:tilt} treats imposed
transverse induction, both uniform and varying with height.
Sections~\ref{B:sec:mass} and \ref{B:sec:patch} treat a constant kinetic tensor
and the energy of perturbations confined to fixed disks.
Section~\ref{B:sec:curved} transfers free-edge trials to curved boundaries.
Section~\ref{B:sec:bec} identifies microscopic limits of the trapped GP
model using only the scalar LLL equality mechanism from the planar
argument. Section~\ref{B:sec:bands} treats a shared-mass two-band model,
connecting a full-energy loss-of-locking test to the reduced lattice
shape diagram. Sections~\ref{B:sec:threeflux} and~\ref{B:sec:fourflux} solve the
three-, four- and six-flux comparisons. Section~\ref{B:sec:freeflux} excludes
collapsing cells and gives a free-shape fixed-flux Gibbs limit.
Section~\ref{B:sec:five} classifies the five-flux minimizers and compares all
six smallest sectors. Section~\ref{B:sec:thermopair} gives the thermodynamic
two-band coefficient, an explicit lower bound due to the rank of the pair,
and a Gibbs asymptotic uniform in flux. Section~\ref{B:sec:ranktheta}
determines the full-repulsion endpoint. Section~\ref{B:sec:coupledsquare}
bounds the possible improvement over the square at intermediate coupling
and classifies pairs with vanishing second and third mixed Taylor coefficients.
Sections~\ref{B:sec:squareinterference}--\ref{B:sec:squarerot} give
finite-amplitude comparisons on repeated squares, finite Fourier certificates
for unrestricted fields and the support of commensurate rotations.
Sections~\ref{B:sec:packets}--\ref{B:sec:axialinterface} treat long-wave
arithmetic packets, the full hundred-flux cell and interfaces between
its minimizing orientations.
Sections~\ref{B:sec:strip}--\ref{B:sec:stripwall} give the axial-line
minimum, diagonal estimates, consequences for nearby finite packets
and the cost of changing the square translation on a long strip.
Section~\ref{B:sec:exchangediagonal} gives the exact diagonal ground
energy on both sides of the upper shear transition.
Section~\ref{B:sec:parallelrows} treats coherent superpositions on
several Bloch lines under explicit difference conditions.
Section~\ref{B:sec:sharedperiod} resolves four shared tangent orders
with coincident Fourier differences. Section~\ref{B:sec:spinrow} treats
high diagonal coupling and the additional unitary equality directions.
Sections~\ref{B:sec:tensorrows} and~\ref{B:sec:packetlimit} use product
constraints to reach the twelve-cycle and determine the decay of the
two-lowest-moment ratio along a family of physical packets.
Section~\ref{B:sec:fourteen} treats the full thirteen- and fourteen-cycles.
Sections~\ref{B:sec:shearoccup} and~\ref{B:sec:chordcost} realize arbitrary
limiting occupation measures and determine the sharp finite-period cost
of a squared chordal mismatch and its critical scaling limit.
Section~\ref{B:sec:periodtransition} gives the exact diagonal phase boundary at every finite period.
Sections~\ref{B:sec:threecycleonset}--\ref{B:sec:crossedonset} determine the
three-cycle energy, the modulation that replaces the square at every
larger fixed period, the position of its extrema at twenty-one periods,
and the transfer to separated diagonal cosets and to free prisms.
Sections~\ref{B:sec:windinglimit} and~\ref{B:sec:windingchange} derive
the variational limit in the simultaneous critical window and locate
its first change of winding. Sections~\ref{B:sec:ellipticwinding} and
\ref{B:sec:allwinding} identify the zero-mean profile, every later
transition, and all equality cases in the limit.
Section~\ref{B:sec:finitewinding} proves exact finite-period selection
on compact scaled intervals above the first winding change and computes
the next correction to the higher transitions, with a one-sided
bound at the first change.
Section~\ref{B:sec:crossedresonance} compares all competing fields on
two crossed diagonals of odd order up to thirteen at half coupling.
Sections~\ref{B:sec:coprimehalf}--\ref{B:sec:halfrefined} treat coprime
parallel supports at resonance, split-band rows at every spacing,
two interfaces at arbitrary common period and the sharpened
unrestricted bound. Sections~\ref{B:sec:transwidth}--\ref{B:sec:allshared}
prove the period-independent transverse interval, the interface cost
for arbitrary binary masks and the all-separation comparison through
shared order fifteen. Sections~\ref{B:sec:smalldef}--\ref{B:sec:dualscreen}
extend the all-spacing comparison to order twenty-three, test full
two-dimensional groups, and give a thermodynamic comparison for one
locally affine line against an arbitrary second line. They also give
an unrestricted rational bound and a necessary test for an infinite
positive certificate. Sections~\ref{B:sec:morecycles}--\ref{B:sec:clusters}
extend the all-spacing comparison to order twenty-six. They reduce
the unrestricted sign question to finite defects in the normal row
variable, classify the diffuse cost, and exclude separated groups
of one or two active rows and clusters of three consecutive rows.
Sections~\ref{B:sec:gcdtwo}--\ref{B:sec:localgrand} treat the unbounded
greatest-common-divisor-two case, the higher finite resonances,
irregular clusters, and spatial localization of a putative improving state.
Sections~\ref{B:sec:twofour} and~\ref{B:sec:relativeangular} settle the
unbounded-order comparisons at gcd three and four, derive an all-period
rotation inequality for two lines, and identify its observation scale.

\subsection{The one-flux LLL section}\label{B:s:reference}
Use coordinates in which one reference flux occupies area one. Set $J(x_1,x_2)=(-x_2,x_1)$, $A_0=\pi Jx$, $D_j=\partial_j-iA_j$, $P_A=D_1+iD_2$, $B=\Abrcurl A$. A lowest-Landau-level (LLL) field at $A_0$ is $u=e^{-\pi|z|^2/2}F(z)$ with $F$ entire. Let $H$ be a unit-area triangular lattice, with $H^*$ its dual for the Fourier character $e^{2\pi i q\cdot x}$. There is a primitive section $T$ with $\Abrav{|T|^2}=1$, with one simple zero per cell and a one-dimensional LLL for its fixed magnetic boundary conditions. We recall the construction. In gauge $(0,2\pi x_1)$ take the cell vectors $(0,1/d)$ and $(d,\sigma/d)$, with $d^2=\sqrt3/2$, $\sigma=1/2$. The series
\[
 (\sqrt2\,d)^{1/2}\sum_{k\in\AbrZ}
 e^{-\pi i\sigma k^2+2\pi i d k x_2-\pi(x_1-dk)^2}
\]
satisfies $P_A T=0$. Translation by the first vector is periodic, and by the second gives multiplier $e^{2\pi i d x_2+\pi i\sigma}$. Integrating first in $x_2$ gives the claimed normalization by the one-dimensional Gaussian integral. Expanding any other section in the first period gives coefficients proportional to $e^{-\pi(x_1-dk)^2}$. The second period determines every coefficient from that at $k=0$, giving dimension one. In symmetric gauge $\Delta\log|T|^2=4\pi\sum m_z\delta_z-4\pi$, so the sum of the zero multiplicities is one on the torus. Move the zero to the origin by a magnetic translation. Rotation through $60$ degrees preserves the divisor. The difference of the two log intensities extends to an entire periodic harmonic function, and the equal mean intensities force it to be zero. The holomorphic factors then differ by a constant phase. In this convention the boundary conditions are invariant under the rotation.

For the initial normalization write
\[
 b=\Abrav{|T|^4}=\sum_{q\in H^*}e^{-\pi|q|^2},\qquad U=T/\sqrt b,\qquad m_0=1/b .
\]
For clarity, the Fourier coefficients of $r=|T|^2$ have modulus $e^{-\pi |q|^2/2}$. Indeed for $v\in H$, the segment product $W_v$ defined in Section~\ref{B:sec:mag} equals a unit constant times $e^{2\pi i Jv\cdot x}r(x-v/2)$ by magnetic periodicity. Its coefficient at $q=Jv$ has modulus one. In the LLL the endpoint derivative \eqref{B:ode} gives $\widehat W_v(q)=e^{\pi Jv\cdot q-\pi|v|^2/2}\widehat r(q)$ by solving a scalar ordinary differential equation. Here $JH=H^*$ since the cell has area one. Parseval gives the asserted expression for $b$. The calculation of \eqref{B:ode} uses just the endpoint derivatives in a constant field.

\section{The scalar LLL estimate}\label{B:sec:lll}
Use magnetic radial gauge at a centre $x$. Denote the corresponding entire factor in the relative coordinate by $F_x$. Its constant phase is immaterial below. Set
\[
 H_x(u)=[w^4]F_x(w)F_x(-w)
 =\frac{F_x F_x^{(4)}-4 F_x'F_x'''+3(F_x'')^2}{12}(0).
\]
Take a smooth real radial Fourier cutoff $0\le\chi\le1$, equal to one near zero and supported in a sufficiently small disk not meeting any positive interpolation circle. Put $r=|u|^2$, $V(r)=r^2/2-r$.
\begin{AbrThm}[LLL energy excess]\label{B:t:lll}
There is a numerical $c>0$ such that every bounded LLL field with stationary intensity law satisfies
\[
 \AbrE V(r)+\frac1{2b}\ \ge\ c\left(\AbrE |H_x(u)|^2+
                         \AbrE |\chi(D)(r-m_0)|^2\right).
 \tag{1}
\]
Magnetic-periodic fields are included by uniform translation. Neither the constant nor the cutoff depends on the number of flux quanta. There is also a homogeneous version
\[
 \AbrE r^2-b(\AbrE r)^2\ \ge\ c\,\AbrE |H_x(u)|^2 .
 \tag{2}
\]
The constant $c$ is uniform in the amplitude bound.
\end{AbrThm}

\paragraph{Dual measure.}
Let $K(t)=\AbrE[r(x+t/2)r(x-t/2)]=\int e^{2\pi i q\cdot t}\Abrdif\mu(q)$, and $d\nu(q)=e^{\pi|q|^2}\Abrdif\mu(q)$. Then $\mu(\{0\})\ge(\AbrE r)^2$; the difference is the variance of the invariant part of $r$. For radial Schwartz functions $a$,
\begin{equation}
 \int a\Abrdif\nu=\int\widehat a\Abrdif\nu .\label{B:self}
\end{equation}
Write $K(t)$ as the Gaussian factor times the product of $F_x$ at opposite half displacements and its conjugate. Continue both real coordinates of $t$ to $iy$. The two conjugate factors interchange, giving $K(iy)=e^{\pi|y|^2}K(Jy)$. The continuation under expectation follows from the deterministic amplitude bound in radial gauge. For the positive spectral measure, even finite differences first give all even directional moments by Fatou, then differentiation identifies them. Summing the nonnegative even terms gives $K(iy)=\int e^{2\pi q\cdot y}\Abrdif\mu(q)$. Consequently $e^{-\pi|\cdot|^2}*\nu(y)=K(Jy)$, so $\nu$ has bounded unit-ball masses. Fourier transformation and division by the Gaussian on compact test supports give \eqref{B:self}.

\paragraph{The radial multiplier for $H$.}
Parseval on the circle $|w|=s$ applied to $F_x(w)F_x(-w)$ gives
\begin{align}
 \AbrE |H_x|^2 &= \int p(|q|^2)e^{-\pi|q|^2}\Abrdif\nu(q),\nonumber\\[-1mm]
 p(y)&=[s^8]e^{2\pi s^2}J_0(4\pi \sqrt y\,s)
      =\sum_{j=0}^4\frac{(2\pi)^{4-j}(-4\pi^2 y)^j}{(4-j)!(j!)^2}.\label{B:pol}
\end{align}
Indeed the circle average of $r(x+w)r(x-w)$ uses the correlation at $2w$. At a triangle zero the elliptic function $v=(\log F)''$ has principal part $-z^{-2}$ with remainder $O(z^4)$ by rotation of order six. The local logarithm of $F$ changes by an affine function under a lattice shift, so $v''+6v^2$ is periodic with removable poles. Rotation makes the constant zero. Thus $H_x(U)=0$ at every centre. Equivalently $p(y)=(2\pi)^4 L_4(2\pi y)/4!$ in the ordinary Laguerre convention.

\paragraph{The weighted Gaussian gap.}
Write $g(q)=e^{-\pi|q|^2}$. Take the particular minorant $f$ at
$\alpha=1$ in the atomic interpolation construction \cite{B:atomic}.
Set $L=g-f+\widehat f$. Thus $L\ge0$ and $L(0)=b$ by Poisson summation on
$H^*$ and contact at each nonzero reciprocal vector. We need a signed
Fourier pair for the single target
$G_p(q)=p(|q|^2)g(q)$ from \eqref{B:pol}. Constructing this pair directly
also specifies which quantitative property of the Gaussian construction is used.

\begin{AbrLem}[A signed interpolation estimate]\label{B:l:slack}
There is a real radial Schwartz function $f_p$ for which
\begin{equation}
 M=G_p-f_p+\widehat f_p,\qquad M(0)=0,\qquad
 |M(q)|\le C_* L(q)\quad(q\in\AbrR^2).
 \label{B:moment}
\end{equation}
In particular $a=1/[2(1+C_*)]$ gives $L_*=L-aM\ge L/2$.
\end{AbrLem}
\begin{proof}
Use $s=\beta |q|^2$, $\beta=\sqrt3/2$, $h_0=17/50$, $H_0=27/50$ and the
positive nodes $\mathcal I=(36\AbrZ+I)\cap(0,\infty)$, with
\[
 I=\{0,1,3,4,7,9,12,13,16,19,21,25,27,28,31\}.
\]
We regard a radial function as a function of $s$ in this proof. Let
$z_0=[\pi(1/\beta-h_0)]^{-1}$ and $N_0=Q_1 z_0 e^{1/z_0}>0$,
where $Q_1$ is the coefficient in (8) of \cite{B:atomic}. In the normalization
of that paper $J_2=N_0 e^{\pi h_0s}\widehat f$. If $m$ is a nearest
positive node to $s$, both $J_2(m)$ and $J_2'(m)$ vanish.
The following numbers are lower bounds for $J_2(s)/(s-m)^2$ off the
nodes. The first three follow by subtracting the Taylor errors in (43)
of \cite{B:atomic} from its finite lower bounds in the proof of
Proposition 6.4. At either endpoint of a half-cell take the corresponding
one-sided value.
\[
\begin{array}{c|ccc}
s &[0,1]&[1,2]&[2,14.5]\\ \hline
\text{lower bound}& .05-.018 & .01-.003 & .0004-.00016
\end{array}
\]
For $14.5\le s\le23$, use a nearest member of $\{16,19,21\}$, including at
the two outer ties. For $s>23$ every nearest node is at least 25. In these
two ranges write $J_2=.006P+J_2^0$, where $P$ is the sine product in
\cite{B:atomic}. It has $P/(s-m)^2\ge3$ and $\ge .054$, respectively.
The half-curvature bounds (41), integrated on the segment from $m$ to $s$,
bound the adverse contribution of $J_2^0/(s-m)^2$. The two resulting
margins are
\[
\begin{split}
 .006(3)-3.01(.00465)-3\cdot10^{-9}(800)-.006(.002)&=.0039891,\\
 .006(.054)-3.01(.000023)-3\cdot10^{-9}(800)-.006(.002)&=.00024037 .
\end{split}
\]
The bounds for $P$ and the curvature envelopes are the finite-certificate
results in \cite{B:atomic}, Lemmas 6.1 and 6.5. They apply along the whole
segment in each tail range. Combining the five ranges and $g-f\ge0$ gives
\begin{equation}
 e^{\pi h_0s} L(s)\ge c_0\Abrdist(s,\mathcal I)^2,\qquad
 c_0=10^{-4}/N_0 .
 \label{B:cert:lower}
\end{equation}
In particular the positive-node convention handles $s=0$.

We next produce the signed pair by imposing values and first derivatives.
Use the two lists of finite and summable tail coefficients in (9) of
\cite{B:atomic}, now setting the free fixed columns at zero and the two
constant columns to zero. Prescribe the jets of $G_p$ on side one and
zero jets on side two. In the divided target coordinates of (19), use
$V_n(s)=e^{\pi v s}p(s/\beta)e^{-\pi s/\beta}$ with $v=H_0$ on the finite
nodes and $v=h_0$ on the tail. The data for the first side at $n$ are
\[
  Q_n^{-1}\big(V_n(n),\, V_n'(n)-D_n V_n(n)\big).
\]
The positive $Q_n$ and the $D_n$ in (8) are periodic. As
$1/\beta>H_0$, these coordinates have summable absolute values, with
an exponentially decreasing tail times a polynomial. For each of the
sum and difference of the two sides, equations (34)--(36) of
\cite{B:atomic} invert a fixed finite block and a Schur complement
$I-\mathcal K$ on $\ell^1$, with $\|\mathcal K\|<1$. Consequently the
inverse $\sum_{j\ge0}\mathcal K^j$ applies to these signed data.
It constructs a real radial Fourier pair $(f_p,\widehat f_p)$ and gives
$M(m)=M'(m)=0$ at every positive node.

For the weighted norm, each direct column after removing its damping is
a Fourier transform of a measure supported in $|t|\le5/6$. Formulas
(11)--(15) of \cite{B:atomic} bound its variation independently of the tail
index. Hence the solved summable lists give measures of finite total
variation. The direct waves are $e^{-\pi(k-it)s}$ with
$k\in\{h_0,H_0\}$. In variable $s$ their Fourier transforms in $q$ are
\[
 [\beta(k-it)]^{-1}
  \exp\{-\pi s/[\beta^2(k-it)]\}.
\]
For $|t|\le 5/6$, their decay exponents before multiplication by $\pi$
exceed $h_0$, since
$k/[\beta^2(k^2+25/36)]-h_0>1/5$ for both $k$.
Each of the first two $s$ derivatives of a weighted wave is therefore
uniformly bounded. All spatial Schwartz seminorms of the undivided
waves are uniformly bounded as well. Integration against the measures
gives the same bounds for the signed pair. In particular
$B_p=\|(e^{\pi h_0s}M)''\|_\infty<\infty$. Integrating twice from a
nearest $m$ bounds $|e^{\pi h_0s}M(s)|\le B_p|s-m|^2/2$.
Equation \eqref{B:cert:lower} proves the comparison with
$C_*=B_p/(2c_0)$. At nodes both sides vanish.

Finally $\sum_{q\in H^*} f_p(q)=\sum_{q\in H^*}\widehat f_p(q)$ since
the dual lattice is a rotation of $H^*$ and $f_p$ is radial. Only the
origin survives in the sum of $M$ over $H^*$. Thus
$M(0)=\sum_{q\in H^*}G_p(q)=0$ by \eqref{B:pol} and $H_x(T)=0$.
\end{proof}

\paragraph{Relation to differentiation in the Gaussian parameter.}
The same construction explains the fourth parameter derivative used in
the earlier formulation of the estimate. In a neighbourhood of
$\alpha=1$ apply the signed inverse above with target
$g_\alpha-g$, where $g_\alpha(q)=e^{-\pi\alpha |q|^2}$, and add the base
pair $(f,\widehat f)$. Denote the first component by $f(\alpha)$.
The data at $n$, differentiated up to four times, are bounded by
$C(1+n)^5 e^{-c n}$, uniformly on a small closed interval about 1.
Finite coordinates and all tail coordinates can therefore be differentiated
in their coefficient norm. The same is true after the bounded inverse and
after synthesis in every Schwartz seminorm and the weighted $C^2$ norm
above. For $L(\alpha)=g_\alpha-f(\alpha)+\widehat{f(\alpha)}$ the combination
$\sum_j p_j(-\pi)^{-j}\partial_\alpha^jL(\alpha)|_{\alpha=1}$
has the same double contacts, vanishing value at zero and domination
by $L$. This supplies an explicitly chosen differentiable continuation
of the base certificate. The subsequent proof uses the directly
interpolated $M$ in \eqref{B:moment}.

Using \eqref{B:self}, $\int M\Abrdif\nu=\AbrE|H_x|^2$, whereas $\int L\Abrdif\nu=\AbrE r^2$. Keeping $L_*(0)=b$ separate gives the exact remainder
\[
 2\AbrE V(r)+1/b =
 a\AbrE|H_x|^2 + \int_{q\ne0} L_*\Abrdif\nu+
 b\AbrE|\Pi_{\rm inv}r-m_0|^2 .
 \tag{3}
\]
Here $\Pi_{\rm inv}$ denotes projection onto the translation-invariant part; the term at the origin in general cannot be replaced by the square of the mean. Near the origin $e^{\pi|q|^2}L_*(q)$ is bounded below. This proves (1); completing the square at the actual mean proves (2).

\section{From two residuals to the local crystal}\label{B:sec:rigid}
Here is the rigidity underlying (1). For a fixed disk radius $R>0$ and integer $j\ge0$, let $d_{R,j}$ be the infimum of the $C^j(B_R)$ distance in centred magnetic gauge to the family of $U$, including its constant phase.
\begin{AbrThm}[Local triangular rigidity in the LLL]\label{B:t:distance}
For any fixed $R,j,K$ there is a finite $C(R,j,K)$ such that on stationary LLL fields with $|u|\le K$,
\[
 \AbrE d_{R,j}^2\ \le\ C(R,j,K)\big(\AbrE V(r)+1/(2b)\big).
 \tag{4}
\]
In particular local squared errors have a bound uniform over flux numbers and cell shapes. A single global translation or orientation is not prescribed on a whole supercell.
\end{AbrThm}
We detail the compactness argument, including its use at vanishing distance.

\paragraph{The exact equations.}
If $H_x(u)=0$ identically, then off the zeros of $F$,
\[
 v''+6v^2=0,\qquad (v')^2+4v^3=C,\qquad v=(\log F)'' .
\]
At a zero of multiplicity $p_0$ the leading coefficient in the first equation is $6p_0(p_0-1)$, hence zeros are simple. With zero or one zero, the bound $|F(z)|\le K e^{\pi|z|^2/2}$ and finite-order factorization give a polynomial of degree at most one times the exponential of a quadratic. The equation sets the quadratic coefficient to zero (use the limit of $v$ at infinity). Thus $r$ has zero spatial mean. With at least two zeros, the Laurent series at a pole is $-t^{-2}+O(t^4)$. In the recursion the coefficient multiplying the new term of degree $k$ is $k(k-1)-12$; the free degree-four coefficient is fixed by $C$. Its value is $C/28$, by the first integral. All poles have the same series; their differences are periods. The order-six rotation about a pole preserves the series. The discrete period group is triangular: the shortest vector and its $60$-degree rotation generate a triangular lattice whose covering radius is smaller than that shortest length. The zeros form precisely one coset of the period group. After a translation and rotation, comparison with $F_T(z/\lambda)$ gives $F=c e^{az} F_T(z/\lambda)$: the difference of logarithmic second derivatives is entire periodic and its constant term at a pole vanishes. Boundedness and nonzero spatial mean force $\lambda=1$ and $a=0$. If $\chi(D)r=m_0$ everywhere the spatial mean is $m_0$. Indeed convolution with its Schwartz kernel of integral one changes large-square averages of a bounded function by $o(1)$. This proves exact rigidity; the zero field violates the low-frequency constraint because $m_0>0$.

\paragraph{At first order.}
At a triangular factor $F$, the kernel of the linearization of $H=0$ consists of
\begin{equation}
 h_F=(a_0+a_1z)F+(a_2+a_3z)F',\qquad a_i\in\AbrC.\label{B:linear}
\end{equation}
The transformations $F(z)\mapsto e^{a+bz}F(cz+d)$ preserve the equation. Their four derivatives are independent: the poles of $F'/F$ at the distinct simple zeros force the coefficients of $(a_2+a_3z)$ in an identically vanishing combination to be zero. The equation off the zeros is a fourth-order complex linear ODE with nonzero leading coefficient. Analytic continuation proves the claim globally. For the corresponding variation of intensity use
$e^{-\pi|z|^2}F'\bar F=\partial_z r+\pi\bar z r$.
On taking the low-frequency part of $2\AbrRea(e^{-\pi|z|^2}\bar F h_F)$ one obtains
\[
 2m_0\AbrRea(a_0+a_1z+\pi a_2\bar z+\pi a_3|z|^2).
 \tag{5}
\]
This follows in tempered distributions since $r$ is periodic, $\partial_z r$ has zero mean, and $\chi$ is constant near zero. Vanishing imposes four independent real conditions. The four remaining real directions are exhausted by phase, the two magnetic translations and rotation. They are independent since the triangular density has discrete Euclidean stabilizer.

\paragraph{Comparing overlapping windows.}
We record details about growth in the argument below. One may enlarge the starting comparison disk to radius $R_0\ge 8+2R$ and use a weaker $C^0$ error there. All $C^j$ bounds on a strictly smaller disk then follow by Cauchy estimates. Write $d(x)$ for this $C^0$ error on the enlarged disk. To prove (4) it suffices to bound $\AbrE d^2$ for each fixed enlarged radius. On two intersecting disks whose overlap contains a unit disk, the difference of two fitted members there controls differences of their Euclidean parameters (angles and displacements measured at the overlap) and of their phases in a common centred gauge. This is the inverse Lipschitz estimate for a compact smooth orbit on a unit disk. Its differential is injective by discreteness of the Euclidean stabilizer and the nonzero field. The estimate follows locally by the finite-dimensional inverse function theorem applied to the Gram projection onto the tangent vectors, and away from the diagonal by compactness. Parameters are taken modulo the discrete stabilizer. Here compactness is for parameters evaluated in a gauge centred on the overlap; the phase under reduction of translation modulo the lattice is included. An error in orientation of size $e$ gives a position error at distance $s$ of at most $C(1+s)e$; magnetic phases under translation in a fixed radial gauge have at most quadratic growth in the distance. Equivalently these claims follow by differentiating $e^{i\pi Jv\cdot y}U(R^{-1}(y-v))$ in centred coordinates, reducing $v$ modulo the lattice and adjusting its constant phase. They give polynomial bounds, with constants depending only on the disk and derivative order.

More explicitly let
\[
 D_p(x)^2=d(x)^2+\int (1+|y|)^{-p}d(x+y)^2\Abrdif y,\qquad p>2.
 \tag{6}
\]
Tile by unit squares. In each square at distance at most $s+2$ from $x$ pick a centre where $d\le C(1+s)^{p/2}D_p(x)$ by integration. Join the fitted member at $x$ to each selected centre by at most $C(1+s)$ neighbouring squares. Compare successive fitted members on the overlap and telescope their field differences at the target disk. In a fixed radial gauge this gives
\[
 \|u-U_x\|_{C^j(B_s(x))}\le C_j(1+s)^{k_j}D_p(x)
 \tag{7}
\]
for some finite exponents, wherever $U_x$ is a best fit at the centre. Disk-boundary derivatives follow by performing the comparison on $B_{s+2}$. Constant phase transitions under a change of centre are common to the two fields. If a comparison error on the chain exceeds the local parameter-chart radius, the absolute uniform field bounds already give (7), with a larger exponent. Norms in (7) may be taken in the gauge centred at $x$; ordinary derivatives of its magnetic phase cost polynomial factors. No propagation by an elliptic estimate over a chain of growing length is used.

\paragraph{Proof of Theorem~\ref{B:t:distance}.}
In this argument all constants controlling derivatives may depend on $K$. Suppose the mean of $G=|H|^2+|\chi(D)(r-m_0)|^2$ divided by $\AbrE d^2$ tends to zero, with $\AbrE d^2>0$. Bias the choice of centre and sample by the weight $d(x)^2/\AbrE d^2$. Under this probability the expectation of $D_p(x)^2/d(x)^2$ is bounded by $1+\int(1+|y|)^{-p}\Abrdif y$ by stationarity. The expectation of the weighted spatial integral of $G(x+y)/d(x)^2$ tends to zero. Markov's inequality supplies centres with the first ratio bounded and the second tending to zero. Pass to a subsequence and work in the centre gauge. If $d(x)$ stays bounded below, local holomorphic compactness and dominated convergence for the Schwartz convolution give an exact solution of the two residual equations. This contradicts the positive distance. If $d(x)\to0$, subtract the fitted triangular field and divide by $d(x)$. By (7) the differences have polynomial bounds on every disk with fixed constants and exponents. Holomorphic compactness gives convergence in all local $C^j$. The two equations now linearize; the tail of the convolution is controlled by (7), also for the intensity differences since $u$ is bounded. Equation \eqref{B:linear} and (5) show that the limit is tangent to the orbit. Moving the fitted member along this tangent by $d(x)$ gives error $o(d(x))$ on the original disk, contradicting its definition. This proves (4) by (1). In particular mere qualitative equality classification would not suffice at this last step.

\section{A comparison identity away from the LLL}\label{B:sec:mag}
For general smooth fields with bounded covariant derivatives put $P=P_A$ and define the gauge-invariant two-point function
\[
 W_d(x)=\bar u(x-d/2)u(x+d/2)
           \exp\left(-i\int_{x-d/2}^{x+d/2}A\right),\qquad
 C_d=m_0 e^{-\pi|d|^2/2}.
\]
Use straight segments. For a real radial Schwartz symbol $a$ and a stationary family $Z_d$ write the real quadratic form
\[
 N_a[Z]=2\int_{\AbrR^2}\AbrE\,\overline{Z_d}
   \big[a(q)e^{-\pi|q-Jd|^2}\big](D)Z_d\Abrdif d.
 \tag{8}
\]
Its polarization is real and symmetric. In particular $a\ge0$ gives a nonnegative expectation. Define $H_x$ by the same pure $w^4$ derivative at $0$ of the product of the two smooth, centred, Gaussian-removed factors. The pure derivative uses $\partial_w$, with $\partial_w\bar w=0$; it agrees with the earlier definition for LLL fields. It transforms with twice the phase of $u(x)$.

\begin{AbrProp}\label{B:p:transport}
There are coefficient fields $p_1$ (of the same charge as $u$) and $p_2$ (real) such that for any smooth stationary pair, bounded with all covariant derivatives and magnetic field derivatives,
\begin{align}
 \AbrE V(r)+1/(2b)={}&\tfrac12 N_{L_*}[W-C]+\tfrac a2\AbrE|H|^2\nonumber\\
 &+\AbrE\big[\AbrRea(\bar p_1 P u)+p_2(B-2\pi)\big].\label{B:transport}
\end{align}
The coefficients and their field derivatives through order two on bounded smooth sets involve only weighted integrals of jets, segment transports and fluxes, with finite moments of every order in the radii involved. They are Euclidean covariant under orientation-preserving motions. These properties concern actual smooth coefficients, including on fields far from any crystal.
\end{AbrProp}
\begin{proof}
We give the constructions since an error bounded only by an additive $O(\Abreps)$ would be too large for exact comparison.

\smallskip\noindent{\itshape Exchange of displacements.}
In the integral kernel of (8), use $K_{a,d}(y)=\int a(q)e^{-\pi|q-Jd|^2}e^{-2\pi i q\cdot y}\Abrdif q$ and the correlation $\AbrE W_d(x+y/2)\bar W_d(x-y/2)$. Under $d\leftrightarrow y$ the four endpoint factors agree; the ratio of the Wilson phases is $e^{i\int_{\square}B}$, with the integral over the oriented parallelogram spanned by the two vectors. Fourier inversion for the Gaussian gives
\[
 K_{a,d}(y)e^{2\pi i Jd\cdot y}
 =\int \widehat a(p)e^{-\pi|p-y|^2}e^{2\pi i p\cdot Jd}\Abrdif p
 =K_{\widehat a,y}(d).
\]
The second equality uses radiality and $q=Jp$. Replacing the flux by $2\pi Jd\cdot y$ introduces a factor
$i\int_{\square}(B-2\pi)\int_0^1 e^{it\int_{\square}(B-2\pi)}\Abrdif t$, up to the common phase. Move its field argument to the origin by stationarity. This constructs a real coefficient of $B-2\pi$ in $N_a[W]-N_{\widehat a}[W]$. The kernel has all polynomial moments in $(d,y)$, by Schwartz decay and integration by parts in $q$. Varying a segment or a flux costs a polynomial in the radius.

\smallskip\noindent{\itshape Radial displacement.}
For a direction $d$, the endpoint derivative of $W_{td}$ satisfies, with $q$ the Fourier variable for $x$,
\begin{equation}
 \partial_t W_{td}=\big(\pi Jd\cdot q-\pi t|d|^2\big)(D)W_{td}+E_{t,d}.\label{B:ode}
\end{equation}
Here $E_{t,d}$ is linear in $Pu$ or its conjugate at either endpoint and in $B-2\pi$ on the segment, times smooth transport factors. To see the signs, write the endpoint directions $D_{e_2}=iD_{e_1}-iP$. A derivative in $x$ of the Wilson product equals the sum of its covariant endpoint derivatives minus $i\int B\det(v,td)$ times the product for direction $v$. A derivative of the displacement gives the half difference of the endpoint derivatives, with the additional path variation weighted by the segment parameter about its midpoint. For $\partial_t$ this last flux vanishes, since the paths are collinear. Thus $\partial_t W_{td}=-i\partial_{Jd} W_{td}/2-t|d|^2\int_{-1/2}^{1/2} B(x+std)\Abrdif s\, W_{td}/2$ plus endpoint $P$ errors. In fact with $d_c=d_1+i d_2$ the endpoint part of $E_{t,d}$ is exactly the segment transport times
$[\overline{d_c}\,\bar u_- (Pu)_+ -d_c\overline{(Pu)_-} u_+]/2$; the remaining term is $-t|d|^2 W_{td}\int_{-1/2}^{1/2}(B(x+std)-2\pi)\Abrdif s/2$. This proves \eqref{B:ode}.

For $a(q)=P_0(|q|^2)e^{-\pi|q|^2}$ with $P_0$ a polynomial, differentiate the quadratic form in $W_{td}$ with weight
\[
 K_t(q,d)=a(q)e^{-\pi|q-Jd|^2}
     e^{2\pi(1-t)Jd\cdot q-\pi(1-t^2)|d|^2}.
\]
The homogeneous terms in \eqref{B:ode} cancel its $t$ derivative. Here the multipliers act on the translation spectrum of the gauge-invariant scalar $W_{td}$. At $t=0$, $2\int K_0\Abrdif d=P_0(|q|^2)$ by the Gaussian integral. Hence $N_a[W]-\AbrE[r P_0(|D|^2)r]$ is an integral linear in the specified errors. No backward evolution of a general field is involved. For convergence observe
\[
 K_t=P_0(|q|^2)e^{-2\pi|q-(1-t/2)Jd|^2}
                     e^{-\pi(2t-3t^2/2)|d|^2}.
\]
In physical space the Gaussian in the displacement $y$ is modulated by $(1-t/2)Jd$. In the integral against $\overline{E_{t,d}(x)}W_{td}(x+y)$ integrate by parts in $y$ to obtain an arbitrary inverse power of $1+|d|$. Derivatives on $W_{td}$ cost polynomial factors in $1+t|d|$, by the segment formula and the bounds on jets. For $0\le t\le1$, $2t-3t^2/2\ge t/2$; the Gaussian absorbs any fixed power of $t|d|$. Thus all moments in the radii of the evaluated fields ($O(t|d|+|y|)$) are finite, also after two field variations and a fixed number of spatial derivatives. The same integration by parts justifies first truncating $|d|$ and then passing to the endpoint identities at $t=0,1$. Explicitly, for polynomials $P_0$ of degree at most four the inverse Fourier kernel before integrating by parts has prefactor bounded by $C(1+|d|)^8(1+|y|)^8$ times the two Gaussians. Using $(1-\Delta_y)^{16}$ on the modulated phase yields factor $(1+4\pi^2(1-t/2)^2|d|^2)^{-16}$. The singled-out errors contribute at most $C(1+|d|)^2$. Thus the absolute majorant after differentiation is bounded by $C(1+|d|)^{-22}(1+|y|+t|d|)^k e^{-c|y|^2-ct|d|^2}$ times the jets of any increments at the indicated offsets. This has all moments in the physical evaluation radius, even at $t=0$. The required jet order is finite. A shift of centre puts the factor $Pu$ or $B-2\pi$ at $x$.

The polarized term with $C$ causes no singularity: $N_{L_*}[C]=b m_0^2$ and $N_{L_*}[W,C]=2bm_0\int e^{-3\pi|d|^2/2}\AbrRea\AbrE W_d\Abrdif d$. Apply \eqref{B:ode} at $q=0$ to this last integral. It equals $bm_0\AbrE r$ up to the same two linear errors (the constant comes from $2\int e^{-2\pi|d|^2}\Abrdif d=1$).

\smallskip\noindent{\itshape Fourth derivative.}
At centre $x$ write $G_x(w)=e^{\pi|w|^2/2}u(x+w)$ in centred radial gauge. Every derivative at zero involving $\Abrpbar G_x$ is a linear combination of jets of $Pu$ and $B-2\pi$ times jets of the fields. Indeed
$A(x+w)=Jw\int_0^1 t B(x+tw)\Abrdif t$ in this gauge. In the degree-eight circle coefficient of $|G_x(w)G_x(-w)|^2$ the purely holomorphic and conjugate contribution is $|H_x|^2$. Every other monomial contains at least one of the error jets just described. After expectation, integrations by parts (covariant for charged expressions) leave linear factors $Pu$ and $B-2\pi$. The moment calculation \eqref{B:pol}, which before enforcing holomorphicity is just the expansion of the circle correlation of $r$, gives $\AbrE[r p(|D|^2)r]$ for the full coefficient.

Apply the exchange identity to $f$ and to the signed interpolant $f_p$ in \eqref{B:moment}. The polynomial-Gaussian calculation then gives $N_L[W]=\AbrE r^2$ and $N_M[W]=\AbrE|H|^2$, in each case modulo the two described linear errors. Polarizing $W-C$, using $bm_0=1$, proves \eqref{B:transport}. These constructions use no division by a field value and have the claimed symmetry and moment bounds.\qedhere
\end{proof}

\paragraph{Uniformity under variation.}
Here are details of the moment estimate used later for a signed density.
For one integration-by-parts term let $R$ be the largest distance of a
participating field argument from the extracted defect, including all
points of each path. In the homotopy calculation
$R\le C(1+|y|+t|d|)$. A variation of $e^{-i\int A}$ inserts
$-i\int\dot A$ and a second variation inserts a product of two such
integrals. A variation of a magnetic flux has area at most the product
of the side lengths. Covariant derivatives of a transported endpoint
introduce endpoint jets and a segment integral of curvature. These rules
hold for each factor before taking expectation. The singled-out defect
in $E_{t,d}(x)$ is independent of $y$ when the other endpoint product is
differentiated. Thus the 32 derivatives in the integration by parts fall
on the Gaussian amplitude or on coefficients and fields, leaving that
factor undifferentiated. For every integer $l\ge0$ and each fixed $k$,
the resulting scalar bound has integral at most a constant times
\[
 \int_0^1\!\int_{\AbrR^2}\!\int_{\AbrR^2}
 \frac{(1+|y|+t|d|)^{k+l}}{(1+|d|)^{22}}
      e^{-c|y|^2-ct|d|^2}\,\Abrdif y\,\Abrdif d\,\Abrdif t<\infty .
\]
Indeed $t|d|\le\sqrt t|d|$ on $[0,1]$, so the Gaussian absorbs the
numerator uniformly, and the remaining $d$ integral converges even at
$t=0$. This works also for the polarized linear term at $q=0$, which has
a fixed Gaussian in $d$. For the displacement exchange, the Fourier
kernel is Schwartz jointly in $(y,d)$: derivatives and polynomial
weights in $(q,d)$ preserve the Schwartz function
$a(q)e^{-\pi|q-Jd|^2}$, followed by a partial Fourier transform.
The local fourth-derivative term uses only finitely many jets at one
point. These give, for $p_i$ and for either of their first two field
derivatives, coefficient majorants with arbitrary moments of $R$.
A derivative of order $j$ in the base point costs a fixed number of
additional field derivatives and powers of $1+R$. All these estimates are
on the plane, with bounds depending only on the covariant field bounds.
They hold under a smooth interpolation in which those bounds are uniform.

\section{The one-cell reference for the GL comparison}\label{B:sec:branch}
For the energy \eqref{B:intro:phys} set $\gamma=1-1/(2\kappa^2)>0$ and $c=1/(2\kappa^2\gamma)$. The parameters $\kappa>1/\sqrt2$ and $h=1-\Abreps$ are in physical units. Tzaneteas and Sigal develop the classical primitive-cell bifurcation for fixed mean induction in \cite{B:ts}. In the Gibbs functional here, stationarity with respect to mean induction is part of the construction.
Let $t^2$ be the mean induction on the small triangular branch, selected by stationarity in cell area below. Introduce the coordinates $x=t X/\sqrt{2\pi}$, pull back the connection as a one-form, and put $u=\sqrt{\gamma/\Abreps}\,\psi$, $\tau=t^2/(2\pi)$. In these coordinates the triangle has area one. The constants
\[
 A_e=\tau/\Abreps,\quad B_e=\kappa^2\gamma/\Abreps^2,\quad
 m=\tau B-h+\Abreps c r
\]
give the exact normalized mean energy
\begin{equation}
 J_e=\AbrE\{ A_e|P u|^2+B_e m^2+V(r)\}.\label{B:GL}
\end{equation}
The mean in \eqref{B:GL} is $\gamma/\Abreps^2$ times the physical energy density by the current identity below. The construction of the reference varies $t$. In subsequent comparisons with competitors the chosen reference $t$ and $\tau$ are held fixed. This use of $B$ always denotes the induction in $x$ coordinates; it has reference mean $2\pi$.

\paragraph{Construction on the primitive cell.}
For fixed $\kappa>1/\sqrt2$, put $\delta=\sqrt\Abreps$ and introduce $z\in\AbrR$ by $t^2=1-\delta^2+\delta^2z$, so $\tau=t^2/(2\pi)$. Use the line bundle of the ideal triangle on $H$. For a real mean-zero $f$, let $a=J\nabla\Delta^{-1}f$ be its mean-zero periodic divergence-free potential. Write
\[
 u=qT+\delta v,\quad v\perp_{L^2}T,\quad q>0,\quad
 A=A_0+\delta^2 a,\qquad a_+=a_1+i a_2 .
\]
The constant phase is fixed by the real positive coefficient of $T$. For $\delta\ne0$, direct substitution in \eqref{B:GL} gives the following material cell average, which extends to both signs of $\delta$:
\begin{equation}
 \mathcal J=\Abrav{\tau|P_0v-i\delta a_+u|^2+
       \kappa^2\gamma (z+\tau f+c|u|^2)^2+ V(|u|^2)} .
 \label{B:b:IFT}
\end{equation}
Here $P_0=P_{A_0}$. The coordinates are singular for the physical normal state, while the right side is a smooth functional at $\delta=0$.

\begin{AbrProp}\label{B:p:branch}
There is a one-flux triangular critical branch stationary in field, holonomies and affine cell variations. On the fixed unit-area cell its rescaled fields are smooth in $\Abreps$ down to zero in each fixed smooth norm and satisfy
\begin{align}
 &u_e=U+O(\Abreps),\quad A_e^{\rm ref}=A_0+O(\Abreps),\quad
 t^2=1-(1+c/b)\Abreps+O(\Abreps^2),\nonumber\\
 &P_{A_e^{\rm ref}}u_e=O(\Abreps),\qquad
 m_e=\tau B_e^{\rm ref}-h+\Abreps c|u_e|^2=O(\Abreps^2).
 \tag{9}\label{B:b:orders}
\end{align}
Both quotients in the second line, by $\Abreps$ and $\Abreps^2$ respectively, extend smoothly. The normalized energy density is $-1/(2b)+O(\Abreps)$.
\end{AbrProp}
\begin{proof}
At $\delta=0$ the first square sets $v=0$. The last term for $qT$ is $bq^4/2-q^2$. Put $q_0=b^{-1/2}$, $r_0=|q_0T|^2$, $\tau_0=1/(2\pi)$,
\[
 z_0=-c/b,\qquad f_0=-c(r_0-1/b)/\tau_0 .
\]
The magnetic square is zero there. The Hessian at this point on the real phase slice is exactly
\begin{equation}
 2\tau_0\|P_0\dot v\|_2^2+4\dot q^2+
 2\kappa^2\gamma\|\dot z+\tau_0\dot f+2c q_0 |T|^2\dot q\|_2^2 .
 \label{B:b:hessian}
\end{equation}
Ellipticity and the one-dimensional kernel give $\|\dot v\|_{H^1}\le C\|P_0\dot v\|_2$ on $T^\perp$ by compactness on the primitive torus. The remaining square, together with $\dot q$, controls the mean $\dot z$ and mean-zero $\dot f$ separately. The functional is real analytic on $H^1\cap T^\perp$ for $v$, $L^2_0$ for $f$, and the two real coordinates. In fact $f\mapsto a$ maps into $H^1$, and $H^1$ embeds in $L^4$ in two dimensions on this cell. By coercivity, the Hessian represents an isomorphism to the real dual. The implicit function theorem gives a unique nearby critical point analytic in $\delta$.

For each integer $k\ge2$ the same equations use $v\in H^{k+1}\cap T^\perp$, $f\in H^k_0$. Their gradients have components in $H^{k-1}\cap T^\perp$, $H^k_0$, and two real scalars. This follows by differentiating \eqref{B:b:IFT}, using the algebra bound in $H^k$ and the one-derivative gain of the curl inverse and its adjoint. The Hessian is invertible in these spaces too. Its $v$ block is $2\tau_0P_0^*P_0$ on the complement. For the other block the bounded triangular change $(\dot q,\dot z,\dot f)\mapsto(\dot q,\dot z+\tau_0\dot f+2cq_0|T|^2\dot q)$ has a bounded inverse by taking mean and fluctuation. Its adjoint has the same property in the indicated Sobolev scales. Uniqueness identifies the high-regularity branches with the initial branch. This gives Taylor estimates at zero in any required finite number of derivatives. On compact subintervals of the positive-parameter branch the field equations bootstrap the regularity. Only finitely many seminorms enter any individual bound.

The functional is invariant under $(\delta,v)\mapsto(-\delta,-v)$. Uniqueness makes $v$ odd and $q,z,f$ even. Thus $u=qT+\delta v$ is even. Also $z+\tau f+c|u|^2$ is even and zero at $\delta=0$. Since $m_e=\delta^2(z+\tau f+c|u|^2)$, this gives its second-order zero in $\Abreps$. The other assertions in \eqref{B:b:orders} follow from $z_0$ and the smoothness just proved.

Rotation through $60$ degrees, with the constant phase which fixes $T$, preserves the magnetic boundary conditions and the slice. By uniqueness the physical branch has that symmetry. Scalar variations fill all periodic directions after adding the constant phase direction, whose energy derivative vanishes. In the connection, the curl coordinate tests all mean-zero divergence-free variations. Gauge invariance and scalar stationarity treat periodic gradients. The derivative on constant one-forms is represented by a cell-mean vector fixed by the $60$-degree rotation, hence it vanishes. This proves stationarity also for changes of the two holonomies. In particular the unconstrained periodic Euler equations hold. At fixed $\Abreps>0$, varying $z$ with $q,v,f$ fixed is a physical dilation, because $dt/dz=\Abreps/(2t)$ and the potential is pulled back as a one-form. It sets the dilation derivative to zero. For a general affine variation the linear functional of the deformation matrix is invariant under conjugation by a $60$-degree rotation. Its symmetric part is proportional to trace, and its skew part vanishes by rotational invariance of the physical energy. The dilation condition therefore proves full affine stationarity.
\end{proof}

\paragraph{Thermodynamic minimizers and their bounds.}
In the rest of this section use unscaled physical coordinates, with induction $B_X$ and $m_X=B_X-h+|\psi|^2/(2\kappa^2)$. Let $E_L$ denote the infimum of the physical energy on the square $Q_L$ of side $L$, divided by its area, with free traces. By a stationary law we mean a translation-invariant probability on physical fields modulo gauge. The large-$\kappa$ bulk bound of \cite{B:fh} uses a different parameter limit. We give the fixed-$\kappa$ argument in these units. For definiteness start with smooth fields whose $|\psi|,|D_A\psi|,|B_X|$ have deterministic bounds, which may depend on the law. Write $e_{\rm st}$ for the infimum of their mean physical energy density. Smooth periodic fields after uniform translation are included.

\begin{AbrProp}\label{B:p:bulk}
The limit $\lim_{L\to\infty}E_L=e_{\rm st}$ exists and an attaining stationary law consists of smooth entire GL solutions. For this law, and for every attaining stationary law of smooth bounded GL solutions, all unit-window covariant derivatives of $\psi/\sqrt\Abreps$ and $B_X$ are bounded by constants depending only on $\kappa$ and the order, for all sufficiently small $\Abreps$. The bounds apply to periodic attaining states of every flux number and cell shape.
\end{AbrProp}
\begin{proof}
We first give bounds before rescaling. A free square has a minimizer. Truncation of $|\psi|$ at one reduces its kinetic and potential energies when needed. In a Coulomb gauge take $A=J\nabla\Delta_D^{-1}B_X$ on the square; the difference from another potential of the same curl is a gradient. The Dirichlet inverse maps $L^2$ to $H^2$ on a square, also seen from its sine series. A truncated minimizing sequence has bounded $B_X$ in $L^2$, $A$ in $H^1$, and $\psi$ in $H^1$ since $|\psi|\le1$. Rellich compactness and weak lower semicontinuity yield the minimum. Interior elliptic regularity gives smoothness in local gauges. The first variations are
\begin{align}
 -D_A^2\psi=(1-\rho)\psi,\quad
 \kappa^2\nabla B_X=J\AbrIma(\bar\psi D_A\psi),\quad
 \rho=|\psi|^2.\label{B:bulk:EL}
\end{align}
Radial truncation also implies $|\psi|\le1$ almost surely for any attaining law after the thermodynamic identity below: restriction of the truncated fields to large squares would otherwise strictly lower the mean potential and would not increase the kinetic energy.

\smallskip\noindent\emph{A disk comparison.}
Put
\[
 F(R)=\int_{D_R}\left\{|P_A\psi|^2+\kappa^2m_X^2+
                  \tfrac\gamma2(\rho-\Abreps/\gamma)^2\right\}.
\]
The physical density equals the density in braces minus $\Abreps^2/(2\gamma)$ plus $\Abrcurl\AbrIma(\bar\psi D_A\psi)$. For concentric disks $D_s\subset D_t$, $R\le s<t\le2R$, assume $D_{2R}$ is interior. Replace $B_X$ in $D_s$ by $h+\xi$ with $|\xi|\le\pi/|D_s|$ so that the flux change is an integral multiple of $2\pi$. For the compactly supported change $g$ of induction add $a=J\nabla\Delta^{-1}g$ to the potential. Outside $D_s$ this is a closed one-form with integer-$2\pi$ periods, hence a unit scalar gauge factor exists there. Set the scalar to zero in $D_s$ and use that gauge factor times the old scalar times a scalar cutoff in the annulus. The cutoff ascends from zero to one with $|\nabla\chi|\le C/(t-s)$. Physical fields and current are unchanged up to gauge outside $D_t$. The modified pair is admissible with the same exterior current; jumps of induction at $\partial D_s$ are allowed in $L^2$, and the two scalar traces agree.

The inner contribution is at most $C_\kappa R^2(\Abreps^2+R^{-4})$. In the annulus the change of $m_X$ apart from gauge is $(\chi^2-1)\rho/(2\kappa^2)$. The cross term is bounded using $|P_A(\chi\psi)|^2\le 2|P_A\psi|^2+2|\nabla\chi|^2\rho$ and $|\nabla\chi|^2\rho\le C[(t-s)^{-4}+\rho^2]$. Since $\rho^2\le C_\kappa[(\rho-\Abreps/\gamma)^2+\Abreps^2]$, comparison and cancellation of the exterior curl yield, with $0<\lambda<1$ depending only on fixed $\kappa$,
\[
 F(s)\le\lambda F(t)+C_\kappa R^2\big(\Abreps^2+R^{-4}+(t-s)^{-4}\big).
\]
Indeed the new annular integral is bounded above by a fixed $C>1$ times $F(t)-F(s)$ plus the displayed errors, giving $\lambda=1-1/C$. Iterate at $s_i=R(2-a^i)$ with $\lambda^{1/4}<a<1$. The geometric series converges, and $\lambda^i F(2R)\to0$ for each disk. In particular
\begin{equation}
 \frac{1}{|D_R|}\int_{D_R}(\rho^2+m_X^2)\le C_\kappa(\Abreps^2+R^{-4}).
 \label{B:bulk:disk}
\end{equation}

\smallskip\noindent\emph{Passage to the plane at a fixed positive $\Abreps$.}
For unit interior disks, (\ref{B:bulk:disk}) bounds $\|B_X\|_2$. In a smaller Coulomb disk gauge $A=J\nabla\Delta_D^{-1}B_X$ this gives $H^1$ control. Testing the scalar equation with a squared cutoff times $\psi$ bounds $D_A\psi$ in $L^2$ locally. Equation \eqref{B:bulk:EL} then bounds $B_X$ in $H^1$ on smaller disks. Recurring on smaller Coulomb disks, or using $\Delta A=-\AbrIma(\bar\psi D_A\psi)/\kappa^2$ in the first gauge, gives a local $H^2$ bound for $A$. The scalar equation first yields $H^2$ for $\psi$, then the two equations and interior estimates yield all fixed derivative bounds on smaller disks. Constants depend on order and $\kappa$ for $0<\Abreps\le1/2$. These bounds also hold in centred radial gauges by the radial formula for the potential and integration of the gauge difference. They give local compactness modulo phase in $C^\infty$ for translated interiors.

Restricting stationary fields to squares gives $E_L\le e_{\rm st}$ for every $L$. Choose free minimizers along a sequence whose energies tend to $\liminf E_L$. Translate by uniformly sampled centres at distance at least $\sqrt L$ from the sides, re-gauge radially at zero and quotient out constant phase. On each fixed disk the laws are tight by the preceding bounds. A diagonal limit gives a smooth whole-plane law satisfying the equations. Translating the centre distribution by any fixed vector changes it by $o(1)$ in total variation; radial re-gauging defines a continuous translation action modulo constant phase. Thus the limiting law is stationary. The physical density is bounded below by $-1/2$. The removed strip has vanishing area fraction, so the mean density on the retained centres is at most $E_L+o(1)$ along this sequence. Local uniform bounds pass that mean to the limit. It follows that $e_{\rm st}\le\liminf E_L\le\limsup E_L\le e_{\rm st}$. The law attains $e_{\rm st}$. The disk inequality passes to its support for every fixed disk by continuity.

For completeness, every other attaining law satisfies the same disk inequality. If the one-step estimate for some fixed radii failed with positive probability, the above explicit replacement would save at least some $\eta>0$ with positive probability. Indeed the upper bound for the constructed energy gives a saving proportional to the positive violation of the one-step estimate. Fix such a threshold and use disjoint disks on a square grid of spacing $5R$, keeping only centres with the saving at least $\eta$ and with disks inside $Q_L$. The potential changes add and the integer periods give one exterior phase on the complement of the selected inner disks. Currents agree near the outer square boundary. Savings add even when the events at the grid sites are dependent. Their expected sum is at least a positive constant times $L^2+o(L^2)$ by stationarity. This contradicts $E_L\to e_{\rm st}$. Taking countably many rational centres and radii, then continuity, gives the estimate on all disks, and iteration gives \eqref{B:bulk:disk}. In particular a periodic attaining field satisfies it by uniform translation. A periodic attaining field of finite Sobolev energy is smooth in local gauges since it minimizes under all smooth periodic field variations. The cell weak equations, a local Coulomb gauge, radial truncation and the bootstrap above give the same regularity.

\smallskip\noindent\emph{A whole-plane amplitude bound for fixed $\kappa$.}
The preceding local derivative bounds hold on every disk in these entire solutions. Taking $R=\Abreps^{-1/2}$ in \eqref{B:bulk:disk} bounds the integral of $\rho^2+m_X^2$ in any such disk by $C_\kappa\Abreps$. Uniform Lipschitz bounds on unit disks consequently give $\|\rho+|m_X|\|_\infty\to0$ uniformly in this class. In particular $B_X\ge1/2$ for small $\Abreps$. We prove
\begin{equation}
 \|\rho+|m_X|\|_\infty\le C_\kappa\Abreps .\label{B:bulk:sharp}
\end{equation}
Take a counterexample sequence and write $M=\Abreps+\|\rho+|m_X|\|_\infty$. Then $M\to0$, $\Abreps/M\to0$. With $u=\psi/\sqrt M$, the scalar is bounded by one, and its local covariant derivatives are uniformly bounded using the scalar equation with the already controlled connection. The exact first-order identities from \eqref{B:bulk:EL} are
\begin{equation}
 P_A^*P_Au=(\Abreps-m_X-\gamma\rho)u,\qquad
 \kappa^2(\partial_1+i\partial_2)m_X=M\bar u P_Au .
 \label{B:bulk:first}
\end{equation}
Since $[P_A,P_A^*]=2B_X$, $\|P_A^*g\|_2\ge\|g\|_2$ for compact tests. Put $v=P_Au$ and use the weight $\omega_x(y)=e^{-a\sqrt{1+|x-y|^2}}$ with $a<1/2$. Applying this estimate to $\omega_x v$, initially with a distant cutoff, gives $\|\omega_x v\|_2\le C\|\omega_x P_A^*v\|_2\le C_\kappa M$. The commutator from the weight costs at most $a\|\omega_x v\|_2$. First-order local elliptic estimates in a unit-disk gauge now give $\|v\|_\infty\le C_\kappa M$. Specifically use $W^{1,2}$, followed by $L^4$ and then $W^{1,4}$ embedding on smaller disks with right side bounded by $C_\kappa M$. Thus $\|\nabla m_X\|_\infty\le C_\kappa M^2$ from \eqref{B:bulk:first}. Comparing any point to the disk average in \eqref{B:bulk:disk} at $R=M^{-2/3}$ yields
\[
 \|m_X\|_\infty\le C_\kappa(\Abreps+R^{-2}+M^2R)
                  \le C_\kappa(\Abreps+M^{4/3})=o(M).
\]
Translate near a supremum of $\rho+|m_X|$, so $|u(0)|$ is bounded away from zero. In centred gauges $B_X\to1$ and $A\to JX/2$ smoothly on compact sets by the uniform bounds. For $w=P_Au/M$ we have a uniform supremum bound, and $P_A^*w=(\Abreps/M-m_X/M-\gamma|u|^2)u$. Passing to a subsequence using local elliptic estimates gives a bounded pair on the plane with
\[
 P_1u=0,\qquad P_1^*w=-\gamma|u|^2u,\qquad u(0)\ne0 .
\]
Distributional convergence for $w$ suffices. Here $P_1=2\partial_{\bar z}+z/2$ denotes the operator at induction one in physical units.

The last pair cannot exist. A right inverse for $P_1$ on compact tests has kernel
\[
 K(z,\zeta)=
 \frac{\exp[-(|z|^2+|\zeta|^2)/4+z\bar\zeta/2]}{2\pi(z-\zeta)} .
\]
This follows from $\partial_{\bar z}(1/(\pi z))=\delta_0$. Its modulus is the integrable $k(z-\zeta)=e^{-|z-\zeta|^2/4}/(2\pi|z-\zeta|)$. Testing against $Kg$ with $g$ compact yields $w=-\gamma K^*(|u|^2u)$, using Gaussian decay at infinity. At centre zero the weight $\omega=\omega_0$ gives
$\|w\|_{L^{4/3}(\omega)}\le C\gamma\|u\|_{L^4(\omega)}^3$ by Young's inequality, since $k(y)e^{3a|y|/4}$ has uniformly bounded $L^1$ norm for $a\le1$. Test $P_1^*w$ against $\omega u$ and use $P_1u=0$. Cutoffs at infinity are removable by boundedness and the weight. The result is
\[
 \gamma\int\omega|u|^4
 \le a\int\omega|u||w|\le C a\gamma\int\omega|u|^4 .
\]
Choose $a>0$ with $Ca<1$. This forces $u=0$, which contradicts its value at the centre and proves \eqref{B:bulk:sharp}.

Finally $\psi/\sqrt\Abreps$ solves the linear scalar equation with bounded right-hand coefficient $1-|\psi|^2$ and a connection having the uniform derivative bounds above. Successive fixed-disk interior estimates give all claimed covariant derivative bounds. Proposition~\ref{B:p:branch} keeps $t$ bounded away from zero and infinity, so rescaling to the $x$ coordinates preserves each of them.
\end{proof}

\paragraph{Orders in physical coordinates.}
The proof also gives a uniform estimate for the defects on the attaining
laws. Write $u_X=\psi/\sqrt\Abreps$ and keep $P_A$ in physical coordinates.
For each fixed derivative order $j$,
\[
 \|P_Au_X\|_{C^j_A}\le C_{\kappa,j}\Abreps,\qquad
 \|\nabla m_X\|_{C^j}\le C_{\kappa,j}\Abreps^2 .
\]
The norms take suprema over centred unit windows and $C^j_A$ uses
covariant derivatives. Indeed \eqref{B:bulk:sharp} bounds $m_X$ in
supremum norm. The second identity of \eqref{B:bulk:first}, with $M=\Abreps$,
first bounds the derivatives of $m_X$ of positive order by $C_j\Abreps$
using the just established bounds on $u_X$. Thus
$(\Abreps-m_X-\gamma\rho)u_X$ is $O(\Abreps)$ in each fixed covariant norm.
The weighted $L^2$ estimate for $P_Au_X$ and local elliptic regularity
for $P_A^*$ now give the first bound. Substitution in the magnetic
identity gives the second. The disk comparison was made in free squares
or for a law attaining the unrestricted density. No lower bound for the
shortest side of a magnetic period cell has entered the estimates.

\section{A local estimate for invariant perturbations}\label{B:sec:balance}
The signed density in \eqref{B:GL} after subtracting the reference squares is estimated using periodic divergences on the primitive cell. We first give the statement for real-valued observables.

Let $n_*(x)$ be a smooth periodic Euclidean texture with discrete spatial stabilizer, invariant under a simultaneous order-six rotation of its arguments and components about some centre. A texture here is a field with values in a fixed finite-dimensional real inner-product space carrying an orthogonal representation of rotations. Use translates and rotations as its orbit; let $d(x)$ be the local distance of a competing $n$ to the orbit on a fixed disk of radius at least $8$. Suppose that in smooth norms of each fixed order, comparison to one fitted member $n_b$ gives
\begin{equation}
 \|n-n_b\|_{C^j(B_s(x))}\le C_j(1+s)^{k_j}D_p(x),\qquad p>2,
 \label{B:grow}
\end{equation}
where $D_p$ is (6). Suppose all fields are bounded with their derivatives. Assume explicitly that restriction of the orbit to the unit disk is an embedding modulo its discrete stabilizer and that the three tangent vectors (two translations and rotation about the disk centre) have a uniformly positive disk Gram matrix. This is a local nondegeneracy condition. We verify this condition below using the analytic limiting intensity. All constants may be taken uniform over a compact family with a common orbit parametrization and these uniform bounds.

Consider a translation- and rotation-invariant scalar density $f[n](x)$ made from jets in bounded windows and integrals with finite moments of every order in the radii. We use the following precise estimates on its first two derivatives. They are integrals of linear or bilinear expressions in jets of the increments evaluated at offsets $z$; the coefficients have integrable polynomial moments in the radii of all field arguments. Spatial derivatives of coefficients on smooth fields have the same bound. A coefficient measure may include a point mass or integration on a path. The constants in the finitely many such bounds needed for \eqref{B:grow}, in the uniform bound on $f$, and in the periodic smooth norms below, are at most $C\eta$. These assumptions hold also along the interpolation of the two fields in \eqref{B:grow}. They imply a Taylor remainder $C\eta D_p(x)^2$ relative to a fitted field. Assume the density has zero cell mean on the reference, zero first variation under compactly supported variations of all components, and zero first derivatives of its cell-average under all affine strains. In defining the last derivative one may take $n_M(y)=n_*((I+M)y)$ and change the cell with it.

\begin{AbrLem}\label{B:l:tame}
Under these hypotheses $|\AbrE f[n]|\le C\eta\AbrE d^2$ on stationary fields. The constant is independent of the period of any competitor.
\end{AbrLem}
\begin{proof}
Write $f_b=f[n_b]$. There is a periodic zero-mean vector $G_b=\nabla\Delta^{-1} f_b$ with $\operatorname{div}G_b=f_b$; inversion here and below takes place on the \emph{primitive reference cell}. Its derivatives in a fixed number of norms are $O(\eta)$. There is a vector-valued linear expression $Q_b[v]$ with
\[
 Df_b[v]=\operatorname{div}Q_b[v].
\]
To construct it, write the variation as integrals of $a(x,z)\partial^I v(x+z)$. Use the product rule in $x$ to remove derivatives of $v$, recording divergences. Then subtract the adjoint expression at $x$ using the identity
\[
 a(x,z)v(x+z)-a(x-z,z)v(x)=
 \operatorname{div}_x\!\left(z\int_0^1 a(x-z+tz,z)v(x+tz)\Abrdif t\right).
\]
For a compact test field, integrate over the plane and use the moment bounds to discard the divergence at infinity. The remaining coefficient of $v(x)$ vanishes by the first-variation hypothesis. More explicitly, after the
product rules the coefficient at $v(x+z)$ is the sum of the signed spatial
derivatives $(-\partial_x)^I a_I(x,z)$. Call it $b_0(x,z)$. Its adjoint
coefficient $\int b_0(x-z,z)\,\Abrdif\lambda(z)$ vanishes componentwise,
where $\lambda$ denotes the original offset measure, with any additional
integration parameters retained. The displayed identity supplies the
remaining part of $Q_b$ by integrating $z\int_0^1b_0(x+(t-1)z,z)v(x+tz)\,dt$.
It costs one extra power of the radius. Hence every required moment
survives the divergence construction. It can be made equivariant by averaging the reference construction over its finite rotation stabilizer and then transporting along its orbit; cell translations already act covariantly.

We need a choice of $Q_b$ that agrees, on tangent vectors to the orbit, with the derivative of $G_b$. Write $t_j=\partial_j n_b$. The periodic vector $Z_j=\partial_jG_b-Q_b[t_j]$ is divergence free. Its mean is zero: apply the identity for $Df_b$ to $v(y)=y_i t_j(y)$. By linearity and the moment bounds, $Q_b[v](x)=x_iQ_b[t_j](x)+R_{ij}(x)$ with $R_{ij}$ periodic. Subtraction of $x_i\partial_j f_b(x)$ accounts for the motion of the integration cell. The mean of the difference is the affine-strain derivative, and equals $\Abrav{(Q_b[t_j])_i}$. In material
coordinates this identity reads
\[
 \left.\frac{d}{ds}\right|_{0}\!
 \Abrav{ f[n_b(L_s\,\cdot)](L_s^{-1}x)}
 =\Abrav{Df_b[x_i t_j]-x_i\partial_j f_b}
 =\Abrav{\big(Q_b[t_j]\big)_i},\qquad L_s=I+s e_j e_i^{t}.
\]
The left hand side vanishes by the strain hypothesis for every $i,j$. Thus $Z_j=J\nabla c_j$ for periodic mean-zero functions $c_j$ with $O(\eta)$ bounds.

At a point $x$ project an increment $v$ by a local disk Gram matrix onto the two translations and rotation about $x$, using a smooth radial disk weight. This gives translation coordinates $a_j(x;v)$ and a rotation coordinate $a_R(x;v)$. The disk Gram hypothesis yields a uniform inverse. Add $J\nabla_x(\sum c_j a_j)$ to $Q_b$. Its divergence stays unchanged. On translations it now has the desired values. For the rotation tangent $t_R$ about a fixed lattice point the remaining mismatch $D_R G_b-Q_b[t_R]$ is periodic: moving the rotation centre adds translations, for which the mismatch is zero. It is divergence free and its cell average is fixed by rotation through $60$ degrees, hence zero. Write it as $J\nabla c_R$ and add $J\nabla(c_R a_R)$. This changes nothing on translations, and $a_R(x;t_R)=1$ at every $x$. We have obtained the simultaneous identities
\begin{equation}
 Q_b[\partial_b n_b]=\partial_b G_b \quad\hbox{for every orbit tangent.}
 \label{B:match}
\end{equation}
The periodic primitives and Gram inverses have uniform bounds on the smooth compact family.

Near the orbit fit $b=b(x)$ by smooth least squares on a fixed smaller disk with radial weight. Compactness, injectivity and immersion modulo the stabilizer give a fixed tubular neighbourhood and smooth dependence by the normal equations. In a chart using displacements at $x$, the derivatives of $b$ \emph{relative to a frozen physical member} are bounded by $C d(x)$: differentiate the fit translated to the moving window, or differentiate the normal equations with a weight centred at $x$ in fixed physical coordinates. In fixed physical coordinates one fits by $\int\omega(y-x)|n(y)-n_b(y)|^2\,dy$. Differentiation of its normal equation in $x_i$ bounds the parameter derivative by the inverse of the normal-equation Hessian times $C\|n-n_b\|$ on that window. At a near fit the Hessian is the Gram matrix plus a term of order the mismatch. The finitely many centred charts give a common bound. At an exact fit the physical member is constant. A smooth invariant cutoff of the squared fitting error permits the following vector to be set to zero outside the neighbourhood:
\[
 G_{b(x)}(x)+Q_{b(x)}[n-n_{b(x)}](x).
\]
For frozen $b$, its divergence is $f_b+Df_b[n-n_b]$. The additional derivative of the first term cancels the derivative hitting $-n_b$ in the second by \eqref{B:match}. The derivative on $Q_b$ itself costs $C\eta D_p(x)d(x)$ by \eqref{B:grow} and its moment bounds (a derivative in rotation costs at most one extra power of the radius of evaluation). The Taylor remainder has the asserted quadratic bound. On the cutoff transition and outside the good fitting neighbourhood $d(x)$ is bounded below; bounded fields and coefficients give the same estimate with a larger constant. If the fitted error is small only in the smaller disk while $d(x)$ is large, that point also falls under this last bounded-error estimate. The vector (with the cutoff) is bounded and translation covariant. The construction uses charts centred at a fixed evaluation point for differentiation, so the parameter velocity measures variation relative to a frozen member, including for the rotation coordinate. Its mean divergence is zero by stationarity. Finally $\AbrE D_p^2=(1+\int(1+|y|)^{-p}\Abrdif y)\AbrE d^2$, which proves the result.
\end{proof}

\paragraph{A reconstruction relative to the reference solution.}
We prove the physical version of Lemma~\ref{B:l:tame} using first variations at each reference and a Taylor comparison in its own gauge. Write $w=(u,A)$ and form the column $v=(u,D_1u,D_2u)^t$, the Hermitian matrix $S=vv^*$ and the two real observables $j_i=\AbrIma(v^*D_i v)$. We use $n=(S,j)$ for variations and $(S,j,B)$ for measuring distances. A subscript $b$ on a field in this argument denotes its fitted translation and orientation. The scalar $b$ in $m_0=1/b$ always denotes the Abrikosov constant. The $j_i$ in this construction include derivatives of $u$ and differ from the usual GL current. The reference pair at a fixed orbit parameter $b_0$ will be denoted by $w_b$, with corresponding $v_b,S_b,j_b$. Write $s_b=|v_b|^2$, $e=v_b/\sqrt{s_b}$ and $P_b=ee^*$. Simplicity of the zero of $T$, compactness of the primitive cell and Proposition~\ref{B:p:branch} give $s_b\ge s_{\min}>0$ uniformly across the reference family.

At a Hermitian matrix $S'$ within a fixed distance $2\delta_0<s_{\min}/4$ of $S_b$ take its largest eigenvalue $s'$ and its spectral projector $P'$. It is a simple eigenvalue and $e^*P'e$ is bounded below. For an ambient input $(S',j')$ define on this neighbourhood
\begin{align}
 e'&=P'e/(e^*P'e)^{1/2},\quad
 u'=\sqrt{s'}(e')_1,\quad
 A'_i=A_{b,i}+\AbrIma\big((e')^*D_{b,i}e'\big)-j'_i/s'.\label{B:g:gauge}
\end{align}
The vectors $e,e'$ have the phase of the reference section. The difference $A'-A_b$ is an ordinary globally defined one-form. Multiply $u'-u_b$ and $A'-A_b$ by a smooth cutoff of $|S'-S_b|^2$ which is one on the $\delta_0$-neighbourhood and zero before $2\delta_0$. Extend the differences by zero and add back $w_b$. Denote the resulting pair on the reference bundle by $R_b(n')$. This defines a smooth map on all bounded smooth inputs. Its scalar is a section and its connection has the correct gauge law even in the cutoff region. Every occurrence of magnetic curvature in the reconstructed density is $\Abrcurl A'$. All spatial and field derivatives of the maps in \eqref{B:g:gauge}, measured in reference gauges on unit disks, have bounds uniform over $b$ and small $\Abreps$, from the fixed spectral gap. No choice of a global unit vector in the trivialization of a nontrivial line bundle is required.

If $n'$ is the observable of a physical pair and the cutoff is one on a disk, there $e'$ differs from $v'/|v'|$ by a smooth unit scalar. The definition of $j'_i$ gives $j'_i/s'=\AbrIma((v'/|v'|)^*\partial_i(v'/|v'|))-A_i^{\rm phys}$. Substitution in \eqref{B:g:gauge} recovers the physical pair in the aligned gauge. This applies at each simple vortex, including its centre.

\paragraph{Derivative on arbitrary observable variations.}
For $h=(H,k)$ with $H$ Hermitian and $k$ real, differentiation at $n_b$ gives
\begin{align}
 \dot s&=e^*He, & \dot e&=(I-P_b)He/s_b,\nonumber\\
 \dot u&=\dot s\,e_1/(2\sqrt{s_b})+\sqrt{s_b}\,(\dot e)_1, &
 \dot A_i&=2\AbrIma(\dot e^* D_{b,i} e)-k_i/s_b+j_{b,i}\dot s/s_b^2 .
 \label{B:g:lift}
\end{align}
Indeed $e^*\dot e=0$, so $e^*D_{b,i}\dot e=-(D_{b,i}e)^*\dot e$. In particular $\dot A$ only uses the values of $h$. For compactly supported $h$ this gives an admissible compactly supported physical variation. If $h$ differentiates a physical family, its lift in \eqref{B:g:lift} agrees with the physical derivative up to an infinitesimal gauge. The same calculation holds for variations of polynomial growth under the kernels used here by their moment bounds.

There is a separate check for affine changes in the observable coordinates of Lemma~\ref{B:l:tame}. Let $L$ be a constant matrix near the identity with positive determinant and set $n_L(y)=n_b(Ly)$, keeping its component indices fixed. A unit lift of the deformed eigenline is $e(Ly)$. Without any comparison cutoff its reconstructed physical pair is exactly
\begin{equation}
 u_L(y)=u_b(Ly),\qquad
 A_L(y)=L^t A_b(Ly)+(L^t-I)\,\frac{j_b(Ly)}{s_b(Ly)}.
 \label{B:g:affine}
\end{equation}
Here the first term is the pullback connection. The second term is periodic for $L^{-1}H$ and is zero at $L=I$. Thus the material mean derivative of the physical signed density along this path vanishes if the physical first variations in fields and affine cell strains vanish. This holds for dilations as well as shears. The derivative at $L=I$ of any gauge-invariant density along this path is its derivative composed with \eqref{B:g:lift} on $(\dot L y)\cdot\nabla n_b(y)$. One may differentiate in a fixed unit disk and then under the nonlocal integrals. The derivatives of the affine path have polynomial growth in the evaluation radius. Formula \eqref{B:g:affine} avoids a smallness requirement on $n_b(Ly)-n_b(y)$ over the whole plane for nonzero strain.

\paragraph{Mean estimate on physical fields.}
We describe precisely the variant of Lemma~\ref{B:l:tame} used below. Let $f[w](x)$ be an invariant real density of size $O(\eta)$ with the kernel and derivative bounds stated there in physical covariant variables. Suppose the mean on $w_b$, the field derivative of the cell mean, and its physical affine-strain derivative vanish. Write
\[
 f_b=f[w_b],\qquad
 \mathcal L_b h=Df[w_b]\big[DR_b(n_b)h\big].
\]
Equation \eqref{B:g:lift} gives a periodic linear operator into neutral scalar densities with uniform kernel bounds. Its integrated first variation vanishes on compact tests. This follows directly from the first variation on the primitive torus by periodizing each compact test; all kernel shifts are allowed by absolute summability. Equation \eqref{B:g:affine} supplies the affine identity used to remove the means of the two translation currents. Gauge equivalence supplies $\mathcal L_b(\partial_b n_b)=\partial_b f_b$ on all translation and rotation tangents.

For a locally fitted $b$, the Taylor comparison needed for this linear operator is
\begin{equation}
 |f[w](x)-f_b(x)-\mathcal L_b(n-n_b)(x)|\le C\eta D_p(x)^2 .
 \label{B:g:taylor}
\end{equation}
Here $n$ is the actual observable. To prove it, write every term of $f$ with its evaluation offsets, enclosing the participating jets and segments in $B_{R_1}(x)$. Integrate with a positive majorant for the coefficient that has all the required polynomial moments, as in Proposition~\ref{B:p:transport}. If $|S-S_b|\le\delta_0$ on this ball, the reconstructed term is exactly the physical term by gauge invariance, including all its segment phases. If this fails, \eqref{B:grow} gives $1\le C (1+R_1)^{2k_0}D_p(x)^2$. The termwise size bound makes the total error from these radii at most $C\eta D_p^2$. For $R_b(n)$ take Taylor's formula along $R_b(n_b+t(n-n_b))$, $0\le t\le1$. Its first derivative field is bounded by a polynomial in $1+R_1$ times $D_p$, in every fixed jet norm required by the term. Its second derivative obeys the same bound with $D_p^2$. These follow by differentiating the smooth cutoff formulas, using \eqref{B:grow} and uniform bounds on the original fields. All intermediate connection differences and covariant jets are bounded. Segment transport has modulus one and its variations cost powers of $1+R_1$. Integrating the bounds for the second derivative with Taylor weight $1-t$ proves \eqref{B:g:taylor}. This construction uses one signed density $f$ and allows $R_b$ to depend on the frozen reference. A global extension of $f$ on the space of all observables is unnecessary for this argument.

Now apply the divergence construction of Lemma~\ref{B:l:tame} with $\mathcal L_b$ in place of $Df_b$. Explicitly its corrected vector satisfies $\operatorname{div}Q_b[h]=\mathcal L_b h$ and $Q_b[\partial_b n_b]=\partial_bG_b$. At the fitted parameter, differentiating $G_{b(x)}+Q_{b(x)}[n-n_{b(x)}]$ cancels the two tangent terms. The term left from that differentiation is
$\sum_{i,\alpha}\partial_i b^\alpha((\partial_\alpha Q_b)[n-n_b])_i$. Absolute values are at most $C\eta d(x)D_p(x)$ in group coordinates centred at the evaluation point. The other error is \eqref{B:g:taylor}. The cutoff region and the stationary mean are treated exactly as in the lemma. We have therefore proved the physical estimate $|\AbrE f[w]|\le C\eta\AbrE d^2$ for this class of densities.

\paragraph{Verification of \eqref{B:grow} for GL solutions.}
Take $d$ to be the minimum on a disk of radius $10$ of the $C^2$ discrepancy of $(S,j,B)$ from the corresponding reference orbit, in centred coordinates. The radius can be increased by any fixed amount. It is bounded uniformly for the solutions in Proposition~\ref{B:p:bulk}. For $|U|^2$, equality on an open disk extends by real analyticity to the plane. Its zero set has discrete Euclidean stabilizer, so the restriction of the parameter orbit to a unit disk is injective and has injective tangent map modulo this stabilizer. The disk-weighted Gram matrix is uniformly invertible by compactness. Restriction of the nearby reference to the disk is $C^1$-close as a map of this compact parameter manifold, by \eqref{B:b:orders} and its equivariance. Local Gram inversion and the positive separation of pairs of parameters away from the diagonal give the stated embedding and uniform tangent condition on the nearby branch. The adjacent-square construction of (7) applies directly to these periodic gauge-invariant observables. It yields a $C^2$ version of \eqref{B:grow}. We give the reason for the lift to higher derivatives, also needed when dividing differences by a vanishing $d(x)$.

On any disk of fixed radius where the $C^2$ differences of the three observables are $\le e$ sufficiently small, choose common centred radial gauges and align a constant phase at the centre using $v$. The potentials differ in $C^2$ by $Ce$ from the radial formula. Equations \eqref{B:g:gauge} first give a $C^1$ potential difference and a $C^2$ scalar difference in the aligned gauge. Multiplying by the relative gauge obtained by subtracting the radial line integral of the potential difference gives a $C^1$ scalar difference $\le Ce$ in common centred radial gauges. The rescaled scalar equation is $-D^2 u=(1-\Abreps |u|^2/\gamma)u/\tau$ and the magnetic equation is $\kappa^2\tau\nabla B=(\Abreps/\gamma)J\AbrIma(\bar uD_Au)$. For the difference in radial gauges, differentiating the radial formula bounds $\|A-A'\|_{C^k}$ by a fixed multiple of $\|B-B'\|_{C^k}$. More explicitly the difference scalar Poisson equation has right side a bounded linear combination of the field difference and its first derivatives, the potential difference and its divergence. The magnetic gradient equation bounds one derivative of the induction difference by the same lower field and potential differences. Interior $W^{2,p}$ estimates with $p>2$, the magnetic equation and this radial integral first give $C^{1,\alpha}$ control, then interior Schauder estimates raise the bound to any fixed $C^k$ on smaller disks. For radial integration at a fixed centre these estimates can use concentric disks; at other centres one recentres first. The constants depend only on the radii and $k$ since both reference and competitor have bounded derivatives. If $e$ exceeds the fixed threshold, absolute bounds give the estimate with a larger constant. To cover $B_s$ use this fixed-radius estimate point by point on $B_{s+4}$ rather than iterating it along a chain. This proves \eqref{B:grow} for $(S,j,B)$ in every fixed order. In a radial gauge about $x$ it also proves polynomial bounds for the differences of charged fields and potentials: integrate the curvature difference radially for the potential. Where the chart is valid, its aligned potential difference has the same estimates, and the scalar phase needed to pass to centred radial gauges is its line integral (the change of the exponential is bounded by the change of its real phase). If a cutoff fails along a radius, its polynomial bound for $D_p$ already controls the absolute fields. Local phase at $x$ is aligned once; differentiating a transport incurs only polynomial costs. In particular normalized differences on bounded disks are precompact in every fixed $C^j$ norm. All constants here concern a primitive reference texture and unit windows.

\section{Comparison with the active magnetic field}\label{B:sec:comparison}
For compactness of notation write $D=Pu$ in this section only. Let $d(x)$ be the local distance just described. Pick the smooth window fit within the tubular neighbourhood of the $(S,j)$ reference texture, with an invariant smooth cutoff equal to one near the orbit. At each point extend the following quantities from the fitted reference:
\[
 K=D_e,\quad M_e^{\rm fit}=m_e,\quad Z=H_e,\quad
 Y_d=W_{e,d}-W_{0,d},\quad P_1=p_{1,e},\quad P_2=p_{2,e}.
 \tag{11}
\]
Here $W_{0,d}$ is for the corresponding member of the ideal orbit in the same unit-area coordinates. We denote $M_e^{\rm fit}$ by $M_f$ to avoid confusion with the multiplier $M$. Parametrize both reference branches by their common lattice, centre and sixfold stabilizer. In a chosen lift put $g=(v_b^*v)/|v_b^*v|$ at the evaluation point. Multiply the charge-one entries by $g$ and $Z$ by $g^2$. Use the same smooth cutoff for all six entries. It selects the neighbourhood of a unique window fit and vanishes before $|v_b^*v|$ reaches zero, with value one near the reference. The resulting entries are independent of the reference lift, since its phase appears conjugated in $g$. Set the fitted entries to zero outside this neighbourhood. On a reference field the fit gives its exact values. Smooth bounds, including two variations in smooth fields, are
\[
 K,Z,Y_d=O(\Abreps),\quad M_f=O(\Abreps^2),\quad P_1,P_2=O(1).
 \tag{12}
\]
A polynomial in $1+|d|$ is allowed in the bound for $Y_d$. This follows from the uniformly $O(\Abreps)$ periodic difference of the two reference connections in the unit-area coordinates and differentiation of their segment phases. The moment bounds for (8) absorb these powers. Furthermore
\begin{equation}
 \|p_i-P_i\|_{L^2(\AbrE)}\le C(\AbrE d^2)^{1/2},\quad i=1,2.\label{B:fiterr}
\end{equation}
For this comparison align the competitor with $w_b$ at the evaluation point by $g$. On each good ball use \eqref{B:g:gauge} and the first derivative kernel bounds in the proof of \eqref{B:g:taylor}. If the cutoff fails within the evaluation radius $R$, the bound $1\le C(1+R)^kD_p(x)$ controls the absolute values of both integrands. Integrating those first-order bounds proves the pointwise estimate $C D_p(x)$ for the difference in this gauge. Changing from the best to the smooth window fit costs $Cd(x)$ in the centred orbit parameters. Outside the neighbourhood or at a failed phase alignment $d(x)$ is bounded below. All coefficients are bounded. Stationarity then gives \eqref{B:fiterr}.

\begin{AbrLem}\label{B:l:cancel}
Uniformly on the fitted extensions, with the same bounds on their first two field derivatives,
\[
 2 A_e K+P_1=O(\Abreps),\qquad
 2 B_e M_f+P_2/\tau=O(\Abreps).
 \tag{13}
\]
\end{AbrLem}
\begin{proof}
It suffices to show the zero-order cancellation on the one-cell reference since (9), the coefficients and the fits are smooth in $\Abreps$ there. We give the variational check, which avoids computing $p_i$ explicitly. Insert \eqref{B:transport} in \eqref{B:GL}. At $w_e$, $H=O(\Abreps)$ and $W-C=(W_0-C)+O(\Abreps)$ in the moment norms. The quadratic form $N_{L_*}$ and all its first field variations vanish on $W_0-C$: its zero Fourier coefficient at each $d$ vanishes (by \eqref{B:ode} at $q=0$), and its other modes are at triangular reciprocal points, where $L_*$ vanishes. Under affine strains there is also no first derivative of the multiplier at these nodes because $L_*$ has double zeros. This assertion can be differentiated termwise on the primitive torus: field derivatives there have arbitrary fixed smooth bounds polynomial in $|d|$, and the Gaussian and Schwartz symbol bounds apply. When $p_i$ themselves are varied the accompanying $D_e$ and $B_e^{\rm ref}-2\pi$ are $O(\Abreps)$; the superscript here denotes physical curvature in the scaled coordinates, not the penalty constant $B_e$.

On passing to $\Abreps=0$ in the first variation at $w_e$, the only terms left are
\[
 \Abrav{\AbrRea(\bar X\,\delta(Pu))+Y\,\delta B}=0,\quad
 X=\lim(2A_e D_e+p_{1,e}),\quad
 Y=\lim(2 B_e\tau m_e+p_{2,e}).
\]
Here $2B_e m_e\Abreps c\,\delta r=O(\Abreps)$ and both limits exist by (9). Varying the scalar alone gives $P_0^*X=0$ on the fixed magnetic torus. Since $[P_0,P_0^*]=4\pi$, $X=0$. Varying the periodic connection then gives constant $Y$. Finally dilate the cell by a constant factor with the connection pulled back as a one-form; the derivative of its mean $B$ at $w_0$ is nonzero. For example if $u(x)$ is replaced by $u(t_1 x)$ and $A(x)$ by $t_1 A(t_1 x)$, its mean induction is multiplied by $t_1^2$. In differentiating averages in a moving cell use material coordinates throughout; $D_0=0$ and $B_0$ is constant, so no convective terms survive in these two variations. Stationarity in cell size gives $Y=0$. Fixed-cell smooth dependence and the shared linear cutoff/phase factors extend the $O(\Abreps)$ bounds to (13).
\end{proof}

\paragraph{A direct leading-order check.}
Already \eqref{B:transport}, \eqref{B:GL} and Proposition~\ref{B:p:bulk} give,
on an attaining law,
\[
 J_e+\frac1{2b}\ge
 \tfrac12 A_e\AbrE|Pu|^2+\tfrac12 B_e\AbrE m^2
 +\tfrac12 N_{L_*}[W-C]+\tfrac a2\AbrE|H|^2-C_\kappa\Abreps .
\]
Indeed $B-2\pi=m/\tau-\Abreps(z_\Abreps+cr)/\tau$ in the fixed reference
coordinates. The coefficients $p_i$ and $r$ are bounded, and completing
squares costs $O(A_e^{-1}+B_e^{-1})$. Testing the triangle then gives
$e_{\kappa,\rm bulk}=-\Abreps^2/(2\gamma b)+O_\kappa(\Abreps^3)$.
The estimates below remove the additive error by comparison with the
exact branch at that same positive field.

\paragraph{The remainder with zero first variation.}
Write $J_\triangle$ for \eqref{B:GL} on $w_e$ and let
\begin{align*}
 T_e={}& A_e\AbrE|D-K|^2+B_e\AbrE|m-M_f|^2+
            \tfrac a2\AbrE|H-Z|^2+\tfrac12 N_{L_*}[W-C-Y],\\
 I_e={}&\AbrE\AbrRea\big(\overline{p_1-P_1}(D-K)\big)
             +\tau^{-1}\AbrE[(p_2-P_2)(m-M_f)] .
\end{align*}
Expansion of the squares gives $J_e-J_\triangle=T_e+I_e+\AbrE f_e$. For clarity, the terms in $\AbrE f_e$ are
\begin{align*}
 &\AbrE\big[(2A_e K+P_1)\mathbin{\cdot}(D-K)
       +(2B_e M_f+P_2/\tau)(m-M_f)\big] \\
 &+\AbrE\big[A_e|K|^2+p_1\mathbin{\cdot} K+
      B_e M_f^2+p_2 M_f/\tau+
      p_2\{(h-\Abreps c r)/\tau-2\pi\}\big] \\
 &+a\AbrE\AbrRea(\bar Z H)-\tfrac a2\AbrE|Z|^2+
       N_{L_*}[W-C,Y]-\tfrac12N_{L_*}[Y]-1/(2b)-J_\triangle .
 \tag{14}
\end{align*}
Dots on complex variables take the real inner product. Use the symmetric real density for polarizations in (8). By (9), (12), (13) every term in (14) is $O(\Abreps)$ in the smooth bounded and moment norms of Section~\ref{B:sec:balance}; the two constants at the end have sum $O(\Abreps)$. For example $B_e M_f^2=O(\Abreps^2)$, even though $B_e$ itself diverges. This verifies smallness before any Taylor expansion about a fitted texture.

On the reference, $T_e=I_e=0$. They have zero first field and strain variations there: the first three squares have zero residuals, each product in $I_e$ has two zero factors, and the multiplier in the last square of $T_e$ has double zeros at all nonzero reference frequencies. The last residual is exactly $W_0-C$ there. Periodic smoothness justifies the affine derivative as in Lemma~\ref{B:l:cancel}. The full GL branch is stationary for all these variations. Hence the density (14) has zero mean and all the vanishing first variations required in Lemma~\ref{B:l:tame}. Field variations here can be taken compactly supported: on a periodic reference the formal adjoint evaluated at the reference is periodic (a periodic section for charged variables); a zero derivative for arbitrary periodic variations makes this adjoint vanish pointwise. This applies to the moment kernels by absolute convergence after the manipulations in Proposition~\ref{B:p:transport}. Equivalently, for the last residual, application of its multiplier gives zero before pairing with the test variation. Apply the physical version of Lemma~\ref{B:l:tame} using \eqref{B:g:gauge}--\eqref{B:g:taylor}. This yields
\begin{equation}
 |\AbrE f_e|\le C\Abreps\AbrE d^2.\label{B:small}
\end{equation}
Together with \eqref{B:fiterr} and Young's inequality,
\begin{equation}
 J_e-J_\triangle\ \ge\ \tfrac12 T_e-C\Abreps\AbrE d^2 .\label{B:almost}
\end{equation}
In fact, subtract half the kinetic and magnetic squares from $T_e$.
The two Young inequalities bound the remaining loss in $I_e$ by
\[
 \frac{1}{2A_e}\AbrE|p_1-P_1|^2+
 \frac{1}{2\tau^2 B_e}\AbrE|p_2-P_2|^2
 \le C_\kappa\Abreps\AbrE d^2
\]
by \eqref{B:fiterr}, $A_e^{-1}=\Abreps/\tau$, $B_e^{-1}=\Abreps^2/(\kappa^2\gamma)$
and the fixed bounds on $\tau$.

\paragraph{Tracking the first two variations in (14).}
For a density represented as integrals over offsets, multiply each
coefficient majorant by $(1+R)^l$, where $R$ encloses all offsets and
segments in that term. Bound each incremental jet of order at most $j$
by its supremum in this window. Write $O_l(\Abreps^k)$ when the integral of
the resulting coefficients for zero, one and two variations is bounded
by $C_{j,l}\Abreps^k$, for the finitely many jet orders needed. Products
obey the ordinary product rule in these bounds, since
$1+\max(R_1,R_2)\le(1+R_1)(1+R_2)$. The fitted entries use a disk of
fixed radius. In the chart use a smooth cutoff on the Gram fit and a
second smooth cutoff on $|v_b^*v|^2$, both one near the orbit; multiply
all six entries by the same product. The phase factor then has uniformly
bounded first and second derivatives on its support. This makes (13) an
estimate on the whole class: the two combinations are the corresponding
reference combinations composed with the fit, multiplied by the common
cutoff and, in the charged case, the same phase. Their derivatives
in the three orbit parameters are $O(\Abreps)$ by spatial smoothness of
the primitive branch and equivariance. No estimate divides by a
competitor's scalar at a vortex.

For the first line of (14), each prefactor is $O_l(\Abreps)$ by this
argument. In its second line $A_e|K|^2$, $p_1\mathbin{\cdot}K$ are
$O_l(\Abreps)$ and $B_eM_f^2$, $p_2M_f/\tau$ are $O_l(\Abreps^2)$.
The remaining magnetic prefactor is exactly
$-\Abreps(z_\Abreps+c r)/\tau$, where $z_\Abreps=(t^2-h)/\Abreps$ stays bounded
by \eqref{B:b:orders}. The terms involving $Z$ or $Y$ have at least one
$O(\Abreps)$ fitted factor. For $Y$ each of its two variations can cost a
fixed power of $1+|d|$ through the Wilson line or the orientation of its
endpoints. The jointly Schwartz kernel for $N_{L_*}$ absorbs it.
The constant $-J_\triangle-1/(2b)$ is also $O(\Abreps)$. These estimates
supply the coefficient majorants used in \eqref{B:g:taylor} for (14).

In particular the transfer from a physical field to $R_b(n)$ can be
localized for each term, including the fitting disks of its coefficients.
If the reconstruction cutoff fails anywhere in its enlarged footprint
$B_R(x)$, \eqref{B:grow} gives $1\le C(1+R)^{2k}D_p(x)^2$. The absolute
majorants for the original and reconstructed terms on this event thus
cost $C\Abreps D_p(x)^2$ after integration. On the other footprints the
two physical fields are gauge equivalent throughout the ball. Taylor's
formula for the reconstructed field gives the same bound for the
quadratic error. The divergence correction in Lemma~\ref{B:l:tame}
cancels the linear term. Its moving-fit error is at most
$C\Abreps d(x)D_p(x)$ and $d(x)\le D_p(x)$. This proves
\eqref{B:small} with a constant determined by fixed-window estimates
on the plane and by the primitive reference cell.

\begin{AbrLem}\label{B:l:detect}
For smooth stationary GL solutions in the uniformly bounded class of Proposition~\ref{B:p:bulk}, $\AbrE d^2\le C T_e$ for all sufficiently small $\Abreps$, with $C$ independent of cell size. One can replace the weights $A_e,B_e$ in this assertion by one.
\end{AbrLem}
\begin{proof}
For $|d'|\le1$ and $q$ in the small support of $\chi$, $L_*(q)e^{-\pi|q-Jd'|^2}$ is bounded below. The spectral theorem for translations gives
\[
 N_{L_*}[W-C-Y]\ \ge\ c_1 \int_{|d'|\le1}
      \AbrE |\chi(D_x)(W_{d'}-C_{d'}-Y_{d'})|^2\Abrdif d'.
\]
The operator $D_x$ here denotes the Fourier variable, not the earlier abbreviation for $Pu$. If the claim fails, take $\Abreps\downarrow0$ and centres as in the weighted-centre selection of Section~\ref{B:sec:rigid}, for the nonnegative sum $G$ consisting of this low-frequency integral and $|D-K|^2+|m-M_f|^2+|H-Z|^2$. More explicitly, a failure of uniformity gives
$0<\Abreps_i<1/i$ and $\AbrE G_i/\AbrE d_i^2\to0$. Write
$w_p(y)=(1+|y|)^{-p}$ and $C_p=1+\int w_p$. Under the law biased by
$d_i(0)^2/\AbrE d_i^2$, the expectations of
$D_p(0)^2/d_i(0)^2$ and $(\int w_p(y)G_i(y)\,dy)/d_i(0)^2$
are bounded by $C_p$ and $C_p\AbrE G_i/\AbrE d_i^2$, respectively, by
stationarity. Markov's inequality gives common centres at which both
ratios are at most four times these upper bounds. In particular the
residual divided by the centre distance tends to zero in local $L^2$
for each of its underlying squared terms. Use \eqref{B:grow} and the GL derivative estimates following \eqref{B:g:taylor}. With $d(x)$ bounded below the limits satisfy $P_0 u=0$, $B=2\pi$, $H=0$. The convolution term vanishes for almost every $d'$ in the unit disk, then for all $d'$ by continuity and bounded convergence. Taking $d'=0$ gives $\chi(D_x)(r-m_0)=0$. The exact classification in Section~\ref{B:sec:rigid} contradicts $d(x)$ bounded below.

If $d(x)\to0$, subtract the exact fitted branch at the centre. On that
branch the first three residuals vanish and
$\chi(D_x)(W_{0,d'}-C_{d'})=0$ for each $d'$.
Phase-align in common centred gauges and divide differences by $d(x)$.

For clarity, consider explicitly the two small parameters in the
vanishing-distance case. Along a sequence let $\delta_i=d_i(0)>0$ and
write a superscript $b$ for the exact GL reference fitted at zero at the
\emph{same} $\Abreps_i$. Uniformly on each fixed disk and for bounded
$|d'|$, division of each fitted difference by $\delta_i$ gives
\[
 (K-K^b)/\delta_i,\ (Z-Z^b)/\delta_i,\
 (Y_{d'}-Y^b_{d'})/\delta_i=O_R(\Abreps_i),\qquad
 (M_f-M_f^b)/\delta_i=O_R(\Abreps_i^2).
\]
Indeed the relative increments in the fit and the phase are bounded
by $C(1+R)^kD_p(0)$ in a common centred gauge, and the reference
entries, with their derivatives in the orbit parameters, have orders
(12). Outside the coordinate neighbourhood, its fixed positive
mismatch gives $1\le C(1+R)^kD_p(0)$, so the same polynomial bound
holds. The choice of centre gives $D_p(0)\le C\delta_i$.
Since the normalized residuals tend to zero in $L^2$ on every fixed
disk, the identities
\begin{align*}
 \tau_i\frac{B_i-B_i^b}{\delta_i}
 &=\frac{m_i-m_i^b}{\delta_i}
    -\Abreps_i c\frac{r_i-r_i^b}{\delta_i},\\
 \frac{P_{A_i}u_i-P_{A_i^b}u_i^b}{\delta_i}
 &=P_{A_i^b}\frac{u_i-u_i^b}{\delta_i}
       -i\frac{(A_i-A_i^b)_+}{\delta_i}u_i
\end{align*}
first give zero limiting curvature and then $P_0v=0$ for the limiting
scalar variation $v$. Precompactness in every fixed local smooth norm,
proved after \eqref{B:g:taylor}, upgrades the curvature limit and the
centred radial potential difference to smooth local convergence.
Similarly the normalized $H$ identity gives its linearization at $U$.

For the low-frequency identity subtract the reference identity
\emph{after} applying $\chi(D_x)$. For $|d'|\le1$ the differences of
$W_{d'}$ divided by $\delta_i$ are bounded at $y$ by
$C(1+|y|)^k$, and the same is true for $Y_{d'}$ by the preceding
estimate. This uses the endpoint difference, the line integral of the
potential difference, and $|e^{it}-e^{it'}|\le |t-t'|$.
The Schwartz convolution and local smooth convergence now give a limit
continuous jointly in $x$ and $d'$. The integrated residual makes it
zero almost everywhere in the product of each disk with $|d'|<1$.
Continuity gives zero at $d'=0$, yielding
$\chi(D_x)\,2\AbrRea(\overline U v)=0$ there and on the entire plane
by exhaustion. This argument places no restriction on the ratio
$\Abreps_i/\delta_i$.

Equation \eqref{B:linear} and the four real constraints in (5) identify the
limit with phase, translations and rotation. The variation of $(S,j,B)$ is
therefore tangent to its observable orbit in $C^2$ on the closed comparison
disk. The compactness argument uses a slightly larger disk before restriction.
The nearby reference branches converge in these norms and in their orbit
parameter derivatives. Move the exact fitted reference by $\delta_i$ times
the limiting parameter vector. Its $C^2$ distance on the comparison disk
is $o(\delta_i)$, contradicting the definition of $\delta_i$. This proves the
estimate with unit weights. The weights $A_e,B_e$ exceed one for sufficiently
small $\Abreps$.

\end{proof}

\begin{AbrThm}[Bulk comparison at fixed applied field]\label{B:t:gl}
For each fixed $\kappa>1/\sqrt2$ there is $\Abreps_*(\kappa)>0$ such that for $0<\Abreps<\Abreps_*(\kappa)$ the unconstrained thermodynamic GL energy density equals the one-flux triangular branch energy density. Every magnetic-periodic competitor with flux $2\pi N$, $N\ge1$, has energy density at least this value. A repetition of the primitive branch attains it for each $N$. Equality in the periodic class forces this branch up to gauge, translation and rotation. For a bulk-minimizing stationary law in the smooth bounded GL class
of Proposition~\ref{B:p:bulk}, almost every sample is a single member
of that orbit.
\end{AbrThm}
\begin{proof}
Fix $\kappa$ and let $\Abreps_0(\kappa)>0$ lie in the common range of
Propositions~\ref{B:p:branch}--\ref{B:p:bulk} and Lemmas~\ref{B:l:cancel}
and \ref{B:l:detect}. For an attaining stationary law of
Proposition~\ref{B:p:bulk} put $D_{\rm loc}=\AbrE d^2$. Equations
\eqref{B:almost} and Lemma~\ref{B:l:detect} give constants $C_1,C_2>0$
with
\[
 J_e-J_\triangle\ge\tfrac12T_e-C_1\Abreps D_{\rm loc},
 \qquad D_{\rm loc}\le C_2T_e .
\]
Both constants concern the fixed parameter $\kappa$, the primitive
reference and the chosen observation windows. Set
$\Abreps_*(\kappa)=\min\{\Abreps_0(\kappa),(4C_1 C_2)^{-1}\}$. It follows that
\begin{equation}
 J_e-J_\triangle\ge\tfrac14 T_e\ge(4C_2)^{-1}D_{\rm loc}.
 \label{B:final:absorb}
\end{equation}
Multiplication by $\Abreps^2/\gamma>0$ returns the physical density.
A uniformly translated triangular branch is admissible in the stationary
infimum, so the opposite bound holds and the minimum equals its energy.

For any attaining stationary law in the stated class,
\eqref{B:final:absorb} gives $\AbrE d(0)^2=0$. Apply stationarity on a
countable dense set and then continuity in the centre: almost surely
every comparison disk has zero distance. On two overlapping disks with
a unit disk in common the fitted observables identify the same member
modulo the discrete stabilizer. Chaining such disks gives one physical
reference on the plane. Its $v_b$ has positive norm everywhere. The
unit scalar $(v_b^*v)/|v_b^*v|$ identifies the two columns globally, and
equality of $j$ identifies their connections by \eqref{B:g:gauge}. The law
may assign mass to distinct orientations.

Finally fix any magnetic-periodic competitor of finite cell energy.
Restriction to the squares defining the unrestricted minimum gives a
lower bound on its cell density: complete cells tile all except a strip
containing $O(L)$ cells for this fixed period lattice. The per-cell
integral of the absolute energy density is finite. Passing to $L\to\infty$
thus compares the two densities. Every index-$N$ sublattice of the primitive
triangle supplies an attaining repetition in flux $2\pi N$. A periodic
equality state minimizes on its own torus under all field variations.
Local elliptic regularity gives smoothness, and uniform translation now
defines a law attaining the unrestricted minimum. Its support classification
just proved gives the periodic equality statement, with gauge understood
as an isomorphism of the magnetic boundary conditions. The limit
$L\to\infty$ for a prescribed competitor has imposed no restriction on
the previously chosen $\Abreps_*(\kappa)$.
\end{proof}

\section{Cubic energy of the primitive triangular branch}\label{B:sec:cubic}
All norms in this section use cell averages in the unit-area coordinates.
Let $\tau_0=(2\pi)^{-1}$, $r_0=|U|^2$, and let $\phi$ be the mean-zero
periodic solution of $\Delta\phi=r_0-m_0$. Set $S=(r_0-1)U$.
Since $\langle r_0^2\rangle=\langle r_0\rangle=m_0$, we have $S\perp T$.
The equation $P_0^*w=S$ has a unique square-integrable solution $w$ on the
one-flux bundle, because $P_0$ maps the complement of its kernel onto $L^2$
and $P_0P_0^*\ge 4\pi I$. Define
\begin{equation}
 \mathcal C_\triangle=\tau_0^{-1}\|w\|_2^2,\qquad
 \mathcal D_\triangle=\tau_0^{-1}\Abrav{\phi(r_0-r_0^2)},\qquad
 \mathcal S_\kappa=\mathcal C_\triangle+
                   \frac{\mathcal D_\triangle}{\kappa^2\gamma}.
 \label{B:branch:coeff}
\end{equation}
The factor $\tau_0^{-1}$ in $\mathcal D_\triangle$ converts the inverse
Laplacian on the unit-area cell to its value in physical coordinates at
criticality.

\begin{AbrProp}[Cubic coefficient]\label{B:p:cubic}
For fixed $\kappa>1/\sqrt2$, the optimized one-flux triangular branch satisfies
\begin{equation}
 e_{\kappa,\triangle}(\Abreps)
   =-\frac{\Abreps^2}{2\gamma b}
    -\frac{\Abreps^3}{\gamma}\mathcal S_\kappa+O_\kappa(\Abreps^4).
 \label{B:branch:cubic}
\end{equation}
In particular $\limsup_{L\to\infty}|Q_L|^{-1}\inf\mathcal G_{Q_L}
\le e_{\kappa,\triangle}(\Abreps)$, and $e^{[N]}_\kappa(\Abreps)\le
e_{\kappa,\triangle}(\Abreps)$ for every $N$.
\end{AbrProp}
\begin{proof}
Use the analytic variables of \eqref{B:b:IFT}. Denote
$v_1=\partial_\delta v(0)$ and $a_0=J\nabla\Delta^{-1}f_0$, where
$f_0=-c(r_0-m_0)/\tau_0$. The magnetic square in \eqref{B:b:IFT} starts at
order $\delta^4$ since its argument is even and zero at $\delta=0$.
Also $u=U+\delta^2(v_1+q_2T)+O(\delta^4)$ for some real $q_2$.
The $q_2$ term has zero pairing with $S$.
Thus the coefficient of $\delta^2$ in the normalized branch energy is
\[
 \tau_0\|P_0v_1-k_0\|_2^2+2\AbrRea\Abrav{\overline S v_1},
 \qquad k_0=i(a_{0,1}+ia_{0,2})U .
\]
Differentiating the criticality equation in $v$ at $\delta=0$ says that
$v_1$ is critical for this strictly convex quadratic expression on $T^\perp$.
Equivalently $P_0v_1=k_0-\tau_0^{-1}w$. Its value is
$-\tau_0^{-1}\|w\|_2^2+2\AbrRea\Abrav{\overline w k_0}$.
For $\phi_0=\Delta^{-1}f_0=-c\phi/\tau_0$ the identity
$i(a_{0,1}+ia_{0,2})=-(\partial_1+i\partial_2)\phi_0$ gives
$k_0=-P_0(\phi_0 U)$. Hence
\[
 2\AbrRea\Abrav{\overline w k_0}
  =-2\Abrav{\phi_0(r_0^2-r_0)}
  =-2c\,\mathcal D_\triangle .
\]
Multiplying the even expansion in $\delta$ by $\Abreps^2/\gamma$ and setting
$\delta^2=\Abreps$ gives \eqref{B:branch:cubic}. Restriction of the branch to
large squares gives the first upper bound. Repetition on an index-$N$
sublattice gives the periodic upper bound. Theorem~\ref{B:t:gl} makes both
bounds equalities throughout its field interval.
\end{proof}

\subsection{Fourier series and numerical enclosures}
Let $q=mq_1+nq_2$ in the dual lattice, with the basis chosen at angle
$\pi/3$, and put $y_q=\pi|q|^2$. For $p=|T|^2$ with the vortex placed at the
origin, the Fourier coefficient is
\begin{equation}
 p_q=(-1)^{m+n+mn}e^{-y_q/2}.
 \label{B:branch:signed}
\end{equation}
Indeed, in symmetric gauge let
$T(x+v)=e^{i\pi Jv\cdot x+i\theta_v}T(x)$ for $v\in H$. The computation
in Section~\ref{B:s:reference} gives
$p_{Jv}=e^{i\theta_v}e^{-\pi |v|^2/2}$. The phases obey
$\theta_{v+w}=\theta_v+\theta_w+\pi Jw\cdot v$ modulo $2\pi$.
Sixfold symmetry gives a common phase on consecutive shortest vectors
$v_1,v_2$ and on $v_2-v_1$. The phase addition rule then gives $\pi$ for
that common phase. Iteration proves \eqref{B:branch:signed} in the basis
$Jv_1,Jv_2$.

Write $T_j=(P_0^*)^jT/( (4\pi)^{j/2}\sqrt{j!})$. These are the normalized
Landau eigenfunctions in the primitive one-flux bundle. Their completeness
follows by lowering the eigenfunctions of the compact-resolvent operator
$P_0^*P_0$, using $[P_0,P_0^*]=4\pi I$ and its one-dimensional kernel.
For $j\ge1$, integration by parts gives
\[
 \Abrav{\overline{T_j}S}
  =b^{-3/2} c_j,\qquad
 c_j=\sum_{q\in H^*}|p_q|^2\,
                 \frac{[i\sqrt{\pi}(q_x+iq_y)]^j}{\sqrt{j!}}.
\]
The rotation symmetry forces $c_j=0$ unless $6$ divides $j$.
Writing $(p*p)_q=\sum_{q'} p_{q'}p_{q-q'}$ for the lattice convolution,
\eqref{B:branch:coeff} now reads
\begin{equation}
 \mathcal C_\triangle
  =b^{-3}\sum_{j\ge1}\frac{|c_j|^2}{2j},\qquad
 \mathcal D_\triangle
  =b^{-3}\sum_{q\ne0}
    \frac{p_q((p*p)_q-bp_q)}{2y_q}.
 \label{B:branch:series}
\end{equation}
The second formula uses the physical critical Laplacian multiplier $-2y_q$.

The accompanying integer-interval calculation from the earlier bulk study
\cite{B:bulk} encloses these quantities as follows:
\[
\begin{array}{c@{\qquad}ll}
 &\text{lower bound}&\text{upper bound}\\[2pt]
 b&1.159595266963928365&1.159595266963928366\\
 \mathcal C_\triangle&0.004168535459791186&0.004168535459791187\\
 \mathcal D_\triangle&0.006992595562403150&0.006992595562403151 .
\end{array}
\]
For the tail estimates write $y_q=v_0(m^2+mn+n^2)$ with
$v_0=2\pi/\sqrt3$. The Gaussian sum
$\sum_q e^{-y_q/10}$ is less than $32$ by comparison with two one-dimensional
Gaussian integrals. The sum of $e^{-y_q/2}$ over $m^2+mn+n^2>160$ is then
at most $32e^{-64v_0}$. This controls the lattice truncations, using
$y^{j/2}/\sqrt{j!}\le e^{y/2}$ for $c_j$, and the $\ell^1$ convolution
bound for $\mathcal D_\triangle$. The estimate
$|c_j|\le32(5/9)^{j/2}$ follows by maximizing
$e^{-9y/10}y^{j/2}/\sqrt{j!}$. It bounds the discarded terms $j>96$ by
less than $10^{-21}$ in \eqref{B:branch:series}. Within these cutoffs the
script computes the sums with outward rounding and includes the analytic
tails. An independent floating-point cell calculation using oscillator
functions confirms the coefficients. These computations concern the
primitive-cell constants and the triangular trial energy.

\begin{AbrCor}[Bulk cubic expansion]\label{B:c:bulk}
Under the hypotheses of Theorem~\ref{B:t:gl}, formula \eqref{B:branch:cubic}
holds for $e_{\kappa,\rm bulk}(\Abreps)$ and each $e^{[N]}_\kappa(\Abreps)$.
The remainder bound is independent of $N$.
\end{AbrCor}
\begin{proof}
Use \eqref{B:intro:bulk} and Proposition~\ref{B:p:cubic}.
\end{proof}

\section{Vortex geometry and the role of the boundary}\label{B:sec:consequences}

\subsection{Vortex windows and bulk limits}
Fix $R>0$ and a position tolerance $\eta>0$ smaller than one quarter of
the spacing of the unit-area triangular lattice. On a disk of radius
$R+2\eta$, a sufficiently small $C^1$ error from the triangular orbit
forces matching of vortex positions in the disk of radius $R$, with
tolerance $\eta$ and with partners allowed in the surrounding annulus.
All matched zeros are simple and have index $+1$. To see this, take
disjoint small disks around the finitely many triangular zeros. The
reference field is uniformly bounded away from zero elsewhere on the
comparison window. Near each zero its real Jacobian is invertible and
positive. By decreasing the disk radii if needed, its Jacobian is close
to the constant Jacobian at the zero. Both properties persist under
small $C^1$ perturbations. The boundary degree gives a zero in each disk
and the derivative bound gives injectivity there. Compactness of the
reference orbit in centred gauges makes the error threshold uniform.

Consequently, on the bounded stationary LLL class of
Theorem~\ref{B:t:distance}, the probability that a window fails this
vortex matching is bounded by
\begin{equation}
 \Pr(\text{failed matching in a radius-$R$ window})
 \le C(R,\eta,K)\left(\AbrE V(r)+\frac{1}{2b}\right).
 \label{B:geometry:bad}
\end{equation}
This is Markov's inequality for $d_{R+2\eta,1}^2$ with the uniform error
threshold just described. The constant depends on the stated amplitude bound. The lattice spacing
is $\sqrt{2/\sqrt3}$ in unit-area coordinates and tends to
$\sqrt{4\pi/\sqrt3}$ in physical coordinates as the applied field tends to
criticality. For a fixed field in the near-critical interval of
Theorem~\ref{B:t:gl}, each periodic equality state has one simple positive
vortex per primitive cell. Its physical density is $t^2/(2\pi)$, since
the primitive cell has physical area $2\pi/t^2$.

The exact comparison also determines the local limits of free-square minimizers. For each fixed sufficiently small $\Abreps>0$, choose
a uniform observation point after deleting a strip of width $\sqrt L$ from
the boundary of $Q_L$. The tightness and energy argument of
Proposition~\ref{B:p:bulk} show that every subsequential limit of the local
laws is stationary and attains the bulk energy. Theorem~\ref{B:t:gl} puts
every such limit on the triangular orbit. In particular, for any fixed
observation radius and any fixed positive error tolerance, the proportion
of windows at larger distance from the exact orbit tends to zero as
$L\to\infty$. The law can mix different orientations.

The preceding bulk manuscript \cite{B:bulk} also studies a simultaneous
near-critical limit in deep interior windows. It gives local crystallization
and a cubic bulk expansion, and treats exact comparison with a prescribed
upper bound on the cell flux. The present fixed-$\kappa$ comparison uses
the local residual estimate to address the quantifier in which the
near-critical threshold is chosen before the flux number.

\subsection{Fixed-induction edges and grain boundaries}
For a square of side $L$ in the unit-area convention, the fixed-induction
LLL boundary problem concerns the ratio
\[
 c_L=\inf_{0\ne u\in\mathrm{LLL}(Q_L)}
 \frac{|Q_L|^{-1}\int_{Q_L}|u|^4}
      {\bigl(|Q_L|^{-1}\int_{Q_L}|u|^2\bigr)^2}.
\]
Here $\mathrm{LLL}(Q_L)$ consists of fields with the local
Bargmann--Fock representation on the square. The edge and branching study
\cite{B:edge} constructs trial fields for fixed interior orientation, with
a single-edge gain exceeding $0.01844$ uniformly in orientation and a
four-edge gain exceeding $0.07624$ in its normalization. These are lower
bounds on the attainable gains. The companion surface study \cite{B:surface}
formulates a boundary-reward and grain-boundary-cost problem for
$L(b-c_L)$, subject to its analytic inputs. The optimizing orientation and the possible advantage of several
crystalline regions remain separate surface questions. The bulk comparison in this paper
applies to the Gibbs functional with variable induction and to an energy
per area. For that functional a compactly supported smooth perturbation
of the triangular field changes the energy on all sufficiently large
squares by a bounded amount. Thus the periodic and stationary-law equality
statements have a precise meaning even though an individual configuration
with a localized defect can have the same limiting energy density.

\section{Three-dimensional products and straight vortex lines}\label{B:sec:product}
Return to physical coordinates. Write $x=(x',z)$, $A=(A',A_3)$,
$B=\nabla\times A=(B_\perp,B_3)$, $D_j=\partial_j-iA_j$, and
$V_0(\psi)=-|\psi|^2+|\psi|^4/2$. On a cylinder $\Omega=D\times(0,T)$
with a uniform applied field $h e_3$, use the local Gibbs energy
\begin{equation}
 \mathcal G^{(3)}_{\Omega,h e_3}(\psi,A)=
 \int_\Omega \big\{\textstyle\sum_{j=1}^{3}|D_j\psi|^2+
 V_0(\psi)+\kappa^2|B-h e_3|^2\big\}\,dx .
 \label{B:3:eq-energy}
\end{equation}
The magnetic energy is integrated over the specimen, with free traces
on its boundary. An exterior vacuum-field energy changes the boundary
problem, a distinction relevant for films \cite{B:brandtfilm}.
Three-dimensional large-$\kappa$ bulk asymptotics in the usual
superconductivity model are studied in \cite{B:fk3}. Here the product
geometry gives an identity at finite size and fixed $\kappa$.

\begin{AbrThm}[Exact product reduction]\label{B:3:product}
Let $D$ be a bounded Lipschitz planar domain, $T>0$, $\kappa>0$ and
$h\in\AbrR$. Denote by $m_2(D,h)$ and $m_3(\Omega,h e_3)$ the infima of
the \emph{total} energies with free traces. Then
\[
 m_3(D\times(0,T),h e_3)=T m_2(D,h).
\]
Every minimizer is gauge equivalent to the constant extension
$(\phi(x'),a_1(x'),a_2(x'),0)$ of a planar minimizer. Every such
extension attains the three-dimensional infimum.
\end{AbrThm}
\begin{proof}
Let $E_z=\mathcal G_{D,h}(\psi(\cdot,z),A'(\cdot,z))$, with the planar
energy of \eqref{B:intro:phys}. Since
$B_3=\partial_1A_2-\partial_2A_1$, Fubini gives
\begin{equation}
 \mathcal G^{(3)}_{\Omega,h e_3}-T m_2(D,h)
 =\int_0^T(E_z-m_2(D,h))\,dz+
    \int_\Omega (|D_3\psi|^2+\kappa^2|B_\perp|^2)\,dx .
 \label{B:3:excess}
\end{equation}
Every term on the right is nonnegative. Constant extension of a planar
minimizing sequence gives the reverse inequality for the infima.
At equality $D_3\psi=0$ and $B_\perp=0$ almost everywhere. Choose a
regular slice $z_0$ and put $\chi(x',z)=\int_{z_0}^z A_3(x',t)\,dt$.
In the axial gauge $v=e^{-i\chi}\psi$, $a=A-\nabla\chi$,
\begin{equation}
 a_3=0,\qquad \partial_z v=e^{-i\chi}D_3\psi,\qquad
 \partial_z a'=(B_2,-B_1).
 \label{B:3:axial}
\end{equation}
Both $v$ and $a'$ are therefore constant along the interval and their
common slice minimizes the planar energy. For $H^1$ data the horizontal
slices are admissible almost everywhere. The identities in
\eqref{B:3:axial} hold along almost all vertical lines or in distributions,
with the right sides in $L^2$. At equality one may take $z_0$ where the
planar pair is $H^1$ and attains $m_2$. The transformed connection is
then this $H^1$ pullback, so $\nabla\chi$ itself is $H^1$. This also
justifies the gauge identification for weak minimizers.
\end{proof}

\begin{AbrCor}[Sharp longitudinal estimate]\label{B:3:poincare}
Write $\Delta_\Omega=\mathcal G^{(3)}_{\Omega,h e_3}-T m_2(D,h)$.
A bar denotes the vertical average at fixed $x'$. In the axial gauge,
\begin{equation}
 \int_\Omega\big(|v-\bar v|^2+\kappa^2|a'-\bar a'|^2\big)\,dx
 \le \frac{T^2}{\pi^2}\int_\Omega (|D_3\psi|^2+\kappa^2|B_\perp|^2)\,dx
 \le\frac{T^2}{\pi^2}\Delta_\Omega .
 \label{B:3:vertical}
\end{equation}
The coefficient $T^2/\pi^2$ is optimal even in the bound by
$\Delta_\Omega$ whenever the planar infimum is attained.
\end{AbrCor}
\begin{proof}
Apply the mean-zero Neumann Poincar\'e inequality on $(0,T)$ to the
components of \eqref{B:3:axial}, and integrate in $x'$. Residual
$z$-independent gauges leave the left side unchanged. To see sharpness
for a nonzero planar minimizer, take $A=(a(x'),0)$ and
$\psi=\phi(x')\exp(i s\cos(\pi z/T))$. Every slice minimizes. Dividing
by $s^2$ and letting $s\to0$ gives equality in the limiting ratio
by the first nonconstant Neumann eigenfunction. For a normal minimizer
$\phi=0$, add $v_0\cos(\pi z/T)$ to $A'$ with a nonzero constant planar
vector $v_0$. Its horizontal curl vanishes, and both inequalities are
equalities for this test.
\end{proof}

\begin{AbrThm}[Bulk energy and equality states in space]\label{B:3:bulk}
For $D=Q_L$ the three-dimensional free energy per unit volume has
exactly the planar value $m_2(Q_L,h)/L^2$ for every height $T>0$.
For $h=1-\Abreps$ in the interval of Theorem~\ref{B:t:gl}, its limit
as $L\to\infty$ equals $e_{\kappa,\triangle}(\Abreps)$, including when the
height varies with $L$. The cubic expansion \eqref{B:branch:cubic}
holds for this three-dimensional density. The stationary minimum is
the same. In the smooth bounded stationary class, every attaining law
is supported on columnar lifts of planar triangular states, up to gauge.
This includes magnetic-periodic equality states. Their vortex lines are
straight, parallel to the imposed field, with one line per planar primitive
cell. Horizontal flux $2\pi N$ and arbitrary positive vertical period
are attained by repetition for every $N\ge1$.
\end{AbrThm}
\begin{proof}
The finite identity and its limit follow from Theorem~\ref{B:3:product}
and \eqref{B:intro:bulk}. For a three-dimensional translation-invariant
law on fields modulo gauge, with the deterministic smooth bounds used
in Section~\ref{B:sec:branch}, restriction to $z=0$ gives an admissible
horizontally stationary law. Its planar mean density is at least the
planar infimum. The remaining mean density is
$\AbrE(|D_3\psi|^2+\kappa^2|B_\perp|^2)$. A uniformly translated planar
triangle lifted to space attains the sum of the two lower bounds.
In any attaining law the two nonnegative defects vanish at every point
almost surely, by stationarity on a countable dense set and continuity.
Equation \eqref{B:3:axial} on the whole space gives a single planar pair
on each sample, with an attaining planar slice law.

For completeness this attaining slice law is supported on planar GL
solutions. A nonzero Euler variation on a disk would give a compact
energy-lowering perturbation there. One may use the negative Euler
gradients multiplied by a smooth nonnegative bump and take a small
rational step. Both the rule and the energy saving are gauge invariant
in the physical pair. If failure had positive probability, some fixed
disk, root-centred bump, rational step and saving $\eta>0$ would work
with positive probability, by a countable exhaustion. Make the changes
only on successful disjoint disks on a fixed square grid inside
$Q_L$. Their expected saving is at least $cL^2$ for large $L$,
contradicting $m_2(Q_L,h)/L^2\to e_{\kappa,\rm bulk}$. The planar
equality classification of Theorem~\ref{B:t:gl} therefore applies. A
periodic equality state gives such a law under uniform translation. For
a prescribed three-dimensional period lattice the horizontal projections
of its periods must preserve the planar zero set. Conversely any lattice
whose projected periods belong to the translation lattice of the chosen
triangle admits its magnetic pullback. In particular, an index-$N$
horizontal sublattice times any vertical period realizes the stated flux.
\end{proof}

Thus a finite free prism inherits its actual planar minimizers, including
their lateral boundary structure. Its excess over the bulk reference is
exactly $T[m_2(Q_L,h)-L^2 e_{\kappa,\rm bulk}]$ at the minimum. Any
asymptotic lateral correction in this local Gibbs model transfers with
this factor. Identifying its coefficient requires the corresponding
planar boundary calculation.

\section{Transverse flux and the energy of a tilt}\label{B:sec:tilt}
Use the isotropic local energy \eqref{B:3:eq-energy} and fix $\kappa>1/\sqrt2$.
Write $g(r)$ for the minimum stationary density at a constant field of
magnitude $r$, and $m(r)$ for the mean induction along that field on an
attaining branch. Rotation of a stationary law rotates its field and
induction. Theorem~\ref{B:3:bulk} and \eqref{B:b:orders} give, for $r<1$
sufficiently close to 1,
\begin{equation}
 g(r)=e_{\kappa,\triangle}(1-r),\qquad
 m(r)=t^2=r-\frac{c}{b}(1-r)+O_\kappa((1-r)^2),\qquad
 g'(r)=2\kappa^2(r-m(r)).
 \label{B:tilt:branch}
\end{equation}
The last identity follows by differentiating the optimized primitive
cell average in material coordinates. All variations of the fields and
of the cell area have zero first variation. Equivalently one can bound
the two difference quotients by inserting the optimizer at the other
field. The functions in \eqref{B:tilt:branch} are smooth from the left at 1.

For $r\ge1$, $g(r)=0$ and the normal law has induction of magnitude
$m(r)=r$. To verify this for the smooth bounded stationary class, rotate
the field to $r e_3$, put $\rho=|\psi|^2$ and complete the planar square
as in Section~\ref{B:sec:branch}. The mean of the horizontal current curl
vanishes distributionally by stationarity and boundedness of the current. The mean density is
\[
 \AbrE\left[|(D_1+iD_2)\psi|^2+|D_3\psi|^2+\kappa^2|B_\perp|^2+
 \kappa^2\left(B_3-r+\frac{\rho}{2\kappa^2}\right)^2
 +(r-1)\rho+\frac{\gamma}{2}\rho^2\right].
\]
Equality forces $\psi=0$ and $B=r e_3$. This also covers the endpoint
$r=1$ since $\gamma>0$.

\begin{AbrThm}[Prescribed transverse mean induction]\label{B:t:transverse}
Take $h<1$ sufficiently close to 1 and impose the applied field $h e_3$.
For $p\ge0$ let $F_h(p)$ be the minimum stationary mean Gibbs density
with $\AbrE B_\perp=p e_1$, leaving the longitudinal mean free. Set
$p_c=\sqrt{1-h^2}$. For $0\le p<p_c$, there is a unique $s\in[0,p_c)$
such that
\begin{equation}
 r=\sqrt{h^2+s^2},\qquad p=\frac{m(r)s}{r}.
 \label{B:tilt:invert}
\end{equation}
The answer and the equality states are
\begin{align}
 F_h(p)&=g(r)+2\kappa^2sp-\kappa^2s^2 &&(0\le p<p_c),
 \label{B:tilt:super}\\
 F_h(p)&=\kappa^2p^2 &&(p\ge p_c).
 \label{B:tilt:normal}
\end{align}
Below $p_c$ the equality laws consist of straight triangular states with
axis $(s e_1+h e_3)/r$. At and above $p_c$ they consist of the normal
state with constant induction $p e_1+h e_3$.
\end{AbrThm}
\begin{proof}
Let $E_H(w)$ denote mean energy at applied vector $H$ for a stationary
law $w$. Expansion of the Maxwell square gives the exact field-change rule
\begin{equation}
 E_H(w)=E_{H'}(w)+2\kappa^2(H'-H)\cdot\AbrE_w B
              +\kappa^2(|H|^2-|H'|^2).
 \label{B:tilt:change}
\end{equation}
Test with $H'=s e_1+h e_3$. Under the transverse constraint the last
two terms have fixed sum $2\kappa^2sp-\kappa^2s^2$ and $E_{H'}\ge g(r)$.
For $p<p_c$ the tilted minimizing branch realizes the prescribed mean
in \eqref{B:tilt:invert}. Indeed its spatial average induction is
$m(r)H'/r$. The map $s\mapsto p$ has positive derivative
$m(r)h^2/r^3+m'(r)s^2/r^2$ since $m(1^-)=1$ and
$m'(1^-)=1+c/b>0$. Its values at $0$ and $p_c$ are $0$ and $p_c$.
For $p\ge p_c$ choose $s=p$. The effective field then has magnitude
$r\ge1$ and the normal law attains the bound. In both cases
\eqref{B:tilt:change} identifies equality with attainment for $H'$.
In the first range $F_h(p)-\kappa^2 p^2=g(r)-\kappa^2(s-p)^2<0$,
so the normal-state energy is strictly higher.
\end{proof}

The same constrained value is obtained by taking infima of lower
limiting volume densities on free cubes with
$\langle B_\perp\rangle_{Q_L^3}\to p e_1$. For a constant effective
field of magnitude $r\in[h,1)$, tile the interior with cubes aligned
with $H'$ and use Theorem~\ref{B:3:product} on each cube. The untiled
volume fraction tends to zero at fixed tile size, the density is at least
$-1/2$, and then the tile size can grow. This gives the lower bound $g(r)$
also for an arbitrarily oriented $H'$. For $r\ge1$, radial truncation
allows $|\psi|\le1$. Take a smooth partition $\eta^2+\zeta^2=1$ with
$\eta$ zero near the cube boundary and one off a layer of fixed width,
with both gradients bounded. The kinetic localization identity and the
bounded potential difference on this layer give
$\mathcal G^{(3)}_{H'}(\psi,A)\ge
\mathcal G^{(3)}_{H'}(\eta\psi,A)-C L^2$.
For the scalar with compact support the integrated current curl
vanishes, and the same completed squares as above give a nonnegative
energy. The finite-cube version of \eqref{B:tilt:change} now proves the
constrained lower bound. Restricting the tilted periodic branch or the
constant normal state gives both the limiting mean flux and the matching
energy upper bound. This assertion prescribes the flux in the limit.

The transition in \eqref{B:tilt:super}--\eqref{B:tilt:normal} has a
measurable curvature jump in the constrained energy. Differentiating
\eqref{B:tilt:super} gives $F_h'(p)=2\kappa^2s$, since
$d g(\sqrt{h^2+s^2})/ds=2\kappa^2(s-p)$. At $p_c$ the left derivative
of $p(s)$ is $1+(c/b)p_c^2$ by \eqref{B:tilt:branch}. Thus $F_h$ is $C^1$
at $p_c$ and its one-sided second derivatives are
\[
 F_h''(p_c^-)=\frac{2\kappa^2}{1+(c/b)(1-h^2)},
 \qquad F_h''(p_c^+)=2\kappa^2 .
\]

At fixed $h$ in this range, \eqref{B:tilt:branch}--\eqref{B:tilt:super}
yield $F_h(p)=g(h)+\kappa^2 h p^2/m(h)+O_{\kappa,h}(p^4)$ near zero.
There is also an exact all-angle statement in the ensemble with the
\emph{entire} mean induction fixed. For $|n|=1$, prescribe
$\AbrE B=m(h)n$ at applied field $h e_3$. Taking $H'=hn$ in
\eqref{B:tilt:change} and testing its rotated minimizer gives
\begin{equation}
 \inf_{\AbrE B=m(h)n} E_{h e_3}
 =g(h)+2\kappa^2 h m(h)(1-e_3\cdot n).
 \label{B:tilt:angle}
\end{equation}
Thus the second derivative in the uniform tilt angle at zero is
$2\kappa^2 h m(h)$ in these units. The thermodynamic proportionality of
the zero-wave-number tilt modulus to $BH$ is classical
\cite[Eq.~(2.42)]{B:tiltclassic}. Equations
\eqref{B:tilt:super}--\eqref{B:tilt:angle} identify the minimizing states
for the stated constraints.

\subsection{A bound at nonzero longitudinal wave number}
Let $(\phi,a)$ be the optimized planar branch at $h$ in physical
coordinates, and denote its induction by $B_*=\Abrcurl a$. Set
$m=\langle B_*\rangle=m(h)$, $n_s=\langle|\phi|^2\rangle$, with the
average over a planar primitive cell. Write $J(v_1,v_2)=(-v_2,v_1)$.
Use a horizontal repetition cell of flux $2\pi N$ and a vertical
period $T$. For a real smooth $T$-periodic planar vector $\beta(z)$ of
zero mean prescribe the \emph{horizontal cell average} of $B_\perp$
on each slice to equal $\beta(z)$. Let $F_T[\beta]$ be the infimum of
the volume-averaged energy on this product torus, with magnetic-periodic
fields. In this notation $N$ and the chosen horizontal repetition cell
are fixed; the bounds below are uniform in those choices.

\begin{AbrProp}[Longitudinally varying transverse induction]\label{B:p:wave}
Put $\ell=\kappa^2(h-m)/m$ and $k_j=2\pi j/T$. With Fourier coefficients
$\beta_j=T^{-1}\int_0^T e^{-ik_j z}\beta(z)\,dz$, one has $\ell>0$ and
\begin{equation}
 0\le F_T[\beta]-g(h)-\kappa^2\sum_{j\ne0}|\beta_j|^2
 \le \sum_{j\ne0}
    \frac{\ell n_s}{n_s+\ell k_j^2}\,|\beta_j|^2 .
 \label{B:tilt:wave}
\end{equation}
For a single nonzero real harmonic, the ratio
$(F_T[\beta]-g(h))/(T^{-1}\int_0^T|\beta|^2)$ tends to $\kappa^2$
as its wave number tends to infinity.
\end{AbrProp}
\begin{proof}
Every horizontal slice is a planar competitor. Theorem~\ref{B:t:gl},
positivity of $|D_3\psi|^2$ and Jensen's inequality for the transverse
magnetic square give the lower bound. For the upper bound move the entire
planar pattern by a $T$-periodic vector $u(z)$ and add a spatially
constant horizontal one-form $\alpha(z)$. In coordinates $y=x'-u(z)$ take
\[
 \psi=\phi(y),\qquad A'=a(y)+\alpha(z),\qquad A_3=-u'(z)\cdot a(y).
\]
The part containing $a$ is the pullback of the planar connection by
$(x',z)\mapsto y$. It therefore defines a magnetic connection on the
product cell including at the vertical seam. Direct differentiation gives
\[
 D_3\psi=-u'\cdot D_a\phi,\qquad
 B_3=B_*(y),\qquad B_\perp=B_*(y)u'+J\alpha',\qquad
 \beta=mu'+J\alpha'.
\]
The cell current has mean zero by holonomy stationarity. The symmetric
tensor $\langle\AbrRea(\overline{D_i\phi}D_j\phi)\rangle$ is a scalar
matrix by the sixfold symmetry. Its trace is
$K=\langle|D_a\phi|^2\rangle$. Cell dilation by $\lambda$ multiplies
this kinetic energy by $\lambda^2$ and the induction by $\lambda^2$ in
material coordinates. Differentiating at $\lambda=1$ gives
\begin{equation}
 K/2+\kappa^2\langle B_*^2\rangle=\kappa^2 h m,\qquad
 \kappa^2 m(h-m)=K/2+\kappa^2\langle (B_*-m)^2\rangle>0 .
 \label{B:tilt:virial}
\end{equation}
Here $K>0$ for the nonzero vortex branch. Combining these identities, the
trial excess averaged in $z$ is exactly
\[
 \frac1T\int_0^T\!
 \left\{\kappa^2|\beta|^2+\ell|\beta-J\alpha'|^2+n_s|\alpha|^2\right\}\,dz .
\]
For every periodic $\alpha$, the constraint
$u'=(\beta-J\alpha')/m$ has a periodic primitive. Minimize the last two
squares over zero-mean $\alpha$. On each Fourier mode the elementary
minimum of $\ell|\beta_j-ik_j J\alpha_j|^2+n_s|\alpha_j|^2$ is
$\ell n_s|\beta_j|^2/(n_s+\ell k_j^2)$. Conjugate modes give real
periodic fields. This proves \eqref{B:tilt:wave}; division by the mode
power proves the limit. The prescribed observable here is the slice
induction. Vortex-position constraints lead to a different variation.
\end{proof}

Near criticality $n_s=\Abreps/(\gamma b)+O_\kappa(\Abreps^2)$ and
$\ell=\Abreps/(2\gamma b)+O_\kappa(\Abreps^2)$ by \eqref{B:b:orders} and
\eqref{B:tilt:branch}. Hence the mode coefficient on the right of
\eqref{B:tilt:wave} is
$\Abreps\,[\gamma b(2+k_j^2)]^{-1}(1+O_\kappa(\Abreps))$.
The relative error is uniform in $k_j$ since the two terms in the
positive denominator $1/\ell+k_j^2/n_s$ each have that relative accuracy.

\begin{figure}[htbp]
\centering
\includegraphics[width=.93\linewidth]{figures/columnar_and_flux.pdf}
\caption{The left panel projects a portion of the bulk equality state,
with one primitive cell shaded. On the right let $P=T^{-1}\int_0^T
|\beta|^2$ for a single nonzero real harmonic. The shaded region bounds
$(F_T[\beta]-g(h)-\kappa^2P)/(\ell P)$ by \eqref{B:tilt:wave}.
Proposition~\ref{B:p:relax} gives a strict improvement on its upper boundary
for a linearly polarized harmonic.}
\label{B:fig:flux}
\end{figure}

\subsection{Relaxation of the order parameter at a fixed wave number}
Flux-line elasticity also arises when vortex displacements are prescribed
\cite{B:brandtelastic}. For the slice-induction constraint studied here
one can vary the order parameter freely while keeping the entire
connection fixed. This gives a strict improvement on the upper curve in
Figure~\ref{B:fig:flux}.

\begin{AbrProp}[Strict relaxation for a transverse harmonic]\label{B:p:relax}
In the setting of Proposition~\ref{B:p:wave}, take
$\beta(z)=\delta e_1\cos(kz)$, $k=2\pi j/T>0$.
Use the primitive-cell area mean for $\|\,\cdot\,\|_2^2$ and put
\[
 d_k=n_s+\ell k^2,\qquad q_k=\frac{k n_s}{m d_k},\qquad
 \sigma=\frac{2\ell m}{n_s},\qquad W=(D_1+i\sigma D_2)\phi ,
\]
where the planar covariant derivatives use the reference connection $a$.
For a planar section $w$ set
\[
 Q_k(w)=\left\langle |D_a w|^2+(k^2-1+|\phi|^2)|w|^2
                    +2\big(\AbrRea(\bar\phi w)\big)^2\right\rangle .
\]
Then $W\ne0$ and the small-amplitude response satisfies
\begin{equation}
 \limsup_{\delta\to0}\frac{F_T[\delta e_1\cos(kz)]-g(h)}{\delta^2/2}
 \ \le\ \kappa^2+\frac{\ell n_s}{d_k}
         -\frac{q_k^2\|W\|_2^4}{Q_k(W)}
 \ <\ \kappa^2+\frac{\ell n_s}{d_k}.
 \label{B:tilt:relax}
\end{equation}
For every $\delta\ne0$ the energy of the optimized translating trial
used in \eqref{B:tilt:wave} can be strictly lowered at fixed connection.
\end{AbrProp}
\begin{proof}
The trial attaining the upper bound within the class of translations
and horizontal constant one-forms has
\[
 u'=\delta\frac{n_s}{m d_k}\,e_1\cos(kz),\qquad
 \alpha=-\delta\frac{\ell k}{d_k}\,e_2\sin(kz).
\]
In coordinates $y=x'-u(z)$ the horizontal covariant derivative is
$D_a-i\alpha$ and the vertical derivative is
$\partial_z-u'\cdot D_a$. The map has Jacobian one. The latter
derivative is skew adjoint on magnetic-periodic sections by integration
by parts. Since $-D_a^2\phi=(1-|\phi|^2)\phi$, the scalar Euler
residual of the translating trial is exactly
\[
 2i\alpha\cdot D_a\phi+u''\cdot D_a\phi
       +|\alpha|^2\phi-(u'_1)^2D_1^2\phi .
\]
Its first harmonic is $-\delta q_k W\sin(kz)$. The other terms contain
only the constant and the second harmonic in material coordinates.

To see that $W\ne0$, suppose it vanishes. Sixfold symmetry gives
$\|D_1\phi\|_2=\|D_2\phi\|_2>0$, hence $\sigma=1$. The equation
$(D_1+iD_2)\phi=0$ gives both $-D_a^2\phi=B_*\phi$ and
$\AbrIma(\bar\phi D_a\phi)=J\nabla|\phi|^2/2$. The scalar equation would
give $B_*=1-|\phi|^2$ wherever $\phi\ne0$, while the planar Maxwell
equation gives $\AbrIma(\bar\phi D_a\phi)=-\kappa^2J\nabla B_*$.
Consequently $(\kappa^2-1/2)\nabla|\phi|^2=0$ there. This contradicts
the nonconstant modulus of the smooth vortex branch with simple zeros.

The direction $W(y)\sin(kz)$ is an admissible magnetic-periodic scalar
perturbation. The connection, and hence the flux on every slice, stay
fixed. Orthogonality of the three harmonics gives the energy derivative
in that direction exactly $-\delta q_k\|W\|_2^2$. Its sign proves the
strict decrease at finite amplitude after a choice of sign.

For \eqref{B:tilt:relax} take the perturbed scalar
$\phi(y)+\delta t\,W(y)\sin(kz)$, with $t$ real. At $\delta=0$ the
fixed-connection planar second variation divided by two is $Q_0$.
It is nonnegative since the branch minimizes on its periodic cell.
Thus $Q_k(W)\ge k^2\|W\|_2^2>0$. Averaging the horizontal terms
against $\sin^2(kz)$ and the vertical derivative against $\cos^2(kz)$
shows that the energy change divided by $\delta^2/2$ is
\[
 -2tq_k\|W\|_2^2+t^2 Q_k(W)+o(1)
\]
at fixed $k,h,t$. All fields are smooth on the compact cell, so Taylor
expansion commutes with integration. Minimizing the quadratic in $t$
gives \eqref{B:tilt:relax}. The same trial repeats on every compatible
horizontal cell. The bound does not assume the existence of the
small-amplitude response limit.
\end{proof}

\section{A constant effective mass with the field on a principal axis}
\label{B:sec:mass}
Replace the kinetic term by
$(D'\psi)^*K(D'\psi)+k_3|D_3\psi|^2$, where $K$ is a real symmetric
positive definite $2\times2$ matrix and $k_3>0$. The local Maxwell
term is still $\kappa^2|B-h e_3|^2$. Thus $K$ is the transverse
\emph{kinetic coefficient}, proportional to the inverse effective mass.
Scaling coordinates to treat mass anisotropy is classical
\cite{B:massGL}. Keeping the transformation of the magnetic term explicit
fixes the critical field and the effective type-II parameter here.

\begin{AbrThm}[Exact anisotropic comparison]\label{B:t:mass}
Let $S=K^{1/2}$, $d=\det S=\sqrt{\det K}$,
$\kappa_{\rm eff}=\kappa/d$ and $h_{\rm eff}=d h$.
On free products the total minimum is
\begin{equation}
 m_{3,K,k_3}(D\times(0,T),h e_3)
   = T d\,m_{2,\mathrm{iso}}(S^{-1}D,h_{\rm eff};\kappa_{\rm eff}).
 \label{B:mass:exact}
\end{equation}
If $\kappa_{\rm eff}>1/\sqrt2$ and
$0<1-h_{\rm eff}<\Abreps_*(\kappa_{\rm eff})$, the physical bulk density
equals the isotropic triangular energy at these effective parameters.
The field interval is uniform in horizontal flux. The equilibrium cross
sections have lattice $S R\Lambda_{\triangle}$ up to translation, where
$\Lambda_{\triangle}$ is the physical optimized isotropic lattice at
$(\kappa_{\rm eff},h_{\rm eff})$ and $R\in SO(2)$. Their lines are
parallel to $e_3$. In the transverse metric $K^{-1}$ the lattice is equilateral, since $(S v)^tK^{-1}(S v)=|v|^2$. The physical mean induction is $m_{\rm eff}/d$, where
$m_{\rm eff}$ is that of the isotropic branch.
\end{AbrThm}
\begin{proof}
The splitting in \eqref{B:3:excess} holds with the anisotropic planar slice
energy and $k_3|D_3\psi|^2$. Its infimum is attained by extension whenever
the slice infimum is attained, and the same conclusion for infima follows
by minimizing sequences. In a planar slice put $x'=S y$,
$\widetilde\psi(y)=\psi(Sy)$ and $\widetilde A(y)=S^t A'(Sy)$.
Then
\[
 D_{\widetilde A}\widetilde\psi=S^t(D_{A'}\psi)(Sy),
 \qquad \widetilde B(y)=d B_3(Sy),\qquad
 \kappa^2(B_3-h)^2=(\kappa/d)^2(\widetilde B-dh)^2 .
\]
The Jacobian $d$ gives \eqref{B:mass:exact} and cancels when taking the
area mean. Also $\int \widetilde B\,dy=\int B_3\,dx'$, preserving the
integer flux. To pass to the thermodynamic limit in a physical square,
tile its transformed parallelogram by contained planar squares of fixed
side $s$. The uncovered area fraction tends to zero as the parallelogram
grows, and the density is bounded below by $-1/2$. Take a lower limit
and then $s\to\infty$. The periodic isotropic branch gives the opposite
bound by restriction. The affine transformation is bijective on stationary
planar laws and magnetic-periodic pairs with their transformed periods.
The equality classification thus follows from Theorems~\ref{B:t:gl}
and~\ref{B:3:bulk} and vanishing of the two longitudinal defects.
In these units $H_{c2}=1/d$ for a field on this principal axis.
\end{proof}
The block structure in the physical field coordinates is essential to
this argument. For a tilted principal axis, mixed horizontal and
longitudinal covariant-derivative terms enter the kinetic energy, while
the Maxwell term still uses the physical curl.

\section{Energy of a defect confined to a fixed disk}\label{B:sec:patch}
A defect supported in a bounded region disappears from the infinite-volume
energy per unit area. Its \emph{total} excess can still be bounded from
below. Fix a physical radius $R>0$ and one exact branch
$(\phi,a_*)$ at $h=1-\Abreps$ in physical coordinates, with $B_*=\Abrcurl a_*$.
Consider smooth planar fields in a disk $D_R$ admitting a representative
that agrees with this reference on a boundary collar. In particular the
perturbation has zero net flux. Define
\[
 {\cal D}_R(\psi,A)
 =\mathcal G_{D_R,h}(\psi,A)-\mathcal G_{D_R,h}(\phi,a_*).
\]

\begin{AbrThm}[A uniform cost for a localized perturbation]\label{B:t:patch}
For fixed $\kappa>1/\sqrt2$ and $R$, there are
$c_{\kappa,R}>0$ and $\Abreps_{\kappa,R}>0$, uniform in the centre,
orientation and surrounding cell, such that every such perturbation
satisfies, for $0<\Abreps<\Abreps_{\kappa,R}$,
\begin{equation}
 {\cal D}_R(\psi,A)\ge c_{\kappa,R}
 \left(\big\|\,|\psi|-|\phi|\,\big\|_{L^2(D_R)}^2+
                  \|\Abrcurl A-B_*\|_{L^2(D_R)}^2\right).
 \label{B:patch:cost}
\end{equation}
Vanishing excess forces gauge equivalence to the reference. On disjoint
disks with reference exterior the costs add. The competitor may be an
arbitrary smooth field. The estimate uses the local bounds and
stationarity of the primitive branch of Proposition~\ref{B:p:branch}.
\end{AbrThm}
\begin{proof}
All norms are on the fixed disk. In its centred radial gauge let
$A^{(1)}=J(x'-x'_0)/2$ have induction one. Proposition~\ref{B:p:branch}
and the fixed coordinate rescaling give
\[
 \|a_*-A^{(1)}\|_\infty+\|B_*-h\|_\infty\le C_{\kappa,R}\Abreps,\qquad
 \|\phi\|_\infty+\|D_{a_*}\phi\|_\infty\le C_{\kappa,R}\sqrt{\Abreps},
 \qquad \|P_{a_*}\phi\|_\infty\le C_{\kappa,R}\Abreps^{3/2}.
\]
Here $P_a=D_1+iD_2$. For $w\in H^1_0(D_R)$, write
$q=e^{|x'-x'_0|^2/4}w$ in the centred complex coordinate. The identities
$P_{A^{(1)}}w=2e^{-|x'-x'_0|^2/4}\partial_{\bar z}q$ and
$\|2\partial_{\bar z}q\|_2^2=\|\nabla q\|_2^2$ yield
\[
 \|P_{A^{(1)}}w\|_2^2\ge
 e^{-R^2/2}\frac{\pi^2}{2R^2}\|w\|_2^2 .
\]
The Dirichlet eigenvalue lower bound follows by extending $q$ by zero
to the containing square of side $2R$. Since
$\|D_{A^{(1)}}w\|_2^2-\|w\|_2^2=\|P_{A^{(1)}}w\|_2^2$, the comparison
$a_*=A^{(1)}+O_{\kappa,R}(\Abreps)$ gives a number $\delta_R>0$, after
decreasing $\Abreps_{\kappa,R}$, such that
\begin{equation}
 \|D_{a_*}w\|_2^2-\|w\|_2^2
       \ge \delta_R\big(\|D_{a_*}w\|_2^2+\|w\|_2^2\big).
 \label{B:patch:gap}
\end{equation}

Put $f=\Abrcurl A-B_*$ and $t=\|f\|_2$. Its integral vanishes by the collar
condition. Solve $\Delta v=f$ with Neumann data zero and mean zero, and
take $\alpha=J\nabla v$. Then $\Abrcurl\alpha=f$,
$\alpha\cdot\tau_{\partial D_R}=0$, and
$\|\alpha\|_{H^1}+\|\alpha\|_{4}\le C_R t$ by the disk Neumann estimate.
The difference $A-a_*-\alpha$ is a gradient with zero tangential trace.
Its primitive can be chosen zero on the boundary. Gauge the competitor
to $A=a_*+\alpha$ and put $w=\psi-\phi$, which has trace zero.
Let $P^2=\|D_{a_*}w\|_2^2+\|w\|_2^2$. The fixed-disk Sobolev estimate
gives $\|w\|_4\le C_R P$ uniformly for the above reference gauges.

Subtract the first variation at the exact branch. It vanishes also for
these variations because $w$ and the tangential trace of $\alpha$
vanish at the boundary. The kinetic remainder is
\[
 \|D_{a_*}w-i\alpha(w+\phi)\|_2^2
 +2\AbrRea\int_{D_R}\overline{D_{a_*}\phi}\cdot(-i\alpha w).
\]
The magnetic remainder is $\kappa^2t^2$. The quadratic potential
contributes $-\|w\|_2^2$, and the Taylor remainder of $|\psi|^4/2$ is
nonnegative by real convexity. Since
$\|\alpha w\|_2\le C_R tP$ and
$\|\alpha\phi\|_2\le C_{\kappa,R}\sqrt{\Abreps}\,t$, \eqref{B:patch:gap}
implies
\[
 {\cal D}_R\ge (\delta_R-C_{\kappa,R}t)P^2+
             \kappa^2t^2-C_{\kappa,R}\sqrt{\Abreps}\,tP .
\]
Choose $t_0>0$ depending only on $\kappa,R$, and then choose $\Abreps$ small.
For $t\le t_0$ the right side bounds a positive multiple of $P^2+t^2$.
This proves \eqref{B:patch:cost} in this range and proves the equality
assertion there.

For $t\ge t_0$ a separate bound avoids any smallness of the competitor.
Set $\rho=|\psi|^2$ and $q_B=\Abrcurl A-h$. After subtracting the integrated
current curl, the density is
$|P_A\psi|^2+\kappa^2 q_B^2+q_B\rho+\rho^2/2-\Abreps\rho$.
The curl integrals cancel between the two fields since their physical
currents agree on the collar. The quadratic form in $(q_B,\rho)$ is
positive definite for $\kappa^2>1/2$. Completing squares and subtracting
the reference, for which all the terms just displayed are $O_{\kappa,R}
(\Abreps^2)$, gives
\[
 {\cal D}_R\ge a_\kappa(t^2+\|\rho\|_2^2)-C_{\kappa,R}\Abreps^2
\]
with $a_\kappa>0$. Here $\|q_B\|_2^2\ge t^2/2-\|B_*-h\|_2^2$.
Absorb the constant using $t\ge t_0$. Finally
$\|\,|\psi|-|\phi|\,\|_2^2\le
2|D_R|^{1/2}\|\rho\|_2+2\|\phi\|_2^2
\le C_{\kappa,R,t_0}(t^2+\|\rho\|_2^2)$ in this range.
This proves the claim. Additivity follows from locality when the
disks are disjoint and the field agrees with the reference outside.
\end{proof}

For example, a patch with
$\|\,|\psi|-|\phi|\,\|_2\ge\eta\sqrt{\Abreps}$ costs at least
$c_{\kappa,R}\Abreps\eta^2$ in physical energy. If the same collar
condition is imposed laterally in $D_R\times(0,T)$, integration on
horizontal slices gives the sum of the right side of \eqref{B:patch:cost}
integrated in $z$ and the two longitudinal penalties in
\eqref{B:3:excess}. This bound is uniform in height and allows longitudinal
variation of the interior defect. The disk radius is fixed: the explicit
Dirichlet gap in the proof decreases with $R$. A grain-boundary tension
requires a different estimate as the interface length grows.

\paragraph{Other regimes.}
The optimized edge coefficient of a free square and the energy of a
relaxed grain boundary involve the surface variational problem in
Section~\ref{B:sec:consequences}. In the dilute-vortex limit the relevant
object is the planar Coulomb renormalized energy of Sandier and Serfaty.
Triangular minimality for that energy is asserted in a separate preprint
\cite{B:coulombtri}. The passage between such a limiting point energy and the
full Gibbs model at intermediate fields requires control of the
nonlinear core energy and magnetic interactions over that field range.

\section{Free edges on curved specimens}\label{B:sec:curved}
Use one flux quantum per unit area, and let $D$ be a bounded planar
open set of positive area. Write $\mathcal L(D)$ for the scalar fields
$e^{-\pi|z|^2/2}F(z)$ with $F$ holomorphic on $D$ and finite fourth mass.
Put $b=b_\triangle$, $g_b(u)=|u|^4-2b|u|^2+b$, and
\[
 c(D)=\inf_{u\ne0}\frac{|D|\int_D|u|^4}{(\int_D|u|^2)^2},
 \qquad \Gamma(D)=\sup_{u\in\mathcal L(D)}-\int_D g_b(u)
             =b|D|\big(b/c(D)-1\big).
\]
The last identity follows by optimizing the constant amplitude. In
particular $c(Q_L)=c_L$. Di Fratta and Slastikov give a free-square
bound with error $O(L^{-1/5})$ \cite[Prop.~8.10]{B:dfs}. The author's
earlier square estimates give $b-c_L\asymp L^{-1}$ and explicit
straight-edge trials \cite{B:stabilityold,B:onedges,B:edge,B:bravaisold}.
In particular an optimized square trial already gives
$\liminf_{L\to\infty}L(b-c_L)>0.13387349$ \cite{B:bravaisold}.
Here an estimate using the inner boundary layer works on general open
sets. It also permits a comparison between curved samples, where a
rigid lattice has weak boundary oscillations, and the corresponding
relaxed edge.

\begin{AbrLem}[Comparison on an open set]\label{B:l:collar}
There are numerical constants $a,C>0$ such that
\[
 0\le\Gamma(D)\le C\int_D
      \exp[-a\,\Abrdist(x,\partial D)]\,dx .
\]
\end{AbrLem}
\begin{proof}
Enclose $D$ with a margin of at least two in a large rectangular
magnetic torus formed from periods of a triangular state $T$ of mean
intensity one. Use its smooth connection. Write $d$ for distance to
the complement of $D$ on the torus and set $w=\exp[-a(d-1)_+]$.
Then $w=1$ outside $D$, $|\nabla w|\le a w$, and $\log w$ is
$a$-Lipschitz. In the same gauge inside the box set
$v=(1-w)u+wT$ in $D$, $v=T$ outside. Its joining region avoids the
boundary trace of $u$ entirely. Put $P=2\partial_{\bar z}+\pi z$.
In the interior $f=Pv$ is a first derivative of $w$ times $T-u$ and
satisfies $|f|\le a w(|u|+C)\mathbf1_D$.

The kernel
\begin{equation}
 K(z,y)=\frac{\exp[-\pi(|z|^2+|y|^2)/2+\pi z\bar y]}{2\pi(z-y)},
 \qquad
 k(z)=\frac{e^{-\pi|z|^2/2}}{2\pi|z|},
 \qquad P_zK(z,y)=\delta_y
 \label{B:curved:kernel}
\end{equation}
has absolute value $k(z-y)$, by the distributional Cauchy formula.
Extend $f$ by the magnetic periods before integrating on the plane.
Joint magnetic-translation covariance of $K$ gives the same periods
for $e=Kf$, and $v-e$ belongs to the torus LLL. Periodization of $k$
preserves its $L^1$ norm. Since $k(z)e^{|z|}$ is integrable, weighted
Young inequalities, for $0<a\le1$, give
\[
 \|w^{-3/4}e\|_4\le Ca\|w^{1/4}(|u|+1)\|_{L^4(D)},\qquad
 \|e\|_j\le Ca\|w(|u|+1)\|_{L^j(D)}\quad(1\le j\le4).
\]
For the first estimate move the weight from $x$ to $y$ at the cost
$e^{3a|x-y|/4}$ in the kernel. These constants are independent of
the torus and its boundary phases.

Real convexity gives $|v|^4\le(1-w)|u|^4+w|T|^4$ in $D$. Expanding
the quadratic part there costs at most $Cw(1+|u|^2)$. The change in
the integral of $g_b$ on passing from $v$ to $v-e$ is at most
$Ca\int_D w(1+|u|^4)$. Indeed a quartic term inside is bounded by a
constant times $\int_D(1+|u|)^{4-j}|e|^j$, $1\le j\le4$.
H\"older with $w^{1/4}(1+|u|)$ uses the weight
$w^{-(4-j)/(4j)}$ on $e$, covered by the displayed estimate.
Lower powers are bounded the same way, including the linear term in
$e$ by its $L^1$ norm. Outside $D$ use boundedness of $T$ and the
unweighted bounds for $\int|e|^j$. Choose $a$ small and absorb the
quartic error using the loss $w|u|^4$. Maximizing
$-t^2/2+C(1+t)$ over $t=|u|^2$ now yields
\[
 0\le\int_{\rm torus}g_b(v-e)
 \le\int_D g_b(u)+\int_{{\rm torus}\setminus D}g_b(T)+C\int_D w.
\]
The first inequality follows from the periodic scalar quartic inequality
and completion of a square. Average over all translations of $T$ in its
primitive cell, allowing its holonomies to vary. The mean of $g_b(T)$ is
zero at every point. This also gives $\Gamma(D)\ge0$ by restricting the
translated triangle to $D$. Finally $w\le e^a e^{-a d}$ in $D$.
\end{proof}

\begin{AbrThm}[A curved free edge]\label{B:t:curved}
Let $D$ be a bounded domain with compact $C^2$ boundary and a positive
tubular radius, and write $P(D)$ for its perimeter, including internal
boundary components. At large dilation $L$,
\begin{equation}
 s_{\rm av}L P(D)-C_D L^{2/3}\le\Gamma(LD)
              \le C L P(D)+o_D(L),\qquad s_{\rm av}=0.0191214786 .
 \label{B:curved:gain}
\end{equation}
One can use any prescribed orientation in the lower construction with
$s_{\rm av}$ replaced by $0.0184444927$. On a disk the stronger constant
holds for every prescribed orientation. In the unit disk $D=B_1$ one has
\[
 \liminf_{L\to\infty}L\big[b-c(B_L)\big]\ge 2s_{\rm av}.
\]
\end{AbrThm}
\begin{proof}
In the inner tubular coordinates $(s,t)$ of $LD$, $s$ is arclength
and $t$ the inward distance. The Jacobian is $1+O_D(t/L)$ up to a
distance proportional to $L$. Beyond that distance the integral in
Lemma~\ref{B:l:collar} is exponentially small times $|LD|$. This proves
the upper bound.

For the lower bound fix a single interior triangle of orientation
$\theta$ and average its translation and constant phase. The straight-edge
trials of \cite[Secs.~2--6]{B:edge} use 31 finite lists of coefficients.
In local complex coordinates with inward normal the positive real axis,
each adds a sum of fields
$h_j e^{-2\pi j d_0 z}M_{j d_0}T$ with $d_0=6/25$, $1\le j\le20$;
$M_v$ is magnetic translation. Include the reflected lists.
The addition is holomorphic in magnetic gauge, and its modulus at signed
depth $x\ge-1$ is at most $C e^{-c x}$. By magnetic translation
invariance, the expected gain density $q(x)=\AbrE[g_b(T)-g_b(T+\text{addition})]$
depends only on $x$. The finite exponentials in the edge correlation
formula of \cite{B:edge} give $|q(x)|+|q'(x)|\le C e^{-cx}$ for $x\ge-1$.
The integrated gains are Lipschitz in orientation: the underlying
finite displacement correlations of the smooth triangular state are
smooth on the angle circle. Let $S(\alpha)$ be their maximum over
the finite lists and symmetries, with $\alpha$ the angle to a reciprocal
lattice axis. The cited checks show $S\ge v_j$ on the half-degree
neighbourhood of $j$ in the fundamental interval $[0,30]$ in degrees.
The 31 lower enclosures, reproduced in the source, give
\[
 \min v_j\ge0.0184444927,\qquad
 \frac{\tfrac12v_0+\sum_{j=1}^{29}v_j+\tfrac12v_{30}}{30}
       \ge 0.0191214786466 .
\]
The second number bounds the circular mean of $S$ from below.

Divide each boundary component into arcs of comparable length
$l=L^{1/3}$. On each arc choose the flat trial giving $S$ at its
midpoint and use the tangent line there. In the common physical gauge
add the trial correction after multiplying it by a smooth cutoff on the
arc, equal to one except within unit distance of its ends and zero near
the ends. Inward, cut off between $H$ and $H+1$ with $H=C_0\log L$.
All cutoff derivatives in physical coordinates are uniformly bounded
for large $L$. The supports on distinct arcs are disjoint. The signed
depth $x$ relative to the midpoint tangent satisfies
\[
 |x-t|\le C_D(l^2/L+t l^2/L^2),\qquad 0\le t\le H+1.
\]
This follows by integrating the curvature bound $C_D/L$ along the arc
and using $1-n(s)\cdot n(0)=O_D(l^2/L^2)$. In particular $x\ge-1$.
Replacing the flat integral by the curved one, using the exponential
bounds, costs $O_D(l^2+1)$ summed over all arcs. Lost end strips cost
$O_D(L/l)$. Normal truncation costs $O_D(Le^{-cH/2})$, made bounded
by choosing $C_0$ large. Replacing midpoint angles by the actual angles
in $S$ costs $O_D(l)$.

The assembled trial $v$ is bounded. The only sources $Pv$ are derivatives
of the cutoffs times the exponentially localized additions, since each
uncut addition is an exact LLL field. Their $L^1$ norm is
$O_D(L/l+Le^{-cH/2})$ and their supremum is bounded. In $LD$ set
$u=v-K(\mathbf1_{LD}Pv)$ using \eqref{B:curved:kernel} on the plane.
This is an admissible LLL field. Integrability of $k$ controls both
the $L^1$ and supremum norms of the correction. The resulting change
in $\int g_b$ is $O_D(L/l+1)$ since $g_b$ is Lipschitz on the bounded
range of the fields. No boundary condition couples this correction
across a hole. Averaging over the common translation of $T$ cancels
its background integral. For a suitable realization the gain is at least
\[
 L\int_{\partial D} S(\arg n-\theta')\,ds-C_D L^{2/3},
\]
where $\theta'$ is the corresponding reciprocal-axis angle. This
proves the fixed-orientation bound. Averaging also over $\theta'$
gives an orientation with the stated stronger constant. For a disk
the normals already have uniform angular distribution. The identity
for $\Gamma$ and the upper bound in \eqref{B:curved:gain} give the final
claim.
\end{proof}

\begin{AbrCor}[Rigid truncations on a strictly convex sample]\label{B:c:brcurve}
Suppose in addition that $\partial D$ is a $C^3$ strictly convex curve
with curvature bounded below by a positive constant. Write $c^{\rm Br}$
for the ratio restricted to rigidly cut plane one-flux Bravais states,
allowing the lattice, orientation and translation to depend on $L$. Then
\[
 c^{\rm Br}(LD)=b+O_D(L^{-3/2}),\qquad
 \liminf_{L\to\infty} L[c^{\rm Br}(LD)-c(LD)]
       \ge s_{\rm av}\,\frac{P(D)}{|D|}.
\]
\end{AbrCor}
\begin{proof}
Near-minimizing lattice shapes stay in a compact part of the modular
domain. Here is the argument of \cite[Sec.~2]{B:bravaisold} for this
geometry. If the shortest primitive period tends to zero, take it as the
tangential period $1/d$, so that the Landau-gauge rows have spacing
$d\to\infty$. Their Gaussian weights are proportional to
$d^{1/2}\exp[-\pi(x-d(j+f))^2]$. Outside width-two strips about the
midlines the nearest row dominates the sum of the others by a factor
growing exponentially in $d$. Thus $\rho=|u|^2$ is between fixed
multiples of $d e^{-2\pi r^2}$ there, with $r$ the distance to the
nearest row. If the ratio is at most $M$, the set
$\langle\rho\rangle/2\le\rho\le4M\langle\rho\rangle$ occupies at
least $|LD|/(16M)$: the low and high parts carry at most one half
and one quarter of the mass. The two-sided Gaussian bound restricts
$r^2$ to an interval of bounded length, so the allowed normal widths
in each period, including the exceptional midlines, total $O_M(1)$.
Their area in a containing box is $O_D(L(1+L/d))$, a contradiction.

On the resulting compact set of shapes the Fourier coefficients of
$|u|^2$ and $|u|^4$ have uniform Gaussian decay in reciprocal length
(normalize cell mean intensity to one). For $L|q|\ge1$,
$|\int_{LD} e^{2\pi i q\cdot x}\,dx|\le C_D L^{1/2}|q|^{-3/2}$.
Indeed the divergence theorem gives a prefactor $L/|q|$ times a
boundary oscillatory integral on $\partial D$. Near the two stationary
points the phase has second derivative bounded below in absolute value
by curvature, and the second-derivative van der Corput bound is
$O_D((L|q|)^{-1/2})$. On the remaining arcs one integration by parts
suffices, uniformly in direction. Summing the Fourier series shows
that the free ratio of each such rigid state is its cell ratio plus
$O_D(L^{-3/2})$. The minimum cell ratio is $b$ by
\cite{B:montgomery}, and a triangle is an admissible rigid trial.
Theorem~\ref{B:t:curved} finishes the proof. Neither estimate evaluates
the relaxed energy of a wall between different interior orientations.
\end{proof}

\section{Microscopic bulk windows in a rotating condensate}\label{B:sec:bec}
Di Fratta and Slastikov \cite[Thms.~2.2, 2.3 and 8.1]{B:dfs} identify
the Thomas--Fermi functional and the triangular coefficient in a
rapidly rotating planar harmonic trap. The macroscopic density is a
weak limit. To recover the vortex pattern on an individual magnetic
length scale we also need the equality information in the scalar LLL
estimate of Section~\ref{B:sec:lll}. We first extend that information to
local random limits with a finite fourth moment.

\begin{AbrLem}[Equality for finite-moment stationary laws]\label{B:l:finitemoment}
Let $U$ be a whole-plane LLL field, stationary under magnetic
translations modulo constant phase, with $\AbrE|U(0)|^4<\infty$.
Write $\rho=|U|^2$, let $\mathcal I$ be the invariant sigma field, and
put $M=\AbrE[\rho(0)\mid\mathcal I]$. With the fourth jet of
Section~\ref{B:sec:lll} and a numerical $c>0$,
\[
 \AbrE\rho(0)^2\ \ge\ b\,\AbrE M^2+c\,\AbrE|H_0(U)|^2 .
\]
If $\AbrE\rho(0)^2=b(\AbrE\rho(0))^2$ and $m=\AbrE\rho(0)>0$, the law is
supported on the magnetic translations, rotations and phases of
$\sqrt m\,T$, where $T$ has unit mean intensity.
\end{AbrLem}
\begin{proof}
Take squares of integer area tending to infinity. Apply the construction
of Lemma~\ref{B:l:collar} with exterior background zero, on the square
torus itself. Thus $\widetilde U=(1-w)U-KP[(1-w)U]$ on the torus,
and $w=1$ in a boundary collar. Both $U$ and $\widetilde U$ are LLL
on the open square. The $L^4$ bound for $K$ and stationarity give
\[
 |Q_L|^{-1}\AbrE\int_{Q_L}|U-\widetilde U|^4\le C L^{-1}\AbrE|U(0)|^4 .
\]
Centered holomorphic Cauchy estimates on a unit disk control each fixed-order jet at its
centre by its local $L^4$ norm. Apply these to the difference on the
interior square at distance at least two from the boundary. Averaged
fourth powers of its jet errors tend to zero, while those of $U$ stay
bounded. Since $H$ is quadratic in these jets, H\"older shows that
the expected interior mean of $|H(\widetilde U)|^2$ tends to
$\AbrE|H_0(U)|^2$, with the original area as denominator. The expected
quartic means of the two fields differ by $o(1)$ as well. Their mean
intensities differ by $o(1)$ in $L^2$ of probability, by Cauchy--Schwarz
in the square and in probability. The mean ergodic theorem on growing
squares sends the original mean intensity to $M$ in $L^2$. Apply the
periodic homogeneous estimate (2) to $\widetilde U$ sample by sample
and keep only the interior fourth-jet integral. Its constant is
independent of the sample amplitude and box. Passing to the limit
gives the claim.

At positive equality, $M=m$ and $H_x(U)=0$ everywhere almost surely,
using stationarity and continuity. A deterministic supremum bound can
be replaced by polynomial growth in the classification of
Section~\ref{B:sec:rigid}. In fact
$\int(1+|x|)^{-4}|U(x)|^4\,dx<\infty$ almost surely by stationarity;
the local centered Cauchy bound gives polynomial growth. The entire
factor has order at most two. With at most one zero, finite-order
factorization and the fourth-jet equation give a Gaussian-decaying
state, or the zero state. With at least two zeros, the pole recursion in
Section~\ref{B:sec:rigid} yields an equilateral zero lattice. After
recentering and rotating, its factor is $c_1e^{a_1 z}F_T(z/\lambda)$.
Its modulus is a bounded periodic triangular modulus times
$|c_1|\exp[\AbrRea(a_1z)+\pi(\lambda^{-2}-1)|z|^2/2]$.
Polynomial growth excludes $\lambda<1$, and at $\lambda=1$ excludes
$a_1\ne0$ by evaluation on translates of a nonzero point of the
lattice pattern. The remaining decaying cases have square-average
intensity tending to zero. They are excluded by $M=m>0$, taking an
almost surely convergent subsequence of the square averages. This
leaves $\lambda=1$, $a_1=0$, $|c_1|=\sqrt m$.
\end{proof}

For the GP functional use the conventions of \cite[Eqs.~(2.9)--(2.13)]{B:dfs}.
Write $\varepsilon=\sqrt{1-\Omega}$ and
$v_\varepsilon(x)=\varepsilon^{-1/2}\Psi_\Omega(x/\sqrt\varepsilon)$,
with mass one. Define $D_\varepsilon=\nabla-iJx/\varepsilon$,
$P_\varepsilon=D_{\varepsilon,1}+iD_{\varepsilon,2}$ and
\[
 \mathcal E_\varepsilon(v)=\|P_\varepsilon v\|_2^2+
       2\int |x|^2|v|^2+\int |v|^4,\qquad
 \rho_*(x)=b^{-1}\big(\sqrt{2b/\pi}-|x|^2\big)_+ .
\]
The exact rescaling has rotation $\Omega$ in $D_\varepsilon$, harmonic
coefficient $1+\Omega$, and magnetic ground energy $2\Omega/\varepsilon$
subtracted. On bounded energy sublevels its difference from
$\mathcal E_\varepsilon$ is $O(\sqrt\varepsilon)$
\cite[Prop.~2.4]{B:dfs}. Put $\lambda_\varepsilon=\sqrt{\pi\varepsilon}$;
a square of that side contains one flux quantum for $D_\varepsilon$.
For a macroscopic centre $x$, the field in the centred gauge is
\[
 V_{\varepsilon,x}(y)=
 e^{-i(\lambda_\varepsilon/\varepsilon)Jx\cdot y}
 v_\varepsilon(x+\lambda_\varepsilon y).
\]
Let $\mathcal T$ denote the unit-mean triangular orbit, with constant
phase included, on the $y$ plane.

\begin{AbrThm}[Bulk windows in a harmonic trap]\label{B:t:bec}
Suppose the excess of the original GP energy above its minimum is
$o(\varepsilon)$ as $\Omega\uparrow1$. Fix a compact
$K\subset\{\rho_*>0\}$, $R>0$, $1\le p<\infty$ and $\eta>0$. Then
\begin{equation}
 \left|\left\{x\in K:
 \inf_{T_0\in\mathcal T}
 \|V_{\varepsilon,x}-\sqrt{\rho_*(x)}\,T_0\|_{L^p(B_R)}>\eta
 \right\}\right|\longrightarrow0 .
 \label{B:bec:windows}
\end{equation}
For exact GP minimizers the same assertion holds in every fixed
$C^j(B_R)$ norm. It also holds in $C^j$ for LLL recovery sequences
with $P_\varepsilon v_\varepsilon=0$ and the stated energy accuracy.
For exact minimizers the proportion of bulk windows with a failure of
simple, positive vortex matching tends to zero at every fixed position
tolerance, with the margin convention of Section~\ref{B:sec:consequences}.
\end{AbrThm}
\begin{proof}
The macroscopic input \cite[Thm.~2.3 and Cor.~2.5]{B:dfs} gives
\[
 |v_\varepsilon|^2\rightharpoonup\rho_* \text{ in } L^2,\quad
 \|P_\varepsilon v_\varepsilon\|_2^2\to0,\quad
 \int |v_\varepsilon|^4\to b\int\rho_*^2 .
\]
We record explicitly how equality is passed to microscopic samples.
Use Lebesgue measure on the centres and identify windows differing by
constant phase. The joint measures on centres and fields admit weakly
convergent subsequences locally in the centre variable with values in
$L^p_{\rm loc}$ modulo phase. For each fixed disk the expected local
$H^1$ norm squared, integrated over a bounded set of centres, is bounded.
Indeed the integrated magnetic gradient squared over all centres is
$|B_R|\lambda_\varepsilon^2\|D_\varepsilon v_\varepsilon\|_2^2$,
and $\|D_\varepsilon v_\varepsilon\|_2^2=2/\varepsilon+
\|P_\varepsilon v_\varepsilon\|_2^2$. On that disk the centred
potential is $\pi Jy$, which is bounded. Local mass has the analogous
bound. Markov's inequality, compactness $H^1\Subset L^p$ on bounded
planar disks for finite $p$, and a diagonal argument prove tightness.
One may use nested disks and any larger finite $p$ to realize all
the required topologies. Disintegrate a limiting measure as $dx\,\nu_x$.

For every fixed displacement $z$, shifting a microscopic window by
magnetic translation is the window at $x+\lambda_\varepsilon z$
up to a constant phase. Changing variables against a smooth compactly
supported function of $x$ shows that $\nu_x$ is stationary, first for
countably many rational translations then by continuity for all.
The integrated local norm of $P V_{\varepsilon,x}$ squared is
$|B_R|\lambda_\varepsilon^2\|P_\varepsilon v_\varepsilon\|_2^2=o(1)$.
The limiting fields satisfy $PU=0$ in distributions, hence are LLL.

Take a nonnegative smooth window weight of integral one and compact
support. The integral of $|V_{\varepsilon,x}|^2$ against that weight
is uniformly integrable in the local joint measures because its
second moment is bounded by the global quartic bound. Smoothing the
macroscopic test function on scale $\lambda_\varepsilon$ changes its
integral against $|v_\varepsilon|^2$ by $o(1)$. Weak density
convergence and stationarity now give $\AbrE_{\nu_x}|U(0)|^2=\rho_*(x)$
almost everywhere. The same window average of the fourth power, by
truncation and lower semicontinuity, gives
\[
 \int_{\AbrR^2}\AbrE_{\nu_x}|U(0)|^4\,dx\le b\int_{\AbrR^2}\rho_*^2 .
\]
Here one first uses compact macroscopic test functions between zero
and one, then exhausts the plane. Lemma~\ref{B:l:finitemoment} gives the
reverse inequality pointwise after integration. Thus almost every
positive-density fibre realizes equality, with its prescribed mean.
The lemma identifies its support with $\sqrt{\rho_*(x)}\,\mathcal T$.
The orbit restricted to a fixed window is compact, and $\rho_*(x)$
is continuous. The closed set at distance at least $\eta$ therefore
has zero limiting measure on $K$. Every subsequential limit has this
property, giving \eqref{B:bec:windows}.

For an exact GP minimizer put $D_{\Omega,\varepsilon}
=\nabla-i\Omega Jx/\varepsilon$. Its scalar Euler equation is
\[
 -D_{\Omega,\varepsilon}^2v=
 [2\Omega/\varepsilon+\mu_\varepsilon-(1+\Omega)|x|^2-2|v|^2]v,
 \qquad \mu_\varepsilon=
 \widehat{\mathcal E}_\varepsilon(v)+\int|v|^4=O(1).
\]
In the gauge centred using $\Omega$ the microscopic equation has
smooth bounded coefficients on fixed disks over compact macroscale
sets: multiply its right side by $\lambda_\varepsilon^2$ and replace
$x$ there by $x+\lambda_\varepsilon y$. The locally bounded $H^1$
events above give, on smaller disks, uniform $W^{2,p}$ bounds for
some $p>2$ by local elliptic estimates (first use $p=2$, then bootstrap
the first-derivative terms). Iteration gives bounds in every fixed
higher norm. Their probability tends to one as the $H^1$ cutoff tends
to infinity. Switching back from the $\Omega$ gauge costs a linear
phase of frequency $O_K(\varepsilon^{3/2})$. Thus the measures are
tight also in $C^j_{\rm loc}$ and have the same identified limits.
For exact LLL fields ordinary centered Cauchy estimates supply this
upgrade. For zeros apply the $C^1$ degree and injectivity argument
of Section~\ref{B:sec:consequences}; $\rho_*$ has a positive lower bound
on $K$.
\end{proof}

\begin{AbrProp}[An exceptional window in an almost minimizer]\label{B:p:becdefect}
There are GP almost minimizers with the energy accuracy of
Theorem~\ref{B:t:bec} and a zero of multiplicity at least two in a fixed
compact subset of the positive-density bulk in rescaled coordinates.
\end{AbrProp}
\begin{proof}
Start with a mass-one LLL recovery sequence for $\rho_*$ from
\cite[Thm.~2.2]{B:dfs}. In a fixed closed interior disk of positive
area choose a centre $x_\varepsilon$ with bounded microscopic local
$L^4$ norm by averaging. The constant and linear Taylor coefficients
$a_0,a_1$ of the centred entire factor are uniformly bounded by
Cauchy estimates. In that gauge subtract the coherent LLL field
$e^{-\pi|y|^2/2}(a_0+a_1(y_1+i y_2))$ and scale it back to the whole
physical configuration. The microscopic entire factor now has zero
constant and linear terms at the centre. The subtracted field has
macroscopic $L^2$ norm $O(\lambda_\varepsilon)$, fourth power integral
$O(\lambda_\varepsilon^2)$ and weighted norm
$\||x|\,\cdot\,\|_2=O_K(\lambda_\varepsilon)$. Its $P_\varepsilon$
term vanishes. By H\"older, subtraction changes the potential and
quartic energies by $o(1)$. Mass renormalization also costs $o(1)$.
The resulting field is nonzero and its original GP energy excess
is $o(\varepsilon)$ by the comparison of rescaled energies. Since
the normalized triangular orbit has a uniformly nonvanishing first
jet on the comparison disk's centre, these exceptional windows stay
a positive $C^1$ distance from the target orbit. Whether exact
minimizers admit such exceptional bulk windows is a stronger question.
\end{proof}

\section{Locking and displacement in a symmetric two-band superconductor}
\label{B:sec:bands}
We specify a two-band model because the relative mass tensors, quadratic
splitting and interband coupling affect which modes reach $H_{c2}$
together. Both components here have the same charge and kinetic term.
For $\rho_j=|\psi_j|^2$, $g>0$, $g_{12}>-g$ and Josephson coefficient
$\eta\ge0$, take the planar Gibbs density
\begin{equation}
 \sum_{j=1}^2(|D_A\psi_j|^2-\rho_j)
 +\frac g2(\rho_1^2+\rho_2^2)+g_{12}\rho_1\rho_2
 +\eta|\psi_1-\psi_2|^2+\kappa^2(B-h)^2 .
 \label{B:bands:model}
\end{equation}
The form of the Josephson term keeps the quadratic coefficient of the
symmetric mode fixed as $\eta$ varies.

\begin{AbrProp}[Exact locking sectors]\label{B:p:locking}
On a free domain or a common magnetic-periodic cell the infimum of
\eqref{B:bands:model} is the locked infimum
\[
 \frac{2}{g+g_{12}}\,m_{\kappa_{\rm eff}}(h),\qquad
 \kappa_{\rm eff}=\kappa\sqrt{(g+g_{12})/2},
\]
where $m$ is the corresponding scalar infimum with quartic coefficient
$1/2$. This holds at every field in either of two parameter ranges:
(i) $-g<g_{12}\le0$ with arbitrary $\eta\ge0$; (ii) $-g<g_{12}\le3g$
with $\eta\ge1/2$. In (i) with $\eta>0$, and throughout (ii), every
minimizer has $\psi_1=\psi_2$ in the common gauge.
\end{AbrProp}
\begin{proof}
With $\psi_1=\psi_2$ the formula follows by rescaling the common order
parameter by $\sqrt{g+g_{12}}$. In (i) split the full energy into two
scalar energies with quartic coefficient $(g+g_{12})/2$ and magnetic
coefficient $\kappa^2/2$, using the same $A$. The difference is
$-g_{12}(\rho_1-\rho_2)^2/2+\eta|\psi_1-\psi_2|^2\ge0$.
For (ii) set $u=(\psi_1+\psi_2)/\sqrt2$, $v=(\psi_1-\psi_2)/\sqrt2$.
At fixed $u,A$ the excess over $v=0$ is the integral of
\[
 |D_Av|^2+(2\eta-1)|v|^2+\tfrac{g+g_{12}}4|v|^4+
 \tfrac{g+g_{12}}2|u|^2|v|^2+(g-g_{12})(\AbrRea(\bar u v))^2 .
\]
For $g_{12}\le g$ every mixed term is nonnegative; for
$g\le g_{12}\le3g$ their sum bounds
$(3g-g_{12})|u|^2|v|^2/2$. The strictly positive quartic coefficient
forces $v=0$ at equality. Common scalar minimizing sequences attain
the infimum in both comparisons.
\end{proof}

For the co-critical limit write $\delta=1-h$, $s=1/(2\kappa^2)$,
$a=g-s$, and $c=g_{12}-s$. The integrated current identity gives,
on magnetic tori or stationary fields with integrable currents,
\begin{equation}
 \left\langle\sum_j|P_A\psi_j|^2-\delta(\rho_1+\rho_2)
 +\kappa^2[B-h+s(\rho_1+\rho_2)]^2
 +\tfrac a2(\rho_1^2+\rho_2^2)+c\rho_1\rho_2+
 \eta|\psi_1-\psi_2|^2\right\rangle .
 \label{B:bands:squares}
\end{equation}
This shifts both quartic coefficients. For example, the leading reduced
LLL mixture with $a>0$, $-a<c\le0$ and mean total intensity $m$
has quartic term at least $b(a+c)m^2/4$. Indeed rewrite it as
$(a+c)(\rho_1^2+\rho_2^2)/2-c(\rho_1-\rho_2)^2/2$ and apply
Lemma~\ref{B:l:finitemoment} separately. Equal component intensities of
the same triangle attain the bound. When $c<0$ and $m>0$ every
attaining finite-moment stationary law has equal moduli samplewise,
equal component means, and scalar triangular components. Their
holomorphic quotient is a constant phase on each sample.

\subsection{The screened Bravais phase diagram}
For a unit-area lattice $\Lambda$ and displacement $\xi$ in the
unit-area coordinates, let $T_\Lambda$ be its normalized one-flux
state. Write
\[
 b_\Lambda=\sum_{q\in\Lambda^*}e^{-\pi|q|^2},\qquad
 J_\Lambda(\xi)=\sum_{q\in\Lambda^*}e^{-\pi|q|^2}
                         \cos(2\pi q\cdot\xi).
\]
The second expression is the mean overlap of its intensity with the
translated intensity, since its Fourier coefficient moduli are
$e^{-\pi|q|^2/2}$. In a translated common-Bravais LLL pair, take mean
intensities $\delta t_1,\delta t_2$. At $\eta=0$ the order-$\delta^2$
functional after completing the magnetic square is
\[
 -(t_1+t_2)+\tfrac{a b_\Lambda}{2}(t_1^2+t_2^2)
                    +c J_\Lambda(\xi)t_1t_2 .
\]
For $a>0$ and $0\le c\le a$, one may minimize at $t_1=t_2$ since
$0\le J_\Lambda(\xi)\le b_\Lambda$. Optimizing that amplitude gives
$-1/D_\xi$ with $D_\xi=a b_\Lambda+c J_\Lambda(\xi)$.
The preferred shapes therefore minimize $b_\Lambda+\alpha
J_\Lambda(\xi)$, $\alpha=c/a$. This is exactly the Mueller--Ho
lattice functional \cite{B:muellerho}. The Bravais-shift theorem of
Luo and Wei \cite{B:luowei} supplies three thresholds
$0<\alpha_{\rm a}<\alpha_{\rm b}<\alpha_{\rm c}<1$. As the ratio
increases from zero the phases at positive coupling are the interlaced
triangle, rhombus, square and rectangle, with coexistence at the first
transition. The corresponding physical coupling values in this
reduced superconducting model are
\begin{equation}
        g_{12,i}=s+(g-s)\alpha_i .
 \label{B:bands:thresholds}
\end{equation}
At $\alpha=0$ the shift is free. When both components have the same
constant transverse kinetic tensor $K$ as in Section~\ref{B:sec:mass},
use $s=\det K/(2\kappa^2)$ and $\delta=1-\sqrt{\det K}\,h$ by the
same affine change of variables. The optimal physical bases are the
images under $K^{1/2}$ of these isotropic bases.

\begin{AbrThm}[Exclusion of all proportional states]\label{B:t:unlock}
Suppose $s<g_{12}\le g$ and $g>s$. Let $e_{\rm prop}(h)$ be the bulk
infimum in the class $(\psi_1,\psi_2)=(c_1\psi,c_2\psi)$ with
constant complex coefficients; optimize also the population split
and the magnetic field. Its value is the equal, in-phase locked
infimum. At $\eta=0$ and all sufficiently small $\delta>0$, the full
two-band bulk infimum is strictly lower. More generally choose any
fixed translated compatible Bravais pair with a nonlattice torsion
displacement, and put $D_0=(a+c)b$. If $D_\xi<D_0$, this strict
inequality persists for $\eta=\zeta\delta$ whenever
\begin{equation}
       0\le\zeta<1-\sqrt{D_\xi/D_0}.
 \label{B:bands:unlock}
\end{equation}
\end{AbrThm}
\begin{proof}
Normalize $|c_1|^2+|c_2|^2=1$. The kinetic and total quadratic
parts then do not depend on the split. Its bare quartic coefficient
is $[g-2(g-g_{12})|c_1c_2|^2]/2$. The equal in-phase split minimizes
both this and the Josephson cost for each $\psi,A$. The scalar
bulk comparison and leading energy expansion in
Theorem~\ref{B:t:gl} and Section~\ref{B:sec:cubic} give
\[
 e_{\rm prop}(h)=\frac{2}{g+g_{12}}e_{\kappa_{\rm eff},\triangle}(\delta)
          =-\delta^2/D_0+O(\delta^3).
\]
Here $\kappa_{\rm eff}>1/\sqrt2$. Only the leading scalar asymptotic
is used for the strict energy comparison.

We construct a trial for the full energy. At fixed $t\ge0$ set
$B_0=h-2s\delta t>0$, rescale the lattice to area $2\pi/B_0$,
and use its two magnetic translates in the same background connection
$A^{B_0}$, each multiplied by $\sqrt{\delta t}$. The displacement is
rescaled with the lattice. If $m\xi\in\Lambda$ one can take the
period cell $m\Lambda$ in the rescaled lattice units. The magnetic
holonomy characters of both sections agree there, by the flux
commutator. On primitive shifts their relative character is
$\exp(\pm 2\pi i\det(\lambda,\xi))$, $\lambda\in\Lambda$,
nontrivial for some $\lambda$ since $\Lambda$ has area one and
$\xi\notin\Lambda$. Averaging over the common larger cell therefore
gives $\langle\bar\psi_1\psi_2\rangle=0$. This explains why a
translated pair is admissible even when two different LLL sections
cannot share the primitive one-flux holonomies.

Add a periodic zero-mean one-form $a'$ to $A^{B_0}$ with
$\Abrcurl a'=-s(\rho_1+\rho_2-2\delta t)$, obtained by applying
$J\nabla\Delta^{-1}$ on the cell. Its supremum is $O(\delta)$ for
this fixed geometry and $t$; the cell scale tends to a nonzero
limit. Thus the Maxwell square in \eqref{B:bands:squares} vanishes
exactly, whereas the two $P_A$ squares cost $O(\delta^3)$. The
Josephson energy is $2\eta\delta t$. With $\eta=\zeta\delta$ and
$0\le\zeta<1$ the trial density is
\[
 \delta^2[-2(1-\zeta)t+D_\xi t^2]+O(\delta^3).
\]
Take $t=(1-\zeta)/D_\xi$. Restriction to growing free squares gives a
limiting trial density $-(1-\zeta)^2\delta^2/D_\xi+O(\delta^3)$;
the same comparison applies in the compatible periodic class against
the infimum lower bound for proportional states. Inequality
\eqref{B:bands:unlock} yields the strict gap. A triangular lattice with
any nonzero torsion shift has $J_\Lambda(\xi)<b$ by strict
Cauchy--Schwarz, since the zero lattice of $T$ is not invariant
under that shift. Hence at $\eta=0$ a trial always exists.
\end{proof}

For example take $\kappa=2$, $g=1$, $g_{12}=9/16$. Then
$s=1/8$ and $\alpha=1/2$, in the square interval of
\cite[Thm.~3.1]{B:luowei}. An interlaced square of half-diagonal shift
has $b_\square=\vartheta_3(0,e^{-\pi})^2$ and
$J_\square=\vartheta_4(0,e^{-\pi})^2$. The source encloses
$1-\sqrt{D_\xi/D_0}$ in $(0.04160945,0.04160946)$.
In particular $\eta\le0.04160(1-h)$ suffices for a periodic
square trial to beat \emph{every} globally proportional state near
$H_{c2}$. This is a sufficient range for loss of locking. Equality
with an unrestricted many-flux infimum in the square phase, and
competition from nonperiodic arrangements require control of arbitrarily large
flux. The finite-flux comparisons below treat $N=2,3,4,6$.

\begin{figure}[htbp]
\centering
\includegraphics[width=.78\linewidth]{figures/two_band_comparison.pdf}
\caption{Leading bulk energies at $\kappa=2$, $g=1$ and $g_{12}=9/16$.
In the shaded interval a displaced square has lower energy than every
proportional state. The crossing compares these two energy coefficients.}
\label{B:fig:bands}
\end{figure}

\subsection{An unrestricted pair on a two-flux torus}
At flux two the reduced minimization can be solved without assuming
that either component is a Bravais state. Work in unit-flux-area
coordinates, let $\Lambda_2$ be any lattice of area two, and fix any
common magnetic holonomies. The LLL space $\mathcal H$ on this torus
has complex dimension two. Indeed in a Landau gauge the Fourier
coefficients along one period are Gaussians, and the other period
identifies tangential indices differing by two. Their two independent
initial coefficients determine the section. Norms below use the cell
area mean. For $p\in\Lambda_2^*/2\Lambda_2^*$ define
\[
 W_p=\sum_{q\in p+2\Lambda_2^*}e^{-\pi |q|^2},\qquad
 W_*=\min_{p\ne0}W_p .
\]
Here $p$ in the sum denotes any representative. Write $W_0$ for
the even-even coset.

\begin{AbrThm}[Full two-flux LLL minimum]\label{B:t:twoflux}
Fix $a>0$, $0\le c\le a$, $\eta=0$, and two arbitrary nonnegative
component masses $t_i=\langle|u_i|^2\rangle$. Over all pairs of
sections of $\mathcal H$, the exact minimum of
$\langle a(|u_1|^4+|u_2|^4)/2+c|u_1|^2|u_2|^2\rangle$ is
\begin{equation}
 \tfrac a2(W_0+W_*)(t_1^2+t_2^2)+c(W_0-W_*)t_1t_2 .
 \label{B:bands:twoflux}
\end{equation}
A pair of one-flux Bravais states related by a nontrivial half-period
shift attains it. After adding $-(t_1+t_2)$ and minimizing also over
the masses, the value is
\[
 -\big[a(W_0+W_*)+c(W_0-W_*)\big]^{-1}.
\]
Over \emph{all} two-flux cell shapes and common holonomies this last
minimum is exactly the infimum of the equal-population one-flux
Bravais energy over lattices with nonzero order-two shifts. In
particular the interlaced square is a global minimizer of the full
two-flux LLL problem throughout the square range of \cite{B:luowei},
including $2/5\le c/a\le23/25$. On that latter interval all attaining
pairs have the square shape and the half-diagonal stacking, up to
translations, rotation, component phases and interchange.
\end{AbrThm}
\begin{proof}
For each reciprocal $q$, compression of multiplication by
$e^{-2\pi i q\cdot x}$ to the LLL acts as
$e^{-\pi|q|^2/2} M_{Jq}$. To check the factor, insert the plane
Fock kernel $\exp[-\pi(|z|^2+|y|^2)/2+\pi z\bar y]$ and write
$u(y)=e^{-\pi|y|^2/2}F(y)$. Reproduction of the entire function
$e^{-i\pi\bar q y}F(y)$ at $z-iq$ gives
$e^{-\pi|z|^2/2-i\pi\bar q z-\pi|q|^2}F(z-iq)$, the stated expression.
The Gaussian is integrable against the bounded magnetic-periodic
section and all its fixed translates. Periodizing the kernel gives
the same compression on the torus. Equivalently the periodized kernel
is self-adjoint, maps to LLL sections, and reproduces them by the
same integral, hence is their orthogonal projector.

The map $q\mapsto Jq\bmod\Lambda_2$ identifies the four reciprocal
parities with the four half-periods. The magnetic translations for
two independent half-periods anticommute: their parallelogram has
area $1/2$. Their squares are scalar holonomies. Constant phases
make them Hermitian unitaries $X,Z$; choose $Y=iXZ$. In a suitable
basis they are the three Pauli matrices up to signs. For every unit
section its three expectations give a real unit vector $r$, and all
such vectors occur, since the associated rank-one projector is
$(I+r_1X+r_2Y+r_3Z)/2$. Thus for any two sections with positive
masses and vectors $r_1,r_2$,
\[
 \langle |u_i|^2 |u_j|^2\rangle
 =t_i t_j\bigg(W_0+\sum_{p\ne0}W_p\,r_{i,p}r_{j,p}\bigg).
\]
This is Parseval applied to the compressed Fourier characters.
The scalar phase within each parity is the same for the two sections
and cancels. Zero masses follow by continuity.

Write $v_i=t_i r_i$ and $\alpha=c/a$. For each $p\ne0$ the anisotropic
part divided by $aW_p/2$ is
$(1-\alpha)(v_{1,p}^2+v_{2,p}^2)+\alpha(v_{1,p}+v_{2,p})^2\ge0$.
Replace $W_p$ by $W_*$ and use $v_1\cdot v_2\ge-t_1t_2$.
Both inequalities are equalities for opposite vectors along a
minimum-weight axis. This gives \eqref{B:bands:twoflux}. At $0<c<a$
and positive masses equality requires antipodal vectors supported
on the minimum-weight axes. The coefficient penalizing mass imbalance
is proportional to $(a-c)W_0+(a+c)W_*>0$, which proves the claimed
free-mass formula.

An eigenvector of a half-period translation has one-flux periods on
the superlattice obtained by adjoining that half-period to $\Lambda_2$.
Its opposite eigenvector is its translate by an anticommuting half-period.
This gives the announced Bravais pair. Conversely for any unit-area
lattice and shift of exact order two the relative holonomy character
has a kernel of index two. The pair therefore fits a common two-flux
torus. These two inclusions prove the assertion over cell shapes
without a compactness assumption on the modular parameter. The
Luo--Wei minimum is a half-diagonal square in the indicated region,
so it gives the value in the two-flux class.

For the uniqueness assertion on $[2/5,23/25]$, a minimizing
two-flux cell has an optimal axis pair by the first part. The
uniqueness of that Bravais minimizer in \cite[Thm.~3.1]{B:luowei} forces
its primitive lattice to be square and its relative shift to be a
half diagonal. The character kernel is then the square rotated by
$45$ degrees, of area two, and the common cell equals this kernel.
On this cell the weights are $E^2, EO, EO, O^2$, where
\[
 E=\sum_{j\ {\rm even}}e^{-\pi j^2/2},\qquad
 O=\sum_{j\ {\rm odd}}e^{-\pi j^2/2}.
\]
Here $0<O<E$ since the alternating Gaussian sum is positive by
Poisson summation. Hence there is only one minimum-weight axis.
Antipodality along it and the equal masses give precisely the stated
pairs.
\end{proof}

\begin{AbrCor}[Matching leading energy in the full two-flux square]
\label{B:c:squaregl}
For $2/5\le c/a\le23/25$, $\eta=0$, take the common square cell
with flux $4\pi$. Optimize its physical area, holonomies and both
fields in \eqref{B:bands:model}, and denote its minimum density by
$e^{[2],\square}(h)$ (or its infimum). Then
\[
 \lim_{\delta\downarrow0}\frac{e^{[2],\square}(1-\delta)}{\delta^2}
   =-\frac1{a b_\square+cJ_\square}.
\]
At excess $o(\delta^2)$ the two fields rescaled by $\sqrt\delta$
(that is, $\psi_j/\sqrt\delta$) approach the minimizing square-pair
orbit in $L^4$ on the rescaled torus, after gauge and cell identification.
\end{AbrCor}
\begin{proof}
The construction for Theorem~\ref{B:t:unlock} uses exactly the common
index-two character kernel here and supplies the upper bound. For
the lower bound take a sequence with energy density at most $O(\delta^2)$.
Since $c\ge0$, the quartic term in \eqref{B:bands:squares} controls a
positive multiple of $(\rho_1+\rho_2)^2$. Absorb
$\delta(\rho_1+\rho_2)$ into half this term at cost $C\delta^2$.
Consequently the cell-mean $L^2$ norms of $\rho_1+\rho_2$, of $B-h$,
and of each $P_A\psi_j$ are $O(\delta)$. The mean induction is
$1+O(\delta)$, so the physical square area tends to $4\pi$.
In Coulomb gauge decompose the connection as a constant-curvature
one with the same mean and flat holonomies, plus a coexact perturbation
of $H^1$ norm $O(\delta)$ by the square Poisson estimate. The holonomies
may be taken in a compact torus modulo common gauge.

Identify the cells by scaling; passage to unit-flux-area coordinates
makes their common square have area two and changes no area-averaged
non-derivative term. For $\psi_j/\sqrt\delta$ the $L^4$ norms stay
bounded. Their annihilation derivatives in the constant-curvature
connection are $O(\sqrt\delta)$ in $L^2$: use the preceding $P_A$
bound and multiply the coexact correction in $L^4$ by the rescaled
fields in $L^4$. Uniform ellipticity on this fixed compact cell gives
$H^1$ bounds; a subsequence converges strongly in $L^4$ to sections
of the same limiting LLL. Drop the nonnegative squares before
passing to the lower limit and apply Theorem~\ref{B:t:twoflux}.
Equality of the limits forces every cluster point onto its minimizing
orbit. This proves the convergence assertion and the energy formula.
This corollary keeps the shape square while varying its area.
Theorem~\ref{B:ff:gibbs} below also optimizes the shape.
\end{proof}

\section{Three flux quanta select an interlaced triangle}\label{B:sec:threeflux}
We continue the symmetric model of Section~\ref{B:sec:bands} at zero Josephson coupling.
Here $a>0$ and $\alpha=c/a$. If the two LLL sections $u_1,u_2$ have total
mean intensity two, put $\rho_i=|u_i|^2$ and write
\[
 Q_\alpha=\left\langle (\rho_1^2+\rho_2^2)/2+\alpha\rho_1\rho_2\right\rangle .
\]
Let $D_N(\alpha)$ be its infimum over arbitrary sections, common holonomies and
flat cell shapes of area $N$ in unit-flux-area coordinates. Scaling both fields
reduces the unrestricted leading Gibbs minimum to $-1/(aD_N)$. For a lattice
$G$, let $\Theta(G)=\sum_{q\in G}\exp(-\pi|q|^2)$. Denote a unit-area
triangular lattice by $G_\triangle$, write $b=\Theta(G_\triangle)$, and set
$b_3=\Theta(\sqrt3\,G_\triangle)$.

\paragraph{Finite magnetic translations.}
On a cell $\Lambda$ of area $N$, the LLL has dimension $N$. In a Landau gauge
one period gives a Fourier series with Gaussian transverse profiles. The other
period identifies coefficients whose indices differ by $N$, leaving $N$
free coefficients. The argument with the projection kernel in
Theorem~\ref{B:t:twoflux} applies at any such flux. In an oriented reciprocal
basis put $G_N=(\mathbb Z/N\mathbb Z)^2$ and, for $p\in G_N$, define
\begin{equation}
 W_p=\sum_{q\in p+N\Lambda^*}e^{-\pi|q|^2},\qquad
 A_{i,p}=\langle u_i,U_p u_i\rangle_{\mathcal H},\qquad
 X_p=\tfrac12(|A_{1,p}|^2+|A_{2,p}|^2),\quad
 Y_p=\AbrRea(A_{1,p}\overline{A_{2,p}}).
 \label{B:ff:weyl}
\end{equation}
In the weight, $p$ denotes its reciprocal representative. $U_p$ is the
magnetic translation by the quarter-turn of the representative, up to a
common scalar phase, and $U_0=I$. The cell inner product uses area mean.
The Fourier coefficient of each density is its translation expectation
times $e^{-\pi|q|^2/2}$ and a common phase. Parseval therefore gives
$Q_\alpha=\sum_p W_p(X_p+\alpha Y_p)$. All these real arrays are even.
Writing $t_i=\langle\rho_i\rangle$, we have $X_0=(t_1^2+t_2^2)/2$,
$Y_0=t_1t_2$. Our normalization gives $X_0+Y_0=2$.

For later use, on even real arrays define
\[
 (Fz)_p=N^{-1}\sum_{q\in G_N}\cos(2\pi\det(p,q)/N)z_q .
\]
The translation commutator is $e^{\pm2\pi i\det(p,q)/N}$. Every nonidentity
$U_p$ has trace zero since conjugation by a suitable $U_q$ multiplies it by
a nontrivial phase. Hence the $N^2$ translations form an orthogonal basis
of the matrix algebra with squared Hilbert--Schmidt norm $N$ each.
Expand $|u_i\rangle\langle u_i|$ in this basis and take the trace of its
product with $U_p|u_j\rangle\langle u_j|U_p^*$. Averaging the identities
at $p$ and $-p$ yields
\begin{equation}
 FX=X,\qquad (FY)_p=\tfrac12\big(|\langle u_1,U_pu_2\rangle|^2+
                                      |\langle u_1,U_{-p}u_2\rangle|^2\big).
 \label{B:ff:fourier}
\end{equation}
These identities also include zero component masses. They imply
$\sum_p X_p=NX_0$ and $\sum_pY_p=N|\langle u_1,u_2\rangle|^2$.

\begin{AbrThm}[Exact three-flux minimum]\label{B:ff:three}
For $0\le\alpha\le1$,
\begin{equation}
 D_3(\alpha)=(1-\alpha/2)b+(3\alpha/2)b_3 . \label{B:ff:threeval}
\end{equation}
For $0<\alpha<1$ the minimizing patterns are equal-population triangular
lattices, with the vortices of one component at the centres of elementary
triangles of the other. Translations, rotations, interchange and independent
constant phases give equivalent pairs. The comparison includes all three-flux
LLL sections, including pairs with different vortex arrangements.
\end{AbrThm}
\begin{proof}
There are four lines through the origin in $G_3$. Each has two nonzero
points $\pm p$. Write $W_* = \min_{p\ne0}W_p$. Summing over one
representative per line gives $\sum X_p=X_0$ and $\sum Y_p\ge -Y_0/2$
by \eqref{B:ff:fourier}. Each $X_p+\alpha Y_p\ge0$. Therefore
\[
 Q_\alpha\ge (W_0+2W_*)X_0+\alpha(W_0-W_*)Y_0.
\]
For a minimizing line the translation has three distinct eigenvalues up to
phase. Indeed a translation with nontrivial commutator cycles its eigenspaces,
and their dimensions sum to three. Choose the two components in different
eigenlines. All off-line expectations vanish and the relative phase on the
minimizing line has real part $-1/2$. The bound is sharp for every fixed
pair of masses and cell. For total mass two the coefficient difference
$(1-\alpha)W_0+(2+\alpha)W_*>0$ forces $t_1=t_2=1$.

Set $G_0=3\Lambda^*$, of covolume three. Adjoining the minimizing line to
$G_0$ gives a reciprocal lattice $G$ of covolume one. The equal-mass value is
\[
 (1-\alpha/2)\Theta(G)+(3\alpha/2)\Theta(G_0).
\]
Montgomery's theorem \cite{B:montgomery} minimizes both positive theta terms
at triangular lattices of their respective covolumes. Both lower bounds can
be attained together. With $\omega=e^{i\pi/3}$ take $G=G_\triangle$,
$G_0=(1+\omega)G$, and $\Lambda^*=G_0/3$. Since
$(1+\omega)(1+\bar\omega)=3$, the inclusions $G_0\subset G\subset\Lambda^*$
have indices three. This proves \eqref{B:ff:threeval}.

At interior coupling equality requires both lattices to be triangular. For
triangular $G_0$ its triangular index-three extension is unique. In
$\mathbb Z[\omega]$ the elements of norm three are the six associates of
$1+\omega$, as follows from $m^2+mn+n^2=3$. Montgomery's strict equality
case thus leaves only one minimizing line. Off this line
$X_p+\alpha Y_p\ge(1-\alpha)X_p$ forces both expectations to vanish.
Purity then forces each normalized state to be an eigenvector on the line,
and equality in the sum of the $Y_p$'s makes the two states orthogonal.
They have the same one-flux periods and different characters on the line.
In the basis $1,\omega$ of $G$, the character quotient is
$m+n\omega\mapsto e^{\pm 2\pi i(m-n)/3}$. In a direct basis at $60$ degrees
this gives the two triangle centres, equivalent under the indicated symmetries.
\end{proof}

\section{Interlaced squares at four and six flux quanta}\label{B:sec:fourflux}
\begin{AbrThm}[Four-flux square and equality cases]\label{B:ff:four}
For every $2/5\le\alpha\le23/25$,
\begin{equation}
 D_4(\alpha)=D_2(\alpha)=b_\square+\alpha J_\square.\label{B:ff:fourval}
\end{equation}
All four-flux minimizing pairs are equal-population one-flux square patterns
with half-diagonal relative displacement. The common cell, its shape, the
common holonomies and both sections are free in $D_4$. Up to changes of
basis and rigid symmetries, the allowed minimizing four-flux cells are the
area-four square and the aspect-two rectangle obtained by doubling a period
of the minimal common two-flux square.
\end{AbrThm}
The proof below uses a finite integer certificate together with the
half-period theorem of Luo and Wei \cite[Thm.~2.1]{B:lw2022}. The exact
verification of the interval bounds is described below.

\begin{proof}
Use the arrays of \eqref{B:ff:weyl} on $G_4$. All physical pairs satisfy the
following linear constraints, independent of the shape,
\begin{equation}
 X_0+Y_0=2,\quad FX=X,\quad X_p\ge |Y_p|,\quad X_p\le X_0,
 \quad |Y_p|\le Y_0,\quad 0\le (FY)_p\le Y_0 . \label{B:ff:poly}
\end{equation}
They follow from \eqref{B:ff:fourier} and unitarity. In particular
$0\le Y_0\le X_0\le2$. At flux four every cosine in $4F$ belongs to
$\{-1,0,1\}$. Thus \eqref{B:ff:poly} defines a rational polytope in twenty
real coordinates, ten per even array. We minimize over this larger set.

Two points of this polytope have a geometric interpretation on every cell.
Let $K$ be either the even-even subgroup generated by $(2,0),(0,2)$, or the
cyclic subgroup generated by $(1,2)$. Both have four elements and trivial
commutator. Use the character $\chi$ equal to $-1$ on each indicated
generator. Put
\[
 v=(X^*,Y^*)=(\mathbf1_K,\chi\mathbf1_K).
\]
Simultaneous eigenlines of this commuting translation group have dimension
one. After fixing phases on the commuting generators, the character
projector has trace one by the vanishing of the three nonidentity traces.
The perfect determinant pairing on $G_4$ realizes every relative character
on $K$ by translating an eigenline. Taking two eigenlines with relative
character $\chi$ realizes $v$. Outside $K$ their individual expectations
vanish by the commutator. Enlarging the periods by the four translations of
$K$ gives a one-flux primitive lattice. The relative displacement has
exact order two on it. In a suitable primitive basis it is $(1/2,1/2)$.
Conversely a physical pair realizing $v$ consists of such two eigenstates,
since $X_0=Y_0=1$ and $|A_{i,p}|=1$ on $K$. For these states the known
half-shift lattice theorem gives $Q_\alpha(v)\ge b_\square+\alpha J_\square$,
with equality precisely at a square with half-diagonal shift throughout
our interval. Its bounding thresholds, as determined by Eq.~(2.11) of
\cite{B:lw2022}, are approximately $0.3732155$ and $0.9256497$.

We now describe how all other points are compared with these physical
competitors. Use the modular coordinate $\tau=x+iy$ and a direct basis
$\sqrt{4/y}(1,0),\sqrt{4/y}(x,y)$. A change of primitive basis and, if
necessary, reflection followed by complex conjugation allow
$0\le x\le 1/2$, $x^2+y^2\ge1$. The weight of $(k,l)$ before reduction
modulo four is
\[
 \exp\!\left[-\tfrac\pi4\{yk^2+(l-kx)^2/y\}\right].
\]
The zero residue alone gives $Q_\alpha\ge(1+\alpha)W_0$, since
$X_0+\alpha Y_0\ge1+\alpha$ and all other terms are nonnegative.
Keeping $k=0,l\in4\mathbb Z$ and applying one-dimensional Poisson summation
gives $W_0\ge\sqrt y/2$. For $y\ge5$ this exceeds the required energy
after multiplication by $1+\alpha$ at both endpoints, as also checked
by the rational bounds below.

On the remaining rectangle use representatives of $p\sim-p$ and let $m_p$
be the orbit length. On each box we enclose $m_p W_p$ between $l_p$ and
$h_p$. Two kinds of certificates suffice. A strict certificate gives a
bound above the target for $\sum l_p(X_p+\alpha Y_p)$ on
\eqref{B:ff:poly}. A relative certificate proves the inequality on the box
against a physical $v$, with strict inequality unless the arrays equal
$v$. To see how its signs are controlled, put $d=X_0-1\ge0$ and
\begin{equation}
 S=X_0-Y_0+\sum_{p\notin K}m_pX_p+
                       \sum_{p\in K}m_p(X_p-\chi_pY_p). \label{B:ff:slack}
\end{equation}
From $\sum m_pX_p=4X_0$ and $|K|=4$, the sum over $K$ of
$m_p(X_0-X_p)$ equals the off-subgroup mass. It follows by the triangle
inequality that $\|(X,Y)-v\|_1\le4S$ on the twenty representative
coordinates. On $K$ the coefficient difference from the trial is
\[
 (1+\alpha\chi_p)(X_p-X_0)+(1+\alpha\chi_p)d
                         -\alpha\chi_p(X_p-\chi_pY_p).
\]
For the first term take $h_p$, for the second take $l_p$, and for the last
take $h_p$ if $\chi_p=1$ and $l_p$ otherwise. Off $K$ take $l_p$.
This gives a linear lower bound on the energy difference, vanishing at
$v$. We subtract $2^{-18}S$ and certify the remaining form with a small
explicit residual as follows.

Write the rational constraints as $Ez=e,Az\ge0$ with integer rows,
clearing factors of four, and $z=(X,Y)$. Let $\alpha=n/d_0$ in lowest
terms. All theta endpoints are integers divided by $2^{36}$. Multiply
costs by $d_0 2^{36}$. For an integer cost $c'$ the certificate gives
integer multipliers with
$c'=E^{\mathsf T}\nu+A^{\mathsf T}\lambda+r$, $\lambda\ge0$.
In a strict comparison the verified lower bound is
$e\cdot\nu-2\|r\|_1$, since $\|z\|_\infty\le2$. It strictly exceeds an
upper enclosure of $d_0 2^{36}D_\square$, where
$D_\square=b_\square+\alpha J_\square$ is evaluated on the known square
pair. In a relative comparison every used inequality is active at $v$,
so its contribution on $z-v$ is nonnegative. The verified residual bound
$4\|r\|_\infty<d_0 2^{36-18}$ absorbs it in the subtracted margin in
\eqref{B:ff:slack}, strictly if $z\ne v$.

\begin{center}
\begin{tabular}{lrrr}\hline
Coupling & Strict comparison & Character comparison & Outside modular domain\\\hline
$2/5$   & 186 & 138 & 13\\
$23/25$ & 632 & 293 & 2\\\hline
\end{tabular}
\end{center}
These counts are the leaves of binary covers of $[0,1/2]\times[3/4,5]$.
Each split bisects the longer coordinate interval. An exterior box is
discarded only when its upper right corner is inside the unit circle.
The complete trees and multipliers are in \emph{four\_flux\_certificate.json}.
The standard-library verifier \emph{check\_flux\_covers.py} reconstructs
the covers, all signs and all integer inequalities. In the Gaussian sums
it keeps $|k|,|l|\le18$. The quadratic form has determinant one and
trace less than seven on the rectangle, so the summand is bounded by
$e^{-(k^2+l^2)/10}$. The discarded total is less than $32(3/8)^{36}<2^{-36}$
by summing the one-dimensional geometric tail. The verifier uses dyadic
endpoints for the quadratic form and outward-rounded integer products for
its exponential. The initial exponential is enclosed by the alternating
arctangent series in Machin's formula for $\pi$ and the first Taylor
bounds for $e^{-t}$. Floating-point multipliers merely suggest the
integers stored in the certificate.

The two endpoint bounds imply the bound at every intermediate coupling
by affinity in $\alpha$ for each fixed normalized pair and for the square
trial. Equality at an interior coupling requires equality at both endpoints.
An attaining endpoint is in a relative box and has $z=v$, which gives the
stated Bravais equality cases. The square pair is admissible. With its
primitive square lattice identified with $\mathbb Z^2$, its relative
holonomy has kernel $H=\{(m,n):m+n\text{ even}\}$. A common four-flux
cell has index two in $H$. In the basis $(1,1),(1,-1)$ the three choices
are the kernels of the two coordinate parities and of their sum. They give
two congruent rectangles and $2\mathbb Z^2$, respectively. The two-flux
identity follows from Theorem~\ref{B:t:twoflux}.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=.87\linewidth]{figures/four_flux_cover.pdf}
\caption{The two certified covers of the four-flux shape domain up to
$\operatorname{Im}\tau=5$. The diamonds mark the two optimal common cell
shapes $i$ and $2i$. The dark and ochre boxes use the indicated commuting
subgroup. The other boxes use a strict energy bound.}
\label{B:ff:fig}
\end{figure}

\begin{AbrCor}[A strict three-flux energy difference]\label{B:ff:gap}
Throughout $2/5\le\alpha\le23/25$ one has $D_3(\alpha)-D_4(\alpha)>0.01355$.
At $\alpha=1/2$ the difference belongs to $(0.0221269,0.0221270)$.
The first four flux sectors are ordered by $D_2=D_4<D_3<D_1$.
\end{AbrCor}
\begin{proof}
Both sides of the difference are affine on this interval. Substitution of
\eqref{B:ff:threeval} and \eqref{B:ff:fourval} gives outward enclosures
$[0.01355247,0.01355252]$ and $[0.05813962,0.05813968]$ at the endpoints.
The independent script \emph{check\_flux\_identities.py} sums the
triangular quadratic form $2(m^2+mn+n^2)/\sqrt3$ with the integer
exponential bounds above. It also checks the Fourier identities against
direct Landau-gauge wave functions on skew cells at both fluxes.
At flux one the two sections are proportional. Equal populations minimize
the quartic at fixed total intensity since $\alpha<1$. Montgomery's theorem
gives $D_1=(1+\alpha)b$, so $D_1-D_3=3\alpha(b-b_3)/2>0$ by strict
termwise comparison of the two triangular theta sums.
\end{proof}

\begin{AbrThm}[Six flux quanta]\label{B:ff:six}
For $2/5\le\alpha\le23/25$, $D_6(\alpha)=D_4(\alpha)$. Every attaining
pair is an equal-population square pair with half-diagonal shift. The
possible shapes of a common six-flux minimizing cell are the modular
classes $3i$ and $(1+3i)/2$.
\end{AbrThm}
\begin{proof}
Use \eqref{B:ff:weyl}--\eqref{B:ff:fourier} and \eqref{B:ff:poly} at $N=6$.
There are twenty reciprocal representatives modulo sign and forty real
coordinates in the comparison. The matrix $12F$ has integer entries since
$2\cos(2\pi j/6)$ takes the cyclic values $2,1,-1,-2,-1,1$ before orbit
multiplicities. An order-six isotropic subgroup $K$ of $G_6$ has six
one-dimensional simultaneous eigenspaces, by the same character-projector
trace argument. Any nontrivial real character of $K$ gives two distinct
one-flux Bravais states displaced by a half-period. The verifier checks
isotropy, cardinality, every character multiplication and nontriviality
for each subgroup used. The half-shift theorem \cite{B:lw2022} applies to
all of them.

For clarity about the changed constants, define $S$ by \eqref{B:ff:slack}
with this $K$ and these orbit lengths. Let $M_o$ be the off-subgroup sum
and $M_s$ the signed on-subgroup sum in that formula. Purity gives
$\sum_{p\in K}m_p(X_0-X_p)=M_o$. Thus the representative-coordinate
norm satisfies
\[
 \|(X,Y)-v\|_1\le 2N(X_0-1)+4M_o+M_s\le6 S.
\]
The strictly positive energy difference against $v$ is certified with
$6\|r\|_\infty<d_0 2^{36-18}$. The absolute comparison uses the same
$2\|r\|_1$ bound as before. The zero-residue estimate is now
$W_0\ge\sqrt{y/6}$ and excludes $y\ge8$ at both endpoints. On the
remaining rectangle the Gaussian is $\exp[-\pi(yk^2+(l-kx)^2/y)/6]$.
The trace of its determinant-one quadratic form is less than ten.
The sum outside $|k|,|l|\le28$ is bounded by the tail of
$e^{-(k^2+l^2)/20}$, which is at most $48(3/8)^{42}<2^{-36}$.

\begin{center}
\begin{tabular}{lrrr}\hline
Coupling & Strict comparison & Character comparison & Outside modular domain\\\hline
$2/5$ & 916 & 685 & 8\\
$23/25$ & 3916 & 1733 & 9\\\hline
\end{tabular}
\end{center}
The same integer verifier reads \emph{six\_flux\_certificate.json} and
checks these two covers. The period tripling of a two-flux square attains
the common lower bound. Every equality pair has one of the certified
physical characters, hence the stated half-diagonal square structure.
Its common period lattice has index three in the square kernel $H$ of
Theorem~\ref{B:ff:four}. In a square basis of $H$, the four index-three
sublattices are the kernels of the four lines of nonzero linear forms
modulo three. The two coordinate forms give a rectangle of aspect three.
The two diagonal forms give, up to symmetry, the basis $(1,1),(-1,2)$,
whose complex modulus is $(1+3i)/2$. This proves the classification.
\end{proof}

\section{Free cell shapes for the full two-band energy at fixed flux}
\label{B:sec:freeflux}
In the full Gibbs functional the field adjusts and the area can change. A
thin sequence of cells presents a compactness issue even at fixed flux. We
exclude it directly in physical variables. Write $e^{[N]}_{\rm pair}(h)$ for
the infimum of the area mean of \eqref{B:bands:model} over all common cells of
flux $2\pi N$, their holonomies, both order parameters and the connection.
The hypotheses in this section are $a>0$, $0\le c\le a$ and $\eta=0$.

\begin{AbrLem}[Vanishing mass on collapsing cells]\label{B:ff:thin}
Let $h=1-\delta\uparrow1$. On a sequence of magnetic tori suppose the
cell-mean energy of \eqref{B:bands:model} is at most $C\delta^2$ and the
shortest physical period tends to zero. Then
\[
 \delta^{-1}\langle |\psi_1|^2+|\psi_2|^2\rangle\longrightarrow0,
 \qquad \liminf \delta^{-2}\langle\mathcal G_{\rm pair}\rangle\ge0 ,
\]
where $\langle\mathcal G_{\rm pair}\rangle$ denotes the Gibbs energy density.
\end{AbrLem}
\begin{proof}
Set $u_j=\psi_j/\sqrt\delta$ and $f_j=|u_j|^2$. Young's inequality in
\eqref{B:bands:squares} and $c\ge0$ give
\begin{equation}
 \big\langle f_j^2\big\rangle\le C',\quad
 \big\langle |P_A u_j|^2\big\rangle\le C'\delta,\quad
 \big\langle |B-1|^2\big\rangle\le C'\delta^2 . \label{B:ff:coerc}
\end{equation}
The periodic magnetic identity then bounds $\langle|D_A u_j|^2\rangle$
by $C'$, using Cauchy--Schwarz on $B f_j$. It follows that the mean of
$|\nabla f_j|$ is bounded. Rotate each lifted configuration so that a
shortest period is $\ell e_1$. Extend to the plane by magnetic periodicity
and sample the centre uniformly on the cell. The translated intensities
form a stationary probability law. On every fixed disk their expected
$W^{1,1}$ norms are bounded. Compactness in $L^1$ on smaller disks,
Markov's inequality and a diagonal argument give local weak convergence
of these laws along subsequences in $L^1_{\rm loc}$. The limiting law is
stationary. For any real $s$, choose $m\in\mathbb Z$ with
$|s-m\ell|\le\ell/2$. Periodicity and the gradient bound give for a fixed
disk $D$
\[
 \mathbb E\int_D |f_j(y+se_1)-f_j(y)|\,dy\le C'|D|\ell/2.
\]
The limiting law is therefore supported on samples invariant along the
first coordinate, first for rational shifts, then for all shifts.

Every limiting intensity is locally the modulus squared of a unit-field
LLL section. Here are the compactness details. On a disk containing a
fixed test disk solve $\Delta w=B-1$ with zero Dirichlet data. After a
local gauge change the potential is $A^1+\nabla^\perp w$ with
$A^1(y)=Jy/2$. The $H^1$ norm of $\nabla w$ is bounded by the local
$L^2$ norm of $B-1$ times a disk constant, so it tends to zero in
probability by \eqref{B:ff:coerc}. Local $L^4$ norms of $u_j$ and $L^2$
norms of $D_Au_j$ are tight, by integrating over the centre. In this
gauge the product $(\nabla^\perp w)u_j$ tends to zero in local $L^2$ in
probability. Thus $P_{A^1}u_j$ tends to zero there and the gauged sections
have tight local $H^1$ bounds. Rellich compactness gives the asserted
representation. More explicitly, on events with fixed local norm bounds,
any sequence with residual tending to zero has an $L^4$ convergent
subsequence on the smaller disk and its limit is annihilated by $P_{A^1}$.
The probability of the omitted events can be made arbitrarily small.
This argument on countably many nested disks suffices for a plane sample.
Local LLL lifts of an identical nonzero modulus differ by a constant phase
on overlaps, by the holomorphic representation, so the lifts can be joined.

A nonzero limiting lift has no zeros. A zero of its one-coordinate
intensity would force a full line of zeros of the entire factor. Write
the lift as $e^{-|z|^2/4}F(z)$. Away from zeros
$\Delta\log |u|^2=-2$. Thus each nonzero limiting intensity has the form
$C_0e^{-(y_2-y_0)^2}$ for some $C_0>0$ and $y_0\in\mathbb R$. Its mean
on growing squares tends to zero sample by sample. The expected means of
the squared intensities are bounded on every square by the same $C'$ by
lower semicontinuity of \eqref{B:ff:coerc}. Jensen's inequality makes the
square means uniformly integrable. Stationarity then forces the expected
intensity on a unit square to be zero. Prior to the limit the unit-square
means are uniformly integrable by the same bound. Hence the rescaled
cell masses tend to zero along every subsequence. Dropping the nonnegative
terms from \eqref{B:bands:squares} gives the energy statement.
\end{proof}

\begin{AbrThm}[Free-shape reduction near the upper critical field]
\label{B:ff:gibbs}
For each fixed positive integer $N$,
\begin{equation}
 \lim_{\delta\downarrow0}\frac{e^{[N]}_{\rm pair}(1-\delta)}{\delta^2}
       =-\frac1{aD_N(\alpha)} . \label{B:ff:gllimit}
\end{equation}
Sequences with energy excess $o(\delta^2)$ have precompact cell shapes
modulo changes of basis and rotations. After gauge, flux-area rescaling
and subsequence extraction, $\psi_j/\sqrt\delta$ converge strongly in
$L^4$ to a minimizing LLL pair with its optimizing amplitude.
For $2/5\le\alpha\le23/25$, fluxes two, four and six therefore select the
interlaced square to leading order, whereas flux three selects the
interlaced triangle and has strictly higher leading Gibbs energy.
\end{AbrThm}
\begin{proof}
For any fixed normalized LLL trial of total mean intensity two take
$\psi_j=\sqrt{\delta t}\,u_j$ on the homothetically rescaled cell with
mean field $B_0=h-2s\delta t$. As in Theorem~\ref{B:t:unlock}, add a
coexact periodic one-form with curl $-s(\rho_1+\rho_2-2\delta t)$.
The Maxwell square vanishes. The new $P_A$ terms cost $O(\delta^3)$ for
this fixed trial and $t$. The rescaled leading energy is
$-2t+aQ_\alpha t^2$. Optimize first $t$, then the fixed comparison pair.
This gives the asserted upper bound. It is strictly negative, since a
smooth nonzero section exists on any fixed cell. Also $D_N\ge1$ by the
mean intensity constraint, $\alpha\ge0$ and Jensen's inequality.

Take a sequence realizing a lower limit of the rescaled infimum, with
$o(\delta^2)$ excess. Estimate \eqref{B:ff:coerc} gives area tending to
$2\pi N$ by flux quantization. Lemma~\ref{B:ff:thin} and the negative
upper bound exclude every subsequence with a collapsing shortest period.
Reduction of the lattice basis now gives a compact family of shapes for
this fixed $N$. We can pass to a limiting basis and identify the cells
linearly with its torus. The pulled-back metrics converge smoothly.
In Coulomb gauge split the connection into a constant-curvature connection
with the same mean and holonomies, plus a coexact perturbation. The latter
has $H^1$ norm $O(\delta)$ by \eqref{B:ff:coerc} and the uniform Poisson
estimate on this compact family. Choose the flat holonomies in a compact
fundamental torus modulo gauge. The rescaled fields are bounded in $L^4$;
removing the coexact perturbation changes their annihilation derivatives
by $O(\delta)$ in $L^2$. These derivatives are thus $O(\sqrt\delta)$ in
the corresponding constant-curvature metrics. Ellipticity on the
identified compact tori gives uniform $H^1$ bounds and strong subsequential
$L^4$ convergence. The limit is in the LLL of the limiting cell. The final
rescaling to unit-flux-area coordinates preserves all cell means used in
the quartic and quadratic terms. Dropping the nonnegative squares gives
the lower bound by the amplitude-optimized LLL problem. Equality of the
limits forces every cluster point to attain that problem. For $N=2,3,4,6$
apply Theorems~\ref{B:t:twoflux}, \ref{B:ff:three}, \ref{B:ff:four}, \ref{B:ff:six}
and Corollary~\ref{B:ff:gap}.
\end{proof}

For the example $\kappa=2$, $g=1$, $g_{12}=9/16$, one has $a=7/8$ and
$\alpha=1/2$. The coefficients of $(1-h)^2$ are approximately $-0.715335$
for $N=2,4,6$, $-0.705563$ for $N=3$, and $-0.657044$ for $N=1$. Theorem~\ref{B:ff:gibbs} takes the
field limit for each fixed $N$. The next section identifies the five-flux phase.
Section~\ref{B:sec:thermopair} proves the uniform leading reduction and
relates the unrestricted bulk coefficient to the finite-cell problems.

\section{Five flux quanta and the displaced rhombus}\label{B:sec:five}
We keep the symmetric two-band model, $\eta=0$ and $\alpha=c/a$.
In the unit-flux-area convention define, for $y>0$,
\begin{equation}
 H_\alpha(x,y)=\sum_{\substack{k,l\in\mathbb Z\\ l\equiv3k\ (5)}}
 \big(1+\alpha\cos(4\pi k/5)\big)
 \exp\left[-\frac\pi5\left(yk^2+\frac{(l-kx)^2}{y}\right)\right].
 \label{B:five:theta}
\end{equation}
The variables $x,y$ here describe the common five-flux cell. Its shape can
differ from that of each component's primitive cell.

\begin{AbrThm}[Five-flux global minimum]\label{B:five:main}
For $2/5\le\alpha\le3/4$, the equation
$\partial_y H_\alpha(1/2,y)=0$ has a unique root $y_\alpha$ in
$[13/8,21/8]$, and
\[
 D_5(\alpha)=H_\alpha(1/2,y_\alpha).
\]
Every attaining pair consists of equal-population congruent one-flux
rhombic patterns. If $e_+,e_-$ are the primitive vectors specified below,
the relative displacement is $\pm 2(e_++e_-)/5$ modulo a primitive period.
The common cell shape is the modular class of $1/2+iy_\alpha$.
The primitive interior angle $2\arctan(2y_\alpha/5)$ increases strictly
with $\alpha$. The patterns are classified up to the usual rigid symmetries,
gauge, component phases and interchange. At $\alpha=1/2$,
\[
 1.996153805<y_{1/2}<1.996153814,\qquad
 1.611493536<D_5(1/2)<1.611493540 .
\]
\end{AbrThm}

\begin{proof}
Use the real even arrays $X,Y$ of \eqref{B:ff:weyl} and the constraints
\eqref{B:ff:poly} with $N=5$. There are thirteen representatives modulo
sign, including zero; their orbit lengths are $m_p$. For the generator
$s=(1,3)$ write $K=\langle s\rangle\subset (\mathbb Z/5)^2$.
Let $\chi_j(k)=\cos(2\pi jk/5)$. Two eigenlines of $U_s$ with eigenvalue
ratio $e^{\pm4\pi i/5}$ give the point
\[
 X^*=\mathbf1_K,\qquad Y^*_{ks}=\chi_2(k),\qquad Y^*_{p}=0\quad(p\notin K).
\]
The energy of this physical trial $v=(X^*,Y^*)$ is \eqref{B:five:theta}, by
\eqref{B:ff:weyl}. The five eigenvalues are simple because a second
translation cycles them. In a phase convention in which the eigenvalues
are fifth roots, let $p_i(t)$ be the squared length of the projection of
$u_i$ onto eigenline $t$. Fold the nonnegative differences
$\sum_t p_1(t)p_2(t-h)$ into the pairs $h,-h$. Denote the resulting
three weights by $b_0,b_1,b_2$. Their sum is $Y_0$, and
\begin{equation}
 Y_{ks}=\sum_{j=0}^2 b_j\chi_j(k),\qquad
 20b_j=\nu_j\sum_{k=0}^4 4\chi_j(k)Y_{ks},
 \quad(\nu_0,\nu_1,\nu_2)=(1,2,2).\label{B:five:fold}
\end{equation}
This adds valid linear inequalities $b_0,b_1\ge0$ to our comparison.
The entries of $20F$ and of these rows are in $\mathbb Z[\sqrt5]$ since
$4\cos(2\pi j/5)$ takes the values $4,-1+\sqrt5,-1-\sqrt5,-1-\sqrt5,-1+\sqrt5$.

We compare over $0\le x\le1/2$, $x^2+y^2\ge1$, as in Theorem~\ref{B:ff:four}.
The zero residue gives $Q_\alpha\ge(1+\alpha)\sqrt{y/5}$ by Poisson summation.
This excludes $y\ge7$ by comparison with the trial heights in the table
below. On each remaining box, at both endpoints of a coupling interval, we
verify either $Q_\alpha>H_\alpha(1/2,h_0)$ for a fixed physical trial, or
$Q_\alpha\ge H_\alpha(x,y)$ with strictness except at $v$.
The same type of comparison is used at both endpoints of each box. Both
sides are affine in $\alpha$ for each fixed array and geometry. The
comparison therefore holds on the entire interval even as the optimal
height changes. The second comparison is used only for boxes wholly inside
$13/8\le y\le21/8$.

For the relative bound put $d=X_0-1\ge0$ and set
\[
 B_o=\sum_{p\notin K}m_pX_p,\qquad S=2d+B_o+b_0+b_1 .
\]
Here and below sums with $m_p$ run over sign representatives.
Purity gives $\sum_{p\in K}m_p(X_0-X_p)=B_o$. Formula~\eqref{B:five:fold}
gives $Y_{ks}-\chi_2(k)=-d\chi_2(k)+\sum_{j<2}b_j(\chi_j(k)-\chi_2(k))$.
Hence $\|(X,Y)-v\|_1\le10S$ on the representative coordinates. The
on-line difference in the integrand of the Fourier sum is
\[
 (X_{ks}-X_0)+(1-\alpha\chi_2(k))d
              +\alpha\sum_{j<2}(\chi_j(k)-\chi_2(k))b_j .
\]
Bound the first term using the upper weight, the second using the lower
weight, and the last terms according to the sign of the character difference.
Each off-line term $X_p+\alpha Y_p$ uses the lower weight. This is a
linear lower form on $(X,Y)-v$ that vanishes at the trial. We subtract
$2^{-18}S$ before applying the dual certificate. In an absolute comparison
we simply use all the lower weights.

\begin{center}
\begin{tabular}{lrrrr}\hline
Coupling & Trial height $h_0$ & Strict & Relative & Exterior\\\hline
$[2/5,1/2]$ & $15/8$ & 1065 & 137 & 8\\
$[1/2,13/20]$ & $17/8$ & 989 & 257 & 16\\
$[13/20,3/4]$ & $9/4$ & 1218 & 303 & 33\\\hline
\end{tabular}
\end{center}
The supplied file \emph{five\_flux\_certificate.json} specifies binary
covers of $[0,1/2]\times[3/4,7]$. For $\alpha=n/d_0$ the verifier scales
costs by $80d_0 2^{36}$. A dual multiplier is an integer; both entries of
each residual $A+B\sqrt5$ are computed exactly. Its absolute value is bounded
using the two consecutive dyadics of denominator $2^{70}$ bracketing
$\sqrt5$. The strict and relative tests are respectively the ones in
Section~\ref{B:sec:fourflux} with residual penalties $2\|r\|_1$ and
$10\|r\|_\infty$. In the relative case every used inequality is exactly
active at $v$ in the quadratic field. Fourier weights keep $|k|,|l|\le25$.
The Gaussian on this rectangle is bounded by $e^{-(k^2+l^2)/16}$ by the
trace and determinant bound. The omitted total is less than
$48(3/8)^{42}<2^{-36}$. These tests use the same outward Gaussian tables
and bisection rule as the even-flux proof. The rational comparisons with
$7(1+\alpha)/6$ verify the cusp cutoff.

The minimum is attained in the compact truncated modular region. Indeed
\eqref{B:ff:weyl} is continuous in the shape and the two spinors on their
compact mass sphere; common holonomies change only scalar phases in the
translation matrices, up to unitary equivalence. The covers force an
attaining array to be $v$ in the stated height band. Any nearby marked
trial is admissible, including across a boundary of the reduced modular
region. A minimizing marked shape must be a critical point of
\eqref{B:five:theta}. Reflection $l\mapsto k-l$ preserves its residue
condition, so that $H_\alpha(1-x,y)=H_\alpha(x,y)$.

For precision about the scalar step, the independent interval verifier
\emph{check\_five\_shape.py} proves the following signs on the height band.
$H_{xx}>0$ for $0\le x\le1/2$ throughout the coupling interval. At
$x=1/2$, $H_y$ is negative at the bottom and positive at the top. At every
possible zero of $H_y$ there, $H_{yy}>0$ and $\partial_\alpha H_y<0$.
The first test uses 310 boxes in $(x,y)$ and both coupling endpoints.
The second uses 699 boxes in $(y,\alpha)$ and drops a box whenever the
interval for $H_y$ excludes zero. The exponential derivative tests follow
by writing $t=\pi[yk^2+(l-kx)^2/y]/5$ and using
$\partial_{ii}e^{-t}=(t_i^2-t_{ii})e^{-t}$. On the band, with
$u=k^2+l^2$, $t\ge u/6$ and the polynomial factors through second order
are bounded by $32u^2+8u+2$ including the weight. For $u\ge361$ their
product with $e^{-u/6}$ is at most $e^{-u/10}$. This follows at $361$
and by logarithmic differentiation thereafter. The omitted Gaussian tail
outside $|k|,|l|\le18$ and the bounded modes with $t\ge60$ together
contribute less than $2^{-35}$ to each constant or coupling coefficient.
All retained products are rounded outward. These signs force $x=1/2$,
a unique root in the band, and $y'_\alpha=-\partial_\alpha H_y/H_{yy}>0$.
Bisection with signed bracket endpoints gives the stated enclosures.

Finally $X_{s}=1$ at equality and $X_0=Y_0=1$, so each unit spinor is
an eigenvector of $U_s$. Its relative eigenvalue is forced by $Y_s$.
Put $L=\sqrt{5/y_\alpha}$ and $e_\pm=(L/2,\pm L y_\alpha/5)$.
The reciprocal vectors in \eqref{B:five:theta} have integer products with
both vectors, which span a unit-area lattice. Their relative Fourier
character $e^{\pm4\pi i k/5}$ is exactly the indicated displacement.
This proves the equality statements.
\end{proof}

\begin{AbrCor}[Ordering of the first six sectors]\label{B:five:order}
For $2/5\le\alpha\le23/25$ one has
\begin{equation}
 D_2=D_4=D_6<D_5<D_3<D_1,\qquad
 D_5-D_2>0.00918,\quad D_3-D_5>0.00380 .\label{B:five:ordval}
\end{equation}
Consequently these strict inequalities carry over in the same order to the
leading Gibbs coefficients $-1/(aD_N)$ with free cell shape. At
$\kappa=2$, $g=1$, $g_{12}=9/16$, the five-flux coefficient is approximately
$-0.7091913$ and the primitive rhombic angle is approximately $77.2120$ degrees.
\end{AbrCor}
\begin{proof}
At $2/5$, the scalar enclosure gives $D_5-D_2>0.00918062$. At $23/25$,
146 strict boxes and nine exterior boxes certify $D_5>D_2+0.015$,
with the same cusp estimate. The infimum of affine costs is concave in
$\alpha$, whereas $D_2$ is affine here. This proves the first gap. For the
second, the same physical trial $H_\alpha(1/2,2)$ lies below the affine
$D_3$ at the two endpoints by more than $0.00380573$ and $0.02710937$,
respectively. Interpolation proves the claim. The remaining comparisons
are Theorems~\ref{B:ff:three}, \ref{B:ff:four}, \ref{B:ff:six} and
Corollary~\ref{B:ff:gap}. Theorem~\ref{B:ff:gibbs} gives the Gibbs statement.
\end{proof}

\begin{figure}[htbp]
\centering\includegraphics[width=.88\linewidth]{figures/five_flux_rhombus.pdf}
\caption{Left, the two sets of vortex zeros in a common cell with five flux
quanta at $\alpha=1/2$. The arrow gives the relative displacement and the
dotted lines outline a primitive rhombus. The open circle is a periodic
copy just outside the cell. Right, the five- and three-flux
costs above the interlaced square, on the proved interval.
The curves illustrate the theta sums. The inequalities use Theorem~\ref{B:five:main} and
Corollary~\ref{B:five:extension}.}\label{B:fig:five}
\end{figure}

\paragraph{A nonphysical point of the linear comparison.}
At $\alpha=23/25$, the basic linear constraints admit an array of energy
between $1.96764$ and $1.96766$ at $\tau=3/10+i$. Here is an exact
obstruction to its realization by a pair of spinors. In the computational
basis write $U_{k,l}e_j=\zeta^{l(j+3k)}e_{j+k}$, $\zeta=e^{2\pi i/5}$,
with indices modulo five. On the tensor square pass from coordinates
$(j,m)$ to $((j+m)/2,(j-m)/2)$ modulo five. The action of
$U_{k,l}\otimes U_{k,l}^*$ on the second coordinate is $U_{k,2l}$ and
its action on the first is the identity. Symmetrizing the tensor products
of the two rank-one densities and tracing out the first coordinate yields
a positive matrix. By translation orthogonality and the reality and
evenness of $Y$ this matrix is
\[
 R_Y=5^{-1}\sum_{p=(k,l)}Y_p U_{k,2l} .
\]
In the order $(0,0),(0,1),(0,2),(1,0),(1,1),(1,2),(1,3),(1,4),
(2,0),(2,1),(2,2),(2,3),(2,4)$, set $r=\sqrt5$ and take
\begin{align*}
16X={}&(16,0,-10+8r,0,0,0,6-2r,-5+3r,15-5r,20-6r,3-r,-3+5r,6-2r),\\
Y_p={}&\sigma_pX_p,\qquad
\sigma=(1,0,-1,0,0,0,1,-1,-1,-1,1,1,1).
\end{align*}
All rows of \eqref{B:ff:poly} and the marked line inequalities hold by
quadratic-field arithmetic. In the basis $e_1-e_4,e_2-e_3$ the determinant
of the matrix of the form $80R_Y$ is $-7200+3040\sqrt5<0$. The independent
script \emph{check\_five\_obstruction.py} verifies this by reducing powers
of $\zeta$ modulo its cyclotomic polynomial. This example supplies a
concrete positivity test for further study above $\alpha=3/4$. The extra positivity
is used in the following extension. The ordering in
Corollary~\ref{B:five:order} holds up to $23/25$.

\begin{AbrCor}[Extension of the five-flux rhombic phase]\label{B:five:extension}
The minimum formula and classification in Theorem~\ref{B:five:main}, and
strict increase of the primitive rhombic angle, hold throughout
$2/5\le\alpha\le83/100$. For $3/4\le\alpha\le83/100$ the minimizing
height is the unique root of $\partial_y H_\alpha(1/2,y)=0$ in
$[2,21/8]$. At the upper endpoint its enclosure is
$[2.3361995378,2.3361995426]$ and that of $D_5$ is
$[1.8978789625,1.8978789647]$.
\end{AbrCor}
\begin{proof}
Append nine linear inequalities $v^*R_Yv\ge0$ to the comparison
polytope. Their vectors have entries $v_j=a_j+b_j\zeta$ with integer
$a_j,b_j$. Write $(v_{j,0},v_{j,1})=(a_j,b_j)$. For a sign representative
$(k,l)$, its coefficient in $20v^*R_Yv$ is
\[
 m_{k,l}\sum_{j=0}^4\sum_{c,d=0}^1 v_{j,c}v_{j+k,d}\,
             4\cos\!\left(2\pi[2l(j+3k)+c-d]/5\right).
\]
All indices $j$ are modulo five. This constructs exact linear rows in
$\mathbb Z[\sqrt5]$ from the test vectors. The zero residue is included.
With these rows, the dual certificates on $[3/4,83/100]$ use the fixed
trial $H_\alpha(1/2,149/64)$ at both endpoints, the same cusp and
relative slack as in Theorem~\ref{B:five:main}, and 2933 strict, 430 relative
and 62 exterior boxes. For relative boxes, an inequality with nonzero
dual weight must vanish at the marked trial.
On the lower band $13/8\le y\le2$, another 1668 scalar boxes bound
$H_\alpha(x,y)$ strictly above the fixed trial at both endpoints. Seven additional intervals give $H_y(1/2,y)<0$ on this lower band.
On the band $[2,21/8]$, 150 boxes give $H_{xx}>0$. A further 62 boxes give the
endpoint signs and positive $H_{yy}$ and negative $\partial_\alpha H_y$
at every possible critical height. The period and equality arguments
of Theorem~\ref{B:five:main} now apply on this band. The verifier
\emph{check\_five\_extension.py} reads the vectors and the exact dual
multipliers from the supplied certificate, then checks the scalar signs.
The five-flux shape remains undetermined on $(83/100,23/25]$.
\end{proof}

\section{The two-band thermodynamic coefficient}\label{B:sec:thermopair}

Let $a=g-s>0$, $s=(2\kappa^2)^{-1}$, $0\le\alpha=(g_{12}-s)/a\le1$,
and $\eta=0$. Write $q_\alpha(f_1,f_2)=(f_1^2+f_2^2)/2+\alpha f_1f_2$
for intensities $f_i$. We distinguish the cost $D_{\rm sq}=b_\square+
\alpha J_\square$ of the primitive displaced-square pair from
$D_N^{\rm box}$, the minimum quartic coefficient on a \emph{square common
cell} of flux $N$. The latter optimizes its two sections and common
holonomies. Set $D_* = \inf_{N\ge1} D_N$. All three coefficients are
in the normalization of Section~\ref{B:sec:threeflux}.

\begin{AbrThm}[Periodization at prescribed flux]\label{B:pair:period}
Let $D_{\rm st}$ be the infimum of $\AbrE q_\alpha(f_1(0),f_2(0))$ over
translation-invariant laws of joint intensities of whole-plane LLL pairs at
induction $2\pi$, with $\AbrE(f_1+f_2)(0)=2$ and finite fourth moments of
the fields. Then the infimum is attained and
\begin{equation}
 D_{\rm st}=D_* =\lim_{N\to\infty} D_N
                  =\lim_{N\to\infty}D_N^{\rm box},\qquad
 0\le D_N\! -D_*\le D_N^{\rm box}-D_*\le C N^{-1/2}
 \label{B:pair:seq}
\end{equation}
for large $N$. For every odd $N$ one also has the trial estimate
\begin{equation}
 D_N\le D_{\rm sq}+\frac{\alpha\pi^2}{2N^2}
             \sum_{k,l\in\mathbb Z}(k+l)^2e^{-\pi(k^2+l^2)} .
 \label{B:pair:odd}
\end{equation}
At even $N$ the half-diagonal square trial itself is admissible.
\end{AbrThm}

\begin{proof}
A uniform random translation of the two intensities of any periodic pair
is admissible, so $D_{\rm st}\le D_*$. Conversely, let a stationary law
have mass two and fourth moment $M=\AbrE(f_1^2+f_2^2)(0)$. Work on $Q_L$,
$L=\sqrt N$, with the constant-curvature connection and any fixed common
holonomies. Select plane LLL lifts $U_i$ of the intensities. For instance,
in symmetric gauge fix the phase of the first nonzero Taylor coefficient
of the entire factor at the origin. This gives a measurable choice:
the Taylor coefficients of its squared modulus recover the rank-one
matrix of the coefficients, and the first nonzero diagonal entry fixes
the choice. The identically zero lift is unique. Choose a cutoff $\chi$
equal to zero within distance one of the boundary and to one past
distance two, with uniformly bounded first derivatives. Extend $\chi U_i$
by the common magnetic periods and set
\[
 V_i=\chi U_i-KP(\chi U_i)
\]
on that torus with the periodized right inverse in \eqref{B:curved:kernel}.
For $d(x)=\Abrdist(x,\partial Q_L)$, Minkowski's integral inequality gives
\[
 \|V_i(x)-U_i(x)\|_{L^4(\mathbb P)}
       \le C M^{1/4}e^{-c d(x)}\qquad (x\in Q_L).
\]
Indeed $P(\chi U_i)$ is supported in the repeated boundary collars
and its pointwise fourth norm is bounded by $CM^{1/4}$. Every contributing
kernel displacement has length at least $(d(x)-2)_+$; the absolute plane
kernel has an integrable exponential moment. The cutoff error satisfies
the same estimate. H\"older's inequality for the quadratic and quartic
products, including $f_1f_2$, now gives
\[
 \left|\AbrE\Abrav{|V_1|^2+|V_2|^2}-2\right|\le C\sqrt{M}/L,\qquad
 \left|\AbrE Q_\alpha(V)-\AbrE q_\alpha(f_1,f_2)(0)\right|\le CM/L.
\]
For each sample the square problem bounds $Q_\alpha(V)$ from below by
$D_N^{\rm box}\Abrav{|V_1|^2+|V_2|^2}^{,2}/4$. Taking expectations and
using Jensen gives the claimed upper estimate for $D_N^{\rm box}$ against
any near-optimal stationary law. Indeed $M\le2\AbrE q_\alpha$ and a fixed
periodic trial bounds $D_{\rm st}$ from above. Thus the constants remain
bounded along a minimizing sequence. Together with
$D_{\rm st}\le D_*\le D_N\le D_N^{\rm box}$ this proves \eqref{B:pair:seq}.

For attainment, translate a normalized minimizing sequence of periodic
intensities randomly. On each fixed disk the expected integrals of the
fourth powers are uniformly bounded. On bounded local fourth-norm sets,
the entire factors in symmetric gauge are precompact on smaller disks
by the holomorphic interior estimates. Markov's inequality and a diagonal
extraction give a stationary limit of the intensities, locally uniformly
in law. The mass at a point is uniformly integrable by its bounded second
moment. The quartic expectation is lower semicontinuous, and local
holomorphic lifts on nested disks agree up to constant phases and hence
give plane lifts. This proves attainment.

For odd $N$, displace one normalized primitive square by
$\xi=((N-1)/(2N),(N-1)/(2N))$. The character
$\lambda\mapsto\exp(2\pi i\det(\xi,\lambda))$ of the primitive square
periods has order $N$ since $(N-1)/2$ is coprime to $N$. Its kernel is an
index-$N$ common cell with identical holonomies for both sections.
In the Fourier series for $J(\xi)-J_\square$ each Gaussian coefficient
is multiplied by $(-1)^{k+l}(\cos(\pi(k+l)/N)-1)$. Bounding its modulus
by $\pi^2(k+l)^2/(2N^2)$ proves \eqref{B:pair:odd}. At even flux use a
sublattice of index $N/2$ of the common two-flux lattice.
\end{proof}

\begin{AbrCor}[Two-component rank bound]\label{B:pair:rank}
The endpoint satisfies $D_*(1)>2.00003042$. Throughout the repulsive interval,
\[
 D_*(\alpha)\ge(1-\alpha)b_\triangle+\alpha D_*(1)
 \quad (0\le\alpha\le1).
\]
In particular $1.5798128434<D_*(1/2)<1.5976540199$. Section~\ref{B:sec:coupledsquare} gives a sharper comparison with the square.
\end{AbrCor}
\begin{proof}
At $\alpha=1$ the cost is $2+v/2$, where $v$ is the variance of the
total intensity $S=f_1+f_2$ at a stationary point. To see the rank
obstruction, equality $v=0$ would force $S=2$ almost surely on every
rational point and hence on the whole plane. The two entire factors
would then satisfy $|F_1(z)|^2+|F_2(z)|^2=2e^{\pi |z|^2}$. The first
three vectors of Taylor coefficients would be mutually orthogonal and
nonzero in $\mathbb C^2$.

We quantify this argument using angular averages at finitely many radii.
Write $(F_1,F_2)(z)=\sum_{n\ge0} a_n(\sqrt\pi z)^n/\sqrt{n!}$,
where $a_n\in\mathbb C^2$. Integrating the squared norm on circles,
then taking expectations, gives
$\sum\AbrE\|a_n\|^2t^n/n!=2e^t$ for $t=\pi |z|^2$, so
$\AbrE\|a_n\|^2=2$. Let
$h_{n,d}=\sum_i a_{n+d,i}\overline{a_{n,i}}-2\mathbf1_{d=0}$.
Cauchy--Schwarz gives $\AbrE|h_{n,d}|\le M_d$, with $M_0=4$ and
$M_d=2$ for $d>0$. For $d=0,1,2$ take the $d$th angular Fourier
coefficient of $e^t(S-2)$ and divide by $t^{d/2}$. The result is
\[
 L_d(t)=\sum_{n\ge0}\frac{h_{n,d}t^n}{\sqrt{n!(n+d)!}},\qquad
 \AbrE |L_d(t)|\le t^{-d/2} e^t\sqrt v.
\]
For $d=0,t=0$ use $t^0=1$. Absolute summability in expectation follows
from the moment bounds. In particular $\AbrE|h_{0,0}|\le\sqrt v$.

For any real weights $w_t$ on finitely many radii, write
$A=\sum_t |w_t|e^t t^{-d/2}$ and
\[
 B=\sum_{n\ge0}\left|
       \frac{\sum_t w_t t^n}{\sqrt{n!(n+d)!}}-\mathbf1_{n=j}\right|.
\]
Then $\AbrE|h_{j,d}|\le A\sqrt v+M_d B$. The following outward bounds
use $\sqrt v\le39/5000$. The verifier \emph{check\_pair\_rank\_gap.py}
gives all five rows of rational weights at nodes $t=m/16\le6$.
\[
\begin{array}{c|rrrrr}
 (d,j)&(0,1)&(0,2)&(1,0)&(1,1)&(2,0)\\ \hline
 10^6(A\cdot39/5000+M_d B)\ \text{at most}
       &181613&1152781&50857&435602&150323
\end{array}
\]
The entries use $n\le47$. For the remainder, each weight costs at most
$|w_t|t^{48}/(48!(1-t/49))$ in $B$; the same series bound encloses $e^t$.
Integer square roots enclose the factors $\sqrt{n!(n+d)!}$. The
$3\times3$ Gram matrix of $a_0,a_1,a_2$ has a kernel vector. In its
coordinate of largest modulus the corresponding row sum of absolute
values of the entries of $G-2I$ is at least two. The sum of the six
absolute values on and above its diagonal dominates every such row sum.
Yet its expectation, including $h_{0,0}$, is at most $61843/31250<2$.
Thus $v>(39/5000)^2$, also for the attaining law of
Theorem~\ref{B:pair:period}. This gives the asserted gap.

At $\alpha=0$ the scalar inequality of Lemma~\ref{B:l:finitemoment} applied
twice gives $D_*(0)=b_\triangle$, attained by two normalized triangles.
Use $q_\alpha=(1-\alpha)q_0+\alpha q_1$ and take the infimum.
For the numerical upper endpoint at $\alpha=1/2$ use the interlaced square
trial $D_2$. Both endpoints use outward Gaussian sums as in
Theorem~\ref{B:five:main}.
\end{proof}

\begin{AbrThm}[Uniform leading Gibbs energy]\label{B:pair:bulk}
Let $e_{\rm pair,bulk}(h)$ be the thermodynamic limit of the infimum per
area of \eqref{B:bands:model} on free squares. Under the assumptions of this
section,
\begin{align}
 \lim_{\delta\downarrow0}\sup_{N\ge1}
 \left|\frac{e^{[N]}_{\rm pair}(1-\delta)}{\delta^2}
              +\frac{1}{aD_N(\alpha)}\right|&=0,\label{B:pair:uniform}\\
 \lim_{\delta\downarrow0}\frac{e_{\rm pair,bulk}(1-\delta)}{\delta^2}
             &=-\frac{1}{aD_*(\alpha)} .\label{B:pair:gibbsbulk}
\end{align}
Along any $N\to\infty$, $\delta\downarrow0$ the same coefficient holds
for magnetic tori with either free shape or square shape and adjustable area.
\end{AbrThm}

\begin{proof}
We first prove a lower bound valid along every periodic sequence.
Take approximate minimizers with error $o(\delta^2)$ per area. The normal
trial has zero energy. The bounds \eqref{B:ff:coerc} are independent of
the geometry and flux. Extend the configurations magnetically to the
plane and sample their centre uniformly on the cell. The compactness and
disk gauge argument in Lemma~\ref{B:ff:thin}, before imposing any invariance
along a short period, gives a stationary limiting law of intensities.
In detail, the expected local $W^{1,1}$ norms of $f_i=|\psi_i|^2/\delta$
are bounded by the mean kinetic bound and Cauchy--Schwarz. In a disk
gauge $A=Jy/2+\nabla^\perp w$, $\nabla w\to0$ locally in $H^1$ in
probability. The rescaled sections have tight local $H^1$ norms and
$P_{Jy/2}(\psi_i/\sqrt\delta)\to0$ in local $L^2$ in probability.
The resulting limits on nested disks are joint intensities of LLL
sections at physical field one. A dilation to unit flux area preserves
their expected density and quartic moments. The averaged mass passes
to the limit by uniform integrability, using the local fourth moment
bound. The nonnegative quartic average is lower semicontinuous in local
$L^1$ of intensities, by subsequence convergence almost everywhere and
Fatou on a fixed square. Write $m$ for the limiting expected total mass.
By amplitude scaling in Theorem~\ref{B:pair:period}, its expected quartic
is at least $D_*m^2/4$, also when $m=0$. Dropping the two nonnegative
squares in \eqref{B:bands:squares} gives
\begin{equation}
 \liminf \delta^{-2}e^{[N]}_{\rm pair}(1-\delta)
        \ge -m+aD_*m^2/4\ge-1/(aD_*).
 \label{B:pair:lower}
\end{equation}

For the upper bound at every prescribed large flux, fix a smooth
normalized periodic LLL pair $U$ of cost $d_0=Q_\alpha(U)$. Its
moduli are bounded. On a square of side $L=\sqrt N$, the construction
of Theorem~\ref{B:pair:period} gives a deterministic pair $V$ with
$|V_i-U_i|\le C_Ue^{-c d(x)}$. The square average of any of the
original periodic quadratic or quartic densities differs from its
period mean by $O_U(L^{-1})$: a smooth mean-zero periodic function is
the divergence of a bounded periodic vector field, so integration by
parts suffices. Multiply $V$ by a common factor $1+O_U(L^{-1})$ to
restore mass two, and call the result $\widehat U$. Its supremum stays
bounded and $Q_\alpha(\widehat U)=d_0+O_U(L^{-1})$.

It is important that the magnetic correction can also be bounded
independently of $L$. Write $r=\sum_i |\widehat U_i|^2$. On the square
torus, with zero-mean inverse Laplacian, one has
\begin{equation}
 L^{-1}\|\nabla\Delta^{-1}(r-2)\|_{2}\le C_U .\label{B:pair:hminus}
\end{equation}
Indeed let $f$ be a periodic mean-zero test function. At every vertical
or horizontal line the trace estimate and Poincar\'e inequality give
\[
 \|f\|_{L^2({\rm line})}^2\le
 C(L^{-1}\|f\|_2^2+L\|\nabla f\|_2^2)\le CL\|\nabla f\|_2^2.
\]
This follows by integrating the one-dimensional trace bound on each
parallel segment in the perpendicular direction. Integrating by parts
against the original periodic divergence
$\sum_i |U_i|^2-2=\operatorname{div}G$ costs at most $C_U L\|\nabla f\|_2$,
including the square boundary, since $G$ is bounded. The density
correction before normalization is $O_U(e^{-c d(x)})$. The same
line estimate bounds its integral against $|f|$ by $C_U L\|\nabla f\|_2$,
by integration over parallel lines. Normalization changes only a bounded
factor and a constant against this test. Duality gives \eqref{B:pair:hminus}.

Now take $t=1/(ad_0)$ and rescale the square to mean field
$B_0=h-2s\delta t$. Use the sections $\sqrt{\delta t}\,\widehat U_i$
and add a coexact one-form of curl $-s\delta t(r-2)$ in the physical
coordinates. The dilation factor $\sqrt{2\pi/B_0}$ remains bounded.
By \eqref{B:pair:hminus} the root-mean-square norm of this one-form is
$O_U(\delta)$ uniformly in $N$. The Maxwell square vanishes exactly.
The $P_A$ terms therefore cost at most $C_U\delta^3$ per area, using the
uniform supremum bound on $\widehat U$. The square trial yields
\[
 \delta^{-2}e^{[N],{\rm box}}_{\rm pair}(1-\delta)
     \le -1/(ad_0)+C_U( N^{-1/2}+\delta).
\]
Take first a joint large-flux, small-$\delta$ limit and then $d_0\downarrow
D_*$. Together with \eqref{B:pair:lower} and the inclusion of square trials
this proves both joint limits. If \eqref{B:pair:uniform} failed, a violating
sequence would have a subsequence of constant $N$ or a subsequence
$N\to\infty$. Theorem~\ref{B:ff:gibbs} covers the former, and the joint
limit and \eqref{B:pair:seq} cover the latter.

Finally write $E_L(h)$ for the free-square infimum per area. The bare
density is bounded below by a constant and the normal trial has zero
cost. Tiling most of a large square by squares of any fixed side
length gives $\liminf_{R\to\infty}E_R(h)\ge E_L(h)$ by restriction.
Thus the thermodynamic limit exists and equals $\sup_L E_L(h)$.
Restricting any fixed periodic trial gives the required upper bound
in \eqref{B:pair:gibbsbulk}. For its lower bound, along any $\delta\downarrow0$
choose $L$ large enough that $L^{-1/2}=o(\delta^2)$ and
$|E_L(h)-e_{\rm pair,bulk}(h)|=o(\delta^2)$. Truncate both moduli
of an approximate minimizer at $g^{-1/2}$. The covariant kinetic terms
decrease, each scalar potential is increasing past that value, and
$g_{12}\ge0$. The bare energy bound implies
$\int_{Q_L}\sum |D_A\psi_i|^2\le C L^2$. Cut both fields to zero in a
boundary strip of fixed width, leaving $A$ in place. The cross term
costs at most $C L^{3/2}$ by Cauchy--Schwarz and the bounded moduli.
The other increases are $O(L)$. The cost per area is $o(\delta^2)$.
For the cut fields the integrated magnetic identity has no boundary
current. Equations~\eqref{B:bands:squares} and \eqref{B:ff:coerc} apply.
Sample centres in the square with a boundary strip of width $\sqrt L$
removed. The translated local laws are asymptotically stationary, since
a fixed translation changes a vanishing proportion of centres. Dropping
this strip changes the mean rescaled mass by $o(1)$ by Cauchy--Schwarz;
the contribution of positive quartic terms may be dropped in the lower
bound. The same local compactness and mass optimization as in
\eqref{B:pair:lower} finish the proof.
\end{proof}

For the corresponding local three-dimensional two-band energy, a free
prism $D\times(0,T)$ in a uniform axial applied field has minimum
$T$ times the two-dimensional minimum on $D$. Indeed slice the two
kinetic energies and the common Maxwell energy as in
Theorem~\ref{B:3:product}; the additional terms are
$\sum_i|D_3\psi_i|^2+\kappa^2(B_1^2+B_2^2)$. Any planar pair extends
along the axis, and equality makes each term vanish. In axial gauge the
fields and horizontal connection are then independent of height.
Thus \eqref{B:pair:gibbsbulk} also gives the coefficient for free cubes.
Identifying $D_*$ with a specific lattice value in the repulsive square
regime still requires a lower bound against every coupled LLL pair.

\section{Total density and the number of occupied LLL modes}\label{B:sec:ranktheta}

At $\alpha=1$, exchange of the two components by any constant unitary
matrix preserves the energy. The cost depends only on their total
density. This permits an exact evaluation of the thermodynamic endpoint
in Corollary~\ref{B:pair:rank}. The same argument applies to any number
of components on a common magnetic torus.

Let $u_1,\ldots,u_r$ be LLL sections at induction $2\pi$ on a cell of
area $N$. Use the area-mean inner product. Let
$\sigma=\sum_j |u_j\rangle\langle u_j|$,
$S=\sum_j |u_j|^2$, and $m=\operatorname{tr}\sigma=\langle S\rangle>0$.
Write $b_t=\Theta(\sqrt t\,G_\triangle)$ for $t>0$, where $G_\triangle$
is a triangular lattice of covolume one. A quantitative measure of the
number of occupied modes is the effective rank
\[
 d=\frac{(\operatorname{tr}\sigma)^2}{\operatorname{tr}(\sigma^2)}
       \in [1,\min(r,N)] .
\]
\begin{AbrThm}[Sharp total-density bound]\label{B:rank:main}
Every such family satisfies $\langle S^2\rangle/m^2\ge b_d\ge b_r$.
The unrestricted infimum of this ratio over positive integer flux,
cell shapes and $r$ components equals $b_r$. It is attained at flux $r$
on a triangular common cell by any orthogonal basis of equal norm,
and on its repetitions. At flux $N=r$, these are all the equality
cases up to the choice of common holonomies and the geometric symmetries.
In the two-band normalization,
\begin{equation}
 \begin{gathered}D_*(1)=D_{2k}(1)=2b_2\quad(k\ge1),\\
 2.00847791859791998287978208<2b_2<2.00847791859791998287978210.\end{gathered}
 \label{B:rank:endpoint}
\end{equation}
The meaning of $D_{2k}(1)$ here includes optimization over all two-band
LLL competitors at flux $2k$.
\end{AbrThm}
\begin{proof}
Let $U_p$ be the finite magnetic translations in \eqref{B:ff:weyl}. Put
$T_p=|\operatorname{tr}(\sigma U_p)|^2$. Its finite symplectic Fourier
transform $FT$ in \eqref{B:ff:fourier} is nonnegative. Indeed the matrix
basis calculation there gives
$(FT)_p=\operatorname{tr}(\sigma U_p\sigma U_p^*)\ge0$.
The latter expression is even by cyclicity. In particular
$T_0=m^2$ and $(FT)_0=\operatorname{tr}(\sigma^2)=m^2/d$.
For a radial Schwartz function $f$, summing Poisson's formula on each
coset of $N\Lambda^*$ gives
\begin{equation}
 \sum_{q\in\Lambda^*} f(q)T_{[q]}
       =\sum_{q\in\Lambda^*}\widehat f(q)(FT)_{[q]}.
 \label{B:rank:poisson}
\end{equation}
Here $[q]$ denotes the reciprocal class modulo $N\Lambda^*$.
Indeed $N\Lambda^*$ has covolume $N$, and its dual is a quarter-turn
of $\Lambda^*$ since $\Lambda$ has area $N$. Pairing cosets gives the
factor $1/N$ and determinant character of $F$. Radiality removes the
quarter-turn. The same identity holds for every even real array in
place of $T$. Parseval on the physical density gives
$\langle S^2\rangle=\sum_q e^{-\pi|q|^2}T_{[q]}$.

Apply the sharp Gaussian minorant theorem \cite[Thm.~1.2]{B:atomic} at
parameter $d$. If $f_d$ minorizes $e^{-\pi d|x|^2}$ on the plane, set
$w(x)=f_d(x/\sqrt d)$. Then $w\le g$, $g(x)=e^{-\pi|x|^2}$, and
$\widehat w(y)=d\widehat f_d(\sqrt d\,y)\ge0$. Retain the origin in
the two nonnegative sums for $g-w$ and $\widehat w$, using
\eqref{B:rank:poisson}. This gives
\[
 \frac{\langle S^2\rangle}{m^2}
        \ge 1-w(0)+\frac{\widehat w(0)}{d}=b_d .
\]
The last equality is Poisson summation on $\sqrt d\,G_\triangle$,
using contact at each nonzero lattice point and vanishing of the
transform at its nonzero dual points. Every positive-radius summand
of $b_d$ is strictly decreasing in $d$.

At $N=r$, take an orthogonal basis of common squared norm $m/r$.
Then $\sigma=(m/r)I$, and the trace of every nonidentity $U_p$ vanishes.
The ratio is exactly $\Theta(r\Lambda^*)$, which equals $b_r$ for a triangular cell.
Repetition preserves both density means. Conversely equality at $N=r$
forces $d=r$, hence $\sigma=(m/r)I$ and the sections form a scaled
orthonormal basis. Montgomery's strict lattice theta theorem
\cite{B:montgomery} then forces a triangular cell. For two components
$Q_1=\langle S^2\rangle/2$ and $m=2$. The attaining two-flux example,
repetition, and Theorem~\ref{B:pair:period} establish \eqref{B:rank:endpoint}.
\end{proof}

In particular the unrestricted two-band Gibbs coefficient for $\alpha=1$
in Theorem~\ref{B:pair:bulk} is $-1/(2ab_2)$, in two dimensions and for
axial free cubes. The triangular common cell in \eqref{B:rank:endpoint}
describes the filled two-dimensional LLL subspace. A unitary change
of its basis can change the two individual vortex patterns. This
endpoint has a larger internal symmetry than the model at $\alpha=1/2$.

\section{A two-band square lower bound and its equality conditions}
\label{B:sec:coupledsquare}
The value for a square pair of half-diagonal displacement is
$D_{\rm sq}(\alpha)=b_\square+\alpha J_\square$ in the normalization
$\Abrav{\rho_1+\rho_2}=2$. The Bravais minimization involves a lattice and
a displacement \cite{B:muellerho,B:luowei}. Here the lower bound ranges over
arbitrary two-component LLL sections. Put
$\Delta(\alpha)=D_{\rm sq}(\alpha)-D_*(\alpha)\ge0$.

\begin{AbrThm}[Certified square comparison]\label{B:sphere:comparison}
For the unrestricted thermodynamic coefficient,
\begin{align}
 0\le\Delta(1/2)&<3.75\,10^{-22},\label{B:sphere:tight}\\
 0\le\Delta(\alpha)&<3.5\,10^{-18}  &&(1/2\le\alpha\le9/10),\nonumber\\
 0\le\Delta(\alpha)&<5.47\,10^{-5} &&(2/5\le\alpha\le23/25).\nonumber
\end{align}
The one-point lower bounds apply at every flux with arbitrary common
holonomies, populations and cell shape. In particular
\[
 1.59765401985313281918567841
       <D_*(1/2)<1.59765401985313281918605281 .
\]
For a pair of energy $Q_{1/2}\le D_{\rm sq}(1/2)$, the mixed Taylor
coefficients defined in \eqref{B:sphere:jets} satisfy
$M_2+M_3<3.75\,10^{-19}$. This holds for both periodic pairs and stationary
intensity laws with finite field fourth moments and normalized mean mass.
\end{AbrThm}

\paragraph{Nonnegative Taylor moments.}
Use $t=2\pi |q|^2$ and the ordinary Laguerre polynomials
$L_n(t)=\sum_{j=0}^n(-1)^j\binom nj t^j/j!$. At a centre $x$ write
$F_{i,x}$ for the local entire factors in centred symmetric gauge. Define
\begin{equation}
 M_n=\frac{n!}{(2\pi)^n}\,\mathbb E_x
        \big|[w^n]F_{1,x}(w)F_{2,x}(-w)\big|^2 .
 \label{B:sphere:jets}
\end{equation}
For a torus $\mathbb E_x$ is an area mean. Write $\sum$ for the reciprocal
lattice sum with residue arrays as in \eqref{B:ff:weyl}. Then
\begin{equation}
 M_n=\sum g L_n Y\ge0,\qquad
 \sum g L_n X=0\ (n\ \mathrm{odd}),\qquad \sum g L_n X\ge0\ (n\ \mathrm{even}).
 \label{B:sphere:positive}
\end{equation}
Indeed multiply $\mathbb E_x\rho_1(x+w)\rho_2(x-w)$ by $e^{2\pi |w|^2}$
and average on $|w|=s$. Parseval for the holomorphic product gives the
squared Taylor coefficients on the left. The coefficient of $s^{2n}$ in
$e^{2\pi s^2}J_0(4\pi|q|s)$ on the Fourier side is
$(2\pi)^n L_n(2\pi|q|^2)/n!$. All fixed derivatives are summable on the
torus by Gaussian decay. For a component paired with itself the product
is even. Averaging the two self identities gives the assertions for $X$.
Also
$\widehat{g L_n(2\pi|\cdot|^2)}=(-1)^n g L_n(2\pi|\cdot|^2)$.
This follows by transforming the Gaussian in
$\sum_{n\ge0} s^n L_n(t)=(1-s)^{-1}\exp[-st/(1-s)]$ and comparing at zero.

\begin{proof}[Proof of Theorem~\ref{B:sphere:comparison}]
Let $P_+,P_-,R$ be three real polynomials nonnegative on $[0,\infty)$.
Let $C(t)=\sum c_j L_j(t)$ have nonnegative coefficients $c_j$ in this
basis. Write $\mathcal F_L L_j=(-1)^jL_j$ and set
\begin{equation}
 H=1-\tfrac12(P_++P_-),\qquad
 V=\alpha-\tfrac12(P_+-P_-)-\mathcal F_LR-C . \label{B:sphere:aux}
\end{equation}
Subscripts on these polynomials denote Laguerre coefficients. With
$Z=FY\ge0$, Poisson summation \eqref{B:rank:poisson} gives the identity
\begin{align*}
 Q_\alpha={}&\tfrac12\sum g\{P_+(X+Y)+P_-(X-Y)\}+\sum gRZ\\
 &+\sum g HX+\sum g VY+\sum_j c_j M_j .
\end{align*}
At zero $(X_0+Y_0)/2=1$, $(X_0-Y_0)/2=(t_1-t_2)^2/4$ where
$t_i=\Abrav{\rho_i}$, and $Z_0=|\langle u_1,u_2\rangle|^2$.
For $\alpha<1$, write
\[
 E=\frac{2}{1-\alpha}\sum_j 5^j
            (|V_j|+\mathbf1_{j\ {\rm even}}|H_j|).
\]
The elementary bound $|L_j(t)|\le5^j e^{t/4}$ follows from its series.
With $g_s=e^{-\pi s|q|^2}$ one has
$\sum g_{1/2}X=2\sum g_2 X\le 2\sum gX\le 2Q_\alpha/(1-\alpha)$
by $FX=X$ and $|Y|\le X$. Thus
\begin{equation}
 (1+E)Q_\alpha\ge P_+(0)+P_-(0)(t_1-t_2)^2/4
         +R(0)|\langle u_1,u_2\rangle|^2+\sum_j c_j M_j .
 \label{B:sphere:cert}
\end{equation}
If $V=0$ and $H_j\ge0$ for even $j$, one may use $E=0$ by
\eqref{B:sphere:positive}.

The two high-precision certificates use sums of terms
\[
 c\,t^k\prod_{r\in I}(1-t/r)^2,\qquad c\ge0,\quad r>0,
\]
for each of the three nonnegative polynomials. The arrays of rational
weights and nodes and the Fourier residuals are verified in
\emph{check\_bulk\_square.py}. Multiplication is in the power basis,
and $t^k=k!\sum_{j\le k}(-1)^j\binom kj L_j(t)$ gives \eqref{B:sphere:aux}.
No bound on the location of a numerical root enters the proof.
At the two outer endpoints, rational Laguerre coefficients give $V=0$
and admissible $H$. Positivity of $P_+,P_-,R$ is verified by substituting
$t=24u/(1-u)$, clearing the denominator and bisecting the Bernstein form
on $[0,1]$ until every coefficient is nonnegative.
\begin{center}
\begin{tabular}{lrrl}\hline
$\alpha$&Degree&Upper bound on $\Delta$&Verification\\\hline
$2/5$&23&$5.47\,10^{-5}$&39, 36, 39 Bernstein intervals\\
$1/2$&35&$3.75\,10^{-22}$&nonnegative factors, $E<10^{-32}$\\
$9/10$&31&$3.5\,10^{-18}$&nonnegative factors, $E<10^{-32}$\\
$23/25$&23&$3.94\,10^{-5}$&25, 24, 35 Bernstein intervals\\\hline
\end{tabular}
\end{center}
At $\alpha=1/2$ both $c_2,c_3$ are at least $10^{-3}$ before division
by $1+E$. After this division the coefficients $P_-(0)/(1+E)$ and $R(0)/(1+E)$ exceed $0.64$ and $0.05$, respectively. The verifier bounds the
resulting quotient for $M_2+M_3$ directly. To bound the square trial
from above it encloses $e^{-\pi}$ by rational Taylor arithmetic and
evaluates the two one-dimensional theta series with a geometric tail,
then squares them. Formula \eqref{B:sphere:cert} proves the one-point
bounds, and convexity of the difference between an affine trial energy
and the infimum of affine costs proves the interval bounds.

For a stationary law apply the torus estimate before mass
normalization to the periodized pair $V_i$ of Theorem~\ref{B:pair:period}. More
explicitly, at any sample mass $m$ the first term on the right of
\eqref{B:sphere:cert} is $P_+(0)m^2/4$ by homogeneity. Its expected lower
limit is at least $P_+(0)$ by Jensen. For each fixed Taylor index the
local Cauchy formula on a unit circle transfers the fourth-norm estimate
of Theorem~\ref{B:pair:period} to every centred Taylor coefficient on
disks a distance $d>2$ from the boundary, with error $C_j e^{-cd}$
times the fourth-moment scale. Products converge in second mean there
by H\"older. The expected squared jets are uniformly bounded also in
the boundary collar, by the same local Cauchy estimate, magnetic
periodicity and the uniform pointwise fourth-moment bound. The
area-average error is $O_j(N^{-1/2})$. Passing to the limit yields
the stated stationary jet estimate.
\end{proof}

\begin{AbrThm}[The zero set of two mixed Taylor coefficients]\label{B:sphere:rigid}
On a magnetic torus, suppose that both components are nonzero.
Then $M_2=M_3=0$ if and only if the components are primitive square LLL
patterns, displaced by half a diagonal, with arbitrary positive
populations. Such a common torus has even flux. In a stationary plane law of finite fourth moment with
$M_2=M_3=0$, the same description holds almost surely on the event where
both components are nonzero. In particular any stationary law of mean
total mass two with $Q_{1/2}<D_{\rm sq}(1/2)$ must have $M_2+M_3>0$.
\end{AbrThm}
\begin{proof}
Vanishing of the moments makes both Taylor coefficients vanish at every
centre, by continuity, stationarity and Fubini. In a single sample let
$F,G$ be the entire factors and define, as meromorphic functions,
\[
 p=F'/F-G'/G,\qquad s=F'/F+G'/G .
\]
The exponential factors in recentering cancel between $w$ and $-w$ up
to a nonzero constant. The second and third coefficients of
$F(z+w)G(z-w)/(F(z)G(z))$ are $(s'+p^2)/2$ and
$(p''+3ps'+p^3)/6$. Hence
\begin{equation}
 s'=-p^2,\qquad p''=2p^3,\qquad (p')^2=p^4+C . \label{B:sphere:lemniscate}
\end{equation}
At a zero with multiplicities $m,n$ in $F,G$, comparison of double
poles gives $m+n=(m-n)^2$. The cubic equation for $p''$ forces any
nonzero residue to be $1$ or $-1$. Thus the zeros are simple and disjoint.

If $C=0$, $p$ is zero or $\pm1/(z-z_0)$. Integrating $s'=-p^2$ gives
constant multiples of a common exponential $e^{b z}$, with at most
one linear factor in one component. Such a pair has finite total plane
mass after application of the LLL Gaussian. For $C\ne0$ use the compact
genus-one curve $v^2=u^4+C$. The differential $du/v$ has no zeros.
The meromorphic pair $(p,p')$ pulls this differential back to $dz$,
also at the branch points. Complex uniformization \cite{B:snowden} therefore
identifies $p$ with the coordinate $u$ on the period torus of $du/v$,
up to translation of the argument. The coordinate has precisely two
simple poles, the two points at infinity. The automorphism
$(u,v)\mapsto(iu,-v)$ fixes both and multiplies the differential by
$-i$. Its period lattice $\Lambda$ is invariant under $i$ and hence is
square, as it is a rank-one fractional ideal of $\mathbb Z[i]$ after
scaling. With one infinity as origin, the other is the nonzero fixed
point of multiplication by $-i$. Its displacement is half a diagonal,
since the kernel of $1+i$ has order two. The residues of $p$ distinguish
the two zero sets.

To recover the fields, let $A$ be the area of $\Lambda$, and take the
two standard primitive square factors $F_0,G_0$ at induction $2\pi/A$,
with these two translated zero sets. They satisfy \eqref{B:sphere:lemniscate}.
Indeed their logarithmic derivative difference $p_0$ and the derivative
$s_0'$ of the sum are elliptic. In symmetric gauge centred at either zero
the two square intensities are invariant under a quarter-turn. The entire
factors transform by constant phases, giving
$p_0(iz)=-i p_0(z)$ and $s_0'(iz)=-s_0'(z)$ in the centred variable.
At each pole $p_0=\pm z^{-1}+O(z^3)$, while
$s_0'=-z^{-2}+O(z^2)$. Both $p_0''-2p_0^3$ and $s_0'+p_0^2$ are
therefore entire elliptic functions. Their quarter-turn factors force
the constants to vanish. This also proves the converse for the unit square.
Now $p-p_0$ is elliptic with removable poles, hence constant. The two
cubic differential equations force this constant to be zero. Then
$s-s_0$ is constant. Thus the original entire factors differ from
$F_0,G_0$ by the same linear exponential $e^{b z}$ and independent
constant factors.

In a unit-flux-area magnetic torus the density of zeros of each nonzero
section is one, so $A=1$. Double periodicity of the intensities forces
$b=0$. For a half-diagonal shift the equal-holonomy periods form an
index-two sublattice of the primitive square, so $N$ is even.
In the stationary case the two periodic reference intensities
are multiplied by constants and by
\[
 \exp\{-\pi(1-1/A)|z|^2+2\AbrRea(bz)\}.
\]
For $A<1$, or $A=1$ and $b\ne0$, their means on growing centred squares
tend to infinity, which stationarity and Fatou exclude. For $A>1$, and
also in the case $C=0$, the means tend to zero samplewise. These events
are translation invariant, and square means are uniformly integrable
by the fourth moment. Stationarity forces the expected mass on them to
vanish. This proves the sample classification.

For a square pair with component means $t_1,t_2$ and sum $m$, its cost is
$D_{\rm sq}m^2/4+(b_\square-\alpha J_\square)(t_1-t_2)^2/4$.
On the invariant event with just one nonzero component the conditional
scalar inequality gives at least $b_\triangle m^2/2$ in terms of its
conditional mean mass $m$. At half coupling $2b_\triangle>D_{\rm sq}$.
Taking square means on the two-component event, using Fatou for the
quartic and uniform integrability for the mass, and finally applying Jensen
across the law gives a lower bound $D_{\rm sq}$ at normalized mass.
\end{proof}

Equations \eqref{B:sphere:tight} and \eqref{B:sphere:lemniscate} locate the
remaining step. A hypothetical lower-energy state must have strictly
positive mixed moments, with their sum below $3.75\,10^{-19}$ after the
normalization in \eqref{B:sphere:jets}. An exact lower bound would follow
from a sequence of valid Fourier comparisons whose origin terms tend
to $D_{\rm sq}$ with residuals tending to zero, or from an estimate that
excludes every energy improvement for states in this remaining range.
The finite certificates above establish the stated positive error bounds.

\section{Stability on every repetition of the interlaced square}
\label{B:sec:squarestability}

Take the common induction to be $2\pi$, the primitive square to be
$\mathbb Z^2$, and the displacement to be $d=(1/2,1/2)$. Let $u_1=u$ be
a primitive square LLL field of mean intensity one and let $u_2=T_d u$
be its magnetic translate. A translation acts on intensities by
$f(x)\mapsto f(x-d)$. Write $b=b_\square$, $J=J_\square$ and
$D=b+\alpha J$. A compatible period lattice is a finite-index subgroup
$\Gamma\subset\mathbb Z^2$ on which the two fields have the same magnetic
boundary phases. Its index $N$ is even. The following calculations concern
the static constrained energy, with the mean total intensity fixed at two.
They apply to every pair of LLL perturbations on each such cell.

The two-component vortex displacement dynamics and numerical Bogoliubov
spectra have been studied in \cite{B:keceli,B:yoshino}. The Bravais energy and
its square phase boundaries are known from \cite{B:muellerho,B:lw2022,B:luowei}.
Here we bound the second variation on the entire magnetic Brillouin zone.
In particular, changes of the primitive cell and perturbations that break
its translation symmetry have the same stability thresholds.

Let $e$ be a unit vector, $e^\perp$ its quarter-turn, and set
\begin{equation}
 c(e,\alpha)=\sum_{n\in\mathbb Z^2} e^{-\pi|n|^2}
  (1+\alpha\epsilon_n)
  \left[4\pi^4(n\cdot e)^2(n\cdot e^\perp)^2
                        -2\pi^3(n\cdot e)^2\right],
 \qquad \epsilon_n=(-1)^{n_1+n_2}.\label{B:bl:elastic}
\end{equation}
Let $\alpha_{\rm L}$ be the zero of $c((1,0),\cdot)$ and let
$\alpha_{\rm U}$ be the zero of $c((1,1)/\sqrt2,\cdot)$.

\begin{AbrThm}[Sharp interval for static square stability]\label{B:bl:main}
For $0\le\alpha\le1$, the constrained second variation is nonnegative on
every compatible repetition of the square exactly when
$\alpha_{\rm L}\le\alpha\le\alpha_{\rm U}$, where
\[
\begin{aligned}
0.373215507908&<\alpha_{\rm L}<0.373215507909,\\
0.925649697403&<\alpha_{\rm U}<0.925649697404.
\end{aligned}
\]
On this closed interval the only null vectors at fixed periods and
holonomies are the two constant phase variations.
Outside it there are mass-preserving perturbations of arbitrarily small
amplitude on sufficiently large compatible square cells that strictly
lower the energy. In particular $D_*(\alpha)<D$ there.

Let $h_+(k),h_-(k)$ denote the lower eigenvalues of the common and
relative component blocks of the quadratic energy coefficient, as defined
in \eqref{B:bl:symbol}. Choose $k\in[-1/2,1/2]^2$. Then
\begin{align}
 h_+(k)&\ge\tfrac34 |k|^4,& h_-(k)&\ge\tfrac3{16}|k|^2
                      &&(\alpha=1/2),\label{B:bl:half}\\
 h_+(k)&\ge\tfrac1{20}|k|^4,& h_-(k)&\ge\tfrac1{16}|k|^2
                      &&(2/5\le\alpha\le23/25).\nonumber
\end{align}
At $\alpha_{\rm L}$ the common component has order $|k|^6$ along an axis.
At $\alpha_{\rm U}$ it has that order along a diagonal.
\end{AbrThm}

\paragraph{Magnetic Bloch decomposition.}
Use $T_aT_b=e^{\pi i\det(a,b)}T_{a+b}$. The allowed labels form
$K=\Gamma^\circ/\mathbb Z^2$, with
$\Gamma^\circ=\{k:\det(k,\gamma)\in\mathbb Z\ \forall\gamma\in\Gamma\}$.
There are $N$ labels. For each component the vectors $T_k u_i$ are an
orthonormal basis in the area-mean inner product. Indeed they have
distinct characters under primitive magnetic translations, have unit norm
and their number is the LLL dimension. If $T_n u_1=\chi(n)u_1$ for
$n\in\mathbb Z^2$, then $T_n u_2=\chi(n)\epsilon_n u_2$. The projected
linear energy gradient in each component is proportional to $u_i$ by
this character relation. Its coefficient is $D$ in both bands.
Thus the stationary quadratic form is the coefficient of the squared
amplitude in $Q_\alpha-D\langle |u_1|^2+|u_2|^2\rangle$.

Write $g(n)=e^{-\pi|n|^2}$ and set
\begin{align*}
 P(k)&=\sum_n g(n)\cos(2\pi\det(n,k)),&
 R(k)&=P(k+d),\qquad U(k)=P(k)+\alpha R(k),\\
 S_\sigma(k)&=\sum_n g(n-k)(1+\sigma\alpha\epsilon_n),&
 B_\sigma(k)&=\sum_n g(n-k)(1+\sigma\alpha\epsilon_n)
                              e^{2\pi i\det(n,k)}
 \quad(\sigma=\pm1).
\end{align*}
The doubled coordinates at $k$ consist of the coefficient of $T_k u_i$
and the conjugate coefficient at $-k$. Taking the sum and difference of
the two band coordinates, divided by $\sqrt2$, gives two Hermitian blocks
with diagonal $A_\sigma=U(k)-D+S_\sigma(k)$ and off-diagonal of modulus
$|B_\sigma|$. In particular
\begin{equation}
             h_\sigma(k)=A_\sigma(k)-|B_\sigma(k)| .\label{B:bl:symbol}
\end{equation}
To verify the formula put $l_i=2\AbrRea(\bar u_i v_i)$ for a perturbation
$v_i$. Its quadratic coefficient is
\[
 H(v)=\sum_i\langle(\rho_i+\alpha\rho_{3-i}-D)|v_i|^2\rangle
       +\tfrac12\langle l_1^2+l_2^2+2\alpha l_1l_2\rangle .
\]
The first term is diagonal in $k$. For the second, label a reciprocal
frequency by its magnetic translation $q=n-k$. The compression formula
of Section~\ref{B:sec:threeflux} gives the linear density coefficient,
up to a common frequency phase, as
\[
 \sqrt{g(n-k)}\,\chi_i(n)
 \left(a_{i,k}e^{\pi i\det(n,k)}
      +\overline{a_{i,-k}}e^{-\pi i\det(n,k)}\right).
\]
For a class equal to its negative one uses both lifts with their
character transition. The doubled form is then restricted to conjugate
coordinates and counted with factor $1/2$. Summing squared moduli gives
\eqref{B:bl:symbol}, including lower bounds at these exceptional characters.
At zero, the two real amplitude eigenvalues are $2(b\pm\alpha J)>0$
and the two imaginary directions are the phases.

\paragraph{The soft coefficient and the change of shape.}
For $k=r e$, multiply $A_\sigma,B_\sigma$ by $e^{\pi r^2}$ and call the
results $a_\sigma,b_\sigma$. In the complex coordinate $z=k_1+ik_2$,
$b_\sigma=\sum g(n)(1+\sigma\alpha\epsilon_n)e^{2\pi\bar n z}$.
Quarter-turn symmetry leaves only powers $z^{4j}$, with real coefficients.
The constant is positive. In the common block the quadratic term of
$a_+-\AbrRea b_+$ vanishes. Expanding the exponentials through degree four
gives
\[
 h_+(re)=r^4 c(e,\alpha)+O(r^6).
\]
Indeed the fourth powers of $n\cdot e$ and $n\cdot e^\perp$ cancel,
leaving their mixed square and the contribution from
$e^{\pi r^2}(U-D)$. The imaginary part of $b_+$ first affects its modulus
at degree eight. In a homogeneous reciprocal shear
$n\mapsto n+t(n\cdot e)e^\perp$, the coefficient of $t^2$ in the
primitive half-shift energy is $c(e,\alpha)/(2\pi^2)$ by Gaussian
differentiation. The axial shear and the diagonal shear span the two
shape directions modulo rotation, with zero mixed Hessian by square
symmetry. These zeros consequently coincide with the shape thresholds
in \cite[Eq.~(1.4)]{B:luowei}. Their signs on the two sides also show
necessity in Theorem~\ref{B:bl:main}. A negative soft coefficient occurs
on an axial or diagonal ray, whose small rational momenta are available
on even integral square repetitions. The corresponding perturbation is
tangent to the mass constraint and normalization gives a strict descent.

\paragraph{Certification for all momenta.}
The following finite polynomial test proves sufficiency, including at
the two exact roots. Reflections and coordinate exchange reduce the zone
to $0\le k_2\le k_1\le1/2$. Set $X=(2k_1)^2=s$ and $Y=(2k_2)^2=st$,
$0\le s,t\le1$. Define entire functions
\[
 H_j(X)=\sum_{n\in\mathbb Z}(-1)^{jn}e^{-\pi n^2}\cosh(\pi n\sqrt X),
 \quad C_j(X)=H_j(-X),\quad E(X)=e^{\pi X/4},\quad j=0,1 .
\]
Putting $Z=(2k_1+2ik_2)^2$ gives the separated formulas
\begin{align*}
 a_\sigma={}&E(X)E(Y)[C_0(X)C_0(Y)+\alpha C_1(X)C_1(Y)-D]\\
             &+H_0(X)H_0(Y)+\sigma\alpha H_1(X)H_1(Y),\\
 b_\sigma={}&H_0(Z)C_0(Z)+\sigma\alpha H_1(Z)C_1(Z).
\end{align*}
For a proposed lower bound $m|k|^{2p}$ subtract
$mE(X)E(Y)((X+Y)/4)^p$ from $a_\sigma$ before forming
$F=a_\sigma^2-|b_\sigma|^2$. Here and in the complex continuation
the second factor in $|b_\sigma|^2$ uses $2k_1-2ik_2$.
Positive determinant away from zero implies positive definiteness by
continuity from the positive diagonal at zero. We use $p=2$ for the
common block and $p=1$ for the relative block. In each case $F/s^p$
extends analytically to $s=0$.

The verifier expands in $X,Y$ through total degree 44, using outward
dyadic arithmetic. With $s=z^2$ and $t$ fixed in $[0,1]$, on $|z|=2$
the one-dimensional sums with complex argument of modulus at most 2
are bounded by $1+2\sum_{n\ge1} e^{-\pi n^2+2\pi n}<64$. At modulus
3 the corresponding bound is $4096$. In $b_\sigma$ the linear
argument is at most $2\sqrt2<3$. Also $|E(X)E(Y)|<2^{10}$.
These estimates give $|a_\sigma|<2^{24}$, including the subtracted
margin, and $|b_\sigma|<2^{25}$ for either analytic factor.
The even Taylor series of $F$ therefore has remainder bounded by
$2^{53}4^{-45}s^{45}$ on the real wedge. For the one-dimensional
sum the omitted terms $|n|>10$ on the same radius have total below
$4\cdot20^{-121}600^{11}<2^{-300}$. The code propagates this
coefficient error and converts lower coefficients in $s,t$ to tensor
Bernstein form on the unit square.

For clarity, the cancellation at either exact root is imposed before
rounding. The common-block leading coefficient of $a_+-\AbrRea b_+$ in
$s^2$ has the form $u(1-t)^2+v t$, by the interchange symmetry.
Here $u=c((1,0),\alpha)/16$ and
$v=c((1,1)/\sqrt2,\alpha)/4$. At the lower root $u=0$ exactly, and
at the upper root $v=0$ exactly. The two roots are enclosed by division
of their affine coefficients. Multiplication by $2S_+(0)$ gives the
leading row of $F/s^2$. The verifier uses its exact zero factor in
Bernstein coordinates. At the lower root it proves $F/s^2\ge
(s+t)/1000$, and at the upper root $F/s^2\ge(s+(1-t)^2)/1000$.
The relative block has $F/s\ge 1/1000$ at both roots. Along the soft ray
the lower bound is thus of order $s^3$ for the determinant, and the
vanishing quartic coefficient supplies the matching upper order.
The affine dependence of each Hermitian block on $\alpha$ proves
positivity throughout the interval. For \eqref{B:bl:half} the verifier
tests the specified margins at $2/5,1/2,23/25$, with interpolation
between the two outer values. Each common-block test uses $43\cdot45$
Bernstein coefficients and each relative-block test uses $44\cdot45$.
All are nonnegative on the initial rectangle. This proves
Theorem~\ref{B:bl:main}.

\begin{figure}[htbp]
\centering\includegraphics[width=.88\linewidth]{figures/square_spectrum.pdf}
\caption{Static eigenvalues of the square pair at $\alpha=1/2$,
divided by their orders of vanishing. The two curves in each panel
use $k=(x,0)$ and $k=(x,x)$. The dotted lines bound every direction
by Theorem~\ref{B:bl:main}.}\label{B:fig:squarespectrum}
\end{figure}

\begin{AbrCor}[A finite-amplitude neighborhood on every fixed cell]\label{B:bl:local}
Fix a compatible cell, its holonomies and $\alpha=1/2$. For a normalized
pair $w$, let $d_2$ be its area-mean $L^2$ distance from the square pair
after minimizing over the two constant phases. Then
\[
 Q_{1/2}(w)-D\ \ge  \big(\tfrac34 N^{-4}-12\sqrt N\,d_2\big)d_2^2 .
\]
In particular any strict improvement requires $d_2>N^{-9/2}/16$.
For a fixed finite index, the square is also a strict local minimum
modulo symmetries when the cell shape varies at any coupling in the
open stability interval.
\end{AbrCor}
\begin{proof}
After phase adjustment the zero-label variations are real. All nonzero
labels have length at least $1/N$ modulo the integer square since
$|K|=N$. Equation \eqref{B:bl:half}, $N\ge2$, and the two real zero-label
eigenvalues give $H(v)\ge(3/4)N^{-4}d_2^2$. The Fourier form factor gives
$\|u_i\|_\infty\le M=2$, since
$\sum_n e^{-\pi|n|^2/2}<4$. The Bloch basis gives
$\|v_i\|_\infty\le M\sqrt N\,d_2$. Writing $w=u+v$, the cubic term
in the grand energy is $\sum_i\langle l_i(|v_i|^2+\alpha|v_{3-i}|^2)\rangle$.
Its modulus is at most $2(1+\alpha)M^2\sqrt N\,d_2^3$.
The quartic part is nonnegative, and the normalized mass removes the
linear chemical-potential term.

For the shape assertion, deform the primitive lattice with the common
cell, keep the half-period displacement, and take the normalized equal
populations. This gives a smooth stationary pair in the field variables
on each nearby cell. Smoothness follows from the convergent primitive
theta series. The two chemical potentials agree by translation through
the half-period. In coordinates centred at this family the mixed
shape--field Hessian vanishes, since the first field derivative on the
mass sphere vanishes along the entire family. The two pure shape
directions have positive quadratic cost by \eqref{B:bl:elastic} and
square symmetry. Finite dimension and Theorem~\ref{B:bl:main} now give
strict minimality modulo the phases and rotation. A common magnetic
translation accounts for changes of the boundary holonomies.
\end{proof}

\section{Finite-amplitude superpositions and repeated Bloch differences}
\label{B:sec:squareinterference}
Keep the square primitive lattice and any compatible repetition. Write
$w_i=\sum_{a\in S} z_{ia}T_a u_i$, where $S\subset K$ is the union of
the two supports. Set $x_{ia}=|z_{ia}|^2$, $t_i=\sum_a x_{ia}$ and
$m=t_1+t_2$. For distinct labels put
\[
 Z_{ab}=x_{1a}x_{1b}+x_{2a}x_{2b},\qquad
 W_{ab}=x_{1a}x_{2b}+x_{2a}x_{1b},\qquad L=b-\alpha J .
\]
For $k\ne0$, let $E_k=\{(a,b)\in S^2:b-a=k\}$. Choose any ordering
on $S$ for sums over unordered pairs, and define
\[
 \mathcal C(S,z)=\sum_{k\ne0}\ 
 \sum_{\{(a,b),(c,f)\}\subset E_k}\sqrt{Z_{ab}Z_{cf}} .
\]
The inner sum is over two distinct ordered pairs, each pair of pairs
being counted once. This quantity measures overlaps between occupied
pairs that contribute to the same Fourier frequency class. It includes
the reversed pair when $2k=0$.

\begin{AbrThm}[Finite-amplitude bound]\label{B:bl:inter}
For all $0\le\alpha\le1$, all complex amplitudes and every compatible
cell one has
\begin{align}
 Q_\alpha(w)-Dm^2/4 \ \ge{}&
    L(t_1-t_2)^2/4+\tfrac14\sum_{a<b} Z_{ab}\nonumber\\
  &+\alpha\sum_{a<b}(R(b-a)-J)W_{ab}
                    -(1+\alpha)b\,\mathcal C(S,z).\label{B:bl:collision}
\end{align}
In particular the square achieves the global minimum within the class
where all ordered nonzero differences are distinct. The same conclusion
holds whenever $(1+\alpha)b\,\mathcal C\le\tfrac14\sum_{a<b}Z_{ab}$.
In the distinct-difference class, with $0<\alpha\le1$ and $m>0$,
equality with $Dm^2/4$ requires one common occupied label and equal band
populations.

For $\alpha_{\rm L}\le\alpha\le\alpha_{\rm U}$ the exact lower bound
$Q_\alpha(w)\ge Dm^2/4$ also holds for every support of at most two
labels, including differences of order two. It holds for every
three-term support contained in $\{a-k,a,a+k\}$ with $k$ of order at
least five. These statements allow arbitrary populations and relative
phases in the two bands.
\end{AbrThm}

\begin{proof}
By square Poisson summation $P(k)=\sum_n g(n-k)$, and
$T(k)=\sum_n\epsilon_n g(n-k)$ has Fourier frequencies in
$\mathbb Z^2+d$ with positive Gaussian weights. Thus
$S_\sigma=P+\sigma\alpha T$. Also $J\le P,R\le b$.
For completeness, $P$ is the product of two positive one-dimensional
periodized Gaussians. Each factor
$1+2\sum_{j\ge1}q^{j^2}\cos(2\pi j x)$, $q=e^{-\pi}$, has its unique
minimum modulo one at $1/2$. After translation by $1/2$, the first
harmonic in the difference from the minimum dominates every adverse
even harmonic by $1-\cos(j\theta)\le j^2(1-\cos\theta)$ and
$\sum_{j\ge2}j^2 q^{j^2}<q$. The latter follows by summing
$\sum_{j\ge2} j^2 q^{2j}$ for $q<1/20$. The maximum is at zero.
In particular $R(k)>J$ unless $k=0$ modulo the square.

A uniform bound used below is
\begin{equation}
                  2P(k)-|T(k)|-b>1/4 .\label{B:bl:mix}
\end{equation}
Put $X=|\cos(\pi k_1)|$ and $Y=|\cos(\pi k_2)|$. The four shortest
nonzero frequencies of $P$ yield
$P\ge1-4q+4q(X^2+Y^2)-r_P$ with $r_P=b-1-4q$.
The four shortest shifted frequencies give
$|T|\le4\sqrt q\,XY+r_T$, $r_T=J-4\sqrt q$. Using
$X^2+Y^2\ge2XY$, $0\le XY\le1$, we get the lower bound
$2-8q-2r_P-r_T-(4\sqrt q-16q)_+-b$ for the left side.
The rational theta estimates give $1/24<q<1/23$, $\sqrt q<21/100$,
$r_P<1/100$, $r_T<1/200$ and $b<119/100$. Substitution proves
\eqref{B:bl:mix}.

The zero difference contributes the products of primitive-periodic
intensities. A single occupied label has cost
$D(x_{1a}+x_{2a})^2/4+L(x_{1a}-x_{2a})^2/4$. For distinct labels the
cross contributions of their primitive-periodic intensities are
$P(b-a)Z_{ab}+\alpha R(b-a)W_{ab}$. After subtracting
$Dm^2/4+L(t_1-t_2)^2/4$, these cross terms are
$(P(k)-b)Z_{ab}+\alpha(R(k)-J)W_{ab}$.

In each nonzero frequency class the density is a sum of contributions
indexed by $E_k$. For a single ordered pair its two-band vector has
entries of modulus $\sqrt{g(n-k)x_{ia}x_{ib}}$. After a common
translation, the contribution comes from the labels zero and $k$.
The two diagonal terms summed over the two orientations of an unordered
pair have combined lower bound
$(P(k)-\alpha|T(k)|)Z_{ab}$. To see this, in the squared Fourier
norm the off-diagonal band entry is multiplied by $\epsilon_n$.
Summing $g(n-k)$ gives $P(k)$ on the diagonal and $\alpha T(k)$ off
the diagonal, up to a constant unitary change of basis. The factor
$1/2$ in the energy is included for each orientation. Thus the bound
also holds for the separate squared terms when $2k=0$.

The cross terms between different ordered pairs in the same class are
bounded below by minus
$(1+\alpha)\sum_n g(n-k)\sqrt{Z_{ab}Z_{cf}}$, because the two-band
interaction matrix has norm $1+\alpha$. Since $P(k)\le b$,
\eqref{B:bl:mix} proves \eqref{B:bl:collision}. When all differences are
distinct, the remaining terms are nonnegative. Equality for $\alpha>0$
forces $t_1=t_2$ and each band to occupy only one label.
If these labels differ then $(R(k)-J)W_{ab}>0$, giving the stated
classification.

For the two-label assertion, translate one label to zero, and write its
two populations as $x_1,x_2$ and the other two as $y_1,y_2$.
Put $X=x_1-x_2$, $Y=y_1-y_2$, $Z=x_1y_1+x_2y_2$.
The nonzero-frequency linear density term is the one in $H$ for the
unit square pair with perturbation coefficients
$\overline{z_{i0}}z_{ik}$. By Theorem~\ref{B:bl:main} it is at least
$(D-U(k))Z$, including when $2k=0$. Combining the zero-frequency
terms with this bound gives
\begin{equation}
 Q_\alpha(w)-Dm^2/4\ \ge   L(X^2+Y^2)/4+(D-2\alpha R(k))XY/2 .\label{B:bl:twomode}
\end{equation}
Since $J\le R\le b$ and $0\le\alpha\le1$, one has
$|D-2\alpha R|\le L$, so this quadratic form is nonnegative.

Finally translate the central label of a three-term progression to zero.
For the pair of outer labels the ordered differences $2k,-2k$ are distinct.
The result already proved for distinct differences bounds their energy
in excess of their mass benchmark by at least $LY^2/4$, where $Y$ is
their total band imbalance. Their nonconstant densities lie at
$\pm2k$, disjoint from the frequencies $\pm k$ of the central--outer
linear density. The remaining squared linear density is bounded by the
Hessian as above, allowing both $k$ and $-k$ perturbation coefficients.
The functions $P,R,U$ are even, so the sum of the two interactions
with the centre has the same bound \eqref{B:bl:twomode} with this total
$Y$ and the central imbalance $X$. This proves the final assertion.
\end{proof}

\begin{AbrCor}[All three-character states at half coupling]\label{B:bl:three}
At $\alpha=1/2$, on every compatible repetition, every normalized LLL
pair supported on at most three magnetic Bloch labels satisfies
$Q_{1/2}\ge D$. The common cell, the amplitudes, the two populations
and all relative phases are arbitrary within this class.
\end{AbrCor}
\begin{proof}
We record constants for the three nonzero half periods. Write
$p(x)=\sum_{j\in\mathbb Z}e^{-\pi j^2}\cos(2\pi jx)$,
so $b=p(0)^2$ and $J=p(1/2)^2$. For a half period $h$ put
$\gamma_h=(R(h)-J)/2$, and write
$\mu_h=(\gamma_h-\min_\sigma h_\sigma(h))_+$.
For the two axial half periods the bounds \eqref{B:bl:half} give
$\min h_\sigma(h)\ge3/64$, and $R(h)=p(0)p(1/2)$.
For $h=d$, $T(d)=0$ and $B_\sigma(d)=\sigma J/2$, giving
$h_\sigma(d)=(2J-b)/2>\gamma_d$. In particular
\[
 L>3/4,\qquad \gamma_h>1/16,\qquad \mu_h<1/25.
\]
For an axial half period,
\begin{equation}
 \tfrac12[R(k)+R(k-h)-2J]>1/16\quad\text{for every }k.
 \label{B:bl:halfperiodsum}
\end{equation}
Indeed one coordinate contributes
$p(x)+p(x+1/2)\ge2-4q^4/(1-q^4)$, and the other contributes at
least $p(1/2)$. If $k$ has order four, one coordinate is a quarter
period, so $R(k)-J>1/20$ from
$p(1/4)\ge1-2q^4/(1-q^4)$. The same rational theta enclosures as in
\eqref{B:bl:mix} check all these constants.

If two labels $a,b$ differ by $h$ of order two, denote their masses in
the two bands by $B_i=x_{ia}+x_{ib}$ and put $Y=B_1-B_2$.
Relative to $D(B_1+B_2)^2/4+LY^2/4$, their combined energy
is at least $-\mu_h Z_{ab}+\gamma_h W_{ab}$. This follows by keeping
the positive lower eigenvalue times $Z_{ab}$ in the proof of
\eqref{B:bl:twomode}. Consequently their energy above the mass benchmark
alone is at least $(L-1/25)Y^2/4$. Indeed
$Z_{ab}-W_{ab}=(x_{1a}-x_{2a})(x_{1b}-x_{2b})\le Y^2/4$ and
$\gamma_h\ge\mu_h$.

First suppose that the three labels form a progression. Theorem
\ref{B:bl:inter} covers step order at least five. At order three they
descend to a cell of flux six. To see this, the common primitive
translations are the annihilator of the group generated by the step
and $d$, which has order six. A common translation first removes the
origin of the progression. The already verified six-flux minimum in
Theorem~\ref{B:ff:six} is $D$. At order four the outer two labels differ
by the half period $h=2k$. Their density frequencies $0,2k$ are still
disjoint from the central--outer linear density frequencies $\pm k$.
Thus the last argument of Theorem~\ref{B:bl:inter} gives the lower bound
\[
 \tfrac L4 X^2+\tfrac{L-1/25}{4}Y^2+
                  \tfrac{D-R(k)}2XY
\]
for the total surplus, where $X$ is the central imbalance. Here
$0<D-R(k)=L-(R(k)-J)\le L-1/20$, and
$(L-1/20)^2<L(L-1/25)$. This proves the assertion for every progression.

If the three labels do not form a progression, equality of two ordered
nonzero differences can only come from reversing an edge of order two.
With two such edges all labels, after a common translation, lie in the
two-torsion group. Adjoining $d$ gives a group of order two or four.
Its annihilator gives a compatible cell of the same index. The
two- or four-flux minimum is $D$ by Sections~\ref{B:sec:bands}
and~\ref{B:sec:fourflux}. With no such edge use \eqref{B:bl:collision}.

It remains to consider one such edge $a,b$ and a third label $c$.
The two edges joining $c$ do not interfere with each other or with
the exceptional edge. They retain their positive terms from
\eqref{B:bl:collision}, with no collision penalty. If $b-a=d$, then
$\mu_d=0$, and all terms are nonnegative. For an axial half period
put $p_i=x_{ia}x_{ib}/B_i$ when $B_i>0$ and $p_i=0$ otherwise.
Then $Z_{ab}=p_1 B_1+p_2 B_2$ and
$W_{ab}\ge p_1B_2+p_2B_1$. The latter inequality follows by putting
$\lambda_i=x_{ia}/B_i$ and subtracting the two sides. When both
denominators are nonzero the result is $B_1B_2(\lambda_1-\lambda_2)^2$.
Also $p_i\le\min(x_{ia},x_{ib})$ and $p_i\le t_i/4$.
The $W$ terms of the other two edges, by \eqref{B:bl:halfperiodsum},
therefore give at least $(p_1 x_{2c}+p_2 x_{1c})/16$.
Combining these estimates bounds the total surplus from below by
\[
 \frac L4(t_1-t_2)^2+
 p_1(t_2/16-t_1/25)+p_2(t_1/16-t_2/25).
\]
Take $t_1\ge t_2$, interchanging the bands if necessary. Both
parentheses are nonnegative when $t_2\ge16t_1/25$. Otherwise the first
term is at least $L(9/25)^2t_1^2/4$, which exceeds the largest possible
loss $t_1^2/100$ if $t_1>0$. This covers every configuration of three labels.
\end{proof}

In particular, at half coupling any strict improvement on a compatible
cell requires at least four occupied labels and
\[
 \mathcal C(S,z)>\frac{1}{6b}\sum_{a<b}Z_{ab}.
\]
Any unrestricted bulk improvement would be detected on arbitrarily large
compatible square cells by Theorem~\ref{B:pair:period}, taking the side to
be an even integer. It would have to meet this interference condition,
the mixed-derivative restriction of Theorem~\ref{B:sphere:comparison} and
the finite-cell distance restriction of Corollary~\ref{B:bl:local}.
A bound for the signed cross terms of general resonant amplitudes that
excludes such energy improvement remains to be proved. The local
radius above decreases with $N$.

\section{Four Bloch momenta on a parallelogram}\label{B:sec:par}
Fix $\alpha=1/2$ and a compatible cell from Section~\ref{B:sec:squareinterference}.
Use $b=P(0)$, $J=P(d)$, $D=b+J/2$ and $L=b-J/2$, with
$d=(1/2,1/2)$. Put
\[
 \delta(k)=b-P(k),\qquad M(k)=2P(k)-b-\tfrac12|T(k)|.
\]
The labels are taken modulo $\mathbb Z^2$. We call
$\{0,k,l,k+l\}$ a parallelogram with distinct side and diagonal
directions if the eight labels
$\pm k,\pm l,\pm(k+l),\pm(k-l)$ are distinct and nonzero.
The two pairs of parallel sides then account for every repeated
nonzero ordered difference.

\begin{AbrThm}[A four-momentum lower bound]\label{B:par:four}
Suppose that the union of the two supports lies in a translate of such
a parallelogram. Use the translated labels $0,k,l,k+l$ as subscripts.
Every choice of the two complex amplitude vectors satisfies
\begin{align}
 Q_{1/2}(w)-Dm^2/4\ \ge{}&
 \tfrac L4(t_1-t_2)^2+
 \tfrac12\sum_{a<b}(R(b-a)-J)W_{ab}\nonumber\\
 &+\tfrac1{20}\sum_{i=1}^2|z_{i0}z_{ik}z_{il}z_{i,k+l}| .
 \label{B:par:gain}
\end{align}
For $m>0$, equality with $Dm^2/4$ is possible precisely for equal
populations at one common label. All constants in \eqref{B:par:gain} are
independent of the size of the cell.
\end{AbrThm}

\paragraph{Separating the scalar part of each difference.}
At nonzero difference $k$ the interaction matrix of the two density
coefficients, after removal of the primitive characters, is
$C_n=I+\epsilon_n\sigma_x/2$, where $\sigma_x$ exchanges the bands.
Choose lifts for each ordered edge and absorb its scalar transition
phase into the corresponding amplitude. In the sum of squared Fourier
coefficients retain $(\delta(k)/P(k))I$. The remainder
$C_n-(\delta(k)/P(k))I$ is positive semidefinite, because
$P(k)\ge J$ and $b<3J/2$ by the rational theta bounds in
Section~\ref{B:sec:squareinterference}. The individual squared terms
of the retained part give $\delta(k)Z_{ab}$ after the two orientations
and the factor $1/2$ are combined. This cancels the deficit
$-\delta(k)Z_{ab}$ from the primitive densities. Both assertions still
hold for a self-opposite class when its two oriented contributions
are counted in the same sum. If a class has only one ordered edge,
use the entire matrix instead. As in the proof of
Theorem~\ref{B:bl:inter}, this leaves at least $M(k)Z_{ab}$ for the
unordered pair after cancellation. In particular $M(k)>1/4$ by
\eqref{B:bl:mix}. For a class with several ordered edges only the
same-band cross products of the retained scalar matrices can decrease
this lower bound.

\begin{AbrCor}[Distinct differences within each band]\label{B:par:sidon}
On any compatible repetition, suppose that within each individual band
all nonzero ordered differences between occupied labels are distinct.
The two sets of differences may overlap. Then
\[
 Q_{1/2}(w)-Dm^2/4\ \ge\ L(t_1-t_2)^2/4+
          \tfrac12\sum_{a<b}(R(b-a)-J)W_{ab}.
\]
For $m>0$ the equal-population state on one common label is the only
way to attain $Dm^2/4$, up to its phases and choice of label.
\end{AbrCor}
\begin{proof}
In the preceding scalar terms each band contributes at most one edge
per class, so no scalar cross product remains. Equality requires
$t_1=t_2$ and, since $R(q)>J$ for $q\ne0$, $W_{ab}=0$ for $a\ne b$.
Choosing an occupied label in one band forces every label of the other
band to coincide with it. Applying this to both bands proves the claim.
\end{proof}

\paragraph{The common quartic product.}
Use lifts $k,l,k+l$ in $\mathbb R^2$ with the last lift the sum of
the first two. Write $a\wedge b=\det(a,b)$ and
$\Pi_i=z_{i0}z_{i,k+l}\overline{z_{ik}z_{il}}$. At the frequency indexed
by $n-k$, $n\in\mathbb Z^2$, the contribution of an edge $(a,a+k)$
has, apart from the weight $\sqrt{g(n-k)}$, the primitive character and a
common frequency phase, the coefficient
\[
 \overline{z_{ia}}z_{i,a+k}\,
 \exp\{\pi i(n\wedge k+2n\wedge a+a\wedge k)\}.
\]
Indeed the phase comes from $T_{-a}T_{n-k}T_{a+k}$ in the Weyl product.
The interference of the parallel sides has a single complex factor
\begin{equation}
 G(k,l)=e^{\pi i l\wedge k}\sum_{n\in\mathbb Z^2}
               g(n-k)e^{2\pi i n\wedge l}=G(l,k).
 \label{B:par:phase}
\end{equation}
To see the symmetry, use Parseval on the two edge products. For either
normalized primitive wave $u_i$, the resulting integral is the
area mean of $u_i T_{k+l}u_i\,\overline{T_ku_i\,T_lu_i}$, symmetric
in $k,l$. The primitive character cancels. The changes of lifts merely
change the coordinates of the same waves. The scalar cross term left
after the above split, including both directions and both bands, is
exactly
\[
 2\left(\frac{\delta(k)}{P(k)}+\frac{\delta(l)}{P(l)}\right)
             \AbrRea\!\left[G(k,l)(\Pi_1+\Pi_2)\right].
\]
Thus an independent choice of an adverse phase on each side would
overparametrize the original amplitudes. In particular
$|G(k,l)|\le\min(P(k),P(l))$.

\begin{AbrLem}[Theta inequality for the two diagonals]\label{B:par:theta}
For all real $k,l$,
\[
 \sqrt{M(k+l)M(k-l)}>\delta(k)+\delta(l)+1/40 .
\]
\end{AbrLem}
\begin{proof}
Put $q=e^{-\pi}$. Square Poisson summation gives
$P(x,y)=p(x)p(y)$ and $|T(x,y)|=|t(x)t(y)|$. Both factors admit elementary enclosures,
\begin{align*}
 p(x)&\ge1+2q\cos(2\pi x)-2q^4/(1-q^5),\\
 |t(x)|&\le2q^{1/4}\big(|\cos(\pi x)|+q^2/(1-q^4)\big).
\end{align*}
The tails follow by summing the successive terms in the integer and
half-integer Gaussian series. In each coordinate take distance to
$\mathbb Z$ and use the monotonicity of cosine on $[0,\pi]$.
Simultaneous reflections of $k,l$, and replacement of $l$ by $-l$,
reduce the calculation to two copies of $[0,1/2]^4$, with one relative
coordinate sign free. For a closed box compute lower endpoints $P_k,P_l$
for $P(k),P(l)$, lower endpoints $M_+,M_-$ for $M(k+l),M(k-l)$, and the
upper endpoint $b_U$ for $b$. Accept when
\[
 M_+,M_->0,\qquad M_+M_->\max(0,2b_U-P_k-P_l+1/40)^2.
\]
Otherwise bisect the first longest coordinate. Cosine is bounded by
its alternating Taylor sums of degrees 30 and 32 on $[0,\pi/2]$ after
reflection. Products and comparisons use outward rounding. The two
trees accept respectively 70\,701 and 56\,549 boxes, both at maximum
depth 22. Their closed boxes cover the original domain.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B:par:four}]
The two isolated diagonals pay for the interference of the sides. In each
band apply the arithmetic--geometric mean inequality and then sum to get
\[
 M(k+l)Z_{0,k+l}+M(k-l)Z_{k,l}\ \ge 2\sqrt{M(k+l)M(k-l)}\sum_i|\Pi_i| .
\]
By \eqref{B:par:phase} the adverse contribution of the parallel sides is
at most $2(\delta(k)+\delta(l))\sum_i|\Pi_i|$ in magnitude.
Lemma~\ref{B:par:theta} now gives \eqref{B:par:gain}. The argument for
the equality case in Corollary~\ref{B:par:sidon} applies unchanged.
\end{proof}

\paragraph{Variation of the coupling.}
The same argument proves \eqref{B:par:gain} for $0\le\alpha\le1/2$
with $D=b+\alpha J$, $L=b-\alpha J$ and coefficient $\alpha$ in
front of the $W$ sum. On $1/2\le\alpha\le9/16$ it gives these
same replacements with last coefficient $1/80$. Indeed the residual
matrix is positive provided $b\le(2-\alpha)J$, which holds at
$\alpha=9/16$ by the certified theta bounds. The diagonal cost
$M_\alpha=2P-b-\alpha|T|$ decreases with $\alpha$. The second run
of the same subdivision, using $9/16$ instead of $1/2$ and $1/160$
instead of $1/40$, accepts 420\,455 and 340\,613 boxes, at maximum
depth 26. Corollary~\ref{B:par:sidon} extends to this entire range with
the same replacements of $D,L$ and the coefficient of $W$; its equality
classification applies when $\alpha>0$.

\section{Unrestricted fields on four square repetitions}\label{B:sec:squarecells}
Here the common period lattice is $n\mathbb Z^2$ and $N=n^2$ is the flux.
The common boundary phases are arbitrary and the total mean intensity is
two. We keep the cell shape fixed. This allows all $N$ complex coefficients
in each band to vary and includes states supported on many resonant momenta.

\begin{AbrThm}[Square cells of sides two, four, six and eight]\label{B:cells:main}
For $n\in\{2,4,6,8\}$ and $2/5\le\alpha\le23/25$, every pair in the full
LLL on this square satisfies $Q_\alpha\ge D(\alpha)=b+\alpha J$. Precisely the equal-population
aligned primitive squares displaced by a half diagonal attain equality,
with their allowed common translations and independent phases.
\end{AbrThm}

\paragraph{Fourier coordinates.}
Let $X,Y,F$ be as in \eqref{B:ff:weyl}--\eqref{B:ff:fourier}. Average both
arrays over the eight symmetries of the aligned square. This preserves
the energy and \eqref{B:ff:poly}, since the weight and the cosine of the
determinant pairing are invariant. Represent each orbit by
$r=(i,j)$, $0\le j\le i\le N/2$, with multiplicity $m_r$. In this
paragraph $F$ denotes the transform on these representatives. Writing
$c_{ij}=\cos(2\pi ij/N)$ gives the explicit entries
\begin{equation}
 F_{(i,j),(u,v)}
 =\frac{m_{(u,v)}}{2N}\big(c_{iu}c_{jv}+c_{iv}c_{ju}\big).
 \label{B:cells:transform}
\end{equation}
The orbit weight is
$w_{(i,j)}=m_{(i,j)}\vartheta_i\vartheta_j$, with
$\vartheta_i=\sum_{a\in\mathbb Z}e^{-\pi(i/n+na)^2}$.
Let $H$ denote the subgroup where both coordinates are divisible by $n$,
let $H'=H+(n/2,n/2)$, and write $e_r=(-1)^{(i+j)/n}$ on $H$.
Use the same letters for their sets of representatives. The aligned
trial has $X^*=\mathbf1_H$, $Y^*=e\mathbf1_H$. The annihilator of
$H$ is itself, so $FX^*=X^*$ and $FY^*=\mathbf1_{H'}$.

Set $s=(X_0-Y_0)/2=(t_1-t_2)^2/4$, so $X_0=1+s$, $Y_0=1-s$.
Use nonnegative deviations
\[
 (a_r,b_r)=
 \begin{cases}
 (X_0-X_r,\;Y_0-e_rY_r),&r\in H\setminus\{0\},\\
 (X_r+Y_r,\;X_r-Y_r),&r\notin H.
 \end{cases}
 \qquad
 \mathcal V=s+\sum_{r\ne0}(a_r+b_r).
\]
They give $2\#\{r\}-1$ coordinates for the deviation of both arrays.
The finite certificates give a quantitative lower bound on the whole interval,
\begin{equation}
       Q_\alpha-D(\alpha)\ \ge\ \mathcal V/(4n^6).
       \label{B:cells:coercive}
\end{equation}

\begin{proof}
The following coefficient formulas specify the entire dual verification.
Write $\Delta X=X-X^*$ and $\Delta Y=Y-Y^*$. Start with
$w\cdot(\Delta X+\alpha\Delta Y)$. Subtract a signed multiplier
$\lambda$ times $(I-F)\Delta X$, then subtract nonnegative multiples of
the following active inequalities:
\[
 X-eY\ge0\ (H),\qquad FY\ge0\ ((H')^c),\qquad Y_0-FY\ge0\ (H').
\]
All these rows vanish at the trial. Denote their nonnegative multipliers
by $\mu,\nu,\xi$ respectively, extended by zero outside the specified
sets. For $n=8$ at $\alpha=23/25$ also subtract the nonnegative
rows $M_2,M_3$ in \eqref{B:sphere:positive}, with multipliers $\zeta_2,\zeta_3$.
These rows vanish exactly at the displaced square by the square identities
in Section~\ref{B:sec:coupledsquare}. Set these multipliers to zero in the
other seven certificates. The result is $A\cdot\Delta X+B\cdot\Delta Y$, where
\[
 A=w-\lambda+F^\top\lambda-\mu,\qquad
 B=\alpha w+e\mu+F^\top(\xi-\nu)-\mathbf1_{\{0\}}\sum_r\xi_r
     -\sum_{h=2,3}\zeta_h w^{(h)} .
\]
Here $w^{(h)}$ is the orbit weight with $g(q)$ replaced by
$g(q)L_h(2\pi|q|^2)$. The coefficient of $s$ is $\sum_{r\in H}(A_r-e_rB_r)$. Those of
$(a_r,b_r)$ are $(-A_r,-e_rB_r)$ on $H\setminus\{0\}$ and
$((A_r+B_r)/2,(A_r-B_r)/2)$ off $H$. Thus a lower bound for every
coefficient proves the same multiple of $\mathcal V$.

The file \emph{square\_cell\_duals.json} specifies the multipliers as
integers divided by $2^{46}$ in lexicographic order of $(i,j)$.
The verifier checks their signs and all coefficients using integer
intervals with denominator $2^{82}$. It encloses each cosine after
reflection to $[0,\pi/2]$ by the alternating Taylor sums of degrees 34
and 36. For the Gaussian it raises an interval for $e^{-\pi/N}$ to
$(i+Na)^2$ for $|a|\le5$. For $w^{(h)}$ expand the Laguerre polynomial and the powers of the sum
of the two squared coordinates. This requires the same one-dimensional
weights multiplied by powers $t^j$ of a squared coordinate, $0\le j\le3$.
In the omitted tails $t\ge121$, and $t^j e^{-\pi t}\le e^{-\pi t/2}$.
Each one-dimensional tail sum is less than $4e^{-121\pi/2}<2^{-82}$. The numbers
of resulting coefficients are respectively $11,89,379,1121$.
At both coupling endpoints every coefficient exceeds $1/(4n^6)$.
The energy difference $Q_\alpha-D(\alpha)$ is affine in $\alpha$ at
fixed fields, and $\mathcal V$ is independent of $\alpha$. Interpolation
proves \eqref{B:cells:coercive}.

At equality $\mathcal V=0$. In particular $t_1=t_2=1$, and the averaged
arrays equal the trial. On $H$ the original unaveraged $X_r$ are bounded
above by one, and $e_rY_r$ is also bounded above by one with the sign
constant on each orbit. Their orbit averages equal one, so both bounds
are saturated before averaging. Thus each wave is a joint eigenvector
of the primitive translations. Their joint eigenspaces have dimension one:
the projector onto any character has trace $N/|H|=1$, by the translation
trace orthogonality of Section~\ref{B:sec:threeflux}. The relative
eigencharacter on $H$ is precisely $e$, which gives displacement $d$.
Conversely these choices realize the trial for the prescribed holonomies.
\end{proof}

\begin{AbrCor}[A three-dimensional prism with transverse LLL sections]\label{B:cells:prism}
Fix a square and a coupling from Theorem~\ref{B:cells:main}. Give the
prism free ends at $0,H$ and an imposed constant axial field. In axial
gauge let $w(z)$ be an $H^1$ path in the pair of transverse LLL spaces
with fixed common holonomies. Denote its slice mass by $m(z)$ and
suppose $H^{-1}\int_0^H m(z)\,dz=2$. For $c>0$ the volume-averaged
reduced energy satisfies
\begin{align*}
 \frac1H\int_0^H\left[Q_\alpha(w(z))+
                 c\sum_i\|\partial_z w_i\|_2^2\right]dz
 \ \ge\ D(\alpha)&+\frac{D(\alpha)}{4H}\int_0^H(m(z)-2)^2\,dz\\
 &+\frac cH\int_0^H\sum_i\|\partial_z w_i\|_2^2\,dz .
\end{align*}
The minimum equals $D(\alpha)$. All minimizers in axial gauge are
constant in $z$ and have the planar equality profile.
\end{AbrCor}
\begin{proof}
The quartic homogeneity gives $Q_\alpha(w(z))\ge D(\alpha)m(z)^2/4$
on each slice, including zero slices by continuity. Integrating and
using the prescribed mean mass gives the displayed estimate. Extending
a minimizing pair constantly in $z$ attains equality with the minimum.
There $\partial_z w_i=0$ for both bands, and Theorem~\ref{B:cells:main}
applies to the common slice. This conclusion uses the imposed axial
field and the transverse LLL constraint; Section~\ref{B:sec:product}
treats the separate one-component Gibbs functional with variable induction.
\end{proof}

\section{How a rotated square occupies several Bloch momenta}\label{B:sec:squarerot}
The label count depends on the choice of primitive axes. On a larger
square a different orientation can use several labels and attain
exactly the same quartic energy. We quantify this effect for the
two displaced components together.

\begin{AbrProp}[Support of a commensurate rotation]\label{B:rot:support}
Identify the primitive lattice $\Lambda$ with $\mathbb Z[i]$ and write
$d=(1+i)/2$. Suppose $r$ is a unit complex number with rational real
and imaginary parts. Write $r=u/v$ in coprime Gaussian integers and let
$s=|u|^2=|v|^2$. On a common compatible repetition, a normalized
one-flux square wave of orientation $r$ has exactly $s$ occupied Bloch
labels in the aligned basis, each of modulus $s^{-1/2}$. For the pair
at displacement $rd$, the two sets of labels coincide when each band
is expressed in its own reference basis $T_a u_i$ of Section~\ref{B:sec:squareinterference}.
On an aligned square $n\Lambda$ with even $n$, this orientation occurs
if and only if $s\mid n$. Each such pair with unit component masses
has energy $b+\alpha J$ at every coupling.
\end{AbrProp}
\begin{proof}
The elementary coincidence-lattice calculation is included to specify
the indices; see also Loquias and Zeiner~\cite{B:loquias}. Coprimality
gives $\Lambda\cap r\Lambda=u\Lambda$: the condition $w=(u/v)t$
with integral $w,t$ is equivalent to $u\mid w$. The index is $s$.
Since $u\bar u=v\bar v$, one has $v$ associated to $\bar u$.
Indeed a prime dividing $u$ must divide $\bar v$ with at least the
same multiplicity, and the norms agree. No common rational prime can
divide both coordinates of $u$, and neither a ramified nor an inert
prime can divide $u$. Hence either $s=1$, or its prime factors are
all $1$ modulo four. Conversely each product of such primes occurs by
choosing just one conjugate factor from each split pair, with the
prescribed exponents.

Translations in $u\Lambda$ impose a single character on the rotated
wave. Its possible aligned labels therefore form one coset of
\[
 K_s=(u\Lambda)^\circ/\Lambda=
                   (1/\bar u)\Lambda/\Lambda,
\]
where the annihilator uses the integral determinant pairing.
This coset has $s$ elements. The subgroup $r\Lambda$ shifts the labels
through all of $K_s$, since its image modulo $\Lambda$ has size $s$
and commutes with $u\Lambda$. Each translation in $r\Lambda$ preserves
the rotated wave up to phase. The coefficients have equal moduli
throughout the orbit, which proves the support and normalization.
Changing from the first to the displaced reference basis shifts the
second support relative to the first by $rd-d$. This lies in the
annihilator, because
\[
 \bar u(rd-d)=(\bar v-\bar u)d\in\Lambda.
\]
Indeed $u,v$ are both units modulo $1+i$. Thus the two support cosets
coincide.

Containment of $n\Lambda$ in the rotated periods is equivalent to
$u\mid n$, which for rational integer $n$ is equivalent to $s\mid n$,
using $(u,\bar u)=1$. If $n$ is even and $s\mid n$, the rotated
coordinates of each $n\Lambda$ period are even Gaussian integers:
$n/r=(n/s)v\bar u$ and $n/s$ is even. Hence the two components have
common boundary phases. A common translation can match any prescribed
holonomies. Finally rotation and translation preserve the area means
of the two self interactions and of the displaced overlap.
\end{proof}

\paragraph{A five-label equality state.}
The smallest nontrivial index is $s=5$. Take
\[
 r=(2+i)/(2-i)=(3+4i)/5,\qquad
 \phi=5^{-1/2}\sum_{j=0}^4T_{jr}u_1 .
\]
For the standard Landau-gauge square wave $T_{(a,b)}u_1=(-1)^{ab}u_1$
at integer $(a,b)$. Since $5r=3+4i$, $T_r$ cycles the five summands.
Also $ir-2r=-2-i$, so $T_{ir}$ preserves their span and commutes with
$T_r$. The invariant line of this five-cycle is one-dimensional.
Consequently $\phi$ is a joint eigenwave on $r\Lambda$. The fields
$(\phi,T_{rd}\phi)$ are allowed on $10\Lambda$ and attain $D$ at half
coupling. Their five label weights in either band are all $1/5$.
Figure~\ref{B:fig:rot} displays the two lattices and the common support.

\begin{figure}[htbp]
\centering
\includegraphics[width=.85\linewidth]{figures/rotated_square.pdf}
\caption{An index-five square rotation. The left panel shows the two
vortex sets, with filled and open points for the respective bands,
against the aligned unit grid. The right panel marks $jr$ modulo the
aligned lattice for $j=0,\ldots,4$. The spatial origin can be translated
with both vortex sets.}\label{B:fig:rot}
\end{figure}

On the $100$-flux square this example rules out any positive global
penalty for all states with several labels measured in the single aligned
basis. The energy could still equal the displaced-square value after
allowing every orientation of the primitive square. The next sections treat finite
arithmetic progressions at small steps and determine the full minimum
on this hundred-flux square. The comparison for unbounded cell sizes
and arbitrary supports is still open.

\section{Finite arithmetic progressions at long wavelength}\label{B:sec:packets}
A set of occupied labels can have many repeated differences even when its
step is arbitrarily small. Phase coherence permits a size-independent
comparison in this limit. Write $D=b+\alpha J$, $L=b-\alpha J$ and
$Q_\alpha$ as in Section~\ref{B:sec:squarestability}.

\begin{AbrThm}[Finite packets at small step]\label{B:pkt:main}
Fix an integer $m\ge1$ and a compact interval
$I\subset(\alpha_{\rm L},\alpha_{\rm U})$. There is $\eta(m,I)>0$
with the following property. On any compatible square repetition,
suppose the union of the two Bloch supports is contained in
$\{a,a+k,\ldots,a+mk\}$ and
$0<\Abrdist(k,\mathbb Z^2)<\eta(m,I)$. For all $\alpha\in I$ and all
pairs of total mean intensity two,
\[
                          Q_\alpha\ge b+\alpha J .
\]
The equality pairs have equal populations at one common occupied label.
The threshold is independent of the period lattice and of the amplitudes.
It may depend on $m$. In particular a sequence of strictly improving
packets with $k\to0$ would need unbounded packet diameter in integer
index units.
\end{AbrThm}

\paragraph{An energy with distinct integer differences.}
Translate the first label to zero and lift $k$ close to zero. For
$\operatorname{ord}(k)>2m$, the nonzero frequency classes are
$\pm h k$, $1\le h\le m$. Write $z_{ia}$ for the coefficient at $ak$,
$x_{ia}=|z_{ia}|^2$, and
$v_{i,h,a}=\overline{z_{ia}}z_{i,a+h}$, with missing coefficients zero.
Put $s_{i,h}=\sum_a v_{i,h,a}$. The zero frequency class contributes
the single-label costs and the cross terms
$P(hk)Z_{a,a+h}+\alpha R(hk)W_{a,a+h}$ of Section~\ref{B:sec:squareinterference}.
In the other classes the two orientations combine to give
\begin{equation}
 \sum_{h=1}^m\sum_{n\in\mathbb Z^2}g(n-hk)
 \left(|f_1|^2+|f_2|^2+
             2\alpha\epsilon_n\AbrRea(\overline{f_1}f_2)\right),
 \quad f_i=\sum_a v_{i,h,a}e^{2\pi i a(n\wedge k)} .
 \label{B:pkt:formal}
\end{equation}
All lifts are collinear, so their Weyl area phases vanish. The formula
follows directly from the edge coefficient preceding \eqref{B:par:phase}.
It defines a real analytic function of $k$ for arbitrary real $k$ even
where frequency classes would coincide on an actual finite torus. We
denote the function by $Q^{\rm sep}(k,z)$, including the zero-class
contribution. Subtract $D$ on the space of total coefficient mass two
and write $F=Q^{\rm sep}-D$. The sum over $n$ shows $F(-k,z)=F(k,z)$,
and its derivatives converge locally uniformly by Gaussian decay.
For $k=\rho e$, $|e|=1$, the function is analytic in $q=\rho^2$ near
zero, uniformly in $e$ and $\alpha\in I$.

At zero its value is the circle average of the primitive two-band
quartic with envelopes $\sum_a z_{ia}e^{ia\theta}$. Equivalently,
\begin{equation}
 F(0,z)=\tfrac L4(t_1-t_2)^2+
 \sum_{h=1}^m\big[b(|s_{1,h}|^2+|s_{2,h}|^2)
                    +2\alpha J\AbrRea(\overline{s_{1,h}}s_{2,h})\big].
 \label{B:pkt:circle}
\end{equation}
The smaller eigenvalue in each summand is $L>0$. A nonzero finite
polynomial of constant modulus on the circle is a monomial: the
autocorrelation at the difference between its highest and lowest
occupied powers is the product of its two endpoint coefficients.
Thus the zero set consists of two monomials of modulus one. Their
integer indices can differ.

\begin{AbrLem}[Exchange of two differences]\label{B:pkt:exchange}
For identical coefficient vectors $z_{1a}=z_{2a}=z_a$ of norm one,
the entire first derivative in $q$ at zero is
\begin{equation}
 \partial_q F(0,z,z)=-2\pi D\sum_{h=1}^m h^2
                    \left|\sum_a\overline z_a z_{a+h}\right|^2 .
 \label{B:pkt:cancellation}
\end{equation}
It is independent of the direction $e$.
\end{AbrLem}
\begin{proof}
Write $v_{h,a}=\bar z_a z_{a+h}$ and $s_h=\sum_a v_{h,a}$.
The common-envelope expression for $F/2$ is the sum over $h$ of
\[
 (U(hk)-D)\sum_a|v_{h,a}|^2+
 \sum_{a,b}\bar v_{h,a}v_{h,b}\sum_n g(n-hk)(1+\alpha\epsilon_n)
                              e^{2\pi i(b-a)n\wedge k}.
\]
Put $A=2\pi^2\sum_n g(n)(1+\alpha\epsilon_n)(n\cdot e)^2$.
Square symmetry gives equal second moments on the two axes and zero
mixed moment on any orthonormal pair. The coefficient of $q$ in
$U(hk)-D$ is $-Ah^2$, and that in the inner sum is
$(A-\pi D)h^2-A(b-a)^2$. The needed algebraic identity is
\[
 \sum_{h,a,b}(a-b)^2\bar v_{h,a}v_{h,b}
   =\sum_h h^2\!\sum_{a\ne b}\bar v_{h,a}v_{h,b}.
\]
Indeed for $b=a+l$, $l>0$, the monomial is
$z_a z_{a+h+l}\overline{z_{a+h}z_{a+l}}$, symmetric in $h,l$.
The terms with $b<a$ supply its conjugate. Interchanging the two
positive differences in the finite sum proves the identity. All
terms with $A$ now cancel, giving \eqref{B:pkt:cancellation}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B:pkt:main}]
Compactness of the coefficient sphere and \eqref{B:pkt:circle} first
localize any putative failure as $q\downarrow0$ to a pair of
unit monomials. The phases can be fixed separately. If their indices
are $p_1\ne p_2$, their energy above $D$ equals
$\alpha(R((p_1-p_2)k)-J)$. Its coefficient in $q$ is strictly positive
uniformly in $e$ and $\alpha\in I$. Indeed $R$ is a product of
one-dimensional shifted theta functions with positive minimum and
positive second derivative there: in the derivative series the
first harmonic dominates $\sum_{j\ge2}j^2e^{-\pi j^2}$.
By continuity $\partial_q F(0,z)>0$ throughout a neighbourhood of
these configurations, while $F(0,z)\ge0$. Taylor's theorem excludes
a failure in that neighbourhood.

Consider a common index $p$. Choose coordinates with $z_{ip}>0$,
$t_{1,2}=1\pm d$, solving for the central amplitudes from these
masses. For each $h>0$ with $p-h,p+h$ both available, introduce
the complex variables
\[
 u_{i,h}=(z_{i,p+h}-\overline{z_{i,p-h}})/2,\qquad
 v_{i,h}=(z_{i,p+h}+\overline{z_{i,p-h}})/2 .
\]
Let $v$ also include $d$ and unpaired side coefficients. At the
monomial the kernel of the Hessian of \eqref{B:pkt:circle} is exactly
the $u$ space: the linear parts of the autocorrelations are $2v_{i,h}$
or the single unpaired coefficient or its conjugate. Their two-band
weight is positive definite, as is the mass-imbalance coefficient.
The Hessian in $v$ is consequently positive definite. By the analytic
implicit function theorem, for small $q,u$ there is a unique local
minimizer $v(q,u)$ in these variables, with a uniform positive lower
Hessian bound. Denote the minimized energy by $\Phi(q,u)$.
The monomial remains stationary with energy zero, so $\Phi(q,0)=0$
and its gradient there vanishes. These assertions and the local
neighbourhoods can be chosen uniformly by compactness in $e,\alpha$.
When there are no paired side labels, positivity in $v$ already proves
the desired conclusion.

Take common and relative coordinates $T=(u_1+u_2)/\sqrt2$ and
$S=(u_1-u_2)/\sqrt2$. Write $H(q,T,S)$ for the quadratic Taylor
term of $\Phi$ at zero. Minimizing the full quadratic form in the
$v$ variables and using \eqref{B:bl:half} yields, for some $c_I>0$,
\begin{equation}
 H(q,T,S)\ \ge\ c_I\big(q^2\|T\|^2+q\|S\|^2\big).
 \label{B:pkt:hess}
\end{equation}
Each paired harmonic has physical momentum $hk$, and the passage to
$u,v$ bounds the full coefficient norm below by a constant times its
$u$ norm. Band exchange separates the two sectors in this quadratic
form. For a general compact $I$ in the open stability interval, the
full Hessian at each coupling in $I$ dominates a fixed positive
multiple of its value at $1/2$: interpolate the affine Hessian with
the semidefinite form at the appropriate endpoint of
Theorem~\ref{B:bl:main}. The bound first obtained on finite repetitions
extends to all small real $k$ by continuity from rational momenta.

Put $B=\Phi-H$ and $a=\|(T,S)\|$. Uniformly near zero, $B$ and its
first two $q$ derivatives have zero Taylor terms through degree two
in $(T,S)$. At $q=0$ we have $H=0$ and $B=\Phi(0,\cdot)\ge0$.
At $S=0$ band exchange and uniqueness give identical minimizing
coefficient vectors. The derivative of the minimized energy is the
partial derivative at this minimizer, since its $v$ gradient vanishes.
Lemma~\ref{B:pkt:exchange} and \eqref{B:pkt:circle} therefore give
\[
 |\partial_q\Phi(0,T,0)|\le \pi m^2\Phi(0,T,0).
\]
The right side has zero quadratic Taylor term, so
$\partial_q H(0,T,0)=0$. The same derivative bound holds with $B$ on
the left. Both $\partial_q B(0,T,S)$ and $\Phi(0,T,S)$ are even in $S$
by band exchange. Their Hessians in $S$ are $O(a)$ because their
quadratic Taylor terms vanish. Subtracting their values at $S=0$ by
Taylor's theorem gives
\[
 \partial_q B(0,T,S)\ge-\pi m^2\Phi(0,T,S)-C a\|S\|^2 .
\]
A second Taylor expansion in $q$, using
$|\partial_q^2B(q,T,S)|\le C a^3$, proves
\[
 \Phi(q,T,S)\ge H(q,T,S)+(1-\pi m^2q)\Phi(0,T,S)
                       -Cqa\|S\|^2-Cq^2a^3 .
\]
For small $a$ and $q>0$ the last two terms are absorbed by
\eqref{B:pkt:hess}. Equality requires $T=S=0$ and then $v=0$. This
covers all common monomials. Taking $\eta<1/(2m)$ ensures that
the frequency classes in \eqref{B:pkt:formal} are distinct for every
nonzero compatible step in the stated ball. The preceding compactness
argument gives the asserted threshold.
\end{proof}

\paragraph{Why the quadratic estimate alone is insufficient.}
For a four-term packet, the polynomial with coefficients
$(-t,1-t^2,t(1-t^2),t^2(1-t^2))$, normalized to norm one, has distance
of order $|t|$ from its limiting monomial. Its three nonconstant
autocorrelations are $O(|t|^3)$ and the last has magnitude asymptotic
to $|t|^3$. The formal zero-step surplus is therefore of order $|t|^6$
when both bands use this polynomial. The signed derivative
\eqref{B:pkt:cancellation} controls the perturbation at this same flat
configuration.

\begin{AbrCor}[Finite clusters and all four-point clusters]\label{B:pkt:cluster}
Fix $I$ as in Theorem~\ref{B:pkt:main}. In a cluster of at most $M$
labels of lifted diameter $\rho$, assume that distinct labels have
distance at least $\sigma\rho$, for fixed $\sigma>0$. There is
$\eta(M,\sigma,I)>0$ such that $0<\rho<\eta$ implies $Q_\alpha\ge D$
for every normalized pair on this cluster. The separation condition can
be omitted if neither individual band's support contains a nontrivial
three-term arithmetic progression. It can also be omitted for at most
four occupied labels with arbitrary additive relations: there is then
a uniform $\eta_4(I)>0$. In each case
equality requires a common single label and equal populations.
\end{AbrCor}
\begin{proof}
For the first assertion write the lifts as $\rho a$ in a unit-diameter
set. Record the partition of the ordered pairs by equality of their
differences $h$. There are finitely many partitions for bounded $M$.
In the full oriented-difference convention, the common-envelope
coefficient at relative shift $l=b-a$ in the class $h$ is
\[
 e^{\pi i\rho^2 l\wedge h}\sum_n g(n-\rho h)(1+\alpha\epsilon_n)
                                    e^{2\pi i\rho n\wedge l}.
\]
For $A$ from the proof of Lemma~\ref{B:pkt:exchange} its coefficient
in $q$ is
$(A-\pi D)|h|^2-A|l|^2+i(2A-\pi D)(h\wedge l)$.
Each term with $h,l\ne0$ has the same amplitude monomial when $h,l$
are exchanged. The imaginary terms therefore cancel, and the real
terms combine as in that lemma. With $s_h=\sum_a\bar z_a z_{a+h}$
the derivative for both bands together is
$-\pi D\sum_{h\ne0}|h|^2|s_h|^2$, summed over all orientations.

The proof using $u,v$ now works with one paired variable per opposite
pair of differences at a carrier. To check uniformity, take a
sequence of normalized shapes, pass to a fixed partition and let
the positions converge. Keep the original classes separate in their
limiting polynomial, including when two limiting differences coincide.
In each band the nonzero autocorrelation of the extreme pair still
excludes every nonmonomial zero: choose a generic linear functional
separating the finitely many limiting positions, which are distinct by
the separation assumption. The maximum-minus-minimum difference of
the occupied positions has a unique ordered pair even in the limit.
The Hessian at a common monomial still has the kernel described by the
original opposite pairs. On the transverse coordinates its limiting
positive bound follows directly from \eqref{B:pkt:circle} with the
class sums. In \eqref{B:pkt:hess} each nonzero normalized $|h|$ is at
least $\sigma$, and all derivatives used in the proof are uniform
on the compact position set. For distinct monomial carriers the
quadratic cost in their separation is also bounded below uniformly.
This proves the first assertion, including noncollinear clusters.

Now allow arbitrarily small relative separations. Fix a difference
partition and the set of allowed slots in each band along a contrary
sequence. The zero-scale polynomial depends only on these discrete
data. To identify its zeros choose any one of the original configurations
realizing the partition, and use the unique extreme occupied pair
in that configuration. This again gives one monomial per band,
even if points merge in the normalized limiting shape. If neither
individual set contains a progression, there are no paired side
variables about either carrier. The full Hessian, with phases fixed
and total mass prescribed, is positive at every such zero and
stays uniformly positive nearby. For every actual configuration
the two selected monomials at equal mass are stationary, since their
densities are primitive periodic and the derivative in the mass
imbalance vanishes. Their energy is $b+\alpha R(p_1-p_2)\ge D$,
where $p_1,p_2$ are the physical label positions. Local convexity
proves the assertion. This argument permits repeated differences
between disjoint edges.

For four points it remains to consider a progression $0,k,2k$ with
at most one extra point $d$. A triple alone follows from
Theorem~\ref{B:pkt:main}. Work in a small lifted ball, so the
relations do not wrap around the primitive lattice. Any additional nontrivial
relation of two pair sums involving $d$ forces
\[
 d\in\{-2k,-k,k/2,3k/2,3k,4k\}.
\]
Indeed $d$ can be the midpoint or endpoint of a progression with two
of the three points, or the fourth corner formed with all three.
Each listed set fits into a progression of diameter at most four
in integer units, so Theorem~\ref{B:pkt:main} applies.

Otherwise the quartic is invariant under multiplying the $d$
coefficient in both bands by a common arbitrary phase independent
of the other three labels. At a vanishing-diameter limit the separated
polynomial has the nonnegative class sum form \eqref{B:pkt:circle}.
Within the three original labels the extreme occupied difference is
unique. Any occupied edge to $d$ is a singleton within its band,
so again the only zeros are unit monomials, one per band. This
argument retains the fixed partition even if two normalized points
approach each other.

If both carriers are in the triple, the Hessian in the two $d$
coefficients is uniformly positive near this limit. Each such variation
produces an unpaired linear autocorrelation, and the two-band
matrix has smallest eigenvalue $L$. The independent phase symmetry
makes the derivative in these coefficients zero when they vanish.
Positive curvature therefore reduces the bound to the triple. When
both carriers are at $d$ the same argument makes the triple
coefficients massive and reduces to the common monomial. Here and
below these comparisons use local coordinates with the carrier phases
fixed and their sizes recovered from the two masses.

Finally suppose that one carrier is $p$ in the triple and the other
is $d$. Combining the independent $d$ phase with the inverse constant
phase of the second band fixes the subspace on which the first band
uses only the triple and the second only $d$. All discarded variables
have positive Hessian there near the limiting monomials: in each
band the discarded linear autocorrelations are unpaired edges joining
the two groups. Their derivative in the discarded variables vanishes
by the symmetry. It remains to minimize on the fixed subspace.
First place the second carrier at $p$, and call the corresponding
surplus $F_p$. The local proof of Theorem~\ref{B:pkt:main} gives
$F_p\ge c|k|^2 A_s^2$, where $A_s^2=\sum_{j\ne p}|z_{1j}|^2$.
In fact $u_2=0$, so the relative coordinate controls $u_1$ in
\eqref{B:pkt:hess}. The uniformly positive transverse Hessian controls
the distance to $v(q,u)$, and $\|v(q,u)\|\le C\|u\|$. This also
covers a carrier at an endpoint of the triple.

Restoring the second carrier to $d$ changes only the overlap energy,
by $\alpha t_2\sum_j x_{1j}[R(j-d)-R(j-p)]$, with $j$ ranging over
the three positions. The Hessian of $R$ is positive definite near
zero, $\nabla R(0)=0$ and $|j-p|\le2|k|$. Since both masses are near
one, Taylor's formula bounds this change below by
$c_1|d-p|^2-C|d-p||k|A_s^2$.
Completing the square gives a lower bound of
$c_1|d-p|^2/2-C'|k|^2 A_s^4$. The last term is absorbed by $F_p$
for small $A_s$. This also excludes equality for distinct carriers.
A contrary sequence of shrinking four-point sets would enter one of
these finitely many cases, proving the uniform assertion.
\end{proof}

\section{The square of side ten with all orientations allowed}\label{B:sec:hundred}
The rotated equality state from Section~\ref{B:sec:squarerot} requires
a different finite comparison from that for the smaller squares.
Fix $N=100$, common magnetic boundary phases, and $I_{10}=[9/20,23/25]$. The total mean intensity is two.

\begin{AbrThm}[The full hundred-flux square]\label{B:cent:main}
On the fixed torus $\mathbb R^2/(10\mathbb Z^2)$ every LLL pair satisfies
$Q_\alpha\ge b+\alpha J$ for $\alpha\in I_{10}$. The equality states are
equal-population primitive square waves displaced by a half diagonal.
Modulo the symmetries of each primitive square their orientations are
exactly $1$, $r=(3+4i)/5$ and $\bar r$. The allowed translations and
independent component phases realize all equality pairs.
\end{AbrThm}

\paragraph{Relative Taylor coefficients of a square pair.}
In the notation of \eqref{B:sphere:jets}, the displaced square satisfies
\begin{equation}
 M_{4a+2}=M_{4a+3}=0\qquad(a=0,1,\ldots). \label{B:cent:selection}
\end{equation}
To see this, fix an orientation and use a centred holomorphic gauge.
For each centre $z$, the function of $w$ given by $F(z+w)G(z-w)$
belongs to the same degree-two theta space on the primitive square.
Indeed its multiplier at $w+v$ is
$\epsilon_v\exp(2\pi\bar v w+\pi|v|^2)$, for $v$ in the primitive
lattice. The common centre phases cancel and the remaining character
is $-1$ on each primitive generator. The space has dimension two by
the LLL count of Section~\ref{B:sec:threeflux}, and rotation $w\mapsto iw$
preserves it. Evaluation and first derivative at zero give independent
functionals: at a simple zero of $F$ disjoint from the zeros of $G$
the value vanishes and the derivative is nonzero, and at a generic
centre the value is nonzero. They thus give coordinates for this
space. In those coordinates the rotation acts by $1,i$, so the only
possible Taylor powers are $0,1$ modulo four. Multiplying by the
constant from the centred gauge leaves the zero coefficients unchanged.

\paragraph{Two points in the space of Fourier arrays.}
Keep the square orbit coordinates of Section~\ref{B:sec:squarecells}.
Let $v$ list $s$ followed by $(a_j,b_j)$ for each nonzero orbit.
Its dimension is $2651$ and $v\ge0$. The aligned trial is $v=0$.
After averaging over the eight square symmetries the two rotated
trials give the same vector $t$. Its nonzero entries occur on a set
$J_f$ of size 56. For clarity, on the orbit represented by $(i,j)$
form the two pairs
\[
 (u_\pm,v_\pm)=(3i\pm4j,3j\mp4i).
\]
For each sign, the trial $X$ is the indicator that both numbers are
zero modulo 50. On that subgroup $Y$ is $X$ times
$(-1)^{(u_\pm+v_\pm)/50}$. Its transform $FY$ is the indicator that
both numbers are 25 modulo 50. These formulas follow from rotating
the primitive periods, their two signs and their annihilator. Average
the two signs before converting the arrays to $v$ to obtain $t$.
Write $Z$ for the other 2595 coordinates.

Let $E$ be the equality matrix for $(I-F)\Delta X$ in the $v$ coordinates.
From the inequalities in the proof of Theorem~\ref{B:cells:main} keep
only those which vanish at both trials, and allow the nonnegative mixed
rows in \eqref{B:cent:selection}. Denote the resulting matrix by $A$.
Every physical array satisfies $Ev=0$, $Av\ge0$. A row of either
matrix annihilates $t$. Let $c\cdot v=Q_\alpha-D$ be the relative
energy. Rotation invariance gives the exact identity $c\cdot t=0$.
All these cancellations hold before any numerical computation.

\paragraph{A certificate transverse to the line of equal energies.}
Fix the last index $j_*$ of $J_f$ in the ordering of
Section~\ref{B:sec:squarecells}. Set $w=v-(v_{j_*}/t_{j_*})t$.
Then $w_Z=v_Z$, $w_{j_*}=0$, $Ew=0$, $Aw=Av$. A certificate supplies
55 pivot rows from $E,A$, with the subset of inequality pivots
denoted by $A_P$. Put
\[
 S(v)=\sum_{j\in Z}v_j+\sum_{i\in P}(A v)_i.
\]
Let $P_0$ be the square pivot matrix restricted to the 55 columns
$J_f\setminus\{j_*\}$, and $P_Z$ the pivot matrix on $Z$.
When $P_0$ is invertible, the pivot equations yield
\begin{equation}
 \|w_{J_f\setminus\{j_*\}}\|_1\le C S(v),\qquad
 C=\|P_0^{-1}\|_1\max(1,\|P_Z\|_1).
 \label{B:cent:inverse}
\end{equation}
The equality rows have zero right side and the inequality pivot
values are nonnegative; this proves the estimate without any
sign condition on the 55 components of $w$.

Choose signed multipliers $\lambda$ for $E$ and nonnegative
multipliers $\mu$ for $A$. Compute $e=c-E^\top\lambda-A^\top\mu$.
Let $p$ be a lower bound for every $e_j$, $j\in Z$, and every
$\mu_i$, $i\in P$. If $\varepsilon$ bounds $|e_j|$ on
$J_f\setminus\{j_*\}$, then
\[
       c\cdot v=c\cdot w\ge(p-C\varepsilon)S(v).
\]
The file \emph{hundred\_flux\_duals.json} supplies the pivot rows
and integer multipliers with denominator $2^{50}$. The verifier
reconstructs their matrices from \eqref{B:cells:transform}. For each
pivot matrix it checks a dyadic approximate inverse $B$ by
$\|I-BP_0\|_1<1/2$, giving $\|P_0^{-1}\|_1\le2\|B\|_1$.
The cosine intervals, Gaussian enclosures and mixed Laguerre weights
are evaluated outward as in Section~\ref{B:sec:squarecells}; the
one-dimensional moments use $350$ intermediate fractional bits.
On omitted coordinate squares $u>3000$ one has
$u^{23}e^{-\pi u}\le e^{-\pi u/2}$. This bounds every omitted
tail through order twenty-three. The certificate at half coupling gives
$C\le3673$. Each supplied endpoint verifies $p-C\varepsilon>10^{-8}$.
Affinity of the energy in
$\alpha$ gives the comparison between them.

\begin{proof}[Equality and proof of Theorem~\ref{B:cent:main}]
The certificates prove the lower bound. At equality $S(v)=0$ for
a certifying endpoint (at an interior point use linear interpolation).
Equation~\eqref{B:cent:inverse} forces $w=0$, hence $v=a t$.
Here $0\le a\le1$. The lower inequality follows from positivity on
$J_f$, and the upper from $X_{(10,0)}=1-a\ge0$. Conversely every
point of that segment attains the same energy in the convex array
relaxation. A physical pair on it has $s=0$ and its two mixed moments
$M_2,M_3$ vanish, by linearity and \eqref{B:cent:selection}. Both bands
have mass one. Theorem~\ref{B:sphere:rigid} now forces a single displaced
square pair. Proposition~\ref{B:rot:support} requires its coincidence
index to divide ten, so it is one or five. The two conjugate Gaussian
prime choices at five give $r,\bar r$ up to units. All three orientations
actually occur at the prescribed common holonomies.
\end{proof}

\section{Packets near a rational step}\label{B:sec:folding}
Some rational limits identify several of the integer labels on the finite
torus. Averaging over a single relative phase retains the information
from the integer indices.

\begin{AbrCor}[Neighbourhoods of certified square grids]\label{B:pkt:grid}
Let $n=2,4,6,8$ and $I\subset[2/5,23/25]$ be compact, or $n=10$
and $I\subset I_{10}$ be compact. For each fixed integer packet
diameter $m$, there is a neighbourhood of
$(n^{-1}\mathbb Z^2)/\mathbb Z^2$ such that
$Q_\alpha\ge D$ for every mass-two arithmetic packet of diameter
$m$ whose step in this neighbourhood has order greater than $2m$,
uniformly for $\alpha\in I$. Equality at these steps requires one
common occupied label with equal populations. At any grid step itself
the full physical comparison holds on its supporting repetition by
descent to the certified square after a common translation.
\end{AbrCor}
\begin{proof}
Fix a grid point $k_0$, of order $d$. Consider the fields on the
$n$-square obtained by giving the $j$th coefficient in each band
the phase $e^{ij\theta}$, using the actual translates $T_{jk_0}u_i$
even if their labels coincide. Let their combined mass be $m_\theta$.
The mean of $m_\theta$ is two. Taking the mean in $\theta$ of the
physical quartic retains precisely the terms with equal integer
differences, regardless of coincidence modulo the lattice. Parseval
and \eqref{B:pkt:formal} give $Q^{\rm sep}(k_0,z)$ as that mean.
The finite-cell comparison gives a lower bound of
$D\,\mathbb E_\theta m_\theta^2/4\ge D$.

At equality $m_\theta$ is constantly two and every folded pair is
a finite-cell minimizer. For fixed holonomies the possible projected
eigenlines in each band are finite: for each allowed orientation one
diagonalizes a commuting primitive translation group on the finite
LLL. The two lines must be constant in $\theta$ by continuity.
Taking each integer Fourier coefficient of the folded wave shows
that each nonzero $z_{ij}T_{jk_0}u_i$ lies in its fixed line. Thus that
line is aligned, even on the hundred-flux square. The scalar coefficient
in this line has constant modulus one, hence is a monomial in
$e^{i\theta}$. Each band has one fine index $p_i$, and they are
congruent modulo $d$, because the aligned pair uses the same physical
label in the two reference bases.

Work in the mass coordinates of the proof of Theorem~\ref{B:pkt:main}
near one such pair. Let $U$ contain the coefficients at indices
congruent to $p_1$ modulo $d$, including both carriers, and let $V$
contain all remaining coefficients. The Hessian at $k_0$ is positive
definite on $V$. Indeed, for variations only in $V$, the first folded
variation contains no component along the carrier in either band.
The averaged Hessian on the constrained coefficient sphere is the mean
of the Hessians of $Q_\alpha-Dm_\theta$ along these folded variations:
the missing second derivatives of the mass sum to zero since its
mean is fixed. Each folded variation has zero linear mass change and
only nonzero physical momenta. Theorem~\ref{B:bl:main} makes the form
strictly positive unless the folded variation vanishes. Its mean
squared norm is the sum of squared fine coefficients by orthogonality
in $\theta$. This proves positive definiteness uniformly for $I$.
The same lower Hessian bound, slightly reduced, holds in a small
neighbourhood by continuity.

The transformation $z_{ij}\mapsto e^{2\pi i(j-p_1)/d}z_{ij}$
preserves the energy with integer differences separated, for every
$k$. It fixes $U$ and has no fixed vector on $V$. Hence the derivative
in $V$ at $V=0$ vanishes for every nearby choice of $U,k$.
Local convexity allows $V$ to be set to zero in a lower bound.
The remaining indices have the form $p+dj$. After a common translation,
$T_{dj k}u_i$ is a unit scalar times $T_{j d(k-k_0)}u_i$, since
$d k_0\in\mathbb Z^2$. These unit factors only change the complex
coefficients. The surviving packet has small step $d(k-k_0)$, so
Theorem~\ref{B:pkt:main} applies. For actual steps of order $>2m$
there are no unintended collisions of its differences either.
Compactness excludes failures away from the finitely many zero
configurations modulo phases; the grid itself is finite. At an
exact grid step the translated fields already have the periods of
the certified square, up to common boundary phases.
\end{proof}

\section{An axial interface between two square orientations}\label{B:sec:axialinterface}
The hundred-flux torus admits several distinct minimizing orientations
at the same common boundary phases. This gives a finite transverse
sample on which an axial transition between two orientations can be
defined without changing either bulk energy. Keep an imposed axial
field, transverse LLL sections and the real Hilbert norm
$\|w\|^2=\sum_i\langle |w_i|^2\rangle$ on the pair of sections.
All energies in this section are per unit transverse area.
For free ends the proof of Corollary~\ref{B:cells:prism} applies
also at side ten and selects columns of constant orientation.

Fix two minimizing pairs $a,b$ with different orientations, a coefficient
$c>0$ of the longitudinal gradient and $\alpha\in I_{10}$. Define
$\mathcal T_H$ as the infimum of
\[
 \int_0^H\{c\|w'(z)\|^2+Q_\alpha(w(z))-D\}\,dz
\]
over paths with endpoints $a,b$ and integrated mass $2H$.
For $V(w)=Q_\alpha(w)-D\|w\|^2+D$, define the weighted length
\[
 d_V(a,b)=\inf_\gamma\int_0^1\sqrt{V(\gamma(t))}\,\|\gamma'(t)\|\,dt ,
\]
over absolutely continuous curves of finite length joining the two
endpoints in the full transverse space. This is the weighted path
construction used in multiwell interfacial energies by
Baldo~\cite{B:baldo}. The finite array comparison determines its wells
here and allows an explicit path cost.

\begin{AbrThm}[Positive transition cost at fixed cross-section]\label{B:wall:main}
For the above endpoints,
\begin{equation}
          \lim_{H\to\infty}\mathcal T_H=2\sqrt c\,d_V(a,b)>0 .
          \label{B:wall:limit}
\end{equation}
For the aligned and rotated endpoints in \eqref{B:wall:waves} below at
$\alpha=1/2$, the limit $\sigma_{10}$ satisfies
\[
   8.5\times10^{-9}\sqrt c<\sigma_{10}<0.6191\sqrt c.
\]
\end{AbrThm}
\begin{proof}
Homogeneity and Theorem~\ref{B:cent:main} give
$V(w)\ge D(\|w\|^2-2)^2/4$. Its zero set is the union of the
classified minimizing pairs. At fixed holonomies this is a finite union
of compact phase orbits. Distinct orientations belong to disjoint
orbits. A closed annulus of sufficiently small positive width about the
orbit of $a$ separates it from the other orbits and has positive minimum
of $V$, by finite dimensionality. Any path to $b$ crosses it, proving
$d_V(a,b)>0$.

The integrated mass constraint replaces $Q_\alpha-D$ by $V$ in
$\mathcal T_H$. Pointwise $c\|w'\|^2+V\ge2\sqrt{cV}\,\|w'\|$ gives
the lower bound. For the reverse limit use an arbitrarily short
weighted-length competitor (within any given positive error of
$d_V$), and parametrize it by arclength $s$ and then by axial speed
$\sqrt{(V+\varepsilon)/c}$. Its action tends to its weighted length
times $2\sqrt c$ by dominated convergence, since its image is compact.
For fixed $\varepsilon>0$ the transition occupies a finite time and
has a fixed integrated excess mass $M$. On an added interval of
length $l$ at the $a$ end take
$w(z)=\sqrt{1+\lambda f(z/l)}\,a$, where $f$ is smooth, vanishes
at both ends, and has integral one on $[0,1]$. Choosing
$\lambda=-M/(2l)$ corrects the total mass. For large $l$ the radicand
is positive and the added action is $O(M^2/l)$ by quartic homogeneity.
Taking $H\to\infty$, then the regularization and approximation errors
to zero, proves \eqref{B:wall:limit}.

\paragraph{An explicit lower bound.}
At half coupling, let $A$ be either of the two wells in
\eqref{B:wall:waves}, denote its orbit under the two phases by
$\mathcal O_A$, and put $s=\Abrdist(w,\mathcal O_A)$.
Choose a closest phase representative $A'$ and write $w=A'+v$.
The two carrier coefficients of $v$ are real in the phase-adjusted
basis. Physical wavevectors before reduction modulo the oriented
primitive lattice belong to $(1/10)\mathbb Z^2$ in laboratory
coordinates. All three primitive lattices lie in this grid, so each
nonzero reduced vector has length at least $1/10$. By
\eqref{B:bl:half} and the two real amplitude eigenvalues,
the quadratic coefficient $H_{A'}(v)$ is at least
$a_0s^2$, where $a_0=3/40000$.

For a uniform quartic bound use the aligned Bloch basis in each band.
The sum of its one hundred squared pointwise moduli is the sum of
the primitive densities translated through the tenth-grid cosets.
Summing their Fourier series eliminates all frequencies outside
$10\mathbb Z^2$. The coefficient at zero is one before summation,
and the primitive density coefficients have modulus
$e^{-\pi|m|^2/2}$. Each resulting diagonal sum is thus bounded by
$100(1+2q/(1-q))^2<101$, with $q=e^{-50\pi}<1/1000$.
Cauchy--Schwarz gives $\sum_i|v_i(x)|^2\le101s^2$.
Since $\alpha=1/2$, this yields $Q_{1/2}(v)\le C_0s^4$ with
$C_0=101/2$ by integrating once.

Stationarity gives
$V(A'+tv)=t^2[H_{A'}(v)+t C_{A'}(v)+t^2 Q_{1/2}(v)]$.
The full cell comparison makes the bracket nonnegative on the real
line, so $|C_{A'}(v)|\le2\sqrt{H_{A'}(v)Q_{1/2}(v)}$.
For $s\le s_*=\sqrt{a_0/C_0}$ this implies
$\sqrt V\ge\sqrt{a_0}s-\sqrt{C_0}s^2$.
The distance between the phase orbits of \eqref{B:wall:waves} is
$2\sqrt{1-1/\sqrt5}$ by the component overlaps computed below.
Their closed $s_*$-neighbourhoods are disjoint. Since distance from
an orbit is one-Lipschitz, the initial and final parts of any path
each contribute at least
$\int_0^{s_*}(\sqrt{a_0}s-\sqrt{C_0}s^2)\,ds
=a_0^{3/2}/(6C_0)$ to its weighted length. With \eqref{B:wall:limit}
this gives $\sigma_{10}/\sqrt c\ge 2a_0^{3/2}/(3C_0)>8.5\times10^{-9}$.

\paragraph{An explicit transition.}
Use Section~\ref{B:sec:squarerot} and put
\begin{equation}
        a=(u,T_du),\qquad b=(\phi,-T_{rd}\phi),
        \qquad r=(3+4i)/5 . \label{B:wall:waves}
\end{equation}
The signs align the phases of the two component overlaps. Here
$K=\|b-a\|^2=4(1-1/\sqrt5)$. For example, in the first component
only the $j=0$ summand of $\phi$ overlaps with $u$. In the second,
$rd-d=(-3/5,1/5)$ and the $j=1$ summand gives a positive overlap
after the indicated sign. The Weyl product gives $1/\sqrt5$ in
both components. Write $W=Q_{1/2}(b-a)$ and $u_t=t(1-t)$.
The polynomial $V(a+t(b-a))$ has a double zero at both endpoints
because they minimize $V$. Comparing its quartic coefficient gives
the exact value $W u_t^2$. The squared norm of the same segment is
$m_t=2-Ku_t$.

On its normalization $w_s(t)=\sqrt{2/m_t}(a+t(b-a))$ the potential
and speed are
\[
 V(w_s)=C u_t^2/m_t^2,\qquad
 \|w_s'\|^2=B/m_t^2,\qquad
 C=4W-DK^2,\quad B=2(2K-K^2/4).
\]
Let $w(t)=(1-u_t/8)w_s(t)$, writing $v_t=1-u_t/8$.
Since $w_s$ has constant norm, its derivative is real-orthogonal to
it, and therefore
\begin{align*}
 V(w)&=u_t^2\big[D(1+v_t)^2/64+v_t^4 C/m_t^2\big],\\
 \|w'\|^2&=(1-4u_t)/32+v_t^2 B/m_t^2 .
\end{align*}
The certificate encloses $W$ between $2.7861327435$ and $2.7861327436$.
It uses the finite Weyl expectations on $(1/10)\mathbb Z^2$ in the
square $[-6,6]^2$. Outside the square, unitarity bounds each
expectation by four, and the one-dimensional Gaussian tails by
$4e^{-36\pi}$. Within it, all Weyl phases are two-hundredth roots
of unity and their cosines have the outward enclosures used in
Section~\ref{B:sec:squarecells}. Integrating the last display by upper
interval sums on 32\,768 equal subintervals of $[0,1/2]$ and reflecting
at $1/2$ gives $2\int_0^1\sqrt{V(w)}\,\|w'\|\,dt<0.6191$.
For comparison the path $w_s$ has the corresponding value between
$0.64436025$ and $0.64436027$. These are explicit upper trials;
the infimum in \eqref{B:wall:limit} allows every path in the two
hundred complex component coordinates.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=.9\linewidth]{figures/axial_transition.pdf}
\caption{The total intensity on the same three-by-three window in the
hundred-flux square along the comparison path for Theorem~\ref{B:wall:main}.
At $t=1/2$ the two waves interfere and their common amplitude is
reduced. The endpoint orientations are those of \eqref{B:wall:waves}.}
\label{B:fig:axialtransition}
\end{figure}
The surface cost in \eqref{B:wall:limit} takes the height to infinity
at fixed transverse area, with two pinned endpoint patterns. Its
behaviour when the transverse area also tends to infinity is open.

\section{An axial Bloch line with arbitrarily many modes}\label{B:sec:strip}
The packet diameter in Theorem~\ref{B:pkt:main} can be removed when all
the momenta lie on a horizontal or vertical circle in the Bloch torus.
The period in the other direction can then tend to infinity while every
mode on the circle is occupied. We determine the exact coupling interval
for this class within $0\le\alpha\le1$.

After a common translation and a quarter turn take the momenta in
$\{(0,t):t\in\mathbb R/\mathbb Z\}$. Equivalently, in the two reference
bases the fields retain their respective characters under the same
unit axial magnetic translation. In Landau gauge one can write
\begin{equation}\begin{aligned}
 w_1(x,y)&=2^{1/4}\sum_{n\in\mathbb Z}c_{1,n}
             e^{2\pi i n y-\pi(x-n)^2},\\
 w_2(x,y)&=2^{1/4}\sum_{n\in\mathbb Z}(-1)^n c_{2,n}
             e^{2\pi i(n+1/2)y-\pi(x-n-1/2)^2}.
\end{aligned}\label{B:strip:waves}\end{equation}
The two unit-translation characters differ by a sign, as required by the
half-diagonal displacement. The complex coefficients in each row may be
arbitrary $P$-periodic sequences, with $P$ any even integer. The common
rectangular period can be taken as $P$ by $2$. Conversely Fourier expansion
of the two rows gives the Bloch coefficients on this line, with a harmless
component phase for each translated basis vector. Every finite periodic
support on the line is included by choosing an even multiple of its
denominators. For fixed holonomies a common carrier or common twist can
first be removed by translation.

Write $q=e^{-\pi}$, $p=\sum_jq^{j^2}$ and $r=\sum_jq^{(j+1/2)^2}$.
Poisson summation gives $r=\sum_j(-1)^j q^{j^2}$. Thus $b=p^2$,
$J=r^2$ and $D=p^2+\alpha r^2$. The one-dimensional moments entering the threshold are
\[
 B=\sum_j j^2q^{j^2},\quad
 B_o=\sum_{j\ {\rm odd}}j^2q^{j^2},\quad B_e=B-B_o,
 \quad B_a=B_o-B_e,\quad C=\sum_l(2l+1)^2q^{(l+1/2)^2}.
\]
For a periodic row let $\mathbb E_n$ denote $P^{-1}\sum_{n=0}^{P-1}$.
Set $x_{i,n}=|c_{i,n}|^2$, $m=\sum_i\mathbb E_n x_{i,n}$ and
$A=\sum_i\mathbb E_n(x_{i,n}-1)^2$. Interleave the two first-neighbour
products as $Y_{2n}=\bar c_{1,n}c_{1,n+1}$,
$Y_{2n+1}=\bar c_{2,n}c_{2,n+1}$.
On these $2P$ sites let $\partial=T-I$ for the shift $T$, with
$\|f\|^2=P^{-1}\sum_{j=0}^{2P-1}|f_j|^2$. Write $E=\|\partial Y\|^2$
and $F=\|\partial^2Y\|^2$.

\begin{AbrThm}[Sharp minimum on an axial Bloch line]\label{B:strip:main}
Let $\alpha_0=4B^2/(CB_a)$ and $\Gamma(\alpha)=\alpha C B_a/4-B^2$.
For $\alpha_0\le\alpha\le1$ every pair in \eqref{B:strip:waves} satisfies
\begin{equation}
 Q_\alpha-Dm+D\ \ge\ A/32+\Gamma(\alpha)E+F/800 .
 \label{B:strip:coercive}
\end{equation}
At half coupling the amplitude coefficient $1/32$ can be increased to $1/4$.
At $m=2$ the minimum is $D$, uniformly in $P$. Modulo independent
phases, the equality pairs have a single common Bloch label and equal
populations. This holds also at $\alpha_0$. For each
$0\le\alpha<\alpha_0$ there are strictly lower-energy mass-two pairs on
arbitrarily long such cells. The threshold is the lower square stability
threshold $\alpha_{\rm L}$ of Theorem~\ref{B:bl:main}, with
\[
 0.37321550790897782596<\alpha_0<0.37321550790897782597 .
\]
\end{AbrThm}

\paragraph{The exact row energy.}
Put $y_{i,h,n}=\bar c_{i,n}c_{i,n+h}$ and let $Y_h$ denote its interleaving,
so $Y_1=Y$. With $T_n$ the shift on a single row, write
$\langle a,b\rangle_P=\mathbb E_n a_n\bar b_n$. Integration in
$y$ matches the two integer frequency differences. Integration of the
four Gaussians in $x$ then gives
\begin{align}
 Q_\alpha=\sum_{h,l\in\mathbb Z} q^{h^2}
 \bigg[&\frac{q^{l^2}}2\sum_i\AbrRea\langle y_{i,h},T_n^l y_{i,h}\rangle_P
  +\alpha(-1)^h q^{(l+1/2)^2}\AbrRea\langle y_{1,h},T_n^l y_{2,h}\rangle_P\bigg].
 \label{B:strip:row}
\end{align}
In fact the two density factors at difference $h$ each have Gaussian
width $2\pi$ and contribute $e^{-\pi h^2/2}$. Their centres are separated
by $l$ or $l+1/2$. The Gaussian integral cancels the normalization factor
$2$ from the four fields. The same calculation for one density gives
$\langle|w_i|^2\rangle=\mathbb E_n x_{i,n}$.

For $h\ne0$ use $2\AbrRea(a\bar b)=|a|^2+|b|^2-|a-b|^2$. In addition to
the amplitude term
$\tfrac12(p+\alpha(-1)^h r)\sum_i\mathbb E_n x_{i,n}x_{i,n+h}$,
the coefficient of $q^{h^2}$ becomes
\begin{equation}
 R_h=-\frac14\sum_l q^{l^2}\|(T^{2l}-I)Y_h\|^2
       -\frac{\alpha(-1)^h}{4}\sum_l q^{(l+1/2)^2}
                                  \|(T^{2l+1}-I)Y_h\|^2 .
 \label{B:strip:parity}
\end{equation}
The factor $1/4$ in the second sum uses reflection $l\mapsto-1-l$,
which exchanges the two starting parities.

\paragraph{Uniform scalar bounds.}
The $h=0$ part of \eqref{B:strip:row} is quadratic in the two amplitude
rows $x_i$. Its Fourier matrix, before the factor $1/2$, has diagonal
$a(t)=\sum_l q^{l^2}\cos(lt)$ and off-diagonal of modulus
$\alpha|d(t)|$, where $d(t)=\sum_l q^{(l+1/2)^2}e^{ilt}$. For
$s=|\cos(t/2)|$ and $t_p=p-1-2q$,
\[
 a(t)-\alpha|d(t)|\ge
 1-2q+4qs^2-t_p-2q^{1/4}s-(r-2q^{1/4})>1/6 .
\]
The quadratic decreases on $[0,1]$ since $8q<2q^{1/4}$, and the
last inequality is checked at $1$. The quadratic coefficient on
$x_i-1$ from $h=0$ is thus at least $A/12$. The other amplitude terms
lose at most $[p(p-1)+r\sum_{h\ne0,\ h\ {\rm even}}q^{h^2}]A/2$,
by Cauchy--Schwarz and $p>r$. Together the constant and linear terms
equal $D+D(m-2)$ since the derivative in each constant row is $D$.

Set $g=\alpha C/4-B$ and $K=B+\alpha C/4$. For a Fourier angle $t$
write $P_j(t)=|e^{ijt}-1|^2/|e^{it}-1|^2$ with its continuous value
at zero. The sum of $|j|$ consecutive exponentials shows $P_j\le j^2$
and
\[
 0\le j^2-P_j(t)\le j^2(j^2-1)(1-\cos t)/6 .
\]
This follows by counting pairs of terms at each distance and applying
$1-\cos(kt)\le k^2(1-\cos t)$. For $j=2$ the deficit is exactly
$2(1-\cos t)$. Define
\[
 M_c=\tfrac16\sum_l q^{(l+1/2)^2}(2l+1)^2((2l+1)^2-1),\qquad
 \beta=(4q-M_c)/8>0.
\]
For odd $h$, keep the deficit at $2l=\pm2$ from the first sum of
\eqref{B:strip:parity} and bound all odd-step deficits in the second sum.
For even $h$ bound every $P_j$ by $j^2$. Parseval gives, with
$E_h=\|\partial Y_h\|^2$, $F_h=\|\partial^2Y_h\|^2$,
\begin{equation}
 R_h\ge gE_h+\beta F_h\quad(h\ {\rm odd}),\qquad
 R_h\ge-K E_h\quad(h\ {\rm even}) .
 \label{B:strip:forms}
\end{equation}
The same norms and $R_h$ occur at $h$ and $-h$ by conjugation and a
common shift. Here $B_a>0$ and $B>B_a$, so $g>0$ at and above $\alpha_0$.

\paragraph{Comparison of successive products.}
For $h\ge1$ set $T_h=16+86h^2$ and $L_h=4h^2(h^2-1)/3$. We claim
\begin{align}
 E_h&\le h^2E+T_h A+6h^2 F,\nonumber\\
 E_h&\ge h^2E-(T_h+64L_h)A-(6h^2+2L_h)F .
 \label{B:strip:products}
\end{align}
To prove this, choose unit phases $v_{i,n}$ of the coefficients, taking
any periodic choice where $c_{i,n}=0$. Let $U$ interleave their first
neighbour products and put $U_{h,j}=\prod_{s=0}^{h-1}U_{j+2s}$.
Then $Y_h=a_h U_h$ with $a_h\ge0$ and $\|a_h-1\|^2\le2A$, since a
geometric mean lies between its two arguments. The exact identity
\[
 |a' u'-a u|^2=(a'-a)^2+aa'|u'-u|^2\qquad(|u|=|u'|=1)
\]
implies
\[
 |E_h-\|\partial U_h\|^2|\le16A+2\sqrt{2A}\,\|\partial U_h\|_4^2 .
\]
Here and below all interleaved power norms use the measure $1/P$ per
site. For the last estimate the $(a-1)(a'-1)$ term costs at most
$4\|a_h-1\|^2$, and the squared amplitude difference costs at most
the same amount. Telescoping the unit products gives
$\|\partial U_h\|_4\le h\|\partial U\|_4$. At each site of a unit
sequence,
\[
 |U_{j+1}-U_j|^2+|U_{j-1}-U_j|^2
 =-2\AbrRea[\bar U_j(U_{j+1}-2U_j+U_{j-1})] .
\]
In particular $\|\partial U\|_4^2\le2\|\partial^2U\|$ and
$\|\partial^2 U\|\le\sqrt F+4\sqrt{2A}$. Applying these bounds at
$h$ and $1$ shows that the total error in replacing $E_h$ and $h^2E$
by their unit-phase versions is at most $T_h A+6h^2 F$.

For the remaining unit-phase comparison write $\partial U_h$ as the sum
of $h$ terms $V_s$ by replacing one factor at a time. These terms have
norm $\|\partial U\|$. The difference of adjacent terms, after removing
a common unit factor and shifting indices, is
$(U_{j+1}-U_j)U_{j+2}-U_{j+1}(U_{j+3}-U_{j+2})$.
Its norm is bounded by $2\|\partial^2U\|+\|\partial U\|_4^2
\le4\|\partial^2U\|$. Hence
\[
 0\le h^2\|\partial U\|^2-\|\partial U_h\|^2
   =\sum_{s<t}\|V_s-V_t\|^2\le L_h\|\partial^2U\|^2 .
\]
Using $\|\partial^2U\|^2\le2F+64A$ proves \eqref{B:strip:products}.

\begin{proof}[Proof of Theorem~\ref{B:strip:main}]
Use \eqref{B:strip:forms} without product errors at $h=\pm1$. At larger
$|h|$ use the lower product bound for odd $h$ and the upper one for even
$h$. The exact coefficient of $E$ is $gB_o-KB_e=\Gamma(\alpha)$.
The preceding estimates leave coefficients of $A,F$ at least
\begin{align*}
 &\tfrac1{12}-\tfrac12\big[p(p-1)+r\!\!\sum_{h\ne0,\ h\ {\rm even}}
      q^{h^2}\big]
 -(B+C/4)\sum_{|h|\ge2}q^{h^2}
       (T_h+64\mathbf1_{h\ {\rm odd}}L_h)>1/32,\\
 &2q\beta-(B+C/4)\sum_{|h|\ge2}q^{h^2}
       (6h^2+2\mathbf1_{h\ {\rm odd}}L_h)>1/800 .
\end{align*}
At half coupling the $h=0$ coefficient of $A$ is at least
$(1+2q-t_p-r/2)/2$, using $8q<q^{1/4}$ in the scalar Fourier bound.
With this replacement the resulting coefficient exceeds $1/4$.
The accompanying rational checker encloses $q^{1/4}$ and sums the
integer, odd and even moments through the first eight half-lattice
indices. It bounds each remaining positive tail by a geometric series
using its first ratio. This verifies the displayed inequalities,
$B_a>0$, $\beta>0$ and the stated bounds on $\alpha_0$.

At equality $A=F=0$ even when $\Gamma=0$. A periodic sequence with
zero second difference is constant. Thus all site amplitudes are one
and both rows have the same constant phase increment. Their Fourier
supports are the same single label, and the converse follows by
substitution.

For sharpness take $c_{i,n}=e^{i\nu(n+s_i)^2}$ with $s_1=0$,
$s_2=1/2$ and $\nu=2\pi/P$. These sequences are periodic and have
mass two. The exact excess in \eqref{B:strip:row} is
\[
 \sum_{h,l}q^{h^2}\left[q^{l^2}(\cos(2lh\nu)-1)
  +\alpha(-1)^h q^{(l+1/2)^2}(\cos((2l+1)h\nu)-1)\right]
       =2\Gamma(\alpha)\nu^2+O(\nu^4).
\]
Gaussian fourth moments bound the remainder, so large even $P$ give
strict descent whenever $\alpha<\alpha_0$.
To identify this root with the axial shear in Section~\ref{B:sec:squarestability},
differentiate the one-dimensional Poisson identity to obtain
$p=4\pi B$ and $C/4=r/(2\pi)+B_a$. The coefficient of $t^2$ in
$\sum_{m,n}(1+\alpha(-1)^{m+n})e^{-\pi[(m+tn)^2+n^2]}$ is then
$2\pi^2\Gamma(\alpha)$. Section~\ref{B:sec:squarestability} identifies
its sign change with $\alpha_{\rm L}$. This computation gives its
full row-sector interpretation.
\end{proof}

\section{Modulations along a square diagonal}\label{B:sec:diagstrip}
An oblique family can be treated by rotating the guiding-centre
coordinates through $45^\circ$. Let $s=\sqrt2$, and take the periodic
$y$ coordinate along $(1,1)$ in the original axes. Primitive periods
in the rotated coordinates are $(0,s)$ and $(1/s,s/2)$. The displacement
of the second lattice is $(0,s/2)$. Write $a_n=e^{i\pi n^2/2}$.
The row representation for both bands, with $i=1,2$, is
\begin{equation}
 w_i(x,y)=(\sqrt2/s)^{1/2}\sum_n a_n(-1)^{(i-1)n}c_{i,n}
             e^{2\pi i n y/s-\pi(x-n/s)^2}.
 \label{B:diag:waves}
\end{equation}
Indeed the two primitive translations preserve the reference wave up
to phase, by $a_n/a_{n-1}=i(-1)^{n-1}$. Translation by $(0,s/2)$
introduces the alternating sign in the second band. Any even period
$P$ is allowed for the $c_{i,n}$. Fourier expansion in $n$ ranges over
all Bloch labels on the corresponding diagonal with the prescribed
characters. The common physical cell can be taken as $P/s$ by $s$.
The other diagonal follows by a square symmetry.

Set $v=e^{-\pi/2}$,
$p(t)=\sum_l v^{l^2}e^{ilt}$, $p_0=p(0)$ and $p_\pi=p(\pi)$.
The following symbols refer only to this section:
\[
 H_o=\sum_{h\ {\rm odd}}h^2v^{h^2},\quad
 H_e=\sum_{h\ {\rm even}}h^2v^{h^2},\quad
 a_-=(H_o-H_e)/2,\quad a_+=(H_o+H_e)/2 .
\]
With $y_{i,h,n}=\bar c_{i,n}c_{i,n+h}$, define
\[
 X_h=\sum_i\|\partial_n y_{i,h}\|_P^2,\quad
 F_h=\sum_i\|\partial_n^2 y_{i,h}\|_P^2,\quad
 Z_h=\|y_{1,h}-y_{2,h}\|_P^2 .
\]
Here $\partial_n=T_n-I$ is the shift difference on an individual row.
As in Section~\ref{B:sec:strip}, $A=\sum_i\mathbb E_n(|c_{i,n}|^2-1)^2$,
$m=\sum_i\mathbb E_n|c_{i,n}|^2$ and $D=b+\alpha J$.

\begin{AbrThm}[The diagonal row comparisons]\label{B:diag:main}
For arbitrary complex coefficients in \eqref{B:diag:waves} and
$0\le\alpha\le5/8$,
\begin{equation}
  s(Q_\alpha-Dm+D)\ \ge\ A/2000+X_1/6000+\alpha Z_1/200 .
  \label{B:diag:all}
\end{equation}
In particular the square gives the exact mass-two minimum on every
diagonal line throughout this interval.

If in each band the site occupation $|c_{i,n}|^2=t_i$ is independent
of $n$, the exact square lower bound holds on the larger interval
$0\le\alpha\le\alpha_1$, where
\[
 \alpha_1=\frac{a_- H_o-a_+ H_e}{a_- H_o+a_+ H_e}=\alpha_{\rm U},
 \qquad
 0.92564969740393552904<\alpha_1<0.92564969740393552905 .
\]
Within this class it fails at every $\alpha>\alpha_1$ up to one on
arbitrarily long cells. In both comparisons, at positive coupling
and mass two, equality requires equal populations at a single common
Bloch label. At zero coupling each band can choose its label separately.
\end{AbrThm}

\paragraph{The rotated Gaussian integral.}
Integrate \eqref{B:diag:waves} as in \eqref{B:strip:row}. Both guiding-centre
rows now have the same offsets. The chirps on four sites supply
$(-1)^{hl}$. This gives
\begin{align}
 s Q_\alpha=\sum_{h,l}v^{h^2+l^2}(-1)^{hl}
 \big[\tfrac12\sum_i\AbrRea\langle y_{i,h},T_n^l y_{i,h}\rangle_P
       +\alpha(-1)^h\AbrRea\langle y_{1,h},T_n^l y_{2,h}\rangle_P\big].
 \label{B:diag:row}
\end{align}
Let $y_\pm=(y_{1,h}\pm y_{2,h})/\sqrt2$. The two symbols of the
$h$th coefficient are $\tfrac12(1\pm\alpha(-1)^h)p(t+\pi h)$.
For $h\ne0$ subtract from it the scalar expression
\[
 \tfrac12(1+\alpha(-1)^h)p(\pi h)\sum_i\mathbb E_n x_{i,n}x_{i,n+h},
 \qquad x_{i,n}=|c_{i,n}|^2,
\]
and call the remainder $R_h$. In the odd case it contains
$\alpha p_\pi Z_h/2$ in addition to the nonnegative Fourier differences
of the two symbols. In the even case the corresponding term is
$-\alpha p_0 Z_h/2$.

Using the $P_l(t)$ polynomials of Section~\ref{B:sec:strip} gives
\[
 p(\pi+t)-p_\pi\ge a_- |e^{it}-1|^2+\xi |e^{it}-1|^4,
 \qquad p_0-p(t)\le a_+|e^{it}-1|^2,
\]
where $\xi=v^4-\sum_{l\ge3,\ l\ {\rm odd}}
v^{l^2}l^2(l^2-1)/12>0$. In the first estimate retain the exact
deficit $4-P_2=2(1-\cos t)$ at $l=2$, bound all adverse odd deficits,
and use $1-\cos t=|e^{it}-1|^2/2$. In particular $p(t)\ge p_\pi$.
It follows that
\begin{align}
 R_h&\ge(1-\alpha)(a_-X_h+\xi F_h)/2+\alpha p_\pi Z_h/2
                  &&(h\ {\rm odd}),\nonumber\\
 R_h&\ge-(1+\alpha)a_+ X_h/2-\alpha p_0 Z_h/2
                  &&(h\ {\rm even}) .\label{B:diag:forms}
\end{align}

\paragraph{Variable site occupations.}
The upper estimates on even products must keep the amplitude cost
uniform in $P$. Clip each complex coefficient to the closed unit
disk by $b_{i,n}=c_{i,n}/\max(1,|c_{i,n}|)$. Put
$u_{i,n}=\bar b_{i,n}b_{i,n+1}$ and
$u_{i,h,n}=\prod_{j=0}^{h-1}u_{i,n+j}$ for $h>0$. Use the two-row
norm with squared value $\sum_i\mathbb E_n|\cdot|^2$. Write
$e_+=(x-1)_+$, $e_-=(1-x)_+$. The endpoint amplitude error in
approximating $\bar c_n c_{n+h}$ by $\bar b_n b_{n+h}$ is at most
$(e_{+,n}+e_{+,n+h})/2$. This follows by the arithmetic--geometric
mean inequality when both amplitudes exceed one, and by
$\sqrt x-1\le(x-1)/2$ when just one exceeds one. The intervening
sites introduce factors $|b|^2$ in $u_h$. Their total loss is bounded
by the sum of their $e_-$ terms. Consequently
\[
 \|y_h-u_h\|\le\|e_+\|+(h-1)\|e_-\|,\qquad
 \|y_1-u_1\|\le\|e_+\| .
\]
Products of numbers of modulus at most one are Lipschitz in the sum of
the individual distances. This bounds the row shift of $u_h$ by $h$
times the row shift of $u_1$ in norm, and likewise for the difference
of the two bands. Row differencing has norm at most two and band
differencing has norm $\sqrt2$. Since
$\|e_+\|^2+\|e_-\|^2=A$, for any $\lambda,\mu>0$ we get
\begin{align}
 X_h&\le(1+\lambda)h^2X_1+8(1+1/\lambda)(h^2+1)A,\nonumber\\
 Z_h&\le(1+\mu)h^2Z_1+4(1+1/\mu)(h^2+1)A .\label{B:diag:clip}
\end{align}

Put $o_0=\sum_{h\ {\rm odd}}v^{h^2}$, $e_0=\sum_{h\ne0,\ h\ {\rm even}}v^{h^2}$.
The amplitude part of \eqref{B:diag:row} consists of the full $h=0$
form and the scalar expressions just subtracted for $h\ne0$.
Its constant and linear parts at $x_i=1$ are $sD+sD(m-2)$.
Indeed the constant is the area mean of the rotated square, and the
two linear coefficients agree by exchange symmetry and homogeneity.
The $h=0$ contribution to the quadratic coefficient is at least
$(1-\alpha)p_\pi A/2$. For the rest the scalar Fourier weight
$\sum_{h\ne0}v^{h^2}(1+\alpha(-1)^h)p(\pi h)\cos(ht)$ takes its
minimum at $t=\pi$. To see this, the positive excess from $h=\pm1$
dominates all adverse even harmonics by
$2v(1-\alpha)p_\pi>(1+\alpha)p_0 H_e$ and
$1-\cos(hu)\le h^2(1-\cos u)$. Other odd harmonics have their minima
at $\pi$ as well. The resulting amplitude coefficient is at least
\[
 c_0=\big[(1-\alpha)p_\pi(1-o_0)+(1+\alpha)p_0 e_0\big]/2 .
\]

In \eqref{B:diag:forms} retain $h=\pm1$ among the positive odd terms.
For even terms use \eqref{B:diag:clip} with $\lambda=49/10$, $\mu=10$.
The resulting coefficients of $A,X_1,\alpha Z_1$ in the grand potential
on the left of \eqref{B:diag:all} are bounded below respectively by
\begin{align*}
 c_0&-\tfrac12(e_0+H_e)
     [8(1+\alpha)a_+(1+1/\lambda)+4\alpha p_0(1+1/\mu)],\\
 &v(1-\alpha)a_--(1+\alpha)a_+(1+\lambda)H_e/2,\\
 &vp_\pi-p_0(1+\mu)H_e/2 .
\end{align*}
Each bound is affine in $\alpha$. The rational checker verifies the
three stated margins and the first-harmonic dominance at $0,5/8$.
This proves \eqref{B:diag:all}. At positive coupling its zeros require
unit occupations, constant first products in each band and agreement
of the two increments. The constant rows with these increments attain
the bound.

\paragraph{Constant site occupations and the upper threshold.}
Compare the energy to the square with the same $t_i$. Its value is
$Dm^2/4+(b-\alpha J)(t_1-t_2)^2/4$. The amplitude terms cancel.
Write $c_{i,n}=\sqrt{t_i}\,v_{i,n}$ with $|v_{i,n}|=1$ and let
$U_{i,h,n}=\bar v_{i,n}v_{i,n+h}$. In the remaining inequalities
\eqref{B:diag:forms} replace $Z_h$ by
$Z'_h=t_1t_2\|U_{1,h}-U_{2,h}\|_P^2$, since the constant contribution
$(t_1-t_2)^2$ already occurs in the reference. The products give
$Z'_h\le h^2Z'_1$ and $X_h\le h^2 X_1$.
There is also $X_h\ge h^2X_1-h^2(h^2-1)F_1/12$. Indeed in the
telescoping argument of \eqref{B:strip:products} the factors now differ
by one site. The difference of adjacent summands, after removal of a
unit factor, is exactly a second row difference of $U_{i,1}$. Sum the
squared bound for all pairs of summands and weight each band by $t_i^2$.

Use the lower product bound for every odd $h$ and the upper one for
even $h$. Keep the curvature and relative terms at $h=\pm1$. For
$s$ times the energy excess above the same-population square we obtain
\[
 \tfrac12[(1-\alpha)a_-H_o-(1+\alpha)a_+H_e]X_1
 +(1-\alpha)\xi_*F_1+\tfrac\alpha2(2vp_\pi-p_0H_e)Z'_1 ,
\]
as a lower bound, with
$\xi_*=v\xi-(a_-/24)\sum_{|h|\ge3,\ h\ {\rm odd}}h^2(h^2-1)v^{h^2}>0$.
The checker gives $2vp_\pi-p_0H_e>1/5$. This proves the comparison
through $\alpha_1$. At the endpoint the curvature still forces each
occupied row to have constant increment. The mass and relative terms
give the equality classification in the theorem.

Finally set $c_{i,n}=e^{i\nu n^2}$ in both rows with $\nu=2\pi/P$.
The exact excess times $s$ is
\[
 \sum_{h,l}v^{h^2+l^2}(-1)^{hl}(1+\alpha(-1)^h)
                                      (\cos(2hl\nu)-1).
\]
Its quadratic coefficient is $4[(1-\alpha)a_-H_o-(1+\alpha)a_+H_e]$.
This gives the asserted strict descent. The chirp changes the second
primitive period to $(1/s,s/2-\nu s/\pi)$ while keeping $(0,s)$ fixed.
It is exactly a homogeneous shear along a diagonal of the square,
so its quadratic sign change is $\alpha_{\rm U}$ in
Theorem~\ref{B:bl:main}. Section~\ref{B:sec:exchangediagonal} extends the comparison to
arbitrary occupations up to $\alpha_1$ and identifies the minimizing
shear on a one-sided interval above it.

\section{Packets near symmetry lines of the square}\label{B:sec:nearstrip}
For bounded packets there is also an open set of admissible step
directions. Its width is independent of the size of the repetition.
Denote the union of the horizontal and vertical Bloch circles by
$\mathcal A$. Distances below are in $\mathbb R^2/\mathbb Z^2$.

\begin{AbrCor}[A neighbourhood of both axial circles]\label{B:strip:near}
Fix $m\ge1$ and compact $I\subset(\alpha_{\rm L},\alpha_{\rm U})$.
There is $\eta(m,I)>0$ such that every mass-two pair on
$\{a,a+k,\ldots,a+mk\}$ satisfies $Q_\alpha\ge D$ for
$\alpha\in I$ and $\Abrdist(k,\mathcal A)<\eta(m,I)$. This includes
every order of the step. Equality requires a single common label
and equal populations. The same result holds with $\mathcal A$ enlarged by both
diagonal circles.
\end{AbrCor}
\begin{proof}
Consider the separated quartic of Section~\ref{B:sec:packets} at
$k_0=(0,t)$. For a rational $t$ fold the indices in the strip
\eqref{B:strip:waves}, first multiplying the $j$th coefficients by
$e^{ij\theta}$. The row coefficients are then samples of polynomials
$f_i(\theta-2\pi nt)$, whose $j$th coefficient is $z_{ij}$ times a
unit phase from the reference translation. The average of the folded
quartics in $\theta$ gives exactly the separated quartic, and the
average of the masses is two. Applying \eqref{B:strip:coercive} before
averaging gives a lower bound of $D$, with in particular the term
$\sum_i\int(|f_i|^2-1)^2\,d\theta/(64\pi)$ on the right as surplus.
The same inequalities at irrational $t$ follow by continuity from
rational steps because all terms after phase averaging have finitely many
amplitude monomials with continuous, Gaussian-summable weights.
At equality both polynomials have constant modulus one and are
monomials. If their indices are $p_1,p_2$, the two first increments
are $e^{-2\pi i p_i t}$. Vanishing of $F$ forces them to agree.
Thus $(p_1-p_2)t\in\mathbb Z$.

At irrational $t$ this gives a common fine index. In its neighbourhood
the Hessian is uniformly positive modulo the two constant phases since
the finitely many nonzero $(j-p_1)k_0$ are bounded away from the
integer lattice. Use \eqref{B:bl:half} and interpolate the affine Hessian
to $I$ with the endpoint forms of Theorem~\ref{B:bl:main}. These bounds
for the separated Hessian extend from rational approximations that have
no collisions. The monomial remains stationary. A Taylor expansion
therefore gives the required uniform lower bound in this neighbourhood.

For rational $t$ of order $d$ apply the residue-class argument of
Corollary~\ref{B:pkt:grid}. The folded Hessian on indices incongruent to
$p_1$ is positive by the same bounds, after integration in $\theta$.
Their first derivative vanishes on the retained subspace by invariance
under multiplication by $e^{2\pi i(j-p_1)/d}$. Eliminating these
coefficients leaves a packet with small step $d(k-k_0)$, to which
Theorem~\ref{B:pkt:main} applies. This also covers $d=1$. Compactness of
the normalized coefficient sphere, of $I$ and of the two axial circles
now gives a common positive width for steps of order greater than
$2m$. The finitely many off-axis points of order at most $2m$ can
be excluded by decreasing the width. Theorem~\ref{B:strip:main} applies
directly at every on-axis step, including the small orders.
For either diagonal use \eqref{B:ex:grand} with $r=0$ in
the same folding calculation. Translation along $(0,s)$ in the rotated
gauge multiplies each Fourier coefficient by an ordinary character.
Averaged equality gives unit monomials from $A=0$. The constant
relative product $z_n$ gives their common increment since $\alpha>0$ on $I$. The transverse Hessian
and residue argument are unchanged.
\end{proof}

\begin{AbrCor}[Separated momenta near one line]\label{B:strip:separated}
For fixed $M$, $s>0$ and compact $I$ as above there is an
$\eta(M,s,I)>0$ with the following property. Suppose the union of
the supports has at most $M$ labels, all within $\eta$ of one
horizontal or vertical circle or its translate, and every two distinct
labels have distance at least $s$. A translate of either diagonal
circle is allowed as well. Then $Q_\alpha\ge D$ at mass two.
The only equality pairs have equal populations at one common label.
\end{AbrCor}
\begin{proof}
Translate and pass to a subsequence of a hypothetical failure.
First take a horizontal or vertical circle. After a quarter turn the labels tend to distinct points
$p_a^0=(0,t_a)$ and their true pair-sum congruences have a fixed
partition. Some new congruences can appear at the limit. They can
be removed by averaging phases, as follows. Lift the small errors
$p_a-p_a^0$ into $\mathbb R^2$ and fix one sufficiently late
configuration. On true congruences the corresponding differences
of two sums of errors vanish as real vectors. For a new congruence
they are nonzero. Choose a real linear functional nonzero on all
these finitely many vectors, and let $d_a$ be its value on the $a$th
error. In the axial limiting fields multiply the $a$th coefficient
in both bands by $e^{i\theta d_a}$. The Cesàro mean in $\theta$ of
the quartic retains exactly the original congruences. Each retained
edge weight has the same limit by the magnetic translation formula
preceding \eqref{B:par:phase}. This identifies the limit of the actual
energies without assuming continuous behaviour across a collision.

For real axial labels the strip inequality applies to the finite
exponential row sums as well. One can replace $\mathbb E_n$ by Haar
measure on the closed subgroup generated by
$(e^{-2\pi i t_a})_a$ of the product of circles. Shift of $n$ is
translation on this group. Parseval, the unit-phase product estimates
and the pointwise inequalities in the proof of Theorem~\ref{B:strip:main}
apply in exactly these norms. For continuous functions this measure
gives the mean along the integer orbit, by orthogonality of characters.
The distinct $t_a$ therefore preserve the mass. Equality implies $A=F=0$.
By continuity the row moduli are one and the second differences of the
first products vanish on the whole orbit. The bounded first products
are constant, so each row is a single exponential with the same
increment. Distinctness of the characters gives one common carrier.

The phase average above is at least $D$. A zero surplus in this
average forces equality at $\theta=0$, since the nonnegative surplus
is continuous on the compact closure of the phase orbit and its mean
is Haar measure there. Thus the original amplitude vectors approach
a common monomial. In the diagonal case replace the interleaved bounds
by \eqref{B:ex:grand} at $r=0$ on the same compact rotation group.
Uniform convergence of the Gaussian multipliers extends the proof by
the spectral theorem for its unitary shift. Unit occupations, constant
first products and constant $z_n$ give the same single common carrier. In the actual tori all the other momenta are at
least $s$ from this carrier. After fixing both phases,
Theorem~\ref{B:bl:main}, \eqref{B:bl:half} and interpolation to $I$
give a positive quadratic lower bound independent of the repetition.
In bounding the cubic remainder as in Corollary~\ref{B:bl:local} one
may use $\|v_i\|_\infty\le2\sqrt M\,\|v_i\|_2$, by counting only
the occupied translated waves. This uniform Taylor bound excludes
any failure approaching the monomial, proving the claim.
\end{proof}
The width in either corollary has no effective value here. For
$m=3$ the first corollary covers intermediate as well as small axial
steps even if two limiting labels coincide. The case of arbitrary oblique supports of unbounded cardinality remains open.

\section{The cost of changing the translation on a long strip}\label{B:sec:stripwall}
Fix the imposed axial field, the transverse row sector
\eqref{B:strip:waves} of period $P$, and the longitudinal stiffness
$c_z>0$. Write $\mathbf c=(c_{i,n})$ for the two rows, with squared
norm $P^{-1}\sum_{i,n}|c_{i,n}|^2$. At $\alpha_0\le\alpha\le1$,
slicing \eqref{B:strip:coercive} on an axial prism of free height $H$
and integrated mass $2H$ gives minimum energy density $D$ for
every $P,H$. All minimizers are constant along the field in the
axial gauge, with the transverse equality waves from
Theorem~\ref{B:strip:main}.

Next pin both row arrays at the two ends. Take the initial rows
$c_{i,n}=1$ and final rows $c_{i,n}=e^{2\pi i n/P}$. These are
neighbouring allowed magnetic translates of the same interlaced
square. Let $\sigma_P$ be the large-height limit of the minimum
excess, integrated along the height and divided by transverse area,
among paths in these row spaces with integrated mass $2H$. The
orientation wall of Section~\ref{B:sec:axialinterface} pins different
orientations at fixed cross-section. Here the orientation is fixed
and the transverse period varies.

\begin{AbrThm}[Inverse-period translation cost]\label{B:strip:cost}
For $\alpha_0<\alpha\le1$ there are positive constants depending on
$\alpha$ for which $\sigma_P$ is bounded above and below by those
constants times $\sqrt{c_z}/P$, for every even $P\ge4$. At half coupling,
\begin{equation}
 \frac{19}{100}\frac{\sqrt{c_z}}P\ \le\ \sigma_P\ \le\
 11\frac{\sqrt{c_z}}P .
 \label{B:strip:scale}
\end{equation}
The upper bound construction works also at $\alpha_0$. In particular,
at half coupling the total transition cost on the $P$ by $2$ section
stays between two strictly positive constants times $\sqrt{c_z}$ as
$P$ grows.
\end{AbrThm}
\begin{proof}
Set $V=Q_\alpha-Dm+D$. As in Theorem~\ref{B:wall:main}, the limit is
twice $\sqrt{c_z}$ times the infimum of $\int\sqrt V\,\|d\mathbf c\|$
over connecting paths. The proof uses \eqref{B:strip:coercive} for
nonnegativity. The pointwise arithmetic--geometric mean gives the
lower bound. Arclength reparameterization and a small radial correction
on a long endpoint plateau give the reverse limit with the integrated
mass constraint. The explicit upper path below has mass two throughout.

Let $a_*=1/32$ in general and $a_*=1/4$ at half coupling, so
$V\ge a_*A+\Gamma E$. If any amplitude falls below $1/2$, that
coordinate already bounds the action from below by
\[
 \frac{2\sqrt{c_z a_*}}P\int_{1/2}^1(1-t^2)\,dt
 =\frac{5\sqrt{c_z a_*}}{12P}.
\]
Otherwise use the phases $v_{i,n}=c_{i,n}/|c_{i,n}|$. Form the mean
circulation $I=\tfrac12\sum_i\mathbb E_n\AbrIma(\bar v_{i,n}v_{i,n+1})$.
Its endpoint values are $0$ and $\sin(2\pi/P)$. At differentiability
points choose local real angles of the phases. Summation by parts moves
the time derivative of the angle onto the difference of the real parts
of neighbouring links. In the interleaving this difference has norm at
most $2\|\partial U\|$, and all the angle velocities together have
norm at most $2\|\dot{\mathbf c}\|$. The factor $1/2$ in $I$ gives
$|\dot I|\le2\|\partial U\|\,\|\dot{\mathbf c}\|$. Since
$\|\partial U\|\le\sqrt E+\sqrt{8A}$, Cauchy--Schwarz yields
\[
 |\dot I|\le 2\sqrt{1/\Gamma(\alpha)+8/a_*}\,
       \sqrt V\,\|\dot{\mathbf c}\| .
\]
For $P\ge4$, $\sin(2\pi/P)\ge4/P$. The two alternatives therefore
give positive lower constants $5\sqrt{a_*}/12$ and
$4/\sqrt{1/\Gamma+8/a_*}$. At half coupling $\Gamma>1/400$ and
$a_*=1/4$, so both exceed $19/100$.

For the upper bound introduce a real length $1\le L\le P$ and choose
the same phases in both rows by setting
\begin{equation}
 c_{i,n}(L)=\exp\!\big(2\pi i\min(n/L,1)\big),
       \qquad 0\le n<P . \label{B:strip:spread}
\end{equation}
The full turn initially fits between adjacent sites. As $L$ increases
it spreads over the whole row. There is no amplitude cost. In
\eqref{B:strip:parity} even $h$ make nonpositive contributions.
For odd $h$, keeping only the positive term gives
$R_h\le(\alpha C/4)E_h\le(\alpha C/4)h^2E$ by unit-phase telescoping.
Thus $0\le V\le\alpha C B_o E/4$. The row increments in
\eqref{B:strip:spread} have angle $2\pi/L$ over each full interval
and at most one intermediate angle. The rest have zero angle.
The sum of squared jumps between these angles is at most $2(2\pi/L)^2$,
also when the final jump and the seam meet. Chord length is bounded by
angular distance. Since both rows agree, only the jumps between
successive pairs of sites contribute to the interleaved $E$, giving
\[
 E\le\frac{8\pi^2}{P L^2},\qquad
 \|\mathbf c'(L)\|^2
   =\frac{8\pi^2}{P L^4}\sum_{0\le n<L}n^2
   \le \frac{8\pi^2}{P L}
\]
at differentiability points. The sum of squares bound follows from
$n<L$ and $\sum_{0\le n<L}n^2\le L^3$ for $L\ge1$.
Integrating the weighted speed yields
\[
 \sigma_P\le
 16\pi^2\sqrt{\alpha C B_o}\,(1-P^{-1/2})\frac{\sqrt{c_z}}P .
\]
To obtain the stated constant at half coupling, use that the two
phase rows in this path coincide. For odd $h$, the coefficient of
the squared single-row difference at displacement $l\ge1$ in $R_h$
is $[\alpha(b_l+b_{-l})-2q^{l^2}]/2$, with $b_l=q^{(l+1/2)^2}$.
Retain the negative term at $l=1$, where the combined coefficient
is positive, and use the squared bound $l^2$ for each unit difference.
Since $\sum_l l^2 b_l=(C+r)/4$, this gives
$V\le K_s B_o E$ with $K_s=(C+r)/16-q$ at $\alpha=1/2$.
For $m=\lfloor L\rfloor$ and $f=L-m$ put
\[
 S_m=m(m+1)(2m+1)/6,\quad
 J_L=4\{\sin^2(\pi/L)+\sin^2(\pi f/L)+\sin^2(\pi(1-f)/L)\}.
\]
The three jumps above show $PE\le J_L$. When $m=P-1$ the two
remaining jumps are equal and $\sin(\pi/L)\ge\sin(\pi(1-f)/L)$.
Consequently $P\sigma_P/\sqrt{c_z}$ is bounded by
$4\pi\sqrt{2K_s B_o}\int_1^\infty \sqrt{S_m J_L}\,dL/L^2$.
The rational checker bounds this integral on each of the first fifteen
unit intervals by subdividing it into 32 parts and using the fifth-order
upper Taylor polynomial for sine on the reflected half period.
Above $L=16$ it uses $\sqrt{J_L}\le\sqrt8\pi/L$ and
$\sqrt{S_m}\le L^{3/2}(1+3/(4L))/\sqrt3$. The resulting upper
bound is less than $11$.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{figures/strip_shear_translation.pdf}
\caption{Left, the energy of the quadratic-phase fields in
Theorem~\ref{B:strip:main}. A small shear lowers the energy below
$\alpha_{\rm L}$. Right, the energy along \eqref{B:strip:spread} as
one phase turn spreads across a period of 32 sites. Both panels use
the row series \eqref{B:strip:row}.}
\label{B:fig:stripshear}
\end{figure}

\section{The ground energy on a square diagonal across the shear transition}
\label{B:sec:exchangediagonal}

In the diagonal row space \eqref{B:diag:waves}, let $D_{\rm diag}(\alpha)$
be the infimum of $Q_\alpha$ at mass two over all even row periods.
Keep $s=\sqrt2$, $w_h=v^{h^2}$, $P_h=p(\pi h)$ and the moments of
Section~\ref{B:sec:diagstrip}. For $t=2(1-\cos\theta)\in[0,4]$, define
\[
 d_h(t)=2(1-\cos(h\theta)),\qquad
 g_h(t)=p(\pi h+\theta),\qquad c_h=(1+\alpha(-1)^h)/2 .
\]
The two functions $g_h$ depend only on the parity of $h$. Define the
energy of a homogeneous shear by
\begin{equation}
 E_\alpha(t)=D+\frac{2}{s}\sum_{h\ne0} w_h c_h
       [g_h(d_h(t))-P_h].                                      \label{B:ex:energy}
\end{equation}
Indeed $c_{i,n}=\exp(i\theta n(n-1)/2+i\chi n+i\phi_i)$ has
$y_{i,h,n}$ proportional to $e^{ih\theta n}$. A suitable $\chi$
makes these rows periodic whenever $P\theta\in2\pi\mathbb Z$.

\begin{AbrThm}[The diagonal shear transition]\label{B:ex:main}
For $0\le\alpha\le39/40$ the unrestricted amplitudes on either
one of the two diagonal Bloch lines satisfy
\[
 D_{\rm diag}(\alpha)=\min_{0\le t\le4}E_\alpha(t).
\]
The minimizer $r=r(\alpha)$ of this one-variable problem is unique.
For $0\le\alpha\le\alpha_{\rm U}$ one has $r=0$. The square
then minimizes on every even period. More precisely, at arbitrary
fixed band masses $t_i=\mathbb E_n|c_{i,n}|^2$ the exact minimum is
\begin{equation}
 B(t_1,t_2)=\tfrac b2(t_1^2+t_2^2)+\alpha Jt_1t_2 .
 \label{B:ex:pop}
\end{equation}
For $\alpha_{\rm U}<\alpha\le39/40$ one has $0<r<2$ and
$E_\alpha(r)<D$. Set $\theta_*=\arccos(1-r/2)$. A finite period $P$
attains this infimum exactly when $P\theta_*\in2\pi\mathbb Z$.
At positive coupling all mass-two equality fields have unit
site occupations and, up to independent constant phases, their two
rows have the same phase increments $e^{i\chi\pm i n\theta_*}$, with
one choice of sign. At zero coupling the two constant increments
may be selected independently. The number $39/40$ is an endpoint
of the estimates used below. Section~\ref{B:sec:spinrow} extends the formula through one.
\end{AbrThm}

The Bravais transition thresholds enter the Mueller--Ho phase diagram
\cite{B:muellerho,B:lw2022,B:luowei}. Here the comparison is over every
amplitude and period preserving the chosen diagonal magnetic translation.

\paragraph{Exchanging the sides of a rectangle.}
Write $C_h=\sum_i\mathbb E x_{i,n}x_{i,n+h}$,
$N_{h,k}=\sum_i\|(T^k-I)y_{i,h}\|_P^2$,
and $z_n=\bar c_{1,n}c_{2,n}$. Direct multiplication gives
\begin{align}
 N_{h,k}-N_{k,h}&=2(C_h-C_k),\nonumber\\
 Z_h&=\|(T^h-I)z\|_P^2+C_h-2\mathbb E x_{1,n}x_{2,n}.
 \label{B:ex:swap}
\end{align}
For the first identity the two cross products coincide at the four
indices $n,n+h,n+k,n+h+k$. In the second the cross product equals
$\bar z_n z_{n+h}$ up to conjugation. Both identities hold at zero
amplitudes and across the periodic seam.

\paragraph{Convex symbols.}
Let $T_h^{\rm Ch}$ denote the Chebyshev polynomial of the first kind,
so $d_h(t)=2[1-T_{|h|}^{\rm Ch}(1-t/2)]$. One has
$|d'_h|\le h^2$ and $|d''_h|\le h^2(h^2-1)/6$ on $[0,4]$.
Indeed differentiating $T_j^{\rm Ch}(\cos u)=\cos(ju)$ gives
$j\sin(ju)/\sin u$. Expand the latter quotient as a sum of the
$j$ cosines with indices $j-1-2k$, $0\le k<j$. A second
differentiation with respect to $\cos u$ uses
$\sum_k(j-1-2k)^2=j(j^2-1)/3$.
In $g_h''$ the pair of indices $l=\pm2$ contributes $2v^4$.
All $|l|\ge3$ together have absolute contribution at most
$\sum_{|l|\ge3}w_l l^2(l^2-1)/12<2v^4$. Consequently $g_h$ is
strictly convex. Its curvature is bounded by
$M=\sum_l w_l l^2(l^2-1)/12<3/800$.
At the two endpoints its slope has absolute values $a_-,a_+$,
in the order fixed by parity. Thus $a_-\le|g'_h|\le a_+$. The
slope is positive for odd $h$ and negative for even $h$.

For $u\in[0,4]$ put
\[
 l_h=g'_h(d_h(u)),\quad e_h=g_h(d_h(u))-P_h-l_h d_h(u),\quad
 J_u(t)=\sum_{h\ne0}w_hc_h l_h d_h(t).
\]
Convexity yields $-8M\le e_h\le0$. The two indices $h=\pm2$
give positive curvature since $d_2(t)=4t-t^2$. For $u,t\in[0,4]$ and $0\le\alpha\le1$, this gives
\begin{equation}
 J_u''(t)\ge 2v^4a_--a_+\sum_{|h|\ge3}w_h h^2(h^2-1)/6
             >1/1500 .                                         \label{B:ex:jconvex}
\end{equation}
Termwise differentiation is justified by the Gaussian moments.
One has $sE'_\alpha(u)/2=J'_u(u)$, and $sE''_\alpha(u)/2\ge J''_u(u)$
because the additional terms $w_hc_hg_h''(d_h(u))d'_h(u)^2$ are nonnegative.
At zero the derivative is determined by
\[
 \Gamma=J'_0(0)=\tfrac12[(1-\alpha)a_-H_o-(1+\alpha)a_+H_e].
\]
At $u=2$ the even $d'_h$ vanish, while the positive $h=\pm1$
contribution dominates the other odd terms by
$2v a_->a_+\sum_{|h|\ge3,\ h\ {\rm odd}}w_hh^2$.
For $\alpha<1$, this gives $E'_\alpha(2)>0$. These signs locate the
unique minimum as claimed. Choosing $u=r$ also minimizes $J_r(t)$ at
$t=r$, including the endpoint case.

\paragraph{The supporting quadratic form.}
Use the two exact band symbols in \eqref{B:diag:row}.
For odd $h$ the quantity $g_h(t)-P_h$ is nonnegative, and the common
component has the smaller prefactor $c_h$. For even $h$ the difference is
nonpositive, and the common component has the larger prefactor.
Thus the Fourier differences of the two density modes are bounded below by
$c_h[g_h(t)-P_h]$ for both band coordinates. The constant relative
term is $\alpha\eta_h P_h Z_h/2$ with $\eta_h=-(-1)^h$.
Support the convex function $g_h(t)-P_h$ by $l_ht+e_h$ at $d_h(r)$.
This yields the two terms $c_h(l_h N_{h,1}+e_h C_h)$.
Apply \eqref{B:ex:swap}. The terms $N_{1,h}$ now have multiplier $J_r(t)$
on the first products $y_{i,1}$. Its minimum contributes $J_r(r)C_1$.
The differences of $z$ have a positive multiplier giving at least
\[
 \tfrac\alpha2(2vp_\pi-p_0H_e)\|(T-I)z\|_P^2
       \ge \tfrac\alpha{10}\|(T-I)z\|_P^2.
\]
Here the first odd pair dominates all even terms since $d_h(t)\le h^2t$.

It remains to control the real occupations. Put $W=\sum_{h\ne0}w_h\eta_hP_h
=p_\pi o_0-p_0e_0$, using the parity sums of Section~\ref{B:sec:diagstrip}.
On $x_\sigma=(x_1+\sigma x_2)/\sqrt2$, $\sigma=\pm1$, the resulting
multiplier at frequency $k$ is
\begin{align}
 G_\sigma(k)={}&\tfrac12(1+\sigma\alpha)p(k)
   +\tfrac12\sum_{h\ne0} w_hP_h\cos(hk)-\tfrac12\sigma\alpha W
   +J_r(r)\cos k\nonumber\\
 &+\sum_{h\ne0}w_hc_h
  [e_h\cos(hk)+2l_h(\cos(hk)-\cos k)].                         \label{B:ex:amplitude}
\end{align}
In particular the two $\alpha$ coefficients on $C_h$ from the scalar
and relative terms cancel. The exact period-dependent identity
$C_h=\sum_\sigma\sum_k\cos(hk)|\widehat x_\sigma(k)|^2$
uses area-mean Parseval normalization.

The first three terms of \eqref{B:ex:amplitude} are bounded below by
$(1+\sigma\alpha)(p_\pi-W)/2$. Indeed $p(k)\ge p_\pi$, and
$\sum_{h\ne0}w_hP_h\cos(hk)$ has its minimum $-W$ at $k=\pi$,
since $2vp_\pi>p_0H_e$. Set
$L_0=4a_+\sum_{|h|\ge2}w_h$ and
$W_*= (1-37/40)o_0/2+e_0$. The last term involving $l_h$ costs at most
$L_0$. If $r=0$, then $e_h=J_0(0)=0$ and
$(1-\alpha_{\rm U})(p_\pi-W)/2-L_0>1/128$.
If $r>0$, then $\alpha>37/40$ and $\sum_{h\ne0}w_hc_h\le W_*$.
On $\cos k\le0$ use $J_r(r)\le J_r(0)=0$ to get
\[
 G_\sigma(k)\ge(1-39/40)(p_\pi-W)/2-L_0-8MW_*>1/2500 .
\]
On $\cos k\ge0$ one has
$\sum_{h\ne0}w_hP_h\cos(hk)\ge-p_\pi(o_0-2v)-p_0e_0$.
The first three terms exceed $1/10$ for both signs throughout
$37/40\le\alpha\le39/40$. The other terms together cost at most
$L_0+(8M+4a_+)W_*<1/25$. The Gaussian interval bounds for these
inequalities are supplied with the paper.

For the common chirp the two band products agree, their spectral
parameters equal $d_h(r)$, and $z$ is constant. Hence all supporting
tangents are exact. In particular $2G_+(0)=s E_\alpha(r)$, also at
irrational angles by continuity or direct substitution. Completing
the square about $x_i=1$ and retaining \eqref{B:ex:jconvex} gives, with
$m=t_1+t_2$, $A=\sum_i\mathbb E(x_i-1)^2$, and $t(k)=2(1-\cos k)$,
\begin{align}
 s[Q_\alpha-E_\alpha(r)m+E_\alpha(r)]\ \ge{}&
 \frac{A}{2500}
 +\frac{1}{3000}\sum_{i,k}(t(k)-r)^2|\widehat y_{i,1}(k)|^2
 +\frac{\alpha}{10}\|(T-I)z\|_P^2.                             \label{B:ex:grand}
\end{align}
When $r=0$ one may replace $1/2500$ by $1/128$ and retain the
additional term $\Gamma X_1$. Keeping both zero-frequency occupation
coefficients in this case gives \eqref{B:ex:pop}, because constant rows
of magnitudes $\sqrt{t_i}$ with a common increment saturate the form
even for unequal populations. All other occupation modes have strictly
positive multipliers.

At mass two, equality in \eqref{B:ex:grand} forces unit occupations.
For positive coupling the two rows are proportional by the $z$ term.
The first product then has Fourier support on $\{\theta_*,-\theta_*\}$.
For $0<\theta_*<\pi/2$, a unit-modulus sum of these two characters
has just one nonzero coefficient since its squared modulus has distinct
nonconstant characters at $\pm2\theta_*$. For $r=0$ only the constant
character occurs. This proves the equality assertions. Choosing
even periods and rational angles tending to either optimal angle gives
the upper bound in the infimum even when no fixed period attains it.
At any coupling above $\alpha_{\rm U}$ up to one, $\Gamma<0$ gives
strict descent from the square by a small commensurate shear.
This completes the proof of Theorem~\ref{B:ex:main}.

\begin{AbrCor}[Rate of the energy decrease]\label{B:ex:rate}
Put $\delta=\alpha-\alpha_{\rm U}$ and
$\gamma=(a_-H_o+a_+H_e)/2$. As $\delta\downarrow0$,
\begin{align}
 D(\alpha)-D_{\rm diag}(\alpha)&=C\delta^2+O(\delta^3),&
 \theta_*/2&=\sqrt{4\gamma/K_4}\,\sqrt\delta+O(\delta^{3/2}).
 \label{B:ex:rateeq}
\end{align}
Here $C=16\gamma^2/(sK_4)$ with $0.72681492458<C<0.72681492460$, and
\[
 K_4=\frac23\sum_{h,l}w_hw_l(hl)^4(-1)^{hl}
           (1+\alpha_{\rm U}(-1)^h).
\]
\end{AbrCor}
\begin{proof}
Write $\theta=2\nu$. Expanding the even cosine in \eqref{B:diag:row}
on the common chirp gives
$s(E_\alpha-D)=-8\gamma\delta\nu^2+K_4\nu^4+
 O(\delta\nu^4+\nu^6)$. Gaussian moments control the remainder and
its differentiated form, and $0.02914<K_4<0.02916$.
The analytic implicit function theorem in $\nu^2$ gives the two
expansions. The error estimates also follow from Taylor's theorem
for the smooth energy in $t$. The coefficient $C$ concerns all
periodic diagonal fields through their infimum.
\end{proof}

\begin{AbrCor}[The penalty for an incommensurate period]\label{B:ex:quantization}
For $\alpha_{\rm U}<\alpha\le39/40$, let $D_P$ be the minimum at
mass two on the diagonal row space of even period $P$. Write
$\epsilon_P=\min_{0\le j<P}|2(1-\cos(2\pi j/P))-r|$. Then
\[
 \epsilon_P^2/5000\ \le\ s[D_P-E_\alpha(r)]\ \le\ \epsilon_P^2/250 .
\]
At fixed such $\alpha$ and large $P$, this is a two-sided bound by
positive multiples of $P^{-2}\Abrdist(P\theta_*,2\pi\mathbb Z)^2$.
\end{AbrCor}
\begin{proof}
The squared norm of the first products is $C_1\ge 2-A$ at mass two,
by expanding the two intensities about one and applying Cauchy--Schwarz.
The first two terms in \eqref{B:ex:grand} are at least
$A/2500+\epsilon_P^2(2-A)_+/3000$. Its minimum for $A\ge0$ gives the
lower bound since $\epsilon_P\le r<2$. For the upper bound take the
compatible chirp giving the nearest spectral parameter. The preceding
derivative estimates yield
\[
 sE_\alpha''(u)/2\le
 a_+\sum_h w_hh^2(h^2-1)/6+M\sum_h w_hh^4<1/250 .
\]
Taylor's theorem at $E'_\alpha(r)=0$ proves the upper bound. The
function $2(1-\cos\theta)$ has nonzero derivative at the two preimages
of $r$, which proves the assertion about distance for fixed coupling.
\end{proof}

\paragraph{Free axial prisms.}
In the imposed axial field, restrict every horizontal slice to this
diagonal sector with common period $P$. Give the prism height $H$,
integrated mean mass $2H$ and longitudinal term
$c_z\int_0^H\|\partial_z\mathbf c\|_P^2\,dz$, with $c_z>0$ in axial gauge.
Define $D_P$ as the planar minimum at mass two also below the transition.
At slice mass $m(z)$ homogeneity gives $Q_\alpha\ge D_P m(z)^2/4$.
Jensen's inequality and constant extension of a planar minimizer give
the exact three-dimensional energy density $D_P$ at every height.
Equality requires a height-independent minimizing pair. The finite-period
penalty is therefore the one in Corollary~\ref{B:ex:quantization}.
Taking the infimum over transverse periods gives $E_\alpha(r)$.

\begin{figure}[htbp]
\centering
\includegraphics[width=.95\linewidth]{figures/diagonal_transition.pdf}
\caption{The optimal angle between successive first products on the
diagonal sector, and its energy gain relative to the square. The curves
evaluate \eqref{B:ex:energy}. The dot marks the limiting coefficient
in Corollary~\ref{B:ex:rate}. Section~\ref{B:sec:spinrow} supplies the comparison up to full repulsion.}
\label{B:fig:diagtransition}
\end{figure}

\section{Coherent superpositions on parallel lines}
\label{B:sec:parallelrows}

Return to the finite magnetic Bloch group $K$ of
Section~\ref{B:sec:squarestability}. In both bands labels are relative to
their respective primitive square wave. Each subset below can carry an
arbitrary complex vector in each band. For a subset $S_j$ write
$\mathbf w^{(j)}$ for its pair of fields and $t_{ij}$ for its mass in
band $i$. Retain $Z_{ab},W_{ab},R$ from
Section~\ref{B:sec:squareinterference}.

\begin{AbrThm}[Several diagonal lines with distinct differences between groups]
\label{B:ex:groups}
Suppose the disjoint sets $S_j$ each lie on one affine diagonal
Bloch line. Assume the sets of nonzero differences internal to distinct
groups are disjoint. Also assume every ordered difference $b-a$ between
different groups occurs exactly once among all ordered pairs in the
union. For $0\le\alpha\le\alpha_{\rm U}$, $t_i=\sum_j t_{ij}$ and arbitrary
amplitudes,
\begin{align}
 Q_\alpha\Big(\sum_j\mathbf w^{(j)}\Big)-B(t_1,t_2)
 \ \ge{}&\sum_j\{Q_\alpha(\mathbf w^{(j)})-B(t_{1j},t_{2j})\}\nonumber\\
 &+\sum_{j<l}\ \sum_{a\in S_j,\ b'\in S_l}
 \{Z_{ab'}/4+\alpha[R(b'-a)-J]W_{ab'}\}\ \ge 0 .             \label{B:ex:groupsineq}
\end{align}
At mass two and positive coupling, equality with the square requires
equal populations at one common label.
\end{AbrThm}
\begin{proof}
Expand the two densities in their ordinary reciprocal-frequency
classes. At nonzero internal differences only one group contributes.
Each ordered pair from distinct groups contributes alone in its class.
Combining its two orientations gives at least
$[P(k)-\alpha|T(k)|]Z_{ab'}$ as in the proof of
Theorem~\ref{B:bl:inter}, with $k=b'-a$ and its alternating Gaussian $T$.
The zero class contributes the cross terms $P(k)Z_{ab'}+\alpha R(k)W_{ab'}$.
Subtracting the cross terms of $B$ and using
$2P(k)-|T(k)|-b>1/4$ proves the first inequality. Each internal
surplus is nonnegative by \eqref{B:ex:pop}, after translating the common
line back to the reference diagonal. The strict inequality $R(k)>J$
at $k\ne0$, together with the $Z$ term, excludes two nonempty groups
at equality when $\alpha>0$. Within one group
Theorem~\ref{B:ex:main} and the strict cost $(b-\alpha J)(t_1-t_2)^2/4$
give the assertion.
\end{proof}

For a concrete family take $H_p=\{(j/p,j/p):j\in\mathbb Z\}$ and
$H_q$ defined in the same way modulo $\mathbb Z^2$. On the parallel
lines through $0$ and $d'$ choose arbitrary subsets of $H_p$ and
$d'+H_q$. If $\gcd(p,q)=1$, then $H_p\cap H_q=\{0\}$ and each forward
difference $d'+b-a$ has a unique representation. If the image of $d'$
modulo the diagonal circle has order greater than two, the forward,
reverse and internal difference classes are disjoint. Both lines can
therefore be fully occupied in both bands, with $p$ and $q$ arbitrarily
large. Choose a compatible repetition containing the labels, for example
an even square whose side is a common multiple of their denominators.
More generally the argument applies to pairwise coprime orders on
several parallel diagonals if all ordered nonzero transverse differences
are distinct and the transverse labels are distinct.

\begin{AbrProp}[An isolated balanced square wave]\label{B:ex:balanced}
Let $a$ be a label and $S$ a set with $a\notin S-S+S$. For any
$\mathbf v$ supported on $S$ and a primitive square pair
$\mathbf U_a$ at $a$, with independent constant phases and unit mass
per band, put $m_v=\sum_i\langle|v_i|^2\rangle$. For $t\ge0$,
\begin{equation}
 Q_\alpha(t\mathbf U_a+\mathbf v)-D(2t^2+m_v)^2/4
 =Q_\alpha(\mathbf v)-Dm_v^2/4+t^2H_a(\mathbf v),
 \label{B:ex:iso}
\end{equation}
where $H_a$ is the quadratic coefficient of $Q_\alpha-Dm$
at $\mathbf U_a$. Throughout the closed square stability interval this
preserves any established mass-normalized lower bound $Q_\alpha(\mathbf v)
\ge Dm_v^2/4$. For $t>0$ and $\mathbf v\ne0$ the resulting bound is strict
on each fixed compatible torus. In particular one line may carry
arbitrary amplitudes and both bands on a full axial or diagonal circle,
while a parallel circle carries a single balanced label. Their separation
may have order two.
\end{AbrProp}
\begin{proof}
If $S$ is nonempty then $S\subset S-S+S$, so the two summands are
orthogonal in each band. In the quartic expansion the terms with one
factor from $\mathbf v$ vanish by the character selection rule, and the
terms with three such factors vanish by $a\notin S-S+S$. This rule
holds also across the two bands because every density uses one factor
and its conjugate from the same band. The remaining mixed terms are
$t^2[H_a(\mathbf v)+Dm_v]$, proving \eqref{B:ex:iso}.
Theorem~\ref{B:bl:main} and magnetic translation give strict positivity
on directions supported away from $a$ on each fixed torus. At half
coupling, if all occupied labels are at torus distance at least $d$
from $a$, \eqref{B:bl:half} gives
$H_a(\mathbf v)\ge(3/8)d^4m_v$, since $d^2\le1/2$.
For a set on one affine line its triple differences lie on the same
affine line. Apply the axial or diagonal comparison and rescale the
mass. Opposite frequencies are already included in $H$, including a
character equal to its negative.
\end{proof}

When two full parallel packets share a tangent cycle, both their
internal density frequencies and their cross differences can coincide.
Section~\ref{B:sec:sharedperiod} handles the first four such orders
on a band of transverse shifts.

\section{Parallel lines with the same tangent period}\label{B:sec:sharedperiod}
Let $H_p=\{(j/p,j/p):0\le j<p\}$ in the magnetic Bloch torus.
The two bands use the respective square reference waves of
Section~\ref{B:sec:squarestability}. Write $D=b+\alpha J$, normalize the
total mass to two, and use $\tau=\Abrdist(k_1-k_2,\mathbb Z)$ for the
transverse displacement of two parallel diagonal circles.

\begin{AbrThm}[Shared tangent orders two through five]\label{B:share:main}
Let $p\in\{2,3,4,5\}$, $1/4\le\tau\le1/2$ and
$1/2\le\alpha\le22/25$. On any compatible repetition containing the
labels, every pair with support in a common translate of
$H_p\cup(k+H_p)$ has $Q_\alpha\ge D$. Both lines can be fully occupied
in both bands, with arbitrary complex amplitudes and arbitrary
commensurate tangent displacement. A mass-two equality pair has a single
common label and equal band masses. The same result holds for the
other diagonal by square symmetry.
\end{AbrThm}

Here every cross difference has $p$ representations before the amplitudes
are specified. In particular the disjoint-difference hypothesis of
Theorem~\ref{B:ex:groups} fails. The proof uses two types of information
about the same fields. A near minimizer has small mixed Taylor coefficients,
and a single square label has a strictly positive mixing cost against
another coset. The argument below gives uniform constants for passing
between the two estimates.

\paragraph{The Taylor form at a fixed sum.}
For $\alpha\in[1/2,22/25]$, $Q_\alpha\le D$ implies
\begin{equation}
 |t_i-1|<10^{-7},\qquad M_2+M_3+M_{11}/128<9\cdot10^{-15}.
 \label{B:share:small}
\end{equation}
The certificates in \eqref{B:sphere:cert} at $1/2$ and $9/10$ have
mass-imbalance coefficient above $0.3$ on $(t_1-t_2)^2/4$.
At $9/10$ the recorded coefficient on $M_2$ vanishes. Use the affine
combination with upper-endpoint weight at most $19/20$, giving the
coupling $22/25$ there. At both ends of this smaller interval the
square error is less than $9\cdot10^{-15}$ times each of the three
coefficients on $M_2,M_3,M_{11}/128$. The rational verifier checks
these inequalities from the actual polynomial weights, including their
Fourier residuals. Interpolation proves \eqref{B:share:small}.

Use one physical primitive basis $T_a u$ for the following calculation.
In the second band this adds $d=(1/2,1/2)$ to its relative labels and
changes only constant phases. Write $a\wedge c=\det(a,c)$. For a fixed
total physical label $S$ modulo $\mathbb Z^2$, lift a pair to
$(a,S-a)$ and absorb the integer transition phase in its coefficient.
The Gram matrix of the $m$th mixed Taylor coefficient,
in the normalization of \eqref{B:sphere:jets}, on these pair products is
\begin{align}
 K_m(a,c;S)&=e^{2\pi i (a-S/2)\wedge(c-S/2)}
   \sum_{n\in\mathbb Z^2} f_m(n+a-c)e^{2\pi i n\wedge(a+c-S)},
 \nonumber\\[-2pt]
 f_m(x)&= e^{-\pi |x|^2}L_m(2\pi|x|^2).                       \label{B:share:gram}
\end{align}
To derive it, polarize \eqref{B:sphere:positive}. A frequency with magnetic
displacement $q$ pairs $T_a u$ against $T_q T_c u$ and $T_{S-a}u$
against $T_{-q}T_{S-c}u$. Both coefficients vanish unless
$q=n+a-c$. If $T_nu=\chi(n)u$, the factors $\chi(n)\chi(-n)=1$ cancel.
Multiplication with $T_aT_c=e^{\pi i a\wedge c}T_{a+c}$ gives the displayed
phase. Distinct total labels give orthogonal Taylor outputs, since the
outputs have charge two and distinct characters of primitive translations.
Equivalently the second matrix element in the polarized Fourier formula
enforces the same sum congruence. For $a,c$ along the diagonal through zero
the prefactor is a diagonal unitary conjugation of the matrix without it.

\begin{AbrLem}[Bounds for the two orderings]\label{B:share:blocks}
For a single coset $a_0+H_p$, in each total-label block the Gram matrix
of $M_2+M_3$ on products with unequal \emph{relative} labels is at least
$I/50$. The other columns in that block vanish.
For the ordering with band one on $H_p$ and band two on $k+H_p$,
each total-label block has lower bound $I/1500$ when
$1/4\le\tau\le1/2$. Use $M_2+M_3$ for $p\le4$ and
$M_2+M_3+M_{11}/128$ for $p=5$. For the reverse ordering the operator
norm of each of these positive Gram matrices is less than $100$.
\end{AbrLem}
\begin{proof}
Common translation gives the single-coset block at $a_0=0$.
At $S=d+j(1,1)/p$ use indices $i=0,\ldots,p-1$ for the first factor.
Delete $2i=j\pmod p$ because the associated square pair has
$M_2=M_3=0$ by Theorem~\ref{B:sphere:rigid}. The positive Gram
matrix then has zero rows and columns at these indices.
In the cross block set $S=d+(t+\tau,t)$, with $t$ making a full turn.
This absorbs the total-label index. Simultaneous inversion handles the
opposite transverse sign. The reverse norm bound follows from the trace
bound $p\sum_n|f(n)|<100$, where $f$ is the indicated combination.
The diagonal entries have arguments $n$ in $f$.

Here are details of the interval verification of the lower bounds.
For row $i$ and column $j$ put $h=(1,1)/p$. After removal of the
diagonal conjugation, the entry is the sum of $f(n+(i-j)h)$ multiplied by
\[
 \exp\{2\pi i[(n_1-n_2)((i+j)/p-1/2-t)+n_2\tau]\}.
\]
The internal check uses $\tau=0$ and $t$ equal to the total-label
index divided by $p$. For the cross check subdivide $[0,1]\times[1/4,1/2]$
into $512\times128$ rectangles. At their vertices enclose all entries
and check positive pivots by Gaussian-integer Schur complements.
For each entry the interpolation error is at most
\[
 \frac{40}{8}\sum_n |f(n+(i-j)h)|
 \left(\frac{(n_1-n_2)^2}{512^2}+\frac{n_2^2}{(4\cdot128)^2}\right).
\]
This follows by applying one-dimensional linear interpolation successively.
The operator error is at most $p$ times the largest entry error.
The verifier truncates at $|n|_\infty\le13$. The bound
$|L_m(z)|\le5^m e^{z/4}$ gives an entry tail below $10^{-60}$, including
the translates. The elementary exponential and cosine enclosures,
fixed-point errors and checked pivot margins are recorded in the source.
The two-dimensional check uses exact integer contractions at the vertices.
A separate calculation covers the transverse third-period itself.
\end{proof}

\paragraph{Excluding a lower energy.}
First suppose $2k\notin H_p$ so that $H_p,k+H_p,2k+H_p$ give
three distinct sum classes modulo the tangent group. Write
$U,V$ for the two pairs on the two cosets, $m_V$ for the total mass of $V$,
and $s_i=\|U_i\|_2^2$. Norms refer to area means. The mixed part is exactly
\begin{align}
 F(U,V)&=Q_\alpha(U+V)-Q_\alpha(U)-Q_\alpha(V)\nonumber\\
 &=2\sum_i\langle|U_iV_i|^2\rangle
          +\alpha\langle|U_1V_2+U_2V_1|^2\rangle .               \label{B:share:cross}
\end{align}
Expansion and the character rule remove the terms linear and cubic in
$V$ and the terms carrying transverse label $2k$ relative to $H_p$.
All remaining interference is included in the last squared norm.

Assume $Q_\alpha\le D$. In each coset separately the first part of
Lemma~\ref{B:share:blocks} and \eqref{B:share:small} give
\[
 \sum_{a\ne b'} |z_{1a}|^2 |z_{2b'}|^2 < e,\qquad e=4.5\cdot10^{-13},
\]
where both indices are relative labels in this coset. If both band masses
in one coset are at least $1/500$, call it $U$. Choose there the largest
band-one population, at $a$. It is at least $s_1-e/s_2$, since the
matched sum $\sum_a|z_{1a}z_{2a}|^2$ is at least $s_1s_2-e$.
The band-two mass away from $a$ is at most $e/(s_1-e/s_2)$.
Write $U=U_0+U'$ with $U_0$ at this one common label. Thus
$\|U'\|_2^2<4.6\cdot10^{-10}$, and both populations of $U_0$ exceed
$1/510$. Each primitive wave has supremum below $4/3$, by the row
Gaussian sum $2^{1/4}\sum_j e^{-\pi j^2}<4/3$ and Poisson summation
for its translated maximum. Hence $\|U_0\|_\infty<2$ and
$\|U'\|_\infty\le(4/3)\sqrt{p-1}\|U'\|_2<5.8\cdot10^{-5}$.

Denote by $B_{\rm cross}(U,V)$ the cross term of \eqref{B:ex:pop} on adding
their band masses. Every difference from $U_0$ to $V$ occurs once, with
its reverse in a different coset. The proof of \eqref{B:ex:groupsineq}
gives $F(U_0,V)-B_{\rm cross}(U_0,V)\ge m_V/2040$. The positive
bilinear-square expression in \eqref{B:share:cross} satisfies
$F(U,V)\ge F(U_0,V)-4\|U_0\|_\infty\|U'\|_\infty m_V$.
The change of $B_{\rm cross}$ is bounded by $b\|U'\|_2^2m_V$.
Consequently $F(U,V)>B_{\rm cross}(U,V)$ if $m_V>0$.
The comparison \eqref{B:ex:pop} inside each coset excludes $Q_\alpha\le D$
unless $V=0$ and $U$ is a square equality pair.

In the other case neither coset has both band masses at least $1/500$.
By \eqref{B:share:small} the two bands are predominantly on opposite
cosets, with both dominant masses greater than $0.997$.
In the cross-sum classes the norm of the Taylor output from the dominant
ordering is at least $0.997/\sqrt{1500}$ by Lemma~\ref{B:share:blocks}.
Indeed the squared norm of its input pair-product coefficients is
the product of its two band masses. For the reverse ordering the norm
is less than $10/500$. The reverse triangle inequality leaves a squared
norm greater than $9\cdot10^{-15}$. This contradicts \eqref{B:share:small}
and uses the two possibly interfering orderings in the same space.

If $2k\in H_p$, the group generated by $k,H_p$ lies on the
aligned square of side $2p$. The full comparisons in
Theorems~\ref{B:cells:main} and~\ref{B:cent:main} apply.
For side ten, a rotated square with five labels has differences on an
order-five subgroup of slope $2$ or $-2$ modulo five, by
Proposition~\ref{B:rot:support}. The only order-five subgroup in
$H_5\cup(k+H_5)$ is $H_5$, of slope one. Thus only the aligned
equality state fits the indicated support. This proves
Theorem~\ref{B:share:main}.

The mixed-mass part of the proof also applies for any nonzero transverse
displacement with $2k$ outside the common tangent circle if one coset has
one of the tangent orders two through five and contains
mass at least $1/500$ in each band. The other coset can then have any
tangent order. The forward differences from $U_0$ remain distinct. The
intra-coset Taylor estimate on $U$ and the independent diagonal lower
bound on $V$ give the same strict comparison. For a free axial prism
restricted slice by slice to the support in Theorem~\ref{B:share:main},
homogeneity and the integrated mass constraint give exact minimum
density $D$ and straight equality columns.

At common order six there is a concrete obstruction to using the same
internal pivot test. Write the relative sum as $j(1,1)/6$ with $j$ odd.
None of the six input columns is a common-label square. In physical
labels interchange of the two factors sends $i$ to $j+3-i\pmod6$,
after harmless phase changes. This involution has two fixed indices,
so its symmetric subspace has dimension four. All odd Taylor maps
annihilate that subspace. A single even Taylor map at a fixed sum
has rank at most two, since its output is a charge-two LLL section with
one fixed primitive character. This last fact also follows by differentiating
$F(z+w)G(z-w)$ in $w$, since the product of the transition factors in $z$ is independent
of $w$. There are at least two blind
symmetric directions even after adding any number of odd orders to
$M_2$. These are tensor directions. Whether a pair of physical band
vectors can exploit them is answered for this cycle in Lemma~\ref{B:rep:product}.

\section{The complete diagonal comparison at high coupling}\label{B:sec:spinrow}
The upper end of the repulsive range has a global unitary symmetry in
the physical components. To preserve its zero directions, we keep the
total intensity and the three real spin components of a row together.
We use $d_h,g_h,E_\alpha$ of Section~\ref{B:sec:exchangediagonal}.
Here $p_0=p(0)$ and $w_j=v^{j^2}$.

\begin{AbrThm}[The diagonal infimum throughout the repulsive range]
\label{B:spin:main}
For $39/40\le\alpha\le1$ the identity
$D_{\rm diag}(\alpha)=E_\alpha(r)$ and the unique minimizer $r$ of
\eqref{B:ex:energy} extend to the endpoint. For $\alpha<1$ the
commensurability and equality statements of Theorem~\ref{B:ex:main}
hold. At $\alpha=1$ one has $r=2$ and $\theta_*=\pi/2$. All equality
pairs are constant unitary transformations in the two physical
components of the common shear at this angle, with its allowed carrier.
A finite even period attains the infimum exactly when $4\mid P$.
For $P=2\pmod4$ the finite-period minimum at full repulsion satisfies
\begin{equation}
 \epsilon_P^2/750\ \le\ s[D_P-E_1(2)]\ \le\ \epsilon_P^2/250,
 \qquad \epsilon_P=2\sin(\pi/P).                               \label{B:spin:finite}
\end{equation}
The same planar minimum holds as the energy density of each free axial
prism with this prescribed transverse sector and period.
\end{AbrThm}

Put $d=(1-\alpha)/2$ in this section. Write $l_h=g_h'(d_h(r))$,
$e_h=g_h(d_h(r))-P_h-l_h d_h(r)$ as before. In the high-coupling
interval $sE''_\alpha/2>1/750$ by the $h=\pm2$ terms of
\eqref{B:ex:jconvex}, retaining their factor $1+\alpha$.
Also $sE'_\alpha(2)/2\le d a_+H_o$. Thus $0\le2-r\le68d$.
At $\alpha=1$ the derivative at two vanishes by even parity.
Set $u_*=d_2(r)=4-(2-r)^2>3$.

\paragraph{An invariant part of the energy.}
In the gauge of \eqref{B:diag:waves} put
$u_n=(c_{1,n},(-1)^n c_{2,n})^{\mathsf T}$, $x_n=|u_n|^2$,
and $L_n=u_{n+1}u_n^*$. The band-independent energy $Q_1$
uses the scalar links $g_{h,n}^{\rm spin}=u_n^*u_{n+h}$.
Let $B_h=\|g_h^{\rm spin}\|_P^2$ and
$C_1^x=\mathbb E x_nx_{n+1}$. Directly exchanging a scalar product
and a matrix trace gives
\begin{equation}
 \|(T-I)g_h^{\rm spin}\|_P^2
 =\|(T^h-I)L\|_{P,\mathrm{HS}}^2+2(B_h-C_1^x).
 \label{B:spin:swap}
\end{equation}
Let $S_n=(-1)^n(2\AbrRea(\bar u_{1n}u_{2n}),2\AbrIma(\bar u_{1n}u_{2n}),
|u_{1n}|^2-|u_{2n}|^2)$. The rank-one identity gives
$|S_n|=x_n$ and
$B_h=\mathbb E[x_nx_{n+h}+(-1)^h S_n\cdot S_{n+h}]/2$.

Write $Q_\alpha=(1-\alpha)Q_0+\alpha Q_1$. Allocate all harmonics
of $Q_1$ to an invariant form $V$ except for a fraction $1-\eta$
of the two harmonics $h=\pm2$. Write $w_h^V=w_h$ except
$w_{\pm2}^V=\eta w_2$. Choose $\eta$ so that
\[
 j(t)=2w_2\eta l_2 u+
       \sum_{|h|\ge4,\ h\ {\rm even}}w_h l_h d_{|h|/2}(u),
 \qquad u=d_2(t),
\]
is stationary as a function of $u$ at $u_*$. This is possible with
$0<\eta<10^{-6}$. Indeed the numerator
$\sum_{|h|\ge4,\ h\ {\rm even}}w_h l_h d'_{|h|/2}(u_*)$ lies between
$4w_4 a_--a_+\sum_{|h|\ge6,\ h\ {\rm even}}w_hh^2/4$ and
$8w_4a_++a_+\sum_{|h|\ge6,\ h\ {\rm even}}w_h h^2/4$.
Divide by $-2w_2l_2$. The $h=\pm4$ terms give second derivative in $u$
at least $4w_4a_-$ before a tail of at most
$a_+\sum_{|h|\ge6,\ h\ {\rm even}}w_hh^4/96$.
In particular $j$ is strictly convex as a function of $u$ and attains
its minimum exactly when $d_2(t)=u_*$. This use of the even harmonics
will keep equality on the desired shear for both parts of the energy.

In $sV$, leave the zeroth harmonic untouched. For odd $h$ use the lower
symbol $p_\pi$. For even nonzero $h$ support $g_h(t)$ by
$p_0+e_h+l_ht$ and apply \eqref{B:spin:swap}. Put $b_h=p_\pi$ for odd $h$
and $b_h=p_0+e_h+2l_h$ otherwise. In the latter case $0<b_h\le p_0$.
With $K=j(r)-2\sum_{h\ne0,\ h\ {\rm even}}w_h^V l_h$, this yields
\[
 sV\ge\tfrac12\langle x,p x\rangle
 +\tfrac12\sum_{h\ne0}w_h^V b_h B_h+\tfrac12 K C_1^x
 +\tfrac12\langle L,[j(t)-j(r)]L\rangle .
\]
Here $p,j$ in inner products are Fourier multipliers and
$t=2(1-\cos k)$ at angular frequency $k$. Write
$S_0(k)=\sum_{h\ne0}w_h^V(-1)^h b_h\cos(hk)$. The $h=\pm1$ terms
and the bound $1-\cos(hk)\le h^2(1-\cos k)$ give
$S_0(k)-S_0(0)>(1-\cos k)/5$ for $k\ne0$.
Use $|S|^2=x^2$ on the constant multiplier $S_0(0)$. The resulting
coefficient $V_x(k)$ on $|\widehat x(k)|^2$ is
\[
 \tfrac12p(k)+\tfrac14\sum_{h\ne0}w_h^Vb_h\cos(hk)
 +\tfrac14 S_0(0)+\tfrac12 K\cos k>4/25 .
\]
Indeed $|K|\le6a_+e_0$ and the bound follows from
$p_\pi/2-(p_\pi o_0+p_0e_0)/2-3a_+e_0>4/25$.
In the old variables $x_\pm=(|c_1|^2\pm|c_2|^2)/\sqrt2$ and
$z_n=\bar c_{1,n}c_{2,n}$ the spin surplus in $s\alpha V$ controls
\[
 \tfrac\alpha{10}\sum_k(1+\cos k)|\widehat x_-(k)|^2
 +\tfrac\alpha{10}\|(T-I)z\|_P^2 .
\]

\paragraph{The remaining harmonics.}
Put $\beta=\alpha(1-\eta)$ and $c_h^R=d+\beta\mathbf1_{|h|=2}$.
The remaining common-link multiplier is
$J_R(t)=\sum_{h\ne0}w_h c_h^R l_h d_h(t)$.
Adding $\alpha j(t)$ recovers $J_r(t)$ of Section~\ref{B:sec:exchangediagonal}, so $J_R'(r)=0$. Also $J_R''>1/750$ by the $\pm2$ pair and
the same tail estimate as above.

For $|h|=2$ the common band mode has coefficient $c_h^R$, and the
relative mode has coefficient $d$. For the former use the tangent
$c_h^R(p_0+e_h+l_h t)$. For the latter use $dp_0+c_h^R l_ht$,
which is a lower bound since $da_+\le c_h^R a_-$.
For every other nonzero $h$ the ordinary tangent applies in both bands.
In the row form before exchange this leaves
$c_h^R(P_h+e_h)C_h+c_h^Rl_h N_{h,1}+q_h Z_h/2$,
where $C_h,N_{h,1}$ have the two-band meaning of \eqref{B:ex:swap}.
Here $q_h=-\beta p_0-c_h^R e_h$ for $|h|=2$, and zero elsewhere.
One has $-p_0\le q_h\le0$. After \eqref{B:ex:swap} and subtraction
of $J_R(r)$ from the first-product multiplier, the two real occupation
coefficients are
\begin{align}
 G_\sigma^R(k)={}&d p(k)+J_R(r)\cos k\nonumber\\
 &+\sum_{h\ne0}w_h\{[c_h^R(P_h+e_h)+q_h/2]\cos(hk)-\sigma q_h/2
         +2c_h^Rl_h(\cos(hk)-\cos k)\}.
 \label{B:spin:occup}
\end{align}
The residual $z$ contribution costs at most $4w_2p_0\|(T-I)z\|_P^2$.

We give the estimates near the only vanishing intensity eigenvalue.
At $k=\pi$, $\sigma=-1$, the two intercepts for $|h|=2$ combine
to $dp_0$. Their slope terms combine with their part of $-J_R(r)$
to give $2w_2 c_2^R l_2(2-r)^2$.
All other terms of \eqref{B:spin:occup} give
\begin{align*}
 G_-^R(\pi)\ge{}&
 d[p_\pi-W-8M(o_0+e_0)-4v a_+-4a_+\sum_{|h|\ge3}w_h]
       -2w_2a_+(2-r)^2\ \ge d/10 .
\end{align*}
Here $W=p_\pi o_0-p_0e_0$ and $M$ is the curvature bound of
Section~\ref{B:sec:exchangediagonal}. Use $(2-r)^2\le 2\cdot34^2 d/40$.
For other $k$, $G_-^R(k)\ge G_-^R(\pi)-(1+\cos k)/16$.
To check the latter estimate put $m_0=(o_0+e_0)/80+2w_2$.
Use $p(k)\ge p_\pi$, $|J_R(r)|\le4a_+m_0$, and
$|\cos(hk)-(-1)^h|\le h^2(1+\cos k)$.
An upper bound for the coefficient of the loss is
\[
 p_0[(H_o+H_e)/80+12w_2]
 +2a_+\big[\sum_{|h|\ge2}w_h(h^2+1)/80+10w_2\big]+4a_+m_0<1/16.
\]
For the common mode, $G_+^R(k)\ge-[p_0m_0+2w_2p_0+8a_+m_0]>-1/20$.
The source gives rational enclosures of these constants.

Combining the two forms gives positive coefficients exceeding $1/4$
on the common occupation, $d/10+(1+\cos k)/32$ as a lower bound on
the relative occupation, and $1/16$ on $\|(T-I)z\|_P^2$.
In addition we retain the two nonnegative dispersions
$J_R(t)-J_R(r)$ on the first products and $\alpha[j(t)-j(r)]/2$ on $L$.
All supporting bounds are sharp on the balanced common chirp in
their constant common coefficient. Its odd spin links vanish, its
spin vector is constant, and its matrix bonds have frequencies
$\theta_*$ and $\theta_*+\pi$, with the same $d_2(t)$.
The zeroth common coefficient is therefore $sE_\alpha(r)/2$, by
direct evaluation or rational approximation. Subtracting
$sE_\alpha(r)(m-1)$ centres this occupation at $\sqrt2$.
At $d>0$ the equality proof of Theorem~\ref{B:ex:main} now applies.

At $d=0$, equality gives $x_n=2$, constant $z_n$ and constant
$(-1)^n(|c_{1n}|^2-|c_{2n}|^2)$. Hence $S_n$ is constant. The
even and odd physical spinors lie on fixed orthogonal rays, because
their rank-one projections are complementary after normalization.
The strict minimum of $j$ in $u$ forces $d_2(t)=4$ on the matrix
bonds. Thus $t=2$ and $L_{n+2}=-L_n$.
In orthonormal bases for the two rays write the spinors as fixed
length times phases $a_n$. The unit links $\bar a_n a_{n+1}$ satisfy
$\bar a_{n+2}a_{n+3}=-\bar a_n a_{n+1}$. Changing the two constant
basis phases makes the ratio of the first two links equal to $i$.
The full sequence is then $e^{i\chi}i^n$.
This proves the unitary classification, its converse, and $4\mid P$.

For the endpoint period estimate repeat the invariant calculation for
the whole $Q_1$, setting $w_h^V=w_h$ for every $h$. Its even multiplier
$j$ is now strictly convex in $t$, with minimum at $2$ and $j''>1/750$
from the $h=\pm2$ terms. The scalar bound $V_x>4/25$ still holds.
At mean mass two put $A_x=\mathbb E(x_n-2)^2$. The squared norm of $L$
is $C_1^x\ge 4-A_x$. Retaining the distance to the allowed frequencies
gives a lower bound $(4/25)A_x+\epsilon_P^2(4-A_x)_+/3000$ for the
excess times $s$. Its minimum for $A_x\ge0$ is $\epsilon_P^2/750$.
The upper bound uses the nearest compatible shear and the curvature
bound of Corollary~\ref{B:ex:quantization}, which was estimated for
$0\le\alpha\le1$. Slice homogeneity and constant extension give the
prism assertion as in Section~\ref{B:sec:exchangediagonal}.

At full repulsion the common chirp gives a short theta sum. The even $h$ contribute $2w_h p(h\pi/2)$ and the
odd terms vanish. Thus
\[
 E_1(2)=\sqrt2\left[p_0\sum_{h\equiv0\ (4)} w_h+
                  p_\pi\sum_{h\equiv2\ (4)} w_h\right],
 \qquad 2.01057540748<E_1(2)<2.01057540750 .
\]
The unrestricted two-component value in \eqref{B:rank:endpoint} is
$2.00847791859\ldots$. Consequently either fixed diagonal sector has a
strict energy excess between $0.00209748$ and $0.00209750$ at this endpoint.

\section{Product constraints on parallel diagonals of common order up to twelve}
\label{B:sec:tensorrows}
The kernel at the end of Section~\ref{B:sec:sharedperiod} concerns arbitrary
coefficients for pairs of momenta. For two physical fields those coefficients
are products. This distinction gives a lower bound even with just the two
lowest moments on the six-cycle. It also permits a comparison on two full
parallel packets, including their exact half-period resonances.

\begin{AbrThm}[The two-packet comparison]\label{B:rep:main}
Let $2\le p\le12$ be an integer. Use the Bloch coordinates,
$H_p$, $\tau$ and mass-two normalization of Theorem~\ref{B:share:main}. If
\[
   \frac14\le\tau\le\frac12,\qquad
   \frac12\le\alpha\le\frac{4499}{5000},
\]
then every pair supported in a common translate of $H_p\cup(k+H_p)$
satisfies $Q_\alpha\ge D=b+\alpha J$. Equality consists precisely of
the two unit-population square waves at a single common relative label,
with independent phases. The result includes arbitrary compatible
tangent displacements, both diagonal orientations and all complex
amplitudes in both components. In a free prism of any height with
imposed axial field and the same slice restriction, the minimum density
is $D$ and equality gives straight columns in axial gauge.
\end{AbrThm}

\paragraph{Measuring unequal labels.}
For two vectors $x,y$ on one relative coset $H_p$, put
\[
  Z(x,y)=\sum_{i\ne j}|x_i|^2|y_j|^2.
\]
For a set $A$ of Taylor orders let $W_A$ be the direct sum over
the fixed sums in \eqref{B:share:gram} of $\sum_{m\in A}K_m$. Its
quadratic form on $x\otimes y$ is $\mathcal M_A=\sum_{m\in A}M_m$.
For this section put
\[
   H=M_2+M_3+M_7+M_{11}+M_{15}+M_{26},\qquad
   C=M_2+M_3+M_7,\qquad F=M_3+M_2/4000.
\]
Denote the corresponding operators by $W_H,W_C,W_F$. These orders
vanish on each aligned square pair by \eqref{B:cent:selection}.
The word \emph{relative} accounts for the fixed physical displacement
$d=(1/2,1/2)$ of the second primitive square.

\begin{AbrLem}[A bound on physical products]\label{B:rep:product}
On one coset of $H_p$, $H\ge Z(x,y)/20$ for $2\le p\le12$.
At $p=6$ already $M_2+M_3\ge Z(x,y)/160$, and at $p=7$
one has $M_2+M_3\ge Z(x,y)/400$.
For the three-order matrix $W_C$ the norm is below $12$.
On the two columns $(a,b),(b,a)$ in their common sum block,
with $a\ne b$, its lower bound is $1/8$.
\end{AbrLem}

\begin{proof}
For $r\ge1$ compress $W_A$ acting on one $x$ coordinate and the $y$
coordinate to $\mathrm{Sym}^r(\mathbb C^p)\otimes\mathbb C^p$,
with the identity on the other $r-1$ coordinates. Call the compression
$W_A^{(r)}$. Every fully diagonal vector $e_i^{\otimes r}\otimes e_i$
lies in its kernel. If the compression is bounded below by $c$ on
their orthogonal complement, evaluation on $x^{\otimes r}\otimes y$
gives, first at unit norms,
\[
 \mathcal M_A(x,y)\ \ge\ c\left(1-\sum_i |x_i|^{2r}|y_i|^2\right)
 \ \ge\ c Z(x,y).
\]
Homogeneity gives the same last inequality at all masses.

Here are the actual finite matrices. Rephase $T_{te}u$ and $T_{te}T_du$,
$e=(1,1)$, by $e^{\pi it}$ so that both are periodic in $t$.
For total label $s$ of a pair the matrix $G_s$ then has entries
\eqref{B:share:gram} without its outer phase, which is one for diagonal
lifts. The two rephasing factors give a common phase at fixed sum
when the second index is lifted to $s-i$. Let $N(a)$ be the number
of ordered arrangements of a multiset $a$ and let $|a|_+$ denote
the sum of its labels in the finite group. At fixed total $T$ for
the $r+1$ coordinates, the last index is determined by the multiset
$a$ of the first $r$. The squared norm of a symmetric array $v$
is $\sum_aN(a)|v_a|^2$. Its quadratic form is
\begin{equation}
 \sum_{|g|=r-1}N(g)
    \sum_{i,j}\overline{v_{g\cup\{i\}}}\,
       (G_{T-|g|_+})_{ij}\,v_{g\cup\{j\}} .                    \label{B:rep:lift}
\end{equation}
The outer sum is over multisets with the stated cardinality.
Remove the fully diagonal coordinates. Common magnetic translation by
$h$ moves $T$ to $T+(r+1)h$ by a unitary change of basis.
For $H$ use $r=2$ through $p=10$ and $r=3$ at $11,12$.
For $M_2+M_3$ use $r=3$ at both $6$ and $7$. Subtraction of $c$
times the displayed norm gives a positive matrix in every remaining
block for the stated constants. The upper and two-column bounds use
$G_s$ itself. A common translation makes one of the two labels zero.

We specify the certification of these and the subsequent finite bounds.
Use the square cutoff $|n|_\infty\le13$. For $m\le26$,
$|L_m(z)|\le5^m e^{|z|/4}$ follows from the power expansion.
It bounds the omitted Gaussian sums by $6\cdot5^{26}\,32\,4^{-169}
<10^{-60}$ for translates of length less than one in each coordinate.
For retained arguments with squared radius at least $80$, replacing
the combined weight by zero costs less than $2^{-60}$ per term.
The verifier encloses the other Laguerre polynomials by rational
Horner evaluation, the Gaussian by powers of an enclosed exponential
and all phases by enclosed cosines. In units of $2^{-50}$ the entry
error in an internal real block is below $32$. For a fixed-sum block
of size $n$, an entry error $u$ costs at most $nu$ in operator norm
in the real case and $2nu$ if both complex components have that error.
Compression retains this norm bound in the multinomial metric.
After subtracting the rounding loss, a rounded Cholesky factor is
used as a witness. Subtracting its exact Gram matrix leaves a positive
diagonally dominant residual. For the larger complex factors, splitting
each integer into two parts gives dot products with every absolute
partial sum below $2^{53}$. These integer products are exact in binary64.
The verifier accounts for the final fixed-point division in the
residual. Floating-point eigenvalues and Cholesky routines only propose
the witnesses.
\end{proof}

\paragraph{Three bounds supplied by the bulk comparison.}
At mass two, $Q_\alpha\le D$ implies throughout the theorem's range
\begin{equation}
 |t_i-1|<10^{-7},\qquad H<2\cdot10^{-7},\qquad
 C<5.5\cdot10^{-12},\qquad F<2.4\cdot10^{-16}.                 \label{B:rep:budgets}
\end{equation}
To see this, divide \eqref{B:sphere:cert} by $1+E$ at $1/2$ and $9/10$.
Interpolate the resulting lower bounds at weight
$w=(\alpha-1/2)/(2/5)$. Write $\delta$ for the interpolated excess
of the square over the constant term and $c_j$ for the interpolated
coefficient on $M_j$. For $H$ the test is
$\delta<2\cdot10^{-7}c_j$ for each of its six indices.
For $C$ use the three corresponding indices.
For $F$ compare $\delta$ with $2.4\cdot10^{-16}$
times each of $c_3,4000c_2$. All comparisons are affine and checked
at $w=0,1999/2000$. The mass-imbalance coefficient exceeds $3/10$.
This argument keeps the small coefficient on $M_{26}$ in the first
bound. The next two bounds use different weights.

\paragraph{Ordered cross terms on the continuous displacement band.}
For the ordering with the first band on $H_p$ and the second on
$k+H_p$, each fixed-sum matrix $G(t,\tau)$ of $W_H$ satisfies
\begin{equation}
                 I/80\ <\ G(t,\tau)\ <\ 24I.                 \label{B:rep:cross}
\end{equation}
The reverse ordering has the same bounds, by common translation and
inversion. Relabeling both factors by the tangent step preserves the
spectrum and shifts $t$ by $2/p$. It suffices to consider
$[0,2/p]\times[1/4,1/2]$. In the Fourier formula of
Lemma~\ref{B:share:blocks}, remove the outer diagonal unitary before
interpolation and use all six Laguerre weights. With
resolution $g=512$ for $p\le9$, $768$ at $10,11$, and $1280$ at $12$,
use $\lceil2g/p\rceil$ equal tangent intervals and $g/4$ transverse
intervals. The linear interpolation remainder per entry, for steps
$\Delta t,\Delta\tau$, is at most
\[
 5\sum_{n}|f(n+(i-j)e/p)|
    [(n_1-n_2)^2(\Delta t)^2+n_2^2(\Delta\tau)^2].
\]
Apply interpolation to the truncated Fourier polynomial and add its
uniform tail. The vertex computation uses fixed-point unit $2^{-28}$.
Each of the $729$ initial rounded terms has complex error at most
$13$ units. The remaining phase multiplications, the $53$ partial
contractions and their floors cost fewer than $300$ further units
in total, using the checked absolute mass bound $30$.
An entry allowance of $16000$ units covers these errors.
After the interpolation and operator losses have been subtracted,
integer square-root witnesses and row sums verify both inequalities
at every vertex. Convex combinations preserve both matrix bounds
on the whole rectangle.

\paragraph{Three distinct sum classes.}
Suppose first that $2k\notin H_p$. Write $U,V$ for the packets as in
\eqref{B:share:cross}, and set $q=1/48$. If a packet has mass at least $q$
in each band, we may choose such a packet $U$ with
$\max(s_1,s_2)\ge1/2$, where $s_i=\|U_i\|_2^2$.
Indeed, if both packets qualify, one has total mass at least one.
Otherwise \eqref{B:rep:budgets} makes the chosen packet carry more than
$1/2$ of the band deficient in the other packet. Thus $s_1s_2\ge1/96$.
The three distinct sum classes make each internal moment a separate
nonnegative contribution. Lemma~\ref{B:rep:product} bounds the mismatch
of the normalized vectors of $U$ by $20H/(s_1s_2)<1/2500$.
If $a$ is the largest first-band population, the matched probability
is at most that population. The second-band probability off $a$ is
at most the mismatch divided by the first-band probability at $a$.
The two normalized off-label probabilities $u,v$ are consequently
both below $1/2400$.

For clarity, split the normalized product tensor into its square column,
the columns with exactly one index off $a$, and the remaining product.
The first part has zero output. The second has squared norm
$\ell=u(1-v)+v(1-u)$ and the last has squared norm $uv$.
The terms in the second part occupy the two-column blocks of
Lemma~\ref{B:rep:product}. When $u,v\le d_0<1$,
$uv\le d_0\ell/[2(1-d_0)]$. The reverse triangle inequality for the
Taylor output therefore gives
\begin{equation}
 C(U)\ \ge\ s_1s_2\ell
 \left(\sqrt{1/8}-\sqrt{12/(2\cdot2399)}\right)^2
 \ >\ (9/100)s_1s_2\ell                                           \label{B:rep:refine}
\end{equation}
when $\ell>0$. If $U_0$ is the common carrier and $U'=U-U_0$, then
$\|U'\|_2^2\le s_1s_2\ell/[q(1-1/2400)]<3\cdot10^{-9}$.
The zero-leakage case gives the same upper bound. Each population of
$U_0$ exceeds $1/49$. The primitive supremum estimate of
Section~\ref{B:sec:sharedperiod} gives
$\|U'\|_\infty\le(4/3)\sqrt{p-1}\|U'\|_2<1/4000$ and
$\|U_0\|_\infty<2$. In \eqref{B:share:cross} the isolated carrier gives
a surplus of at least $m_V/196$ over the cross term of
\eqref{B:ex:pop}. Perturbing that carrier costs at most
$(8/4000+b\|U'\|_2^2)m_V$. The surplus is strictly positive for
$m_V>0$. The diagonal comparison at fixed populations now gives only
the asserted square equality.

If neither packet contains $q$ of both bands, the two dominant
populations lie in opposite packets and each exceeds $0.979$.
The smaller ordering of pair products has norm below $q$. By
\eqref{B:rep:cross} the cross Taylor output has norm at least
$0.979/\sqrt{80}-\sqrt{24}/48>1/250$. Its square contradicts
\eqref{B:rep:budgets}. This proves the nonresonant assertion.

\paragraph{The exact half-period resonance.}
If $2k\in H_p$ then $\tau=1/2$. Up to a tangent relabeling the full
support is the group $G_{p,m}$ of order $2p$ generated by $e/p$
and $(1/2+m/(2p),m/(2p))$, with $m=0,1$. We describe the full
coherent matrix in this group. Take $L=2p$, representatives in
$[0,1)^2$ and a total relative label $s$. For a first label $a$ set
$S=d+s$, $b=(s-a)\bmod\mathbb Z^2$ and $N=b+d-(S-a)$.
In the primitive translation basis the columns in \eqref{B:share:gram}
are multiplied by
\[
                  (-1)^{N_1N_2}\exp[-\pi i(S-a)\wedge N].
\]
Thus \eqref{B:rep:lift} applies with group sums in $G_{p,m}$ and
preserves all interference, including that between the two
internal packets.

For $p\le5$ the square-cell theorems used in
Theorem~\ref{B:share:main} cover the present coupling interval.
For $(p,m)=(8,0),(10,0)$ the groups lie on the aligned square of
side $p$. At side ten the only subgroup of order five in the packet
is the diagonal $H_5$. Its slope excludes both rotated equality
orientations of Theorem~\ref{B:cent:main}. Reflection in the diagonal,
with conjugation as needed for the magnetic field, interchanges
$m=0,1$ at odd $p$. For the remaining groups the following bounds
are certified using the complex matrices above:
\begin{align}
 H&\ge Z/10000, & \|W_C\|&<20,\nonumber\\[-2pt]
 W_C|_{(a,b),(b,a)}&>I/8, &
 W_F|_{(a,b),(b,a)}&>I/1600\quad(a\ne b).                  \label{B:rep:collision}
\end{align}
Here the two-column notation means compression. For the first bound
use $r=2$ at $p=6,7,8,9$ and $r=3$ at $10,11,12$. For the $W_F$ two-column test the two diagonal entries agree by inversion
of the summation lattice. The outer phase changes only the argument of
the off-diagonal entry. A full complex
entry has error below $64$ units of $2^{-50}$ per component, including
the outer phase. For each nonzero label in these groups both square
Hessian symbols \eqref{B:bl:symbol} exceed $1/16000$. The last check
uses a Gaussian cutoff $9$ with error below $10^{-10}$ in the diagonal
and each off-diagonal component. Testing both coupling endpoints
suffices by concavity of the smaller eigenvalue.

To use these bounds, $t_1t_2>1-10^{-14}$ by \eqref{B:rep:budgets}.
The normalized mismatch is below $10000H/(t_1t_2)$. Choosing the
largest first-band carrier as above gives $u,v<1/480$. Repeating
\eqref{B:rep:refine} with $12$ replaced by $20$ now gives
$C>(1/25)t_1t_2\ell$ for nonzero leakage.
It follows that $u,v<1.4\cdot10^{-10}$. Apply the same estimate to
$F$ with two-column lower bound $1/1600$ and full upper bound $20$,
since $W_F\le W_C$. Its square-root surplus is greater than $1/41$.
Therefore $t_1t_2\ell<41^2\cdot2.4\cdot10^{-16}$.
If $d_2$ is the distance to the unit-population square after phase
alignment, then
\[
 d_2^2=t_1u+t_2v+
       (\sqrt{t_1(1-u)}-1)^2+(\sqrt{t_2(1-v)}-1)^2,
 \qquad d_2<7\cdot10^{-7}.
\]
The same conclusion holds when the leakage vanishes. At zero label the
two real amplitude directions have Hessian coefficients at least
$2(b-\alpha J)>1/16000$. For the other labels use the finite Hessian
bound just certified. The cubic remainder in the mass-centred energy
is at most $2(1+\alpha)(4/3)^2\sqrt{2p}\,d_2^3$, by the proof of
Corollary~\ref{B:bl:local} on this support. The quartic term is
nonnegative. The quadratic gain strictly exceeds the cubic cost
unless $d_2=0$. This proves the resonance claim. For the prism,
scale the planar bound by the squared slice mass, apply Jensen's
inequality under the mean mass constraint, and extend a planar
minimizer constantly. Equality in the axial kinetic energy and
planar comparison gives the stated columns.

The mixed-packet argument also gives a useful asymmetric case.
Suppose one diagonal packet has order at most twelve and at least
$1/48$ of each band, with one band of mass at least $1/2$ in that packet.
A second parallel packet may then have any finite tangent order, at
any nonzero transverse displacement for which $2k$ lies outside the
common tangent circle. The three sum families stay disjoint and the
proof from \eqref{B:rep:refine} only needs the isolated-carrier
comparison against the second packet. The square conclusion holds
throughout the same coupling interval.

\section{A fourth-order obstruction to a period-independent mismatch bound}
\label{B:sec:packetlimit}
The constants of Lemma~\ref{B:rep:product} cannot be kept positive over
all periods by adding a fixed finite list of vanishing Taylor orders.
This failure already occurs for two occupied momenta in each component.

\begin{AbrProp}[Neighbouring physical labels]\label{B:rep:soft}
Let $A$ be a fixed finite collection of orders at which the mixed Taylor
coefficient of the half-diagonally displaced square vanishes. For each
$p\ge2$ there are normalized physical packets on $H_p$, supported on
$0,e/p$, whose mismatch is $1/2$ and for which
$\sum_{j\in A}M_j=O_A(p^{-4})$. For $A=\{2,3\}$ these packets satisfy
\[
       \frac{M_2+M_3}{Z}=C_{23}p^{-4}+O(p^{-6}),
       \qquad 295<C_{23}<296 .
\]
\end{AbrProp}
\begin{proof}
Write $u,v=T_du$ for the reference waves, $e=(1,1)$, and $T=T_{te}$
with $t=1/p$. Take $(u+Tu)/\sqrt2$ and $(v+Tv)/\sqrt2$. Orthogonality
of the two characters gives the asserted populations. Write $J_m$ for
the bilinear Taylor map with the normalization of \eqref{B:sphere:jets}.
Both $J_m(u,v)$ and $J_m(Tu,Tv)$ vanish. By bilinearity,
\[
        J_m(Tu,v)+J_m(u,Tv)=-J_m(Tu-u,Tv-v).
\]
On a fixed primitive cell all covariant derivatives up to the fixed
order of either field difference are $O(t)$, by smooth dependence on
translation. The squared modulus of the left side is primitive-periodic
because both terms have the same total character. Its full area mean
is therefore $O(t^4)$.

For the two lowest moments put $f=f_2+f_3$ from \eqref{B:share:gram}.
The ratio in the proposition is exactly
\begin{equation}
 R(t)=\sum_n(-1)^{n_1+n_2}
 \big[f(n)\cos(2\pi(n_1-n_2)t)+f(n-te)\big].                \label{B:rep:softformula}
\end{equation}
Indeed the two mismatch columns of the product each have amplitude
$1/2$, and the other columns have zero output. This real analytic
function is even, so $C_{23}=[t^4]R(t)$. For the translated term
multiply the two polynomials $L_2+L_3$ evaluated at
$2\pi |n|^2-4\pi(n_1+n_2)t+4\pi t^2$ by
$e^{-\pi|n|^2}\exp(2\pi(n_1+n_2)t-2\pi t^2)$ and keep degree four.
On $|t|=1/10$, each summand for each order and each of the two
terms is bounded by $5^3e^{-\pi|n|^2/4}$ when $|n|\ge2$.
Cauchy's formula bounds the coefficient tail outside the same cutoff
$13$ by $4\cdot5^3\cdot10^4\cdot32\,2^{-196}$.
The supplied rational calculation gives the stated enclosure.
\end{proof}

\begin{AbrCor}[Necessary order of a distance weight]\label{B:rep:weight}
Let $w\ge0$ with $w(0)=0$, and use Euclidean distance on the Bloch torus.
Suppose there is a period-independent $c>0$ such that
\[
 M_2+M_3\ \ge\ c\sum_{i,j}w(\mathrm{dist}(a_i,a_j))|x_i|^2|y_j|^2 .
\]
Then
\[
 \limsup_{p\to\infty}\frac{w(\sqrt2/p)}{(\sqrt2/p)^4}
       \le \frac{C_{23}}{4c}.
\]
In particular a weight bounded below near zero by a positive multiple
of $s^\nu$ with $0\le\nu<4$ cannot work.
\end{AbrCor}
\begin{proof}
The two distinct labels in Proposition~\ref{B:rep:soft} are separated
by $\sqrt2/p$. Divide the weighted estimate on that pair by $Z=1/2$
and use the expansion of $R(1/p)$.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=.93\linewidth]{figures/packet_moments.pdf}
\caption{Left, one allowed pair of six-cycles in the primitive Bloch
torus at transverse distance $1/3$. Each point is available to both
components. Right, the rescaled physical mismatch ratio from
\eqref{B:rep:softformula}. The horizontal band marks the certified
interval for its limiting coefficient.}
\label{B:fig:packetmoments}
\end{figure}

\paragraph{An independent Landau-gauge check.}
On a square of integral side $L$ in primitive units, expand each field
as $\sum_s a_{i,s}e^{2\pi i s x/L}e^{-\pi(y+s/L)^2}$.
For labels on the $1/L$ grid in the square gauge used here,
$a_{i,s+L^2}=a_{i,s}$, including the primitive normalization in $a$.
With $H_m^{\mathrm{Herm}}$ denoting the physicists' Hermite polynomial,
completing the square gives
\[
 M_m=\frac1{2L}\sum_{r=0}^{2L^2-1}\left|
 \sum_s a_{1,s}a_{2,r-s}e^{-X^2/2}
       \frac{H_m^{\mathrm{Herm}}(X)}{\sqrt{2^m m!}}
 \right|^2,\qquad X=\sqrt\pi(2s-r)/L .
\]
For a pair of ordinary frequencies the centred holomorphic product
contains $\exp(\pi w^2+2\pi i(2s-r)w/L)$, which gives this Hermite
factor up to $i^m$. Parseval in $x$ and the Gaussian integral in $y$
give $1/(2L)$ after summation over the translates of $r$ by $2L^2$.
Evaluating this positive formula for actual wave coefficients checks
the column phases, the six individual orders through $26$, and
coherent superpositions at exact half-period resonance.

At $p=13$ the six Taylor maps at fixed sum in a single ordered cross
packet have combined output dimension at most twelve. The unrestricted
matrix bound \eqref{B:rep:cross} therefore fails there. Physical products
across different sums still satisfy the constraints expressed by
\eqref{B:rep:lift}. Proposition~\ref{B:rep:soft} shows why a uniform
lower bound on their unweighted label mismatch cannot by itself prove
the unrestricted half-coupling square equality.

\section{Two complete diagonal packets of orders thirteen and fourteen}
\label{B:sec:fourteen}
Each mixed Taylor coefficient maps a fixed pair-sum sector into a space
of dimension two. Six such coefficients leave a kernel as soon as the
ordered sector has thirteen columns. The bulk inequality has further
positive coefficients, with different weights at its two coupling endpoints.

\begin{AbrThm}[Two longer tangent periods]\label{B:ext:main}
Under the normalization and support condition of Theorem~\ref{B:rep:main},
allow all compatible tangent shifts and $1/4\le\tau\le1/2$. Then
$Q_\alpha\ge D=b+\alpha J$ on the following two closed intervals:
\[
 \begin{array}{c|c}p&\alpha\\ \hline
 13 &[1/2,4499/5000]\\
 14 &[1/2,13/25].
 \end{array}
\]
At equality each band has unit mass at the same relative label.
The corresponding three-dimensional infimum on every free axial prism,
with this fixed restriction on its slices, is $D$; its equality
fields are constant columns in axial gauge.
\end{AbrThm}

\begin{proof}
It suffices to compare the endpoints of each interval, since both sides
are affine in $\alpha$ at fixed fields. Equality at an interior coupling
requires equality at both endpoints. Write $H,C,F$ as in
Section~\ref{B:sec:tensorrows} and put
\[
 A_-=H+M_{34}+M_{35},\qquad A_+=H+M_{23}+M_{30}+M_{31},
 \qquad A_0=A_++M_{34}+M_{35}.
\]
These expressions all vanish on an aligned square. If $Q_\alpha\le D$,
\eqref{B:sphere:cert} gives $A_-<1/2000$ at $1/2$ and $13/25$, and
$A_+<1/2000$ at $4499/5000$. The bounds $H<2.4\,10^{-9}$ and
$C<2\,10^{-16}$ hold at both fourteen-cycle endpoints. We will also use
$A_-<9\,10^{-7}$ at $1/2$ and $A_0<4.3\,10^{-4}$ at $13/25$.
Each bound is obtained by comparing the square error with each retained
coefficient. The scripts use the rational weights including the Fourier
normalization error.

First let $2k\notin H_p$. The ordered cross matrix for $A_-$ has spectrum
in $(1/50,28)$ on the whole displacement band for both $p$. The same
is true for $A_+$ at $p=13$. For an internal packet the following lower
bounds on $H/Z$, upper bounds on $\|W_C\|$ and lower bounds on its
two-column compression hold, respectively:
\[
   (1/32,12,9/100)\quad(p=13),\qquad
   (1/25000,13,7/100)\quad(p=14).
\]
The internal estimate uses three symmetric copies in \eqref{B:rep:lift}.
For the ordered matrices use \eqref{B:share:gram} on the same
quarter-to-half rectangle as in \eqref{B:rep:cross}. The cell counts
are $10112$ for each test at thirteen and $84480$ at fourteen.
For reproducibility, the weight cutoff is $|n|_\infty\le13$, and
the Fourier contractions have unit $1/K$, $K=2^{27}$. The sum of
absolute radial weights on each translated grid is bounded by $70$.
Rounding the first coefficients costs at most $(4\cdot729+3\cdot70)/K$
in complex norm. Each subsequent phase contraction has phase error at
most $3/K$ times the absolute mass, bounded successively by $71$ and
$72$, with at most $53$ intermediate complex floors. An allowance of
$10000/K$ per entry includes the tail. The bilinear interpolation
remainder is the second-moment bound of Section~\ref{B:sec:tensorrows}.
For the largest list the omitted radial tail is bounded by
$11\cdot5^{35}\,32\,4^{-169}<10^{-60}$. At squared radius at least
$80$ the radial error is less than $2^{-60}$. After rounding and
interpolation losses the code verifies positive definiteness by exact
integer residuals. In the small-gap internal test it splits a square
root rounded in units of $2^{-35}$ at base $2^{20}$; all partial
products used in binary64 are integers below $2^{53}$ in absolute value.

Use $q=1/48$. If the two dominant bands are on opposite packets and
neither packet qualifies in both bands, the ordered estimates give
a cross output norm exceeding
$0.979/\sqrt{50}-\sqrt{28}/48>23/1000$, contradicting $1/2000$.
Otherwise choose the packet $U$ of Section~\ref{B:sec:tensorrows};
its component masses satisfy $s_1s_2\ge1/96$. The internal estimate
bounds its normalized mismatch by $96H/c$, where $c$ denotes the certified internal lower bound.
Concentration at the largest first-band carrier gives off-label fractions
$u,v<1/1500$ at thirteen and $u,v<1/170$ at fourteen. In
\eqref{B:rep:refine} the resulting squared surplus exceeds $1/20$ and
$1/250$, respectively. Thus
$\|U'\|_2^2\le C/[q(1-\max(u,v))\,\mathrm{surplus}]$ and
$\|U'\|_\infty<1/2800$. Each carrier mass exceeds $1/49$.
The perturbation cost $(8/2800+b\|U'\|_2^2)m_V$ is smaller than the
isolated-carrier gain $m_V/196$. The fixed-population single-diagonal
comparison \eqref{B:ex:pop} now proves the assertion.

At $2k\in H_p$ work with the full group $G_{p,m}$ of
Section~\ref{B:sec:tensorrows}. Diagonal reflection identifies the two
classes at thirteen. At fourteen both classes are tested. The
three-copy coherent bounds, with $Z$ computed on the whole group, are
\[
 \begin{array}{c|c|c|c|c}
 p&\text{product bounds}&W_C\text{ on two columns}&
 W_F\text{ on two columns}&\|W_C\|\\ \hline
 13&H\ge Z/10000&>9I/100&>I/1800&<20\\
 14&A_-\ge Z/200,\quad A_0\ge Z/100&>7I/100&>I/2300&<22 .
 \end{array}
\]
At fourteen the two-column bound on $W_H$ exceeds $43I/100$, and its
norm is less than $30$. Use \eqref{B:rep:lift} with the group phases
from the resonance proof of Theorem~\ref{B:rep:main}. For the
eleven-order sum use an entry error of $96$ units of $2^{-50}$ per
component, including the final unitary. The corresponding Hessian
lower bounds on all nonzero labels are $1/22000$ and $1/2200$
respectively. Concavity of the least Hessian eigenvalue gives the
bounds between the two tested endpoints.

Here are details of the absorption at the weaker fourteen-cycle
endpoint. The normalized mismatch is at most
$z_0=0.043/(1-10^{-14})$ at either endpoint. Put
$d_0=z_0/(1-z_0)$; the same carrier choice gives $u,v\le d_0$.
Writing $\ell=u(1-v)+v(1-u)$, one has $\ell\le z_0$ and
$\ell\ge(1-d_0)(u+v)$. Thus
$uv/\ell\le z_0/[4(1-d_0)^2]$ when $\ell>0$.
The square-root estimate with $W_H$ leaves a squared surplus larger
than $1/900$. The bound on $H$ now makes both off-label fractions at most
$900(2.4\,10^{-9})/[(1-10^{-14})(1-d_0)]$. At thirteen start directly
with normalized mismatch $10000H/(1-10^{-14})$. In both cases the
two-column estimate for $C$ now leaves a squared surplus greater than
$1/50$. Use $C<5.5\,10^{-12}$, then $F<2.4\,10^{-16}$, as in
\eqref{B:rep:collision}. The last squared surplus exceeds $1/45^2$ at
thirteen and $1/52^2$ at fourteen. The resulting $L^2$ distance to
a phase-aligned equal-mass carrier is below $9\,10^{-7}$. The cubic
coefficient $2(1+\alpha)(16/9)\sqrt{2p}$ times this distance
is smaller than the corresponding Hessian bound. The quartic remainder
is nonnegative. This proves rigidity also at the resonances.
Homogeneity on slices and constant extension prove the prism statement.
\end{proof}

\section{Arbitrary limiting Bloch occupations at the square energy}
\label{B:sec:shearoccup}
Fix a diagonal and an even period $P$. In \eqref{B:diag:waves} the
Fourier coefficients are
\[ \widehat c(j)=P^{-1}\sum_{n=0}^{P-1}c_n e^{-2\pi ijn/P}. \]
For a common unit-modulus row $c_{1,n}=c_{2,n}=c_n$ define the
probability measure
\[
 \mu_P=\sum_{j=0}^{P-1}|\widehat c(j)|^2\delta_{2\pi j/P},
 \qquad z_n=\bar c_n c_{n+1}.
\]
Angles here parametrise relative labels $je/P$, $e=(1,1)$.
The next theorem identifies every possible weak limit of $\mu_P$
along sequences with energy tending to the square value.

\begin{AbrThm}[Realization of occupation laws]\label{B:occ:law}
Given any Borel probability measure $\mu$ on the circle, one can
choose a common unit row for every even $P$ such that $\mu_P\Rightarrow\mu$.
Uniformly in the choice of $\mu$ and $0\le\alpha\le1$,
$|Q_\alpha-D|=O(P^{-1})$. For every fixed Taylor order $m$ that
vanishes on the interlaced square, $M_m=O_m(P^{-1})$.
At square-minimizing couplings on this diagonal these are minimizing
sequences. Constant extension gives the same laws and energies on a
free axial prism of every height.
\end{AbrThm}

\begin{proof}
Put $d(h)=|h|(|h|+1)/2$ and $\partial=T-I$ on the cyclic rows.
Choose $P$ angles from the midpoint quantiles of $\mu$ represented
on $[0,2\pi]$, in nondecreasing order. Rotate them all by an angle
of absolute value at most $\pi/P$ so that the product of their
unit complex numbers $z_n$ is one. Their increasing circular order
gives $\sum_n|z_{n+1}-z_n|\le2\pi$, including the closing link.
Accumulating the links from $c_0=1$ defines a periodic unit row and
$\|\partial z\|_P^2\le4\pi/P$, with all row norms taken using the mean.

For $h\ge0$ the product $\bar c_n c_{n+h}$ contains $h$ successive
links. Replacing each by $z_n$ and telescoping costs at most
$d(h)\|\partial z\|_{L^a(P)}$ in $L^a(P)$, $a=1,2$. For $h<0$
use conjugates of backward links, giving the same bound. Parseval
identifies the average of the product with $\int e^{ih\theta}d\mu_P$.
The quantile function has total variation at most $2\pi$. Midpoint
sampling on $P$ equal probability intervals therefore costs at most
$2\pi|h|/P$ for $e^{ih\theta}$, including quantiles with jumps.
The closing rotation costs at most another $\pi|h|/P$. Hence
\[
 \left|\int e^{ih\theta}\,d(\mu_P-\mu)\right|
 \le [2\pi d(h)+3\pi |h|]/P .
\]
Density of trigonometric polynomials gives weak convergence.

For $y_{h,n}=\bar c_nc_{n+h}$, telescoping along $h$ links gives
$\|(T^l-I)y_h\|_P\le |hl|\|\partial z\|_P$. In
\eqref{B:diag:row} the common unit row has correlation difference from
the square equal to $-\|(T^l-I)y_h\|_P^2/2$. With
$s=\sqrt2$ and $w_h=e^{-\pi h^2/2}$, this proves
\begin{equation}
 |Q_\alpha-D|\le\frac{1+\alpha}{2s}
      \left(\sum_h h^2w_h\right)^2\|\partial z\|_P^2 .
 \label{B:occ:upper}
\end{equation}

For the Taylor moments use the Hermite integration of
Section~\ref{B:sec:packetlimit} in the rotated cell of width $P/s$,
period $s$ and row normalization $(\sqrt2/s)^{1/2}$. At total
row $2k+\epsilon$, $\epsilon=0,1$, the product of row coefficients
for the two bands is
$a_{k+j}a_{k+\epsilon-j}(-1)^{k+\epsilon-j}
 c_{k+j}c_{k+\epsilon-j}$.
Its kernel is
\[
 K_{m,\epsilon}(j)=e^{-X^2/2}
       H_m^{\rm Herm}(X)/\sqrt{2^m m!},\qquad
       X=\sqrt\pi(2j-\epsilon)/s .
\]
The squared norm of the sum over $j$, averaged in $k$ and summed in
$\epsilon$, has prefactor $1/s$: the integral in the normal coordinate
contributes $1/2$, division by its period gives $s/P$, and the fourth
power of the wave normalization is $2/s^2$. When $c\equiv1$, every
inner sum vanishes for the stated $m$. Subtract the same sum multiplied
by $c_k^2 z_k^\epsilon$. The product replacement just proved bounds
the $L^2(P)$ norm of the difference of the row products by
$[d(j)+d(\epsilon-j)]\|\partial z\|_P$. The triangle inequality gives
\[
 M_m\le s^{-1}\sum_{\epsilon=0,1}
 \left(\sum_j|K_{m,\epsilon}(j)|[d(j)+d(\epsilon-j)]\right)^2
 \|\partial z\|_P^2 .
\]
The sums converge by Gaussian decay. All estimates are independent of
the target law. Constant extension adds zero axial kinetic energy.
\end{proof}

\begin{AbrProp}[Flat occupations under a small homogeneous shear]\label{B:occ:flat}
For every even $P$, the common row $c_n=\exp(\pi i n^2/P)$ occupies
all $P$ labels with probabilities $1/P$. For a continuous nonnegative
weight $w$ on $[0,1/\sqrt2]$ let $Z_w$ be the independent two-band
average of $w$ of the torus distance. Then
\[
 Z_w=\frac1P\sum_{j=0}^{P-1}w\big(\sqrt2\,\Abrdist(j/P,\mathbb Z)\big)
 \longrightarrow 2\int_0^{1/2}w(\sqrt2 x)\,dx .
\]
In particular for $w(r)=r^4$,
\[
 Z_w=\frac1{20}+\frac1{3P^2}-\frac2{15P^4},\qquad
 M_2+M_3=A_{23}P^{-2}+O(P^{-4}),\quad 14.961<A_{23}<14.962 .
\]
Thus no nonzero continuous nonnegative distance weight on this interval
admits the period-independent bound in Corollary~\ref{B:rep:weight},
even with any fixed finite family of square-vanishing moments on the left.
\end{AbrProp}
\begin{proof}
The cyclic autocorrelation is
$e^{\pi i h^2/P}P^{-1}\sum_n e^{2\pi i nh/P}=0$ for $P\nmid h$.
Fourier inversion gives flat occupations. This autocorrelation identity
is classical for quadratic phase codes \cite{B:chu}. Averaging over
differences gives the Riemann sum; the fourth-power sum gives the exact
displayed expression. The links rotate by $2\pi/P$ per row, so every fixed
vanishing moment is $O_m(P^{-2})$ by the preceding proof.

For the coefficient take the primitive shear with periods $e=(1,1)$
and $(0,1)+u e$, $u=1/P$, and displacement $e/2$. In the rotated
coordinates one may orient the transverse axis in either direction.
In \eqref{B:diag:waves} the ratio $c_{n+1}/c_n$ acquires the factor
$e^{2\pi in/P}$ up to a constant phase, which shifts the other primitive
period by $\pm e/P$. The two choices give the same radial sums.
Equivalently the shear is $I+u e(-1,1)^{\mathsf T}$ on the original
square, fixing $e$. The reciprocal squared length at $(a,b)\in\mathbb Z^2$
is $R+2u(a^2-b^2)+2u^2(a+b)^2$, $R=a^2+b^2$.
The displacement contributes $(-1)^{a+b}$ throughout. In
\eqref{B:sphere:positive} set $f(R)=e^{-\pi R}(L_2+L_3)(2\pi R)$.
The series is even by interchanging $a,b$, and analytic near $u=0$
by Gaussian domination. Its quadratic coefficient is
\[
 A_{23}=\sum_{a,b}(-1)^{a+b}
   [2(a+b)^2 f'(R)+2(a^2-b^2)^2 f''(R)] .
\]
Outside $|a|,|b|\le13$ the absolute summand is bounded by
$30000R^5e^{-\pi R}\le30000\,8^{-R}$, since $R^5\le2^R$ for
$R\ge32$. Rational enclosures on the square and the tail yield the
claimed interval. Every continuous nonnegative weight positive
somewhere on the accessible distance interval has strictly positive
limiting integral.
\end{proof}

\section{The best period-dependent cost of a label mismatch}
\label{B:sec:chordcost}
Allow arbitrary complex amplitudes $c_{i,n}$ in both bands of one diagonal
row space. Set $t_i=\mathbb E|c_{i,n}|^2$, $m=t_1+t_2$, and
$\mu_{i,j}=|\widehat c_i(j)|^2$. Define
\[
 W=\sum_{j,k}|e^{2\pi i j/P}-e^{2\pi i k/P}|^2\mu_{1,j}\mu_{2,k},
 \qquad c_P(\alpha)=\inf_{m=2,\ W>0}\frac{Q_\alpha-D}{W}.
\]
The weight is squared chord length in the relative Bloch circle.
Let $\lambda_P=4\sin^2(\pi/P)$ and
$\Gamma_\alpha=[(1-\alpha)a_-H_o-(1+\alpha)a_+H_e]/2$ as in
Section~\ref{B:sec:exchangediagonal}.

\begin{AbrThm}[Exact cost at finite period]\label{B:occ:cost}
Put $a_{hl}=w_hw_l(-1)^{hl}(1+\alpha(-1)^h)$ and
$d_h(t)=2(1-\cos h\theta)$ when $t=2(1-\cos\theta)$.
For every even $P\ge12$ and $1/2\le\alpha\le\alpha_{\rm U}$,
\begin{equation}
 \sqrt2\,c_P(\alpha)
 =-\frac1{4\lambda_P}\sum_{h,l\in\mathbb Z}
             a_{hl}d_h(\lambda_P)d_l(\lambda_P).                 \label{B:occ:exact}
\end{equation}
For each fixed $0<\alpha<1/2$ the same formula holds for all
sufficiently large even $P$. Its sharp ratio is approached by the common
phase row $\exp(i\eta\cos(2\pi n/P))$ as $\eta\to0$.
For fixed $0<\alpha<\alpha_{\rm U}$,
\[
 \lim_{P\to\infty,\ 2\mid P}P^2c_P(\alpha)=4\pi^2\Gamma_\alpha/\sqrt2 .
\]
At half coupling the limit lies in $(0.51417189729,0.51417189731)$.
At $\alpha=\alpha_{\rm U}$ the limit of $P^4c_P$ exists and lies in
$(0.91480143054,0.91480143057)$. In a free axial prism with mean
mass two and the same diagonal restriction, the sharp constant with
the slice-averaged $W$ is exactly $c_P(\alpha)$ at every height.
\end{AbrThm}

\begin{proof}
Write $x_i=|c_i|^2$, $y_i=\bar c_iTc_i$, $m_i=\mathbb E y_i$,
$z=\bar c_1c_2$, and $A=\sum_i\mathbb E(x_i-1)^2$. Parseval gives
$W=2t_1t_2-2\AbrRea(m_1\bar m_2)$. Direct multiplication gives
$\|\partial z\|_P^2=2\mathbb E x_1x_2-2\AbrRea\mathbb E(y_1\bar y_2)$.
Subtracting, and bounding each covariance by half the sum
of the two variances, yields
\begin{equation}
 W\le \sum_i\mathrm{Var}(y_i)+\|\partial z\|_P^2+A .          \label{B:occ:variance}
\end{equation}
Here $\mathrm{Var}(y)=\mathbb E|y-\mathbb E y|^2$, and
$\sum_i\mathrm{Var}(x_i)\le A$. This estimate allows vanishing
sites and unequal populations.

\emph{The secant at the first frequency.}
Abbreviate $\lambda=\lambda_P$ and $c_h=(1+\alpha(-1)^h)/2$.
Recall $g_h(t)=p(\pi h+\theta)$, $P_h=g_h(0)$ from
Section~\ref{B:sec:exchangediagonal}. Put
\[
 b_h=\frac{g_h(\lambda)-g_h(0)}{\lambda},\qquad
 J_P(t)=\sum_{h\ne0}w_h c_h b_h d_h(t).
\]
Every frequency in the row Fourier spectrum has $t=0$ or $t\ge\lambda$.
Convexity of $g_h$ therefore gives $g_h(t)-P_h\ge b_h t$ at every
allowed frequency, with equality at $0$ and $\lambda$.
For odd $h$, $a_-\le b_h\le a_+$; for even $h$,
$-a_+\le b_h\le-a_-$. Also $b_h\ge g'_h(0)$ by convexity.
Thus $J'_P(0)\ge\Gamma_\alpha\ge0$.
The two terms $h=\pm2$ and the remaining derivative tail as in
\eqref{B:ex:jconvex} give
\[
 J_P''(t)\ge 2w_2 a_--a_+\sum_{|h|\ge3}w_hh^2(h^2-1)/6>1/1500 .
\]
In particular the least nonconstant value of this multiplier is
$J_P(\lambda)$.

We give the occupation terms after applying the secant so that the
lower bound also covers arbitrary amplitudes. In \eqref{B:diag:row}
use $c_h[g_h(t)-P_h]$ as the lower difference on both band
coordinates, as in Section~\ref{B:sec:exchangediagonal}. Its secant
gives $c_h b_hN_{h,1}$. Exchange $N_{h,1}$ with $N_{1,h}$ in
\eqref{B:ex:swap}. The first products then have multiplier $J_P(t)$,
and the remaining two occupation multipliers, for $\sigma=\pm1$, are
\begin{align*}
 \widetilde G_\sigma(k)={}&(1+\sigma\alpha)p(k)/2
       +\tfrac12\sum_{h\ne0} w_hP_h\cos(hk)-\sigma\alpha W_0/2\\
       &+2\sum_{h\ne0}w_hc_h b_h[\cos(hk)-\cos k],\qquad
       W_0=\sum_{h\ne0}w_h(-1)^{h+1}P_h .
\end{align*}
The relative $z$ term retains the multiplier bound
$(\alpha/10)\|\partial z\|_P^2$ from \eqref{B:ex:swap}. The first
line of $\widetilde G_\sigma$ is at least
$(1-\alpha)(p_\pi-W_0)/2$. The terms $h=\pm1$ disappear in the
second line, which costs at most $4a_+\sum_{|h|\ge2}w_h$. The
rational margin used after \eqref{B:ex:amplitude} therefore still gives
$\widetilde G_\sigma>1/128$. At $k=0$, $2\widetilde G_+(0)=sD$.
Completing the square about $x_i=1$ now gives, at mass two,
\[
 s(Q_\alpha-D)\ge A/128+(\alpha/10)\|\partial z\|_P^2+
                       J_P(\lambda)\sum_i\mathrm{Var}(y_i).
\]
The coefficient works on all of $W$ in \eqref{B:occ:variance} provided
$J_P(\lambda)\le\min(1/128,\alpha/10)$.

To check the last condition, evaluate the preceding estimate on the
common quadratic phase. Its two first products are pure first frequency
and each has variance one. Hence
$J_P(\lambda)\le s[E_\alpha(\lambda)-D]/2
 \le\Gamma_\alpha\lambda+\lambda^2/500$, using
$sE'_\alpha(0)/2=\Gamma_\alpha$ and $sE''_\alpha(t)/2<1/250$ from
Corollary~\ref{B:ex:quantization}. For $1/2\le\alpha\le\alpha_{\rm U}$,
$\Gamma_\alpha\le\Gamma_{1/2}<1/50$ and $\lambda<27/100$ at the
stated periods. For each fixed $0<\alpha<1/2$ the condition holds as
soon as $P$ is large enough.

\emph{Matching trial.} Let $k=2\pi/P$, $f_n=\cos(kn)$ and use
$c_{1,n}=c_{2,n}=e^{i\eta f_n}$. The mean of $(T-I)f$ is zero.
Expanding the mean of $e^{i\eta(T-I)f}$ gives
$W=2\eta^2\|(T-I)f\|_P^2+O(\eta^4)=\eta^2\lambda+O(\eta^4)$.
In \eqref{B:diag:row} the phase in each real correlation is
$\eta(T^h-I)(T^l-I)f$, up to its sign. The squared mean norm of
this difference is $d_h(\lambda)d_l(\lambda)/2$. Therefore
\[
 s(Q_\alpha-D)=-\frac{\eta^2}4\sum_{h,l}a_{hl}
       d_h(\lambda)d_l(\lambda)+O(\eta^4).
\]
The remainder is summable since $f$ is bounded. On the other hand,
$b_h=-\sum_lw_l(-1)^{hl}d_l(\lambda)/(2\lambda)$, so the limiting
ratio is exactly $J_P(\lambda)$. This proves \eqref{B:occ:exact}.

Expanding $d_h(t)=h^2t-h^2(h^2-1)t^2/12+O_h(t^3)$ yields
\begin{align}
 s c_P(\alpha)&=\Gamma_\alpha\lambda+B_\alpha\lambda^2+O(\lambda^3),
 &B_\alpha&=\frac1{48}\sum_{h,l}a_{hl}h^2l^2(h^2+l^2-2).      \label{B:occ:coeff}
\end{align}
The derivatives grow at most polynomially in $h,l$ at each fixed
order on $[0,4]$, by the Chebyshev representation of $d_h$.
The Gaussian sums give a uniform remainder on the stated coupling
interval. At criticality $\Gamma_{\alpha_{\rm U}}=0$, giving the
constant $16\pi^4 B_{\alpha_{\rm U}}/s$. The numerical enclosures
follow by separating even and odd Gaussian moments of orders two
and four.

For a slice of arbitrary mass $m$, quartic homogeneity gives
$Q_\alpha-Dm^2/4\ge c_P(\alpha)W$; at $W=0$ use the planar
square comparison. If the prism has height $T$ and mean mass two,
its total energy density $\mathcal E_T$ satisfies
\[
 \mathcal E_T-D\ge c_P(\alpha)\overline W+
   (D/4)\overline{(m-2)^2}
   +c_z\overline{\|\partial_z\mathbf c\|_P^2},
\]
where bars denote height means and $c_z>0$. Constant extension of
the matching trial gives the reverse bound on the best constant.
\end{proof}

\begin{AbrCor}[Critical scaling window]\label{B:occ:cross}
Put $\gamma=(a_-H_o+a_+H_e)/2$. For fixed $\xi\ge0$ and even periods,
\[
 \lim_{P\to\infty} P^4 c_P(\alpha_{\rm U}-\xi/P^2)
 =\big[16\pi^4B_{\alpha_{\rm U}}+4\pi^2\gamma\xi\big]/\sqrt2 .
\]
The slope is in $(1.20796960606,1.20796960609)$. At $\xi=0$,
the quadratic-phase trial by itself gives a larger limiting ratio,
in $(1.00382540300,1.00382540304)$ after multiplication by $P^4$.
\end{AbrCor}
\begin{proof}
Use $\Gamma_\alpha=\gamma(\alpha_{\rm U}-\alpha)$ in
\eqref{B:occ:coeff}. For the quadratic-phase ratio replace
$d_h(\lambda)d_l(\lambda)/\lambda$ in \eqref{B:occ:exact}
by $d_{hl}(\lambda)$. Its second coefficient is
$\sum_{h,l}a_{hl}h^2l^2(h^2l^2-1)/48$ at criticality.
The same parity-separated interval calculation encloses the two constants.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=.97\linewidth]{figures/shear_occupations.pdf}
\caption{\protect\raggedright Left, cumulative occupations for a three-atom target.
Right, shear energy above the square at half coupling and at criticality.}
\label{B:fig:occupation}
\end{figure}

The realizable occupation laws do not change the energy comparison
on a single diagonal. They show why convergence of energy cannot force
concentration at one globally chosen Bloch label as the period grows.
The estimate on first products supplies information about local changes
of registration. An argument for unrestricted two-dimensional
competitors still needs to control interactions between distinct
diagonal families.

\section{The square transition at every finite diagonal period}
\label{B:sec:periodtransition}
Fix the coefficient period $P$ on a single diagonal. For odd $P$,
use the $P$-periodic rows on a physical cell of $2P$ rows so both
reference bands have compatible boundary phases. All means of row
products and all Fourier multipliers in \eqref{B:diag:row} then use just
the $P$ coefficient frequencies. Define
\[
 O_P=\sum_{h\ {\rm odd}}w_h d_h(\lambda_P),\qquad
 E_P=\sum_{h\ {\rm even}}w_h d_h(\lambda_P).
\]
The Bravais phase diagram varies a lattice shape and its relative
displacement \cite{B:muellerho,B:luowei}. At fixed diagonal period the two
complex row arrays vary independently, including the magnitudes at each site.

\begin{AbrThm}[Exact finite-period phase boundary]\label{B:occ:phase}
For every integer $P\ge2$ the interlaced square minimizes $Q_\alpha$
over all mass-two diagonal rows of period $P$ precisely for
$0\le\alpha\le\alpha_P$ within $0\le\alpha\le1$, where
\begin{equation}
 \alpha_P=\frac{O_P^2-2O_PE_P-E_P^2}{O_P^2+E_P^2}.
 \label{B:occ:threshold}
\end{equation}
For $P\ge3$ one has $\alpha_P>\alpha_{\rm U}$.
For $P\ge4$ a positive-coupling minimizer at or below $\alpha_P$
has a single common relative label and unit band masses.
At $P=3$ the threshold equality family consists of all common
unit-modulus rows, up to separate band phases. At $P=2$,
$\alpha_2=1$ and at that endpoint the equality fields are the
orthonormal bases of the two-dimensional magnetic cell.
Below either exceptional endpoint, positive-coupling equality again
requires a single common relative label and unit band masses.
These thresholds and equality families carry over to free axial prisms
with the same slice restriction, by constant extension.
\end{AbrThm}

\begin{proof}
For $P\ge3$ the trial $e^{i\eta\cos(2\pi n/P)}$ in
Theorem~\ref{B:occ:cost} has second-variation ratio
$J_P(\lambda_P)/s$ for all couplings, since the real Fourier mode has
squared norm $1/2$. Separating the parities of $h,l$ gives
\[
 4\lambda_P J_P(\lambda_P)
  =(1-\alpha)O_P^2-2O_PE_P-(1+\alpha)E_P^2.
\]
At $\alpha_{\rm U}$ this is positive: $J'_P(0)\ge0$ and $J_P$ is
strictly convex. At $\alpha=1$ it is negative since $E_P>0$.
Above its unique root the trial thus has energy strictly below $D$
for all sufficiently small nonzero amplitudes.

At the root $J_P(0)=J_P(\lambda_P)=0$. Strict convexity gives
$J_P(t)>0$ for $t>\lambda_P$; there are no allowed frequencies in
$(0,\lambda_P)$. The occupation bound used in Theorem~\ref{B:occ:cost}
continues to be positive at this coupling. Indeed for $P\ge4$,
$\lambda_P\le2$, $O_P\le H_o\lambda_P$ and
$E_P\ge2w_2\lambda_P(4-\lambda_P)$. Thus $E_P/O_P>1/60$ and
\eqref{B:occ:threshold} gives $\alpha_P<97/100$. On that interval
$(1-\alpha)(p_\pi-W_0)/2-L_0>1/600$,
where $L_0=4a_+\sum_{|h|\ge2}w_h$.
At $P=3$, every $\cos(hk)$ in the occupation multiplier is at least
$-1/2$. The bounds
$p_\pi>1/2$, $1/5<W_0<1/4$, $\sum_{h\ne0}w_hP_h<1/3$ and
$L_0<1/250$ give $\widetilde G_\sigma(k)>0$ for both signs
on $9/10\le\alpha\le1$. For example, the relative multiplier
exceeds $9/100-1/12-1/250$. Consequently $Q_{\alpha_P}\ge D$
on every compatible row. Affineness and the square minimum at
$\alpha=0$ cover all lower couplings.

At a positive threshold the strict occupation and relative estimates
give $|c_{i,n}|=1$ and $\bar c_{1,n}c_{2,n}$ constant. The two rows
therefore coincide up to phase. At $P\ge5$ their common first
link $y_n=\bar c_n c_{n+1}$ has Fourier support in $0,\pm k$,
$k=2\pi/P$. Write $y_n=a+b e^{ikn}+c e^{-ikn}$.
The Fourier coefficient of $|y_n|^2$ at $2k$ forces $b\bar c=0$.
The coefficient at $k$ then leaves only one character. A link with
frequency $k$ or $-k$ would give $y_{2,n}=y_n y_{n+1}$ at
$\pm2k$. Its spectral parameter exceeds $\lambda_P$, so strict
convexity of $g_2$ makes the secant inequality strict there.
The remaining constant link gives precisely the single-label square.
At $P=4$ the two frequencies $2k,-2k$ coincide. Unit modulus now
gives $\AbrRea(b\bar c)=0$; the forbidden coefficient of $y_ny_{n+1}$
at $2k$ is $i(b^2-c^2)$. Together these give $b=c=0$.
At $P=3$ all frequencies have parameter $0$ or $\lambda_P$. On any
common unit row both band modes reduce to the common one, the secants
are equalities at every frequency, and $J_P$ vanishes on the whole row
spectrum. This proves the stated threshold family. At positive
couplings strictly below the root, interpolate with a coupling inside
$(0,\alpha_{\rm U})$, where Theorem~\ref{B:ex:main} classifies equality.

For $P=2$ one has $E_P=0$. The physical cell has flux two. At $\alpha=1$
the energy depends only on the squared total density. Average its
trace-two density matrix over the magnetic Pauli translations of
the two-flux cell. The average is the
identity: conjugation by the two Weyl generators kills every traceless
Pauli component. Translation invariance and convexity of the squared
density show that the identity minimizes. Equality forces the density
to equal its translated average. By the nonvanishing Gaussian form
factor each traceless Pauli expectation is then zero, so the matrix
is the identity. The two unit square waves are orthogonal because
their physical characters differ by $e/2$. Thus the equality family
is precisely the set of orthonormal pairs. Interpolation with a
strictly subcritical positive coupling gives the result below one.
For prisms use the quartic mass scaling and the positive axial
kinetic term as in Theorem~\ref{B:ext:main}.
\end{proof}

Writing $P\to\infty$ through all integer periods, the same Taylor
calculation as in \eqref{B:occ:coeff} at the zero of $J_P(\lambda_P)$
gives
\begin{equation}
 \alpha_P=\alpha_{\rm U}+K P^{-2}+O(P^{-4}),\qquad
 K=4\pi^2 B_{\alpha_{\rm U}}/\gamma,\quad
 0.75730500663<K<0.75730500666 .
 \label{B:occ:shift}
\end{equation}
Indeed the expansion is uniform in $\alpha\in[0,1]$ for the explicit
multiplier. Its leading slope is $-\gamma$ after division by
$\lambda_P$. Inserting the root first gives
$\alpha_P-\alpha_{\rm U}=O(\lambda_P)$ and then
$\alpha_P-\alpha_{\rm U}=B_{\alpha_{\rm U}}\lambda_P/\gamma+
O(\lambda_P^2)$. For example $0.93077946513<\alpha_{12}<0.93077946516$
and $0.92944348944<\alpha_{14}<0.92944348947$.
For $P\ge4$ the endpoint has square equality even though its first
phase harmonic has zero quadratic cost. These are finite-period
thresholds for an entire diagonal row space.

\section{The complete energy on the three-cycle}\label{B:sec:threecycleonset}

We now determine which fields replace the square above the finite-period
boundary. Write $D_P^{\rm row}(\alpha)$ for the minimum of $Q_\alpha$ at
mass two on one full diagonal of coefficient period $P$. Both complex
row arrays and their populations vary. Set $s=\sqrt2$, $D=b+\alpha J$,
$\lambda=4\sin^2(\pi/P)$ and
\[
 \ell_P=(O_P^2+E_P^2)/4,\qquad
 j=J_P(\lambda)=-\ell_P(\alpha-\alpha_P)/\lambda.
\]
Here and below $Q_\alpha$ is the quartic LLL energy in the imposed field.
The odd-period convention is the one in Section~\ref{B:sec:periodtransition}.

\begin{AbrThm}\label{B:on:three}
At coefficient period three and $0\le\alpha\le1$,
\[
 D_3^{\rm row}(\alpha)=D(\alpha)-
             \frac{2\ell_3}{3s}(\alpha-\alpha_3)_+ .
\]
Above $\alpha_3$, every minimizer has, up to separate constant phases,
two identical unit-modulus rows $c_n$. Their three links satisfy
$\bar c_n c_{n+1}=e^{i\chi}e^{\pm2\pi i n/3}$, with $e^{3i\chi}=1$.
Conversely all these rows minimize. Each band has squared Fourier
coefficients $(1/3,1/3,1/3)$. At $\alpha_3$ the equality family is every
common unit-modulus row. The same ground energy per volume holds at
every height in the free axial product with this slice space.
\end{AbrThm}

\begin{proof}
Section~\ref{B:sec:periodtransition} gives the formula through the boundary.
For $\alpha>\alpha_3$ the first-product multiplier has only the values
$0$ and $j<0$. Write $y_i=\bar c_iTc_i$, $x_i=|c_i|^2$,
$z=\bar c_1c_2$, $T c_n=c_{n+1}$ and $\partial=T-I$. In the secant
bound of Section~\ref{B:sec:chordcost} its exact contribution is
$j\sum_i(\mathbb E x_i T x_i-|\mathbb E y_i|^2)$. On moving the first
term into the intensity part the two multipliers become
$\widetilde G_\sigma(q)+j\cos q$. They are positive throughout
$[\alpha_3,1]$. To see this, put $U_0=\sum_{h\ne0}w_hP_h$ and use the
notation $W_0,L_0,p_\pi$ of Section~\ref{B:sec:periodtransition}.
The Gaussian sums give
\[
 .23<W_0<.25,\quad U_0<.26,\quad L_0<.004,\quad
 p_\pi>.5,\quad .98<\alpha_3<.99,\quad |j|<.006.
\]
Every $\cos(hq)$ is at least $-1/2$. For $\sigma=-1$ the lower bound
$.9(.23)/2-.26/4-.004-.006$ is positive. For $\sigma=+1$ a lower
bound is $1.9(.5)/2-.25/2-.26/4-.004-.006>0$.
The zero coefficients of the original intensity part are exactly
$sB(t_1,t_2)$ with $t_i=\mathbb E x_i$ by \eqref{B:ex:pop}.
Keeping these coefficients and the relative term gives
\begin{equation}
 sQ_\alpha\ge sB(t_1,t_2)+j(t_1^2+t_2^2)
             -j\sum_i|\mathbb E y_i|^2+(\alpha/10)\|\partial z\|_P^2 .
 \label{B:on:threepop}
\end{equation}
The discarded nonconstant intensity terms have strictly positive
coefficients. At mass two the population difference has positive cost
since $b-\alpha J+2j/s>.3- .012/s>0$. Thus the lower value is
$D+2j/s$. Equality requires constant unit intensities, proportional rows
and $\mathbb E y=0$. Three unit complex numbers of sum zero form an
equilateral triple. Their product equals one by telescoping. Conversely
the secants are equalities at every frequency on a common unit row and
the relative term vanishes, so these triples attain the bound. The only
nontrivial cyclic autocorrelations of $c$ are $\mathbb E y$ and its
conjugate. Their vanishing proves flat occupation by discrete Fourier
inversion. Constant axial extension and the mass scaling argument below
give the prism assertion.
\end{proof}

\section{The nonlinear onset at each fixed period}\label{B:sec:nonlinearonset}

Take $P\ge4$, write $k=2\pi/P$, $d_h=2(1-\cos hk)$, and abbreviate
$C_{hl}=\cos(hk)\cos(lk)$. The following sums use
$a_{hl}=w_hw_l(-1)^{hl}(1+\alpha_P(-1)^h)$ at the threshold. Define
\begin{align}
 A_2&=\sum_{h,l}a_{hl}(2C_{hl}^2-1),&
 t&=\tfrac12\sum_{h,l}a_{hl}d_hd_l C_{hl},\nonumber\\
 B_0&=\tfrac1{64}\sum_{h,l}a_{hl}d_h^2d_l^2-t^2/(8A_2),&
 B_1&=\tfrac1{192}\sum_{h,l}a_{hl}(-1)^{h+l}d_h^2d_l^2-t^2/(8A_2).
 \label{B:on:quartic}
\end{align}
Only $P=4$ uses $B_1$. Put
$\beta_P(\theta)=B_0+\mathbf 1_{\{P=4\}}B_1\cos4\theta$,
$\beta_*=\min_\theta\beta_P(\theta)$, where $\mathbf 1$ denotes the
indicator. The angle $\theta$ locates the phase modulation relative to
the discrete rows.

\begin{AbrThm}[Finite-period energy and wave profile]\label{B:on:fixed}
For each fixed $P\ge4$, $A_2>0$, $\beta_*>0$. Write
$\delta=\alpha-\alpha_P$. For all sufficiently small $\delta>0$ the
global minimizers in the full diagonal row space have two identical
envelopes after removing their constant band phases and a common Fourier
character. Write their common row as $\sqrt{1+u_n}\exp(i\phi_n)$,
with $\mathbb E u=\mathbb E\phi=0$. For some $r>0$ and $\theta$,
\begin{align}
 \phi_n&=r\cos(kn+\theta)+O_P(r^3),\nonumber\\
 u_n&=r^2\,\frac{t}{2A_2}\cos(2kn+2\theta)+O_P(r^4+\delta r^2),\nonumber\\
 r^2&=\frac{\ell_P}{2\beta_*}\delta+O_P(\delta^2),&
 D-D_P^{\rm row}&= C_P\delta^2+O_P(\delta^3),\qquad
 C_P=\frac{\ell_P^2}{4s\beta_*}.                         \label{B:on:gain}
\end{align}
The phase remainder has zero projection on the first Fourier harmonics.
In particular, the order parameter has a modulation of order
$\sqrt{\delta}$ while the leading response of the intensity has order
$\delta$ or smaller. Along integer $P\to\infty$ the coefficients satisfy
\[
 \lim C_P=\frac{16\gamma^2}{s H_{44}}=\tfrac23 C,\qquad
 H_{44}=\sum_{h,l}a_{hl}(\alpha_{\rm U})h^4 l^4,\qquad
 .48454328305<\tfrac23 C<.48454328307 ,
\]
where $C$ is the free-period coefficient of Corollary~\ref{B:ex:rate}.
The limit here takes the onset at each fixed $P$ first.
\end{AbrThm}

\begin{proof}
Quotient by the two constant phases and choose the common reference
label to be zero. The compact mass sphere and Theorem~\ref{B:occ:phase}
localize all minimizing fields in these charts as $\delta\to0$.
Use the real coordinates $u_i=|c_i|^2-1$,
$\phi_i=\arg c_i$ with $\sum_i\mathbb E u_i=0$ and $\mathbb E\phi_i=0$.
At the root the threshold proof bounds $s(Q-D)$ below by a positive
multiple of $\sum_i\mathbb E u_i^2$, by the relative term
$(\alpha_P/10)\|\partial(\bar c_1c_2)\|_P^2$, and by
$\sum_{i,m}J_P(d_m)|\widehat y_i(m)|^2$, where $y_i=\bar c_i Tc_i$
and $d_m=2(1-\cos(mk))$. All three bounds hold together.
The multipliers $J_P(d_m)$ are positive off $0,\pm1$ (indices modulo
$P$). Linearizing at the reference row first removes all intensities
and the relative phase, and then all common phases except the first
harmonics. Conversely the common first phase has zero quadratic cost
by the trial computation in Section~\ref{B:sec:chordcost}. Thus the
Hessian is positive definite on the complementary real coordinates.

Fix the common first phase $r f_n=r\cos(kn+\theta)$ by orthogonal
projection. The analytic implicit function theorem applied to the
complementary gradient gives a unique locally minimizing graph. The
exchange of the two bands fixes this projection and preserves the full
energy, so the two envelopes on its graph coincide exactly. Conjugation
makes the intensity even and the phase odd in the chosen projection.
Translation invariance diagonalizes the linear response in Fourier
space at every nearby $\alpha$. Together with conjugation and band
exchange this forbids a linear term in the complementary variables.
Consequently $u=O_P(r^2)$ and the complementary phase is $O_P(r^3)$.

For common envelopes define
$S=(I+T^h)(I+T^l)$ and $M=(T^h-I)(T^l-I)$ at each pair $(h,l)$.
In \eqref{B:diag:row} the common real product is
$\sqrt{\prod_{v=0,h,l,h+l}(1+u_{n+v})}\cos(M\phi_n)$, with
all four factors counted with multiplicity. The quadratic energy
is $-\ell_P\delta r^2$. For $u=r^2 g$ with $\mathbb E g=0$, the
quartic coefficient at $\delta=0$ is
\begin{equation}
 \sum_{h,l}a_{hl}\mathbb E\left[
 \frac{(Mf)^4}{24}-\frac{Sg\,(Mf)^2}{4}
                     +\frac{(Sg)^2}{8}-g^2\right].              \label{B:on:qform}
\end{equation}
A cubic complementary phase cannot pair with a Hessian kernel vector.
The intensity multiplier at frequency $q$ is
$\sum a_{hl}(|(1+e^{ihq})(1+e^{ilq})|^2/8-1)$, strictly positive on
mean-zero modes by the Hessian bound. At $q=2k$ this is $A_2$.
The mean-zero part of the linear forcing is $t\cos(2kn+2\theta)$, as follows by applying $S^*$ to $(Mf)^2/4$, using the midpoint
$(h+l)/2$ in the phase of each symbol. Minimization gives
$g=t\cos(2kn+2\theta)/(2A_2)$. In $(Mf)^4$ only its constant term
survives unless $P=4$, when the fourth harmonic also has nonzero mean.
For $P=4$ the norm of the second harmonic is $\cos^2(2\theta)$.
These two contributions give \eqref{B:on:quartic} including its second
subtraction. On the graph,
\begin{equation}
 s(Q-D)=-\ell_P\delta r^2+\beta_P(\theta)r^4+
                          O_P(|\delta|r^4+r^6).                 \label{B:on:normal}
\end{equation}
The Taylor bound also holds after differentiation, with the corresponding
loss of radial degree.

For $P\ge5$, if the minimized quartic vanished, the strictly positive
intensity term in the threshold estimate would force $g=0$. In
$y=\exp(i r\partial f+O_P(i r^3))(1+O_P(r^4))$ the term
$-r^2(\partial f)^2/2$ then has a nonzero second harmonic. The frequencies
$2$ and $-2$ are distinct and their spectral parameter exceeds
$\lambda$. The strictly positive multiplier there contradicts
vanishing of the quartic. At $P=4$ direct enclosure in
\eqref{B:on:quartic} gives
$-.001525435<B_1<-.001525434$ and
$.00010954417<B_0+B_1<.00010954419$.
A trial radius of order $\sqrt{\delta}$ has negative energy. Radial
stationarity of every minimizing field in \eqref{B:on:normal} gives
$r^2=\ell_P\delta/(2\beta_P(\theta))+O_P(\delta^2)$. Comparison with a
minimizing angle of the quartic gives
$\beta_P(\theta)=\beta_*+O_P(\delta)$ and proves \eqref{B:on:gain}.

Finally $d_h\le h^2 k^2$. Dominated convergence gives
$\ell_P/k^4\to\gamma$ and $A_2\to sD(\alpha_{\rm U})>0$.
The threshold identity $\sum a_{hl}d_hd_l=0$ permits replacing
$C_{hl}$ by $C_{hl}-1$ in $t$, giving $t=O(k^6)$. Thus
$\beta_*/k^8\to H_{44}/64$. Since $K_4=2 H_{44}/3$ in
Corollary~\ref{B:ex:rate}, the asserted ratio follows.
\end{proof}

\begin{AbrCor}[Prescribing a small mismatch]\label{B:on:mismatch}
Let $W$ be the squared chordal mismatch of Section~\ref{B:sec:chordcost}.
For fixed $P\ge4$, real $\xi$, $w\downarrow0$ and
$\alpha=\alpha_P+\xi w$,
\[
 \min_{\sum_i t_i=2,\ W=w}(Q_\alpha-D)
 =\frac1s\left(\frac{\beta_*}{\lambda^2}-
                        \frac{\ell_P\xi}{\lambda}\right)w^2+o_P(w^2).
\]
\end{AbrCor}
\begin{proof}
On the graph $W=\lambda r^2+O_P(r^4)$ by the cyclic autocorrelation
formula and $\mathbb E u=0$. Along a quartic-minimizing direction
analyticity permits choosing $r$ with $W=w$, giving the upper bound.
Compactness and threshold equality again localize every constrained
minimizer near a square. Let $v$ denote its displacement from the graph
in the complementary variables. Strict convexity in those variables
bounds the excess over the reduced energy below by $c_P\|v\|^2$.
Then \eqref{B:on:normal} and the upper bound give
$r^4+\|v\|^2=O_P(w^2)$ by completing the square in $r^2$.
The smooth nonnegative $W$ has zero derivative at the square, so that
$W=\lambda r^2+O_P(r^4+r\|v\|+\|v\|^2)$. Substitution gives
$r^2=w/\lambda+o_P(w)$ and the matching lower bound.
\end{proof}

\begin{figure}[tb]
 \centering\includegraphics[width=.93\linewidth]{figures/period_onset.pdf}
 \caption{At each fixed period the left panel gives the coefficient of
 $(\alpha-\alpha_P)^2$ in the energy gained over the square. The dashed
 line is its large-period limit. Right, the two curves give the normalized
 leading phase $\cos(2\pi n/P+\theta)$ for two selected periods,
 vertically offset for legibility. Dots mark the discrete rows.
 Period eight has an extremum on a row and period ten has an extremum
 halfway between two rows.}\label{B:fig:onset}
\end{figure}

\section{Where the finite-period modulation is centered}\label{B:sec:angularonset}

The quartic term distinguishes angles at period four. At higher periods
the lattice translation acts on the first harmonic by a rotation of
$2\pi/P$, conjugation changes its sign, and reflection reverses its
angle. These symmetries determine the first possible angular degree.
Static minimization of both complex row profiles is the setting here.
For the collective-mode spectrum of two-component vortex lattices see
Ke\c{c}eli and Oktel \cite{B:keceli}.

\begin{AbrThm}[Registration at periods four through twenty-four]\label{B:on:angle}
Let $d=P$ for even $P$ and $d=2P$ for odd $P$.
For $4\le P\le24$ and sufficiently small $\alpha-\alpha_P>0$, the
common first phase at every minimizing field has angle
\[
 \begin{cases}
 \pi/d \pmod {2\pi/d}, & P=10,14,18,22,\\
 0 \pmod {2\pi/d}, &\text{all other }P\text{ in this range}.
 \end{cases}
\]
In each case the minimizing radius is unique. All minimizers form one
orbit under the two constant phases, common characters, translations,
reflection and conjugation.
\end{AbrThm}

\begin{proof}
Write $z=(r/2)e^{i\theta}$. The graph is real analytic in $(z,\bar z)$
and $\delta$, and after subtracting $sD$ the reduced energy is invariant
under $z\mapsto e^{2\pi i/d}z$ and $z\mapsto\bar z$. Its first possible
angular term is $R_P(z^d+\bar z^d)$ at the threshold. The analytic
series and $|\sin(mv)|\le m|\sin v|$ give the differentiated angular
part in the form
\[
 -2d(r/2)^d\sin(d\theta)\,[R_P+O_P(r^2+|\delta|)].
\]
It suffices to certify $R_P$. The following recurrence specifies the
entire finite computation, including the relaxation in the stable modes.

On the common graph write $c_n=\exp(U_n+i\phi_n)/
\sqrt{\mathbb E e^{2U}}$, $\mathbb E U=\mathbb E\phi=0$.
This smooth coordinate change preserves the first phase projection.
Complexify the Taylor series and set its independent variable $\bar z=0$.
Translation covariance forces the coefficient of $z^i$ at row $n$ to be
a constant times $e^{ikni}$. Conjugation makes $U$ even and $\phi$ odd
in $z$, and reflection makes the coefficients real. Write $u_i$ for
the even log-amplitudes and $f_i$ for the odd phases. Thus $f_1=1$,
the constant modes vanish, and higher $f_i$ with $i\equiv\pm1\bmod P$
vanish by the choice of projection. Until degree $d$, the means of
both the energy numerator and the normalization have no nonconstant
holomorphic terms, by parity and translation invariance.

For each $(h,l)$ remove the midpoint phase $e^{i\pi(h+l)i/P}$ from
the symbols of $S$ and $M$ in \eqref{B:on:qform}, leaving
\[
 s_i=4\cos(\pi hi/P)\cos(\pi li/P),\qquad
 m_i=-4\sin(\pi hi/P)\sin(\pi li/P).
\]
Put $L_i=s_i u_i$ at even indices and $L_i=m_i f_i$ at odd indices.
For $1\le n\le d$, with $V_0=N_0=1$, compute
\[
 v_n=\frac1n\sum_{i=1}^{n-1}i(-1)^{i(n-i)}L_iV_{n-i},\qquad
 n_n=\frac1n\sum_{\substack{2\le i<n\\ i\ {\rm even}}}2i\,u_iN_{n-i}.
\]
Here $V_i$ includes the $i$th term of $\exp(SU+iM\phi)$ after removing
the midpoint phase and one factor $\sqrt{-1}$ at odd indices.
$N_i$ is the coefficient of $\exp(2U)$ before taking the cyclic mean.
The recursion is the coefficient identity for the derivative of an
exponential. Write $G=\sum a_{hl}=sD(\alpha_P)$. At the permitted
stable indices $n<d$ the equations are
\[
 u_n=-\frac{\sum a_{hl}s_n v_n-4G n_n}
                {\sum a_{hl}s_n^2-8G},\qquad
 f_n=-\frac{\sum a_{hl}m_n v_n}{\sum a_{hl}m_n^2},
\]
using the first formula at even indices, the second at odd ones.
They follow by varying the normalized energy against the opposite
Fourier character in $U$ and $\phi$. The two normalization contributions
$4G,8G$ in the amplitude equation arise by varying
$(\mathbb E e^{2U})^{-2}$ and then $e^{2U}$, respectively.
The denominators are nonzero by the complementary Hessian estimate.
Set $V_n=v_n+L_n$ and $N_n=n_n+2u_n$ at even $n$,
$N_n=n_n$ at odd $n$. At $n=d$ the required coefficient is
\begin{equation}
 R_P=\sum_{h,l}a_{hl}(-1)^{(d/P)(h+l)}v_d-2G n_d .          \label{B:on:angular}
\end{equation}
This uses the zero mean of the log-amplitude, so $u_d=0$.

For reproducibility, fold each Gaussian weight into
$\{\pm h\bmod 2P\}$ and sum over $0\le h\le l\le P$, adding the swapped
weight when $h<l$. After pairing with the variation, each summand is
even separately in $h,l$. The total unused tail from $|h|\ge16$ is
at most $2v^{256}/(1-v)$, $v=e^{-\pi/2}$. Adding this as an upper
error in each folded class also covers $P>16$. Bound cosines by
reflecting their arguments to $[0,\pi/2]$ and summing to degree
100 with the first omitted term as error. The source verifier rounds
each arithmetic operation outward on a $2^{-250}$ grid. The resulting
intervals exclude zero with relative width below $10^{-8}$ at all
twenty-one periods. Positive intervals occur precisely at
$10,14,18,22$. For example,
\[
 -3.234319\,10^{-5}<R_6<-3.234318\,10^{-5},\qquad
 6.86435\,10^{-9}<R_{10}<6.86437\,10^{-9}.
\]
At $P=4$ the independent identity is $R_4=8B_1$. The derivative test
therefore gives the asserted angles exactly for small $\delta>0$.
On one selected ray the implicit function theorem in $r^2$, using
$\beta_*>0$, gives a unique positive critical radius close to zero.
The angular and radial minimizations together exhaust the localized
global minimizers.
\end{proof}

\begin{AbrProp}[Exact reduction of the four-cycle branch]\label{B:on:four}
For $P=4$ and all sufficiently small $\delta=\alpha-\alpha_4>0$,
a representative of the minimum has both rows equal to
\[
 \big(\sqrt{1+u}\,e^{i r},\,\sqrt{1-u},\,
             \sqrt{1+u}\,e^{-i r},\,\sqrt{1-u}\big).
\]
Put $x=\sin^2 r$,
$A=\sum a_{hl}(\alpha)(2C_{hl}^2-1)$,
$B=4(1+\alpha)(\sum_{h\equiv2\bmod4}w_h)^2$,
$C_1=B-\ell_4\delta$ and $K=A-(B+C_1)x+Bx^2$. Then
$u=Bx(1-x)/K$. The optimal $x$ is the unique small positive stationary
point of the following rational energy:
\[
 s(Q_\alpha-D)=-\ell_4\delta x+Bx^2-
                           B^2x^2(1-x)^2/K .
\]
\end{AbrProp}
\begin{proof}
Select $\theta=0$. The reflection $n\mapsto-n$ and the composition of
translation by two with conjugation fix the first phase. By uniqueness
they fix the whole graph. This gives exactly the stated row. In
\eqref{B:diag:row}, the terms with $h,l\equiv2\bmod4$ supply
$-B(1+u)^2x(1-x)$, from $\cos(4r)-1$. Every other nonzero phase
difference is $\pm2r$, and its four amplitudes have product $1-u^2$.
The zero-phase part contributes $A u^2$ above the reference, exactly
since the product has either two even and two odd factors or four of
one parity. The coefficient of $(1-u^2)x$ is $C_1$ by the quadratic
expansion at $u=0$. Completing the square in $u$ gives the formula.
$K(0)=A>0$ near threshold and the quartic coefficient on this ray at
threshold is $\beta_*=B(1-B/A)>0$, proving the stationary assertion.
\end{proof}

\section{Onset on separated diagonal cosets and on prisms}\label{B:sec:crossedonset}

Let $S_j$ be finitely many disjoint, full affine cyclic cosets on
either square diagonal. Assume that the nonzero internal difference
sets of different cosets are disjoint and that each ordered difference
between different cosets occurs only once among ordered pairs in the
whole union. The labels and the Fourier group are those of
Section~\ref{B:sec:parallelrows}.

\begin{AbrThm}\label{B:on:groups}
Suppose the orders are $P_j\ge4$, and write
$\alpha_*=\min_j\alpha_{P_j}$. At mass two the square is a global
minimizer on this union precisely for $0\le\alpha\le\alpha_*$.
For sufficiently small $\alpha-\alpha_*>0$, its ground value equals
$\min_j D_{P_j}^{\rm row}(\alpha)$ and every minimizer is supported in
one coset. Its energy gain coefficient is the largest $C_{P_j}$ among
cosets attaining $\alpha_*$. If instead every coset has order three,
the formula of Theorem~\ref{B:on:three} gives the exact union minimum
throughout $0\le\alpha\le1$. At positive coupling every minimizer in
this last case occupies only one coset.
\end{AbrThm}

\begin{proof}
The first inequality of \eqref{B:ex:groupsineq} follows from independent
reciprocal difference classes and the positive cross estimate, both valid
for $0\le\alpha\le1$. On an individual coset the fixed-population estimate
$Q_j\ge B(t_{1j},t_{2j})$ extends through $\alpha_{P_j}$ by retaining the
zero frequency of both intensity multipliers in the threshold proof.
They give $sB$, the remaining multipliers are nonnegative, and affine
interpolation with $\alpha=0$ finishes. Crossing a particular threshold
produces a strict competitor in that coset alone.

At $\alpha_*$ the only minimizing states are balanced squares at one
label, by the strict cross terms and Theorem~\ref{B:occ:phase}. At such
a square the amplitudes in other cosets have a positive quadratic cost.
Indeed the cross term $Z/4$ in \eqref{B:ex:groupsineq} contains one
positive multiple of the squared norm of each outside band vector,
since both bands are populated at the same reference label. The
fixed-population estimate bounds all internal surpluses below by zero.
Use the mass-sphere chart $(\sqrt{1-\|V\|^2/2}\,U,V)$ with
$\|U\|^2=2$, where $V$ lies outside the occupied coset. For each $U$
in that coset the derivative in $V$ at zero vanishes identically:
a quartic term with one outside label would require a member of
$S_j-S_j+S_j=S_j$ outside $S_j$. The Hessian in $V$ stays positive
in a neighborhood of the square and threshold. Taylor's theorem
therefore gives strict gain by setting $V=0$ whenever $V\ne0$
in that chart. Compactness of this fixed union localizes every minimizer
there for sufficiently small positive detuning. The expansion in
Theorem~\ref{B:on:fixed} gives the coefficient. For order three above
threshold sum \eqref{B:on:threepop} over groups and use $j<0$ and
$\sum_j t_{ij}^2\le t_i^2$ in the same cross bound. Strict cross costs
give concentration on one group; below and at threshold the previous
fixed-population argument applies.
\end{proof}

For example, for every odd $P\ge5$ take $H_P^\pm=\{(j/P,\pm j/P)\}$
modulo $\AbrZ^2$ and the union of $H_P^+$ and $(1/(3P),0)+H_P^-$.
The two subgroups intersect trivially since two is invertible modulo
$P$. Each mixed difference has a unique representation within its
orientation, and neither the offset nor twice the offset belongs to
the $P$-grid. The two orientations and the internal differences
are therefore separated. The onset selects one of these intersecting
directions in reciprocal space even though the fields can occupy
either entire coset in each band. When mixed differences repeat, the
orthogonality in this argument is lost. The unrestricted two-dimensional
two-component equality at half coupling remains open in this analysis.

For a free axial prism with a fixed allowed slice space, let $m(z)$ be
its mass at height $z$ and $D_{\cal S}$ its planar minimum at mass two.
Quartic homogeneity bounds the slice energy below by
$D_{\cal S}m(z)^2/4$. With mean mass two, integration and Jensen give a
volume-average lower bound $D_{\cal S}$. A constant extension attains
it. Positivity of $D_{\cal S}$ and of the longitudinal kinetic term
forces constant mass and an axially constant minimizing field in axial
gauge. This transfers the ground energies and the minimizing profiles
of Sections~\ref{B:sec:threecycleonset}--\ref{B:sec:crossedonset} to all
heights with the stated slice restriction. The prescribed planar
mismatch in Corollary~\ref{B:on:mismatch} is imposed on a single slice.

\section{The simultaneous long-period and critical-coupling limit}
\label{B:sec:windinglimit}

The neighborhood in Theorem~\ref{B:on:fixed} depends on $P$. We next
let the coupling vary with $P$ and identify the limiting minimum,
including the cost of changes along the rows. Put
\[
 B=B_{\alpha_{\rm U}}\text{ from \eqref{B:occ:coeff}},\qquad
 L=H_{44}/24,\qquad K=4\pi^2B/\gamma,\qquad C=\gamma^2/(sL).
\]
All four constants are positive. Let $\mathbb T=\AbrR/\AbrZ$, with integral
of one equal to one. For a real $g\in H^1(\mathbb T)$ define
\[
 {\cal F}_\eta(g)=
    \int_{\mathbb T}\big(2 B |g'|^2-2\gamma\eta\,g^2+L g^4\big).
\]
The field $g$ measures the rotation of the adjacent-row phase increment
over a scaled unit interval. The possible integrals of $g$ record the
winding of that increment. At fixed mean this is a one-dimensional
Cahn--Hilliard free energy. Novick-Cohen and Peletier studied its
steady states as functions of length and prescribed mass \cite{B:ncp}.
Here the mean runs over integers times $2\pi$, and the coefficients
come from the two-band LLL rectangle sums.

\begin{AbrThm}[Critical window with arbitrary two-band rows]\label{B:on:window}
For every real $\eta$, set $\alpha=\alpha_{\rm U}+\eta/P^2$. Then
\begin{equation}
 \lim_{P\to\infty}P^4[D(\alpha)-D_P^{\rm row}(\alpha)]
 =-\frac1s\min_{\substack{g\in H^1(\mathbb T;\AbrR)\\
                    \int g\in2\pi\AbrZ}}{\cal F}_\eta(g)
 =:{\cal G}(\eta).                                          \label{B:on:windowlimit}
\end{equation}
Convergence holds through all integer periods and is locally uniform in
$\eta$. Every sequence of minimizers has a subsequence whose first
links in both bands converge to the same unit circle map $Y$ on
$\mathbb T$, uniformly after trigonometric interpolation.
The real function $g=-i\bar Y Y'$ minimizes the right side.
Every smooth admissible $g$ has a common unit-row recovery sequence.
\end{AbrThm}

\begin{proof}
For $q_m=2\pi m/P$, write $t_m=2(1-\cos q_m)$ and
$y_{i,h,n}=\bar c_{i,n}c_{i,n+h}$. Set $y_i=y_{i,1}$,
$x_i=|c_i|^2$, $z=\bar c_1c_2$, $A=\sum_i\mathbb E(x_i-1)^2$.
Use $\alpha=\alpha_{\rm U}+\eta/P^2$ in $c_h,J_0$ of
Section~\ref{B:sec:exchangediagonal}. Retain the full remainder at the
tangent point zero in its supporting quadratic form:
\[
 R_h(t)=g_h(t)-P_h-g'_h(0)t,\qquad
 U(t)=J_0(t)-J'_0(0)t,\qquad J'_0(0)=-\gamma\eta/P^2 .
\]
Both remainders are nonnegative on $[0,4]$. For all sufficiently large
$P$, the rectangle exchange gives, with $c>0$ independent of $P$,
\begin{align}
 s(Q_\alpha-D)\ \ge{}&cA+\tfrac{\alpha}{10}\|\partial z\|_P^2+
 \sum_{i,m}\big[-\gamma\eta\,t_m/P^2+U(t_m)\big]|\widehat y_i(m)|^2
 \nonumber\\
 &+\sum_{i,h\ne0,m}w_h c_h R_h(t_m)|\widehat y_{i,h}(m)|^2 .
 \label{B:on:keep}
\end{align}
Indeed apply the two symbol comparisons before \eqref{B:ex:amplitude},
exchange the term $g'_h(0)N_{h,1}$ by \eqref{B:ex:swap}, and leave
$R_h$ untouched. The intensity multipliers are \eqref{B:ex:amplitude}
with tangent point zero, $e_h=J_0(0)=0$. At $\alpha_{\rm U}$ their
strict margin is $1/128$ and they vary uniformly continuously in
$\alpha$. Their constant common value gives $sD$ at mass two.
For common unit rows all discarded intensity and relative contributions
vanish and the two symbol comparisons are equalities.

Consider a mass-two sequence with $P^4(Q_\alpha-D)$ bounded above.
The comparison \eqref{B:ex:grand} at the minimizing shear parameter
$r_{\rm sh}$ gives
\[
 A+\|\partial z\|_P^2+
 \sum_{i,m}(t_m-r_{\rm sh})^2|\widehat y_i(m)|^2=O(P^{-4}).
\]
Indeed $r_{\rm sh}=O(P^{-2})$ and $E_\alpha(r_{\rm sh})=D+O(P^{-4})$
by Corollary~\ref{B:ex:rate} and the subcritical formula.
The same proof of \eqref{B:ex:grand} uses the actual coefficient spectrum
for either parity of $P$. Thus the intensities converge uniformly to
one since the supremum norm is at most $\sqrt P$ times the mean $L^2$
norm. The first links have bounded mean squared norm. For frequency
representatives $|m|\le P/2$, one has $P^2t_m\ge16m^2$.
The trigonometric interpolants of the first links are bounded in
$H^2(\mathbb T)$ and hence, along a subsequence, converge strongly in
$H^1$ and uniformly. Their limits have modulus one at every point.
The identity $\bar y_1 y_2=\bar z\,Tz$, with $|z|\to1$ and
$\|\partial z\|_\infty\to0$, shows that both limits equal the same $Y$.
For each fixed $h$ the grid values of $y_{i,h}$ then converge uniformly
to $Y^h$: for positive $h$ multiply $h$ successive first links and
divide by the $h-1$ intermediate intensities. Negative $h$ follow by
conjugation and a shift. In particular each fixed Fourier coefficient
converges.

In $P^4$ times \eqref{B:on:keep} the term with coefficient $-\gamma\eta$
converges by strong $H^1$ convergence and $P^2 t_m\le(2\pi m)^2$.
For the two nonnegative terms first retain finitely many indices and
then let these sets increase. At each fixed mode
$P^4U(t_m)\to J_0''(0)(2\pi m)^4/2$ and
$P^4R_h(t_m)\to g_h''(0)(2\pi m)^4/2$, with limiting parameters
evaluated at $\alpha_{\rm U}$. Thus the lower limit is at least
\[
 -2\gamma\eta\int|Y'|^2+J_0''(0)\int|Y''|^2+
               \sum_{h\ne0}w_hc_h g_h''(0)\int|(Y^h)''|^2 .
\]
The $H^2$ circle map has an $H^2$ phase lift on $[0,1]$.
Its derivative $g=-i\bar Y Y'$ belongs to $H^1(\mathbb T)$ with
$\int g=2\pi j$, $j\in\AbrZ$. The last squared derivative equals
$h^2|g'|^2+h^4g^4$ pointwise. The two coefficients reduce to
\[
 J_0''(0)+\sum_{h\ne0}w_hc_hg_h''(0)h^2=2B,\qquad
 J_0''(0)+\sum_{h\ne0}w_hc_hg_h''(0)h^4=L .
\]
To verify these identities use $d_h'(0)=h^2$,
$d_h''(0)=-h^2(h^2-1)/6$ and
$g_h(t)=\sum_l w_l(-1)^{hl}(1-d_l(t)/2)$.
In the second sum the residual term is
$-\sum a_{hl}h^2l^2/24=0$ at $\alpha_{\rm U}$.
This proves the lower bound for all complex amplitudes in both bands.

For the upper bound let $g$ be smooth of mean $2\pi j$ and choose
$F''=g$ on the line, adding an affine function so that
$F(x+1)-F(x)=2\pi j x$. The rows $c_{i,n}=\exp(i P F(n/P))$
are periodic. In their common rectangle phase, at the midpoint
$x=(n+(h+l)/2)/P$, the double integral of $F''$ gives
\[
 (T^h-I)(T^l-I)(PF)=\frac{hl}{P}
 \left[g(x)+\frac{h^2+l^2}{24P^2}g''(x)
                  +O_g((|h|+|l|)^4/P^4)\right].
\]
Inserting this into the cosine, averaging, and integrating
$g g''$ by parts yields
$P^4s(Q_\alpha-D)={\cal F}_\eta(g)+o(1)$.
The quadratic term uses
$\sum a_{hl}(\alpha)h^2l^2=4\gamma(\alpha-\alpha_{\rm U})$;
the derivative term has limiting coefficient
$\sum a_{hl}h^2l^2(h^2+l^2)/24=2B$, and the fourth power gives $L$.
Shifted mesh averages of smooth periodic functions have error
$O_{g,M}(P^{-M})$ for each $M$, by Fourier summation.
All Taylor errors are bounded by summable Gaussian moments.
Smooth approximation preserves the prescribed mean. The limiting
minimum exists by $H^1$ coercivity, compactness and the closed
winding condition. Recovery and the lower bound prove the limit and
the assertion about minimizers. Each scaled gain is convex in $\eta$,
as a supremum of affine functions. Its finite convex pointwise limit
gives local uniform convergence.
\end{proof}

\section{The first change of winding}\label{B:sec:windingchange}

Define $E=4\pi^2 L/\gamma$ and $\eta_j=Ej^2$.
The constant profile $g=2\pi j$ has energy gain
$C(2\eta\eta_j-\eta_j^2)$ in \eqref{B:on:windowlimit}.
For instance $1.66200440469<E<1.66200440472$ and
$.75730500663<K<.75730500666$.

\begin{AbrThm}[First change and intervals of constant shear]\label{B:on:winding}
For $\eta\le K$ the only minimizing profile is $g=0$.
There is a unique first change of winding at $\eta_c$, where
\begin{equation}
                 .83212810<\eta_c<.83212819 .                 \label{B:on:firstwind}
\end{equation}
For $K<\eta<\eta_c$ every minimizing profile is nonconstant with zero
winding. At $\eta_c$ such profiles coexist with $g=\pm2\pi$. From
$\eta_c<\eta\le E+K$ precisely the two constant profiles
$g=\pm2\pi$ minimize. The one-sided derivatives of $\mathcal G$ differ
at $\eta_c$. More generally, for every integer $n\ge1$ the only
minimizers on
\[
 I_n=[\eta_n+K-\sqrt{2K(\eta_n-\eta_{n-1})},\,\eta_n+K]
\]
are $g=\pm2\pi n$, and $\mathcal G=C(2\eta\eta_n-\eta_n^2)$ there.
For every $\eta>0$ one has $\mathcal G\le C\eta^2$, with equality exactly
at $\eta=\eta_n$, $n\ge1$.
\end{AbrThm}

\begin{proof}
Normalize $g=\sqrt{\gamma/L}\,v$, so that the energy divided by
$sC=\gamma^2/L$ is
\[
 {\cal E}_\eta(v)=\frac{2B}{\gamma}\int|v'|^2-2\eta\int v^2+\int v^4,
 \qquad (\mathbb E v)^2=\eta_j\quad\text{in winding sector }\pm j .
\]
Let $G_j(\eta)=-\min{\cal E}_\eta$ in that sector. Poincar\'e's
inequality and $\int v^4\ge(\int v^2)^2$, applied with
$t=\int(v-\mathbb E v)^2$, imply
\[
 2\eta\eta_j-\eta_j^2\le G_j(\eta)\le
 2\eta\eta_j-\eta_j^2+(\eta-\eta_j-K)_+^2.                 \tag{*}
\]
Indeed the additional gain is bounded by
$\max_{t\ge0}[2(\eta-\eta_j-K)t-t^2]$. If $\eta\le\eta_j+K$
equality requires $t=0$. When $\eta>K$, testing the zero sector
with $v=a\cos(2\pi x)$ gives
$G_0(\eta)\ge\frac23(\eta-K)^2>0$.

Because $E>2K$, for $0\le\eta\le E+K$ all nonzero sectors have
constant minimizers, and the best among these is $j=1$.
For $\eta\le K$, (*) gives the unique zero profile, including negative
$\eta$. In $K<\eta\le E+K$ it remains to compare the convex
function $G_0$ with the line $H_1=2\eta E-E^2$.
It is positive relative to that line at $\eta=E/2$ and strictly below
it at $E+K$ by (*). A convex function with these signs has exactly one
zero between them and stays negative through the right endpoint.
For $K<\eta<E/2$ the line is negative and $G_0$ positive.
At the crossing the right derivative of $G_0-H_1$ is strictly negative,
by the secant slope to $E+K$. This proves coexistence and the change of slope.

For the quantitative crossing, put $t=\eta-K$, $d_3=9K-\eta$,
and consider $.83212<\eta<.83214$. By translation write the first
harmonic as $a\cos(2\pi x)$, $a\ge0$, and let $b$ be the orthogonal
remainder, of zero mean. The minimizing zero-sector energy is negative.
The Poincar\'e--Jensen bound implies $\int v^2\le2t$, hence $X=a^2\le4t$.
The tangent inequality for the quartic gives
$(a\cos+b)^4\ge(a\cos)^4+4(a\cos)^3 b$.
Only the third harmonic pairs with the linear term. Every complementary
quadratic mode is positive since $\eta<4K$. Minimizing the third mode
in this lower bound gives
\[
 G_0(\eta)\le \max_{0\le X\le4t}
           \left[tX-\tfrac38X^2+X^3/(16d_3)\right].
\]
The maximum is attained at
$X=2t/(3/4+\sqrt{9/16-3t/(4d_3)})$ by strict concavity on this
interval. For a lower bound take
$v=\sqrt X[\cos(2\pi x)-h\cos(6\pi x)]$,
$h=X/(4d_3+6X)$. Direct integration yields
\[
 G_0(\eta)\ge tX-d_3Xh^2-
 X^2\big(3/8-h/2+3h^2/2+3h^4/8\big).
\]
Rational outward evaluation gives the lower bound strictly above $H_1$
at $.83212810$ and the upper bound strictly below it at $.83212819$.
All constants, the interior maximum and both strict signs are checked
in the source archive. The interval in \eqref{B:on:firstwind} is for
the limiting problem.

For higher sectors write $H_j=2\eta\eta_j-\eta_j^2$. On $I_n$ one
has $\eta\ge\eta_{n-1}+K$, since $\eta_n-\eta_{n-1}>2K$.
For $j<n$ the upper bound in (*) is
$(\eta-K)^2+2K\eta_j$, largest at $j=n-1$. The defining inequality
for $I_n$ is exactly $H_n\ge(\eta-K)^2+2K\eta_{n-1}$.
At the lower endpoint equality for a lower sector would require positive
variance and $\int v^4=(\int v^2)^2$, impossible for a continuous
nonconstant real function. All $j\ge n$ have constant minima, and
$\eta_n+K<(\eta_n+\eta_{n+1})/2$, so among them $H_n$ is strictly
largest. Finally completing the pointwise square gives
$\mathcal E_\eta(v)\ge-\eta^2$, with equality precisely at a constant
of squared value $\eta$, establishing the last assertion.
\end{proof}

\begin{AbrCor}[First winding transition at large finite periods]\label{B:on:finitewind}
For all sufficiently large $P$, the first change of winding of a
minimizing diagonal row, as coupling increases from the square phase,
occurs at
\[
 \alpha_{\rm wind}(P)=\alpha_{\rm U}+\eta_c(P)/P^2,\qquad
 \eta_c(P)\longrightarrow\eta_c .
\]
In a fixed scaled neighborhood of $\eta_c$ this transition is unique.
At the finite-period crossing there are minimizing rows of winding
zero and of windings $\pm1$. The one-sided derivatives of the minimizing
energy with respect to the coupling differ. In particular
$.83212810<P^2(\alpha_{\rm wind}(P)-\alpha_{\rm U})<.83212819$
eventually. No explicit onset period for this last inequality is used.
\end{AbrCor}
\begin{proof}
On a bounded interval of scaled couplings the compactness proof of
Theorem~\ref{B:on:window} is uniform. For every sufficiently large $P$
and every globally minimizing row the site intensities lie in
$(1/2,3/2)$, and the normalized first links of either band have successive
chord distances less than one. Their piecewise short-arc interpolants
then have a well-defined winding. Along the compactness subsequence they
have the degree of the common limit $Y$, by uniform convergence.
For fixed $j$ define the sector gain as $P^4(D-\inf Q)/(C)$, using
the compact set with the two weak intensity bounds, successive chord
distances at most one, and degree $j$ in both bands. This set is
independent of $\eta$, is closed because the linking arcs avoid
antipodes, and contains the smooth recovery profiles for all sufficiently
large $P$. The same lower and recovery arguments show pointwise and
locally uniform convergence of these convex sector gains to $G_{|j|}$.
For restricted minimizers the recovery bound first supplies the uniform
upper bound on $P^4(Q-D)$ required for compactness. Reflection of the
phase by complex conjugation pairs $j$ and $-j$.

Near $\eta_c$ only $0,\pm1$ can minimize for large $P$: otherwise
take a convergent subsequence of scaled couplings and the compact
first links of the competing minimizers, contradicting the limiting
winding classification. The limiting $G_1$ is affine there, of slope
$2E$, and the right derivative of $G_0$ at $\eta_c$ is strictly less
than $2E$. Choose a small closed neighborhood on which the subgradients
of $G_0$ are uniformly below $2E$, with the same property on a slightly
larger neighborhood. By the bounding secants for convex functions and
local uniform convergence, every subgradient of the finite sector-zero
gain in the smaller interval is strictly below every subgradient of the
sector-one gain there, for large $P$. For the affine limit the latter
subgradients converge uniformly to $2E$. The two sector gains have
opposite order at the two endpoints. Hence they cross exactly once,
with distinct one-sided slopes of their maximum and with both sectors
attaining the common value. Compactness forces the crossing to converge
to $\eta_c$. On any compact scaled interval below this neighborhood and
above zero every limiting minimizer has winding zero. Together with
the exact square comparison through $\alpha_P$ this proves that the
crossing is the first one from the square phase.
\end{proof}

\begin{figure}[tb]
 \centering\includegraphics[width=.94\linewidth]{figures/winding_change.pdf}
 \caption{Near the first winding change the zero-winding upper and
 lower bounds coincide to plotting precision. The winding-one gain
 is exactly affine in the scaled coupling. The right panel shows the
 two-harmonic zero-winding trial used for the lower gain bound, and one
 of the two exact constant profiles.}\label{B:fig:windingchange}
\end{figure}

For $K<\eta<E/2$ every homogeneous shear has nonpositive limiting gain,
yet a zero-winding modulation has strictly positive gain. In physical
units the gain is of order $P^{-4}$. At $\eta_c$ the change is from a
sign-changing local shear to a profile with one full turn of the adjacent
phase increment across the period. The axial slicing argument of
Section~\ref{B:sec:crossedonset} transfers the limiting minimum to free
prisms of arbitrary height, with this diagonal slice space.
The intervals $I_n$ give initial comparisons between sectors.
Section~\ref{B:sec:allwinding} determines the transitions in between.

\section{The zero-winding profile}\label{B:sec:ellipticwinding}

Write $t=2\pi x$ on the limiting circle and let $\langle\cdot\rangle$
denote the mean over $0\le t\le2\pi$. In the normalization of
Theorem~\ref{B:on:winding}, $v=\sqrt{L/\gamma}\,g$ has mean
$j\sqrt E$, $j\in\AbrZ$, and its energy, in units $sC$, is
\[
 \left\langle 2K(v')^2+(v^2-\eta)^2\right\rangle-\eta^2 .
\]
A prime in this section denotes differentiation in $t$. We use the
first integral of the one-dimensional phase-transition equation, as in
the fixed-mass setting of Carr, Gurtin and Slemrod \cite{B:cgs} and
Novick-Cohen and Peletier \cite{B:ncp}. The comparison over all the
quantized means is made in Section~\ref{B:sec:allwinding}.

\begin{AbrLem}[Turning points at a fixed mean]\label{B:st:orbit}
Consider $\langle \rho(u')^2+(u^2-a)^2\rangle$ with $\rho>0$, fixed
real mean, and angular period $2\pi$. A nonconstant minimizer has
exactly one oscillation. Write its two extremal values as $c-d,c+d$,
$d>0$. Set $u=c+d\sin t_0$ in a monotone half-oscillation and let
$[\cdot]$ denote the uniform average over $-\pi/2\le t_0\le\pi/2$.
With $s_0=\sin t_0$ and
\[
 Q(s_0)=2a-6c^2-d^2-4cds_0-d^2s_0^2
\]
one has $\sqrt{\rho}[Q^{-1/2}]=1$ and
$\langle u\rangle=c+\sqrt{\rho}\,d[s_0 Q^{-1/2}]$.
In particular its mean has the sign of $c$ and vanishes exactly at $c=0$.
If $c\ge0$ then $(c+d)^2+2c^2<a$ and
\begin{equation}
 \langle u\rangle\le c+d-
      \frac{\sqrt{\rho}\,d}{\sqrt{2a-6c^2-3d^2/2+2cd}} .
 \label{B:st:mean}
\end{equation}
\end{AbrLem}
\begin{proof}
The constraint is linear. The initial-value theorem for the smooth
Euler--Lagrange ODE and its first integral
$\rho(u')^2=(u^2-a)^2-\lambda u-C_0$ give simple turning points
at both ends of a nonconstant periodic orbit. All oscillations of
this orbit are identical. Stretching one oscillation to the full
period preserves the mean and potential, and divides the gradient
cost by the square of their number. A minimizer thus has one
oscillation. Factoring the monic quartic at $c\pm d$ gives
$d^2(1-s_0^2)Q(s_0)$. The travel time between the turning points
is $\pi$, giving both identities by integration. The integrand at
$s_0>0$ has larger weight than its reflection if $c>0$, proving the
sign assertion. At the upper endpoint $Q(1)>0$, yielding the stated
strict range bound. Finally $[1-s_0]=1$. Jensen for $x^{-1/2}$
with weight $1-s_0$ gives
$[(1-s_0)Q^{-1/2}]\ge [(1-s_0)Q]^{-1/2}$, whose denominator is
the one in \eqref{B:st:mean}.
\end{proof}

\begin{AbrThm}[Exact zero-winding minimum]\label{B:st:elliptic}
For every $\eta>K$, the minimizing zero-winding $v$ is unique up to
translation. If $0<m<1$ is the unique solution of
$\eta=K(1+m)p(m)^2$, it is
\[
 v(t)=\sqrt{2Km}\,p(m)\,
       \operatorname{sn}(p(m)(t-t_0)\mid m),\qquad
 p(m)=\frac2\pi\int_0^{\pi/2}(1-m\sin^2 t)^{-1/2}\Abrdif t .
\]
Here $m$ is the elliptic parameter (the square of the modulus).
Put $p_r(m)=\tfrac2\pi\int_0^{\pi/2}
 \sin^{2r}t\,(1-m\sin^2 t)^{-1/2}\Abrdif t$. Then
\[
 G_0(\eta)=4K^2m^2p(m)^3p_2(m).
\]
In particular the first transition in Theorem~\ref{B:on:winding}
satisfies the sharper strict bounds
\[
 .83212810515249306253420927383559
 <\eta_c<
 .83212810515249306253420927383560 .
\]
\end{AbrThm}
\begin{proof}
A nonzero first harmonic of sufficiently small amplitude improves
on zero when $\eta>K$. Apply Lemma~\ref{B:st:orbit} with $c=0$,
$a=\eta$, $\rho=2K$. The half-period condition, with
$m=d^2/(2\eta-d^2)$, gives $d^2=2Km p(m)^2$ and the equation
for $\eta$. Its right side increases from $K$ to infinity.
Inverting the separated integral gives the displayed Jacobi function
\cite{B:dlmf22}. Its sign reversal is a translation by half a period.
The mean-zero wave satisfies $K v''=v^3-\eta v$. Multiplying by $v$
and integrating shows $G_0=\langle v^4\rangle$, giving the formula
by the same time integral.

At the crossing with unit winding, $G_0=2E\eta-E^2$.
All numerical bounds above use the positive series
\[
 p_r(m)=\sum_{k\ge0}b_k b_{k+r}m^k,\qquad
 b_k=4^{-k}\binom{2k}{k}.
\]
It follows by the binomial expansion and the even sine integrals.
After fifty terms the tail is bounded by $m^{50}/(1-m)$. At
$m_0=.0634908695242913527170359228739844121069$ and $m_0+10^{-40}$
the difference of the two gains is respectively positive and
negative by outward rational evaluation. The previous uniqueness
and strict monotonicity of $\eta(m)$ give the enclosure.
\end{proof}

\section{Every change of the minimizing winding}\label{B:sec:allwinding}

\begin{AbrThm}\label{B:st:all}
Above $\eta_c$ every minimizer of the limiting diagonal problem has
constant shear. For $n\ge1$ the transition between absolute winding
$n$ and $n+1$ occurs exactly at
\[
 \eta_{n+1/2}=E(n^2+n+1/2).
\]
At such a point the four profiles $g=2\pi j$, $j=\pm n,\pm(n+1)$,
are the entire equality family. In each open interval select the
positive $n$ nearest in squared value $E n^2$ to $\eta$ among the
positive integers, and $g=\pm2\pi n$ are the two minimizers. In
particular
\begin{equation}
 {\cal G}(\eta)=C\max_{n\ge1}(2\eta E n^2-E^2n^4)
 \qquad(\eta\ge\eta_c).                                  \label{B:st:diagram}
\end{equation}
At $\eta_c$ the additional elliptic profile of
Theorem~\ref{B:st:elliptic} coexists. For $K<\eta<\eta_c$ that profile
gives the complete set of minimizers up to translation. The second
change is at $5E/2=4.1550110117593723013\ldots$.
\end{AbrThm}
\begin{proof}
Set $u=v/\sqrt E$, so $j=\langle u\rangle\in\AbrZ$, and put
$\rho=2K/E$, where $9/10<\rho<1$. At the proposed transition
write $a=n^2+n+1/2$, $b=n+1/2$, and $W(u)=(u^2-a)^2$.
It suffices to prove
\begin{equation}
 \langle \rho(u')^2+W(u)\rangle\ge b^2                       \label{B:st:mid}
\end{equation}
with equality only at the four claimed constants. Indeed the energy of
each fixed profile before adding the common $\eta^2$ is affine in $\eta$.
Equalities at two consecutive transition values certify the intervening
line and force any interior equality to attain both endpoint bounds.
To the left of the first such value start at $E$ in the unit-winding
interval of Theorem~\ref{B:on:winding}.

If $|j|\ge n+1$, the identity
\[
 W(u)-W(j)-W'(j)(u-j)=(u-j)^2[(u+j)^2+2j^2-2a]
\]
gives $\langle W(u)\rangle\ge W(j)\ge b^2$, strictly for a
nonconstant profile. It remains to treat $|j|\le n$. Reflect $u$
in sign if necessary so that $M=\max|u|=\max u$. If $M<n$, then
$W>b^2$ everywhere. For $M\ge n$ a second tangent identity is
\begin{equation}
 \langle W(u)\rangle-b^2=
 2n(2n+1)(n-j)+
 \left\langle (u-n)^2[(u+n)^2-(2n+1)]\right\rangle .        \label{B:st:tangent}
\end{equation}
We also use a range bound. If $W\ge q_0$ throughout the range and
$[A,D]$ is contained in the range, then
\begin{equation}
 \langle \rho(u')^2+W(u)\rangle
 \ge q_0+\frac{2\sqrt\rho}{\pi}\int_A^D\sqrt{W(x)-q_0}\Abrdif x .
 \label{B:st:action}
\end{equation}
The arithmetic--geometric mean inequality applies pointwise and a
periodic continuous $H^1$ profile traverses this interval twice.
The prefactor exceeds $3/5$.

For $n\ge3$ a nonnegative profile is covered by \eqref{B:st:tangent},
since $n^2>2n+1$. If it takes both signs, \eqref{B:st:action} on
$[0,n]$ with $q_0=0$ gives more than
$\tfrac35(an-n^3/3)>b^2$. The last inequality follows by writing
$n=3+k$ and expanding in $k\ge0$.

For $n=2$, if $\min u\ge1/32$, use
$\langle(u')^2\rangle\ge\langle(u-2)^2\rangle-(2-j)^2$ in
\eqref{B:st:tangent}. The coefficient of $\langle(u-2)^2\rangle$
is at least $(2+1/32)^2-5+\rho>0$, and the remaining term is
$(2-j)[20-\rho(2-j)]\ge0$. Suppose henceforth $\min u<1/32$.
If $M\ge11/5$, use $q_0=0$ on $[1/32,11/5]$. The lower action
$\tfrac35\int_{1/32}^{11/5}(13/2-x^2)\Abrdif x$ exceeds $25/4$.
If $2\le M\le11/5$, set $q_0=W(M)$, the minimum of $W$ on
$[-M,M]$. Then $q_0\ge W(11/5)$ and $q_0\le25/4$.
On $[1/32,1]$ and $[1,3/2]$ the integrand in \eqref{B:st:action}
exceeds $24/5$ and $17/5$, respectively. Consequently the energy
exceeds $W(11/5)+\tfrac35[(1-1/32)24/5+17/10]>25/4$.

For $n=1$ it is enough to test minimizers at each fixed mean, whose
existence follows by coercivity. At $j=0$ a nonconstant minimizer has
symmetric range by Lemma~\ref{B:st:orbit}. If its maximum is at least
one, the action on $[-1,1]$ exceeds $\tfrac35(5-2/3)>9/4$.
If its maximum is smaller, the potential alone is strictly larger
than $9/4$. At $|j|=1$ use sign symmetry to take $j=1$. We show
that a nonconstant minimizer cannot have this mean. The turning
parameters satisfy $0<c<1$, $d<8/5$, $(c+d)^2+2c^2<5/2$.
For $c+d\ge1$ the following strict polynomial inequality holds on
the feasible region:
\[
 (5-6c^2-3d^2/2+2cd)(c+d-1)^2< (9/10)d^2 .
\]
For an explicit certificate use lower grid corners $(i/N,k/N)$,
$N=64$, $0\le i<N$, $0\le k<\lceil8N/5\rceil$. Drop a box if
$2[2i^2+(i+k)^2]>5N^2$ or $i+k+2<N$. On each of the remaining
1591 closed boxes put $A=10N^2-12i^2-3k^2+4(i+1)(k+1)$.
The integer test is
$5A_+(i+k+2-N)_+^2<9k^2N^2$. The source verifies each inequality.
Now \eqref{B:st:mean} gives $\langle u\rangle<1$. The case $c+d<1$
already has mean below one. This proves \eqref{B:st:mid} including
the equality conditions. Interpolation proves the theorem.
\end{proof}

\begin{figure}[tb]
 \centering\includegraphics[width=.95\linewidth]{figures/winding_phases.pdf}
 \caption{Absolute winding of the limiting minimizer and the energy
 penalty relative to a freely chosen constant shear. The penalty is
 $\eta^2-{\cal G}(\eta)/C$ for positive $\eta$. The short nonconstant
 interval of zero winding begins at $K$ and ends at $\eta_c$. At every
 later jump the two adjacent absolute windings coexist.}
 \label{B:fig:staircase}
\end{figure}

\section{Exact shears at large finite periods}\label{B:sec:finitewinding}

A constant limiting shear permits a stronger conclusion at finite period.
Let $t_m=2(1-\cos(2\pi m/P))$ and $E_j=E_\alpha(t_j)$ as in
\eqref{B:ex:energy}. Indices of discrete Fourier coefficients are taken
modulo $P$. A shear of winding $j$ is a pair of proportional rows of
unit modulus whose adjacent products are
\begin{equation}
 y_{i,n}=\bar c_{i,n}c_{i,n+1}=e^{i\chi+2\pi i jn/P},\qquad
 P\chi+\pi j(P-1)\in2\pi\AbrZ .                              \label{B:st:chirp}
\end{equation}
The last condition is the product constraint around the period.

\begin{AbrThm}\label{B:st:finite}
Let $I$ be a compact subset of $(\eta_c,\infty)$. There is a $P_I$
such that for every integer $P\ge P_I$ and every $\eta\in I$, all
mass-two minimizers on a single diagonal are the shears
\eqref{B:st:chirp} that minimize $E_j$ over $j$ modulo $P$.
For each fixed $n\ge1$, in a fixed sufficiently small scaled
neighborhood of $\eta_{n+1/2}$ only absolute windings $n,n+1$ occur
for large $P$. There is precisely one change there, at the root
$E_\alpha(t_n)=E_\alpha(t_{n+1})$, and both windings minimize at
that root.
\end{AbrThm}

\begin{proof}
Suppose a sequence of non-shear minimizers exists with $P\to\infty$
and $\eta\in I$. Pass to a subsequence with $\eta\to\eta_*\in I$.
The compactness proof of Theorem~\ref{B:on:window}, which allows varying
bounded $\eta$, and Theorem~\ref{B:st:all} give a common limit
$Y=e^{i\chi_0+2\pi i jx}$ of the first links, with $j$ a winning
nonzero winding at $\eta_*$. Compare with the exact shear of that
fixed $j$. Write $r=t_j$, and use $l_h,e_h,J_r$ from
Section~\ref{B:sec:exchangediagonal} with supporting point $r$. Put
$R_{h,r}(t)=g_h(t)-P_h-l_ht-e_h\ge0$. The same rectangle exchange
as in \eqref{B:on:keep} gives
\begin{align}
 s(Q_\alpha-E_j)\ \ge{}&
 cA+c\|\partial z\|_P^2+
 \sum_{i,m}[J_r(t_m)-J_r(r)]|\widehat y_i(m)|^2 \nonumber\\
 &+\sum_{i,h\ne0,m}w_hc_h R_{h,r}(t_m)|\widehat y_{i,h}(m)|^2 .
                                                               \label{B:st:retain}
\end{align}
Indeed after the exchange subtract $J_r(r)C_1$ from the first-link
multiplier and include it in the occupations. Their multipliers are
then exactly \eqref{B:ex:amplitude}, valid at this supporting point.
Their margin at $(\alpha_{\rm U},0)$ persists uniformly as
$(\alpha,r)\to(\alpha_{\rm U},0)$ by the Gaussian derivative bounds.
The zero common mode gives $sE_j$ on the reference shear. The relative
gradient has coefficient at least $\alpha/10$. This derivation does
not require $E_\alpha'(r)=0$.

Let $\delta_P^2=\sum_{i,m\ne j}|\widehat y_i(m)|^2$. Compactness
gives $\delta_P\to0$. If $\delta_P=0$, \eqref{B:st:retain} and
$Q_\alpha\le E_j$ force $A=0$ and constant $z$, yielding
\eqref{B:st:chirp}. Otherwise $J'_r(r)=sE_\alpha'(r)/2=O(P^{-2})$
and $J''_r>1/1500$. Completing the square in $t_m-r$ for $m\ne j$
in \eqref{B:st:retain} gives
\begin{equation}
 A+\|\partial z\|_P^2+
 \sum_{i,m\ne j}(t_m-r)^2|\widehat y_i(m)|^2
       =O(P^{-4}\delta_P^2).                                  \label{B:st:normalized}
\end{equation}
Write $\widehat y_i(j)=a_i e^{i\beta_i}$ with $a_i\to1$, and set
\[
 f_{i,n}=\big(e^{-i\beta_i-2\pi i jn/P}y_{i,n}-a_i\big)/\delta_P .
\]
The $f_i$ have mean zero and total squared norm one. Their trigonometric
interpolants have bounded $H^2(\mathbb T)$ norm: for demodulated
representatives $|q|\le P/2$, the fourth-power weight $q^4$ is at
most $C_j[1+P^4(t_{j+q}-r)^2]$, by the sine lower bound for distance
to $P\AbrZ$. Pass to strong $H^1$ and uniform convergence, and weak
$H^2$ convergence. The limits have the form $i\psi_i$ with $\psi_i$
real. To see this, \eqref{B:st:normalized} gives
$\|x_i-1\|_\infty=O(P^{-3/2}\delta_P)$ and
$\|y_i\|_P^2=\mathbb E(x_iTx_i)=1+O(P^{-2}\delta_P)$.
Parseval yields $a_i-1=O(\delta_P^2+P^{-2}\delta_P)$.
Expand $|a_i+\delta_P f_{i,n}|^2=x_{i,n}x_{i,n+1}$ and divide
by $\delta_P$. The limiting real part is zero. In particular
$\int\psi_i=0$ and $\sum_i\|\psi_i\|_2^2=1$.

For fixed $h>0$, multiply $h$ consecutive first links and divide by
the intervening $h-1$ occupations. After their carrier of frequency
$hj$ and a constant phase are removed, the nonconstant part, divided
by $\delta_P$, has limiting Fourier coefficient
$ih\widehat\psi_i(q)$ at every $q\ne0$. This follows by expanding
the product to first order, since all fixed translates of $f_i$
have the same uniform limit and $(x_i-1)/\delta_P\to0$ uniformly.
Conjugation and translation give the formula for $h<0$.

Subtract the linear term $J'_r(r)(t_m-r)$ from $J_r(t_m)-J_r(r)$.
Scale \eqref{B:st:retain} by $P^4/\delta_P^2$. Write
$\omega_q=2\pi q$. At criticality $r=\omega_j^2/P^2+O_j(P^{-4})$
and $P^2J'_r(r)\to-\gamma\eta_*+L\omega_j^2$ by \eqref{B:ex:energy}
and the two moment identities in Theorem~\ref{B:on:window}.
Strong $H^1$ convergence handles the signed linear term, since
$P^2|t_{j+q}-r|\le C_j(1+q^2)$. For the remaining two nonnegative
sums retain fixed $q,h$ and then exhaust the indices. The quadratic
Taylor limits, after pairing $q,-q$ for real $\psi_i$, use
\[
 \tfrac12\sum_{\pm}(\omega_{hj\pm q}^2-\omega_{hj}^2)^2
       =\omega_q^4+4h^2\omega_j^2\omega_q^2 .
\]
For the $J_r$ remainder take $h=1$ in this identity. For $R_{h,r}$
the weight also includes $h^2$ from its Fourier coefficient. Thus the
lower limit of the scaled left side of \eqref{B:st:retain} is at least
\begin{equation}
 \sum_i\big[B\|\psi_i''\|_2^2+
           (3L\omega_j^2-\gamma\eta_*)\|\psi_i'\|_2^2\big].
                                                             \label{B:st:hessian}
\end{equation}
Here we used the two curvature sums immediately following
\eqref{B:on:keep}. The circle Poincar\'e inequality bounds
\eqref{B:st:hessian} below by
$\gamma(K+3Ej^2-\eta_*)\sum_i\|\psi_i'\|_2^2$.
Its coefficient is positive since
$\eta_*\le E(j^2+|j|+1/2)$ for either winning winding.
The zero means and unit total norm make the bound strict.
This contradicts $Q_\alpha\le E_j$ and proves the uniform finite
classification on $I$.

Choose a closed neighborhood of one higher transition that meets no
other. Compactness of the first links excludes every other winding
there for large $P$: distinct characters are orthogonal on the grid,
and uniform convergence to a limiting character forces its frequency
modulo $P$. At the two ends of the neighborhood the two chirp
energies have opposite order by the limiting comparison. Their
difference is affine in $\alpha$, so it has one root with both
families attaining equality.
\end{proof}

\begin{AbrCor}[Fourth-order displacement of each higher transition]\label{B:st:shift}
Write $q=(2\pi n)^2$, $r=(2\pi(n+1))^2$ and
$T_{2k}(\alpha)=\sum_{h,l}a_{hl}(\alpha)(hl)^{2k}$ with
$a_{hl}(\alpha)=w_hw_l(-1)^{hl}(1+\alpha(-1)^h)$. Then, for fixed
$n\ge1$, the physical crossing is at
\begin{align*}
 \alpha_{n,n+1}(P)&=\alpha_{\rm U}+\frac{A_n}{P^2}
                    +\frac{B_n}{P^4}+O_n(P^{-6}),\\
 A_n&=E(n^2+n+1/2),\\
 B_n&=\frac{T'_4 A_n(q+r)/24-
            T_6(\alpha_{\rm U})(q^2+qr+r^2)/720}{2\gamma}.
\end{align*}
For the change from absolute winding one to two the enclosure is
\[
 -85.96628825740582<B_1<-85.96628825740581 .
\]
\end{AbrCor}
\begin{proof}
Set $\Delta_{hl}=\cos(2\pi(n+1)hl/P)-\cos(2\pi n hl/P)$.
The exact equality from Theorem~\ref{B:st:finite} is
$\sum a_{hl}(\alpha)\Delta_{hl}=0$. Its root is
\[
 -\frac{\sum_{h,l}w_hw_l(-1)^{hl}\Delta_{hl}}
        {\sum_{h,l}w_hw_l(-1)^{hl+h}\Delta_{hl}} .
\]
Expand the cosines and divide their difference by $(r-q)/P^2$.
The first three terms are $-T_2/2+T_4(q+r)/(24P^2)
 -T_6(q^2+qr+r^2)/(720P^4)$. Gaussian moments bound the
remainder by $O_n(P^{-6})$ locally uniformly in $\alpha$.
Now $T_2=4\gamma(\alpha-\alpha_{\rm U})$ and
$T_4(\alpha_{\rm U})=24L$. Matching powers gives the formula and
the denominator has a nonzero leading coefficient. The source
encloses the moments for $n=1$ by rational Gaussian tails.
\end{proof}

These theorems give an implicit sufficiently large period for each
compact scaled interval. The first coexistence with a nonuniform
profile has the leading finite-period description in
Corollary~\ref{B:on:finitewind}.

\paragraph{The first change at finite period.}
The nonconstant profile at the first crossing provides a quantitative
bound with a different coefficient. Let $g_0$ denote the profile of
Theorem~\ref{B:st:elliptic} at $\eta_c$, in the $g$ normalization of
Theorem~\ref{B:on:window}, and put $g_1=2\pi$.

\begin{AbrProp}\label{B:st:firstshift}
Let $F$ be the mean-zero periodic solution of $F''=g_0$ and
form the common rows $c_n=\exp(iPF(n/P))$. For large $P$ there is a
unique coupling $\alpha_{\rm tr}(P)$ at which this trial and the
unit-winding shear have equal energy. The first actual winding
transition of Corollary~\ref{B:on:finitewind} satisfies
\[
             \alpha_{\rm wind}(P)\ge\alpha_{\rm tr}(P)
   =\alpha_{\rm U}+\frac{\eta_c}{P^2}+\frac{\beta}{P^4}
                     +O(P^{-6}),\qquad
 \beta=-4.650634503889836\ldots .
\]
In particular the lower limit of
$P^4[\alpha_{\rm wind}(P)-\alpha_{\rm U}-\eta_c/P^2]$ is at least
$\beta$.
\end{AbrProp}
\begin{proof}
For $S_{ij}(\alpha)=\sum a_{hl}(\alpha)h^i l^j$ evaluate unmarked
coefficients and their $\alpha$ derivatives at $\alpha_{\rm U}$. Put
\[
 d_1=(S'_{42}+S'_{24})/24,\quad
 d_2=(S_{62}+S_{26})/720+S_{44}/288,\quad
 d_3=(S_{64}+S_{46})/48 .
\]
For smooth fixed admissible $g$, the common rows of the recovery
construction at $\alpha_{\rm U}+\eta/P^2$ satisfy, uniformly for bounded
$\eta$,
\[
 sP^4(Q_\alpha-D)={\cal F}_\eta(g)+P^{-2}{\cal H}_\eta(g)
                         +O_g(P^{-4}),
\]
where derivatives are in $x\in\mathbb T$ and
\begin{align*}
 {\cal H}_\eta(g)={}&
 \eta\int\big[d_1(g')^2+S'_{44}g^4/24\big]
 -\int\big[d_2(g'')^2+d_3g^2(g')^2+S_{66}g^6/720\big].
\end{align*}
Indeed at the midpoint the row rectangle phase is $hl/P$ times
\[
 g+\frac{h^2+l^2}{24P^2}g''
  +\frac1{P^4}\left(\frac{h^4+l^4}{1920}
                      +\frac{h^2l^2}{576}\right)g^{(4)}
  +O_g\big((1+|h|+|l|)^6/P^6\big).
\]
The coefficients are the centered moments of two uniform intervals
of lengths $|h|/P,|l|/P$. Expand the cosine through degree six,
integrate $gg^{(4)}$ and $g^3g''$ by parts, and use the affine
dependence of the moments on $\alpha$. Smooth shifted mesh averages
have errors of arbitrary algebraic order and the Gaussian weights
sum all polynomial Taylor majorants. This proves the expansion for
the zero-mean trial and for the admissible constant $g_1$.

Since $\mathcal F_{\eta_c}(g_0)=\mathcal F_{\eta_c}(g_1)$, their
leading energy difference has positive slope
$D_1=2\gamma[(2\pi)^2-\int g_0^2]$ as a function of $\eta$.
The finite difference is affine as well. Applying the expansion at
two fixed $\eta$ values controls both the intercept and slope.
It has one root with the stated expansion and
\[
 \beta=\big[{\cal H}_{\eta_c}(g_1)-{\cal H}_{\eta_c}(g_0)\big]/D_1 .
\]
For a reproducible evaluation set $U_r=\int g_0^{2r}=
[(\gamma/L)2Km p(m)^2]^r p_r(m)/p(m)$ and use
$B g_0''=L g_0^3-\gamma\eta_c g_0$ to obtain
\begin{align*}
 \int(g_0')^2&=(\gamma\eta_c U_1-L U_2)/B,\\
 \int(g_0'')^2&=(L^2U_3-2L\gamma\eta_cU_2+\gamma^2\eta_c^2U_1)/B^2,\\
 \int g_0^2(g_0')^2&=(\gamma\eta_c U_2-LU_3)/(3B).
\end{align*}
The rational sums and tails of Theorem~\ref{B:st:elliptic} give
$D_1>3.3136$ and
$-4.650634503889837<\beta<-4.650634503889835$.

It remains to compare this trial crossing with the first actual one.
At $\alpha_{\rm wind}(P)$ choose a global minimizer of nonzero winding,
whose existence is part of Corollary~\ref{B:on:finitewind}. Along any
subsequence its scaled coupling tends to $\eta_c$. Uniform convergence
of the unit-normalized first links preserves their degree. Every
limiting nonzero-winding minimizer is therefore $g=\pm2\pi$.
The contradiction proof \eqref{B:st:retain}--\eqref{B:st:hessian}
applies to this sequence too: its strict coefficient is now
$\gamma(K+3E-\eta_c)>0$. Hence a unit-winding shear attains the
actual crossing for every sufficiently large $P$. There its energy
is at most that of the trial. The trial-minus-shear affine difference
has positive slope, so $\alpha_{\rm wind}(P)\ge\alpha_{\rm tr}(P)$.
This argument gives a one-sided estimate on the true transition.
\end{proof}

\section{Two crossed diagonals with resonant differences}\label{B:sec:crossedresonance}

On the square Bloch torus put $G=(P^{-1}\AbrZ/\AbrZ)^2$ and
$H^\pm=\{(k/P,\pm k/P):k\in\AbrZ/P\AbrZ\}$. The label of the second
band is always relative to its physical square displacement
$d_\square=(1/2,1/2)$. On the set
\[
                    S=H^+\cup(d+H^-)
\]
let each band have arbitrary complex coefficients on every label.
A shared label occurs only once in each band. Translates of $S$
give the same problem by magnetic translation.

\begin{AbrThm}\label{B:st:cross}
For $P=3,5,7,9,11,13$, every compatible relative displacement $d$
and $\alpha=1/2$, the minimum of $Q_\alpha$ at mass two on $S$
is $D=b+J/2$. Equality consists of the balanced interlaced
square waves occupying the same single relative label, up to a
constant phase in each band. This includes both intersecting
cosets and every coincidence of opposite mixed differences.
\end{AbrThm}
\begin{proof}
For odd $P$, $H^+\cap H^-=\{0\}$ and $H^++H^-=G$. Thus mixed
differences in a fixed orientation have unique representations.
If $2d\notin G$, both oriented mixed families and the two nonzero
internal families are disjoint. Theorem~\ref{B:on:groups} then gives the
claim, including equality by its positive cross estimate and the
single-diagonal square comparison at half coupling.
Otherwise write $d$ modulo $G$ as $(o_1,o_2)/(2P)$,
$o_i\in\{0,1\}$. Changing the representative by a member of $G$
amounts to a common translation by a member of $H^+$ and a
reindexing in $H^-$. Interchanging the two axes, with conjugation to
preserve the magnetic field, exchanges $(1,0)$ and $(0,1)$.
It therefore suffices to test $(0,0),(1,0),(1,1)$. In the first
case there are $2P-1$ labels, in the other two there are $2P$.

We give the details of the finite certificates. Write $x,y$ for the
vectors of band coefficients and $t_1,t_2$ for their squared norms.
Use $H=M_2+M_3+M_7+M_{11}+M_{15}+M_{26}$ and
$V=M_2+M_3+M_7$ from the mixed Taylor moments. For each total label
$s_0$ list \emph{all} ordered pairs $(a,b)\in S^2$ with $a+b=s_0$.
The Gram matrices $W_H,W_V$ on each list are computed by
\eqref{B:share:gram} at physical total $s_0+d_\square$, with the lift
phase for the second coordinate as in Section~\ref{B:sec:tensorrows}.
To specify the finite matrices completely, in units of $1/(2P)$ set
$L_0=2P$, lift $s_0$ to $[0,L_0)^2$, set
$\sigma=s_0+(P,P)$, $r_a=\sigma-a$,
$k_a=(b+(P,P)-r_a)/L_0\in\AbrZ^2$, and
\[
 \phi_a=k_{a,1}k_{a,2}/2-\det(r_a,k_a)/(2L_0).
\]
For row $(a,b)$ and column $(a',b')$ multiply the translated
Laguerre lattice sum in \eqref{B:share:gram}, at differences
$(a-a')/L_0$ and $(a+a'-\sigma)/L_0$ modulo the lattice as in that
formula, by the phase with argument $2\pi$ times
\[
 \det(2a-\sigma,2a'-\sigma)/(4L_0^2)+\phi_{a'}-\phi_a .
\]
The implementation uses coordinate representatives for $a-a'$ and
reduces $a+a'-\sigma$ modulo $L_0$ inside the magnetic character.
It retains all interference terms sharing the same total.

Compress $I\otimes W_H$ to
$\mathrm{Sym}^2\AbrC^S\otimes\AbrC^S$, omit the fully diagonal kernel
coordinates, and block by total label of the three entries. Within
a block use vectors $(i,k;b)$ for $i\le k$, summing over distinct
orderings of the first two entries. Their squared norms are one for
$i=k$ and two otherwise. For each possible spectator among $i,k$,
add the Gram block on the other first-band label and $b$, as in
\eqref{B:rep:lift}. On all eighteen sets the verifier establishes
\begin{align*}
 (I\otimes W_H)_{\rm sym}&\ge (3\,000\,000)^{-1}I
        &&\text{on the indicated complement},\\
 W_V\big|_{(a,b),(b,a)}&\ge 1/2500 &&(a\ne b),\\
 \|W_V\|&<24,\qquad
 \min_{\substack{k\in S-S\\k\ne0}}\lambda_{\rm sq}(k)>1/600000 .
\end{align*}
Here $\lambda_{\rm sq}$ is the smaller square Hessian coefficient
from the two symbols in \eqref{B:bl:symbol}. Each complex Gram entry
has error below $64$ units of $2^{-50}$ per real component by the
cutoff and Gaussian bounds in Section~\ref{B:sec:tensorrows}, including
the outer phase. A fixed-sum block of length $N$ costs at most
$128N$ such units in norm. Compression preserves this error in
the displayed multinomial metric. After deducting the error and
the claimed margin, an approximate Cholesky factor rounded on the
$2^{-35}$ grid proposes the witness. Its real and imaginary integer
parts are split at base $2^{20}$. The verifier bounds every dot
product's absolute partial sums below $2^{53}$, checks the scaling
and final integer division, and verifies strict diagonal dominance
of the remaining Hermitian residual. The test of the square Hessian
uses Gaussian bounds from Section~\ref{B:sec:squarecells}. Independent
physical-field integrations at $P=7,13$ check all three displacement
conventions.

Suppose $Q_{1/2}\le D$. The bulk moment budget of
Section~\ref{B:sec:tensorrows}, at this coupling and with the square
deficit below $3.75\,10^{-22}$, gives $H<5\,10^{-12}$,
$V<4\,10^{-19}$ and $|t_i-1|<10^{-10}$.
Evaluation on $x^{\otimes2}\otimes y$ gives
$H\ge(3\,000\,000)^{-1}\sum_{a\ne b}|x_a|^2|y_b|^2$
by Lemma~\ref{B:rep:product}'s argument. Let $u,v$ be the fractions
of the two masses outside a largest first-band label. If
$z_0=\sum_{a\ne b}|x_a|^2|y_b|^2/(t_1t_2)$, then
$u\le z_0$, $v\le z_0/(1-u)$. Therefore $u,v<1/60000$.

Put $\ell=u+v-2uv$. In the product of the normalized band
vectors, terms with both labels at the carrier belong to the kernel.
Terms with precisely one off label have squared norm $\ell$.
At each other label they lie in the two-column block above and
different other labels have distinct sums. The remaining terms have
squared norm $uv$. The triangle inequality after applying $W_V^{1/2}$
gives, for $\ell>0$,
\[
 V\ge t_1t_2\ell
      \left(1/50-\sqrt{24uv/\ell}\right)_+^2 .
\]
When $u,v\le d_0<1/2$, $uv/\ell\le d_0/[2(1-d_0)]$.
Starting at $d_0=1/60000$, the parenthesis exceeds $1/180$.
Replace $d_0$ by the resulting bound for $\ell/(1-d_0)$ and
repeat: it then exceeds $1/51$. The rounded constants give
\[
 d_2^2=t_1u+t_2v+
  \big(\sqrt{t_1(1-u)}-1\big)^2+
  \big(\sqrt{t_2(1-v)}-1\big)^2<(3.5\,10^{-8})^2 .
\]
The case $\ell=0$ follows directly from the bounds on $t_i$.
This is the squared distance to the phase-aligned balanced square.
The zero-label real amplitude coefficients exceed $1/600000$ as
well. In the mass-centred expansion the quadratic part dominates
$d_2^2/600000$, the cubic part in absolute value is at most
$3(4/3)^2\sqrt{2P}\,d_2^3$, and the quartic part is nonnegative,
as in Corollary~\ref{B:bl:local}. The cubic bound is strictly smaller
than the quadratic one for every stated $P$ and $d_2>0$.
Consequently $d_2=0$. The reference squares attain $D$.
\end{proof}

\paragraph{Free axial prisms.}
Fix the same admissible horizontal slice space at every height, give
the prism free ends and impose a uniform parallel field. For either
Theorem~\ref{B:st:finite} or Theorem~\ref{B:st:cross}, a slice of mass
$m(z)$ costs at least $D_{\cal S}m(z)^2/4$, where $D_{\cal S}$ is
its planar mass-two quartic minimum. Jensen at mean mass two, the
nonnegative axial kinetic energy, and constant extension give
equality of the minimum densities at every height of the prism.
A minimizing field has constant mass and is the pullback of a
single planar minimizer in axial gauge. This transfers the diagonal winding changes and the crossed-diagonal
square comparisons in the two-band LLL model with its specified slice
space. Section~\ref{B:sec:product} treats the separate scalar
Gibbs problem with variable magnetic field.
The unrestricted two-band quartic coefficient at half coupling
also satisfies the sharper estimate in Section~\ref{B:sec:halfrefined}.

\section{Parallel supports of coprime tangent orders}\label{B:sec:coprimehalf}

Fix $\alpha=1/2$, $D=b+J/2$ and $L=b-J/2$. A line is an affine
circle of slope one in the magnetic Bloch torus. The other diagonal is
equivalent by square symmetry. All statements about finite cells use
compatible magnetic periods. Coordinates in the two bands refer to
their respective primitive square waves. Tangent order $p$ means
support in a translate of $H_p=\{(j/p,j/p):j\in\AbrZ\}$ modulo $\AbrZ^2$.

\begin{AbrThm}\label{B:tw:coprime}
On any two distinct parallel lines, suppose the two supports are
contained in $A=H_p$ and $B=d+H_q$ after a common translation, with
$\gcd(p,q)=1$. Both bands may occupy every label in $A\cup B$ with
arbitrary complex amplitudes. At total mass $m$,
$Q_{1/2}\ge Dm^2/4$ for every displacement and every compatible period.
For $m>0$, equality requires balanced populations at one common label.
\end{AbrThm}

\begin{proof}
Put $K_0=H_p+H_q$. Each forward difference occurs once since
$H_p\cap H_q=\{0\}$. The nonzero internal differences are disjoint
across the two lines. If $2d\notin K_0$ apply Theorem~\ref{B:ex:groups}.
Otherwise the two transverse characters differ by a half turn. Every
mixed class contains exactly one forward and one backward edge,
including when the class is its own negative. Missing labels can be
assigned amplitude zero.

For a class $k$, let $l$ be the difference of its two origins. Both
$k$ and $l$ lie on the transverse half circle $u_1-u_2=1/2\bmod 1$.
Use $g(n-k)=e^{-\pi|n-k|^2}$, $\epsilon_n=(-1)^{n_1+n_2}$,
$P=\sum_n g(n-k)$ and $T=\sum_n\epsilon_n g(n-k)$. The edge formula
preceding \eqref{B:par:phase} and the displacement of the square bands
give, after constant unitary changes of the coordinates on each edge,
two Hermitian Gram blocks indexed by $\sigma=\pm1$. Before the common
factor $1/2$, their diagonal entries are $P+\sigma T/2$ and the
off-diagonal entries have modulus
\[
 |G_\sigma(k,l)|=\left|\sum_n
 (1+\sigma\epsilon_n/2)g(n-k)e^{2\pi i n\wedge l}\right|.
\]
Indeed in a common lift the two origins supply $e^{2\pi i n\wedge l}$.
The primitive relative band character is $\epsilon_n$ times an
edge-dependent constant phase. Absorb these phases in the coordinates
before taking the sum and difference of the two bands. Changing an
integer lift can interchange the signs of the blocks. The resulting
lower bound also applies to the conjugate coordinates of self-opposite
classes.

On the two half circles we use the uniform inequalities
\begin{align}
 2P-b+\sigma T/2-|G_\sigma(k,l)|&>-19/500,&
 (R(k)-J)/2&>3/40.                                  \label{B:tw:halfgram}
\end{align}
Here $R(k)=P(k)$ since shifting both coordinates by $1/2$ permutes
them modulo one. Verification details are given below. Write
$t_{iA},t_{iB}$ for the band masses in the groups, $t_i=t_{iA}+t_{iB}$,
$Z=t_{1A}t_{1B}+t_{2A}t_{2B}$ and $W=t_{1A}t_{2B}+t_{2A}t_{1B}$.
In the zero class the cross costs relative to the fixed-population
baseline $B(t_1,t_2)=Dm^2/4+L(t_1-t_2)^2/4$ are
$(P(k)-b)Z_{ab}+(R(k)-J)W_{ab}/2$ for each pair.
On summing both orientations, the two factors $1/2$ from the
Gram forms supply the remaining term in \eqref{B:tw:halfgram}
for each unordered pair. The internal surpluses are nonnegative by
\eqref{B:ex:pop}. The energy above $Dm^2/4$ is consequently at least
\[
 L(t_1-t_2)^2/4-19Z/500+3W/40
 \ \ge\ (L-19/500)(t_1-t_2)^2/4+(3/40-19/500)W .
\]
For the last step use $Z-W=(t_{1A}-t_{2A})(t_{1B}-t_{2B})$ and
$4xy\le(x+y)^2$. At equality $W=0$ and $t_1=t_2$ concentrate the
two bands on one of the two lines. Its equality classification gives
the stated single label.
\end{proof}

\paragraph{Continuous Gram verification.}
Take $k=(x,x-1/2)$, $l=(y,y-1/2)$, $0\le x,y\le1$.
The phase is $(n_1-n_2)y-n_1/2$ in turns. Each double sum factors
into two one-dimensional Gaussian Fourier sums. On the mesh $1/512$
we test the two by two Hermitian matrices with diagonal
$2P-b+19/500+\sigma T/2$ and off-diagonal $G_\sigma$.
The integer test subtracts $1/400$ (up to one unit of rounding)
from the diagonal, then tests the leading entry and determinant.
It also tests $P-J>3/20+1/400$ at the vertices, up to rounding.
The maximum operator norm of each pure second derivative of the
tested matrices is below $1500$. One direct bound uses
$\sum e^{-\pi(n-r)^2}<1.1$ by Poisson summation and
$\sum (n-r)^2e^{-\pi(n-r)^2}<1/2$ uniformly in $r$.
For the latter, center $r$ in $[-1/2,1/2]$, bound the three middle
summands by $1/(\pi e)$ each, and use the decreasing Gaussian
tail. For the $x$ derivative of order two the absolute weight is
bounded by $[4\pi^2(n_1-k_1+n_2-k_2)^2+4\pi]g$.
For $y$ it is $4\pi^2(n_1-n_2)^2g$ in the off-diagonal sum.
The same bound covers the scalar test. Sequential linear interpolation
in the two coordinates costs at most $2(1500)/(8\cdot512^2)$.
All Fourier products are truncated to $|n_j|\le8$.
Each omitted one-dimensional tail is below $10^{-60}$ in this first test.
The integer program uses units $2^{-26}$, and its total matrix error
is less than $10000$ such units. In particular the two errors fit
inside the vertex reserve. Section~\ref{B:sec:splitparallel} gives the
corresponding grid arithmetic for the shifted row test.

\begin{AbrCor}[Arbitrarily many parallel supports]\label{B:tw:many}
Let $A_i=d_i+H_{p_i}$ be on distinct transverse circles, with
pairwise coprime tangent orders. For distinct unordered pairs
$\{i,j\}$ assume their signed difference sets
$\pm(A_j-A_i)$ are disjoint. There is no disjointness requirement
between the two signs of one pair. Then arbitrary complex occupations
in both bands on the whole union satisfy $Q_{1/2}\ge Dm^2/4$.
At positive mass equality requires balanced populations at one
common label. The union can span both Bloch coordinates.
\end{AbrCor}
\begin{proof}
Put $X_i=t_{1i}-t_{2i}$. Edges for which the two signs coincide
occur only between transverse antipodes. Such pairs form a matching:
each line has at most one antipode. Distinct pairs with overlapping
transverse characters are allowed if their full signed difference
sets are disjoint. For a resonant pair the preceding proof gives
$-cX_iX_j+(3/40-c)W_{ij}$ above its cross baseline, with
$c=19/500$. For other pairs \eqref{B:ex:groupsineq} gives at least
$Z_{ij}/4+r_{ij}W_{ij}$, where $r_{ij}$ is the minimum of
$(R(k)-J)/2$ over the pair. The only possible negative terms are
therefore $-cX_iX_j$ for a resonant pair of the same imbalance sign.

To compare with all lines of the other sign, write $\delta_{ij}$ for
transverse distance modulo one. If $q=e^{-\pi}$ and $j_0=\sqrt J$,
the one-dimensional theta factor at $1/2+x$ exceeds its minimum
$j_0$ by at least $4(q-\sum_{n\ge2,\ n\ {\rm even}}n^2q^{n^2})
\sin^2(\pi x)$. This keeps the first harmonic and all possible losses
from the even harmonics. Multiplication of the two factors gives
\[
 r_{ij}\ge 2\eta\sin^2(\pi\delta_{ij}/2),\qquad
 \eta=2j_0\Big(q-\sum_{n\ge2,\ n\ {\rm even}}n^2q^{n^2}\Big)>39/500 .
\]
Here $\sin^2(\pi k_1)+\sin^2(\pi k_2)\ge1-|\cos\pi(k_1-k_2)|$.
For antipodes $i,j$ and a third line $k$ one has
$\delta_{ik}+\delta_{jk}=1/2$. By concavity of the sine on
$[0,\pi/4]$ this gives
$(\sqrt{r_{ik}}+\sqrt{r_{jk}})^2\ge\eta$.

For a same-sign resonant pair let $x=|X_i|$, $y=|X_j|$ and
$h_{ij}=xy/(x+y)$. Against a line $k$ of opposite imbalance
the two cross costs supply at least
$(r_{ik}x+r_{jk}y)|X_k|\ge\eta h_{ij}|X_k|$ by Cauchy--Schwarz,
since $W_{ik}\ge|X_iX_k|$ for opposite signs. On summing these
estimates, a cross edge is counted at most twice. Let $S_\pm$ be the
totals of the positive and negative absolute imbalances and $H_\pm$
the sums of $h_{ij}$ on same-sign resonant pairs. The available cost
is at least $g(H_+S_-+H_-S_+)$ with $g=39/1000$.
The adverse terms cost at most $c(H_+S_++H_-S_-)$. Moreover
$H_\pm\le S_\pm/4$ since the pairs form a matching.

Exchange the two band names so that $S_+\ge S_-$. When $S_+>0$ put
$t=(S_+-S_-)/S_+$. After including the global imbalance term
$L(S_+-S_-)^2/4$, the total excess is bounded below by
\[
 \frac{S_+^2}{4}\{Lt^2-[c-g+gt]_+\}.
\]
It is positive for $t>0$, since $L>3/4$ and $g-c>g^2/(4L)$.
At balanced total imbalance, a positive $H_++H_-$ leaves a strict
surplus because $g>c$. In the remaining equality cases every pair has
nonnegative cost. A nonresonant pair of nonempty groups has strictly
positive cost by \eqref{B:ex:groupsineq}. For a resonant nonempty pair,
$W_{ij}=0$ would force the same single band on both groups, hence
$X_iX_j>0$ and $H_++H_->0$. This proves concentration on one line
and then at one label. The case $S_+=S_-=0$ follows by the same
nonnegative pair bounds.
\end{proof}

For example choose transverse carriers $(0,0),(1/2,0),(1/7,0)$ and
tangent orders $3,4,5$. The first two have a repeated forward and
backward class. Every one of the twelve labels can be occupied in
both bands. Additional rational transverse carriers can be chosen
successively outside the finitely many signed coincidence conditions,
using new coprime tangent orders.

\section{One diagonal per band at every separation}\label{B:sec:splitparallel}

We now allow arbitrary shared periods, with arbitrary multiplicities of
internal Fourier differences. The two components occupy one line each.
Rotate as in \eqref{B:diag:waves}, put $s=\sqrt2$ and write the guiding
indices as $n$ for band one and $n+\tau$ for band two,
$-1/2\le\tau\le1/2$. Thus in the second exponential in \eqref{B:diag:waves}
the plane-wave index and the Gaussian centre both use $n+\tau$.
The chirp and the alternating sign still use $n$. A tangent shift of a
carrier is a linear phase in the row $c_{i,n}$, and integer reindexing
of a chirp only changes it by a linear phase and a constant. A common
even multiple of the periods therefore covers every compatible
displacement and choice of amplitudes. Take mass two and retain
$A,X_h,Z_h$ from Section~\ref{B:sec:diagstrip}, $z=\bar c_1c_2$ and
$\partial=T-I$ on the row.

\begin{AbrThm}\label{B:tw:split}
With one line per band, every complex pair satisfies
\[
 s(Q_{1/2}-D)\ \ge\
 A/40+X_1/400+\|\partial z\|_P^2/220+
                      (3/200)\sin^2(\pi\tau).
\]
The separation can tend to zero through arbitrary periods. At $\tau=0$
the balanced square on one common label gives all equality cases for
$Q_{1/2}=D$.
\end{AbrThm}
\begin{proof}
Put $w_l=e^{-\pi l^2/2}$, $v=w_1$,
$p(k)=\sum_l w_l e^{ilk}$ and $p_\tau(k)=\sum_l w_{l+\tau} e^{ilk}$,
where $w_x=e^{-\pi x^2/2}$ also for real $x$. Write $p_0=p(0)$
and $p_\pi=p(\pi)$ for the two constants in the rest of this proof;
in expressions with an argument $p_{\tau=0}(k)=p(k)$.
At density harmonic $h$ and row Fourier angle $q$ the contribution
to $sQ$ is $w_h/2$ times the following matrix on the two row
products $y_{i,h,n}=\bar c_{i,n}c_{i,n+h}$, up to conjugating its
off-diagonal entry,
\[
 M_h=\begin{pmatrix}p(k)&(-1)^h p_\tau(k)/2\\
 (-1)^h\overline{p_\tau(k)}/2&p(k)\end{pmatrix},\qquad
 k=q+\pi h .
\]
To obtain it, integrate in $y$ to match the two differences $h$.
The mixed Gaussian centres are separated by $(l+\tau)/s$ and the
chirps contribute $(-1)^{hl}$, giving $w_hw_{l+\tau}$ in the
mixed term. This sums all copies of a repeated difference.

Put $t=2(1-\cos q)$, $w=\sin^2(\pi\tau)$,
$K=\left(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\right)$,
$a=d=1/20$ and $c=3/50$. The following bounds are in Hermitian order:
\begin{align}
 M_h&\ge p_\pi I/2 &&(\text{all }h),\nonumber\\
 M_h&\ge (p_\pi/2+at+cw)I+dK &&(h\ \text{odd}),\label{B:tw:oddsym}\\
 M_h&\ge (3p_0/2-t-w)I-(p_0/2)K &&(h\ \text{even}).\nonumber
\end{align}
Indeed Poisson summation gives $|p_\tau(k)|\le p(k)$ and
$p(k)\ge p_\pi$. For the even bound use
\[
 p_0-p(q)\le .22t,\qquad
 0\le p_0-p_\tau(0)\le .011w,\qquad
 p_\tau(0)-\AbrRea p_\tau(q)\le .8t.
\]
The first is the single-row estimate. The second follows from
$4\sqrt2\sum_{j\ge1}j^2e^{-2\pi j^2}<.011$ by Poisson summation.
For the third use $1-\cos(lq)\le l^2t/2$ and
$\sum_{l\ge1} l^2 w_{l-1/2}<.8$. Pairing opposite indices gives
$|\AbrIma p_\tau(q)|\le3|\tau|\sqrt t\le1.5\sqrt{wt}$.
Here the mean value estimate on $w_{l-\tau}-w_{l+\tau}$ uses
$2\pi[(\pi e)^{-1/2}+\sum_{l\ge2}l(l-1/2)w_{l-1/2}]<3$.
Thus $.22t+.4t+.0055w+.75\sqrt{wt}\le t+w$, as required.

For the odd bound it suffices by conjugation and reflection to take
$0\le\theta=q/(2\pi),\tau\le1/2$. Put $k=\pi+q$ and
\[
 U=p(k)-p_\pi/2-at-cw-d,\qquad V=p_\tau(k)/2-d .
\]
When $\theta,\tau\le1/32$, the two nearest frequencies in the Poisson
formula for $p(k)-\AbrRea p_\tau(k)$ have weights greater than $.23$ each
and absolute frequencies between $15\pi/16$ and $17\pi/16$.
Their factors $1-\cos((k+2\pi j)\tau)$ are at least
$.49(k+2\pi j)^2\tau^2$. All other terms are nonnegative, so
$p(k)-\AbrRea p_\tau(k)\ge .19w$. Also $p(k)-p_\pi\ge .19t$.
The direct series gives $\AbrRea V>.20$ using
$w_{1/32}-2\sum_{l\ge1}w_{l-1/32}>.51$.
The preceding imaginary-part estimate applies at $\pi+q$ by
$|\sin(l(\pi+q))|=|\sin(lq)|$. Hence
$|V|-\AbrRea V\le(\AbrIma V)^2/(2\AbrRea V)<.006t$ for $t>0$,
with zero error at $t=0$. These inequalities give $U\ge |V|$
on the origin patch.

On the rest of the square, the supplied integer program tests $U>|V|$
with diagonal reserve $1/4000$ up to rounding on the $1/512$ mesh.
Both pure second derivatives of the matrix have operator norm below
$100$. In $\theta$ use $4\pi^2\sum_l l^2 w_l<18$ and
$\sum_l l^2w_{l+\tau}<1.6$, as well as $|t''|\le8\pi^2$.
In $\tau$ bound the Gaussian derivative by
$\sum_l(\pi^2(l+\tau)^2+\pi)w_{l+\tau}<50$ and $|w''|\le2\pi^2$.
Bilinear interpolation costs at most $2(100)/(8\cdot512^2)$.
For both grid tests the trigonometric entries follow from rational
Taylor bounds. For Gaussian entries $e^{-\pi j^2/(a512^2)}$, the
consecutive ratios have common multiplier $e^{-2\pi/(a512^2)}$.
A downward-rounded recurrence in units $2^{-170}$ accumulates less
than $3(j+1)^2$ units. After conversion each entry has error below
$2\cdot 2^{-26}$. A one-dimensional sum uses 17 terms and has error
less than $71\cdot 2^{-26}$ per coordinate including its tail.
The row-matrix error is below $512\cdot2^{-26}$. This finishes
\eqref{B:tw:oddsym} on the full continuous square.

Write $C_h=\sum_i\AbrE x_{i,n}x_{i,n+h}$, $x_i=|c_i|^2$.
At mass two $|C_h-2|\le A$ and
$|C_h-2\AbrE x_1x_2|\le 2A$. By \eqref{B:ex:swap},
\[
 X_h\le h^2X_1+2(C_h-C_1),\qquad
 Z_h=\|(T^h-I)z\|^2+C_h-2\AbrE x_1x_2 .
\]
Use the full odd bound at $h=\pm1$, its scalar part $p_\pi I/2$
at every other odd index, and the even bound at $h\ne0$.
At $h=0$ complete the square about $x_i=1$ using $M_0\ge p_\pi I/2$.
The linear part vanishes at mass two and the shift loses at most
$.011w/2$ from the reference constant.
Let $o,e$ be the sums of $w_h$ over odd and over nonzero even indices,
respectively, and $H_e=\sum_{h\ {\rm even}}h^2w_h$.
The coefficients retained on $X_1,\|\partial z\|^2,w$ are
$va-H_e/2$, $vd-p_0H_e/4$, and $2vc-e-.011/2$.
For instance the negative even $X_h$ terms lose at most $2eA$
in exchanging the two differences, and replacing a $Z_h$ by its
relative-row derivative costs at most $2A$ per unit coefficient.
The occupation coefficient is at least
\[
 p_\pi/4-(p_\pi o/2+3p_0e/2)/2-vc-e/2-2vd-2e-p_0e/2.
\]
The rational Gaussian sums bound these four coefficients as stated.
At zero separation the classification follows from the single-line
theorem, or directly from $A=X_1=\|\partial z\|^2=0$.
\end{proof}

\section{Mixed occupations and the cost of two sharp interfaces}\label{B:sec:mixedtwolines}

Here both bands occupy both lines of a common arbitrary tangent period.
There is an exact criterion for a pair of packets and a family on which
it has vanishing margin as the period grows.

\begin{AbrProp}\label{B:tw:criterion}
Let $U=(U_1,U_2)$ and $V=(V_1,V_2)$ have mass two each and be
supported on distinct parallel lines. Put $a=Q_{1/2}(U)-D$ and
$b'=Q_{1/2}(V)-D$, both nonnegative by the single-line theorem. Define
\begin{align*}
 F&=2\sum_i\Abrav{|U_iV_i|^2}
       +\tfrac12\Abrav{|U_1V_2+U_2V_1|^2},\\
 G&=\tfrac12\sum_i\Abrav{\bar U_i^2V_i^2}
       +\tfrac12\Abrav{\bar U_1\bar U_2 V_1V_2}.
\end{align*}
The square comparison holds on every mixture
$\sqrt{x}U+e^{i\phi}\sqrt{1-x}V$, $0\le x\le1$, exactly when
\begin{equation}
 F-2|G|+2\sqrt{ab'}\ \ge\ 2D .                         \label{B:tw:criterionineq}
\end{equation}
When twice the transverse displacement is nonintegral, $G=0$.
\end{AbrProp}
\begin{proof}
The transverse character eliminates all terms with one or three
factors from $V$. The two lines are orthogonal in each band. Direct
expansion gives the excess
$x^2a+(1-x)^2b'+x(1-x)[F-2D+2\AbrRea(e^{2i\phi}G)]$.
Minimize the phase, divide by $x(1-x)$, and minimize
$a x/(1-x)+b'(1-x)/x$. Its infimum is $2\sqrt{ab'}$, also when
one of $a,b'$ is zero by taking an endpoint limit. In particular a
strict failure with $ab'>0$ specifies the mass ratio
$x/(1-x)=\sqrt{b'/a}$ and the phase for a lower trial. The
coefficients above are integrals of physical fields, so every
coincident frequency is summed with its phase.
\end{proof}

\paragraph{Two complementary half rows.}
For an even period $P$, let $u_n=1$ on $0\le n<P/2$ modulo $P$ and
zero elsewhere, and put $v_n=1-u_n$. On the line at zero take the
rows $u_n$ in both components. On the other line take
$e^{in\chi+i\phi_i}v_n$ in component $i$ with guiding indices
$n+\tau$ as in Section~\ref{B:sec:splitparallel}. Use the chirp and
the band signs of \eqref{B:diag:waves} on both. Here
$0<|\tau|\le1/2$, and the registry $\chi$ is compatible with the cell
(or is included in its carrier). The full field is the sum of the two
packets. Each line carries half of each band mass.

\begin{AbrThm}\label{B:tw:walls}
For these fields every even $P\ge2$, every separation, both band phases
and every compatible registry satisfy
\[
 Q_{1/2}-D\ \ge\ \frac{1}{14\sqrt2\,P}.
\]
For some absolute $C,c>0$, uniformly in these parameters,
\[
 \big|\sqrt2\,P(Q_{1/2}-D)-\sigma(\tau,\chi,\phi_1-\phi_2)\big|
 \le Ce^{-cP^2},\qquad \sigma>1/6 .
\]
In particular order-one occupations of both lines are compatible with
convergence to $D$, even at a fixed nonzero separation.
\end{AbrThm}
\begin{proof}
Let $B_P(h,l)$ count the residues for which the four indices
$n,n+h,n+l,n+h+l$ all have the same color ($u$ or $v$). Let $A_P(h,l)$
count the residues with both $n,n+h$ of color $u$ and both
$n+l,n+h+l$ of color $v$. Put $\beta=\phi_1-\phi_2$. The contribution
to $sP(Q-D)$ from the two unmixed energies is $-K_P$, where
\[
 K_P=\sum_{h,l} w_hw_l(-1)^{hl}[1+(-1)^h/2]\,[P-B_P(h,l)] .
\]
The phase-independent term under a common rotation of the second
packet is, in addition to $-K_P$,
\begin{equation}
 \sum_{h,l} w_h w_{l+\tau}(-1)^{hl} A_P(h,l)\cos(h\chi)
             [4+(-1)^h+(-1)^l\cos\beta].                    \label{B:tw:wallmix}
\end{equation}
This follows by matching the integer density harmonic $h$. The
same-band terms contribute $4$, the two opposite-band density
products give $(-1)^h$, and their exchange product uses $(-1)^l$
from the two starting rows. Its imaginary part cancels under $h\to-h$,
since $A_P(-h,l)=A_P(h,l)$. A remaining term $2sP\AbrRea G$ only occurs
at $|\tau|=1/2$, with $G$ evaluated on the actual unscaled packets.

For all $P$, $P-B_P\le2(|h|+|l|)$ by counting seam crossings in the
smallest interval containing the four indices. Equality holds if
$|h|+|l|\le P/2$. For $P\ge4$ this includes every term with
$|h|+|l|\le2$. The limit $K_\infty$ is given by replacing $P-B_P$
by $2(|h|+|l|)$ in $K_P$. An upper bound on $K_P$ is obtained by
retaining this substitution for all positive terms and omitting
the negative terms with $|h|+|l|>2$. It is below $1.39$.
When $P=2$, $P-B_P=2$ if $h$ or $l$ is odd and zero otherwise,
giving $K_2<1.50$.

We always have $A_P(h,l)\le |l|$ by comparing the colors at $n,n+l$,
and $A_P(0,\pm1)=1$. The $h=0$ contribution in \eqref{B:tw:wallmix}
is at least $4(w_{1-\tau}+w_{1+\tau})\ge8v$.
For the last inequality use
$\cosh(\pi\tau)\ge1+\pi^2\tau^2/2\ge e^{\pi\tau^2/2}$
on $|\tau|\le1/2$. If $|h|=|l|=1$, then $A_P=0$ because
two required colors at a common row differ. The possible loss
from $h\ne0$ in \eqref{B:tw:wallmix} is therefore at most
\[
 6\left[\sum_{h\ne0}w_h\sum_{l\ge2}l(w_{l-1/2}+w_l)
          +\sum_{|h|\ge2}w_h(w_{1/2}+w_1)\right]<.18 .
\]
For $P=2$, odd $h$ give $A_P=0$ as well, and the loss is below $.023$.

At $\tau=\pm1/2$ the two $u$ indices $n,n+h$ and the two $v$
indices $j,j+r$ in $G$ must have identical sums of their shifted
guiding indices. Thus $2j=2n+h-r-2\tau$ and $h,r$ have opposite
parity. The remaining Gaussian weight after the physical integrals
is $w_{h/\sqrt2}w_{r/\sqrt2}/(sP)$ per allowed residue. Matching
corresponding endpoints of the two intervals gives a pair with
opposite colors whose integer displacement has absolute value
$\big||h|-|r|\big|/2-1/2$. The number of starting residues is at most
this displacement, including zero. Taking absolute values over
the three quartics gives
\[
 2sP|G|\le
 3\sum_{h-r\ {\rm odd}}e^{-\pi(h^2+r^2)/4}
                 \frac{\big||h|-|r|\big|-1}{2}<.012 .
\]
For $P=2$, both $u$ indices are even and both $v$ indices odd, so
the shifted sum rule is impossible. Combining the bounds proves the
first assertion, including minimization over the common relative phase.

For $|h|+|l|<P/4$ the half-row counts give
$A_P(h,l)=(|l|-|h|)_+$: intersect the first half interval with its
translate by $-h$, do the same for the other color, and translate
the latter interval by $-l$. In this range at most one seam contributes
for the prescribed orientation. Thus $\sigma$ is $-K_\infty$ plus
\eqref{B:tw:wallmix} with $A_P$ replaced by $(|l|-|h|)_+$.
All omitted Gaussian tails, including their polynomial factors,
are $O(e^{-cP^2})$. For $G$, if $|h|+|r|+2<P/4$ all four unshifted
indices lie within an interval meeting at most one seam; at such a seam
the two colors lie on opposite sides. Their shifted pair centers
cannot then coincide, since distinct integer indices across the seam
differ by at least one. The same Gaussian tail estimate applies.
Finally the adverse $h\ne0$ contribution to $\sigma$ costs at most
$6\sum_{h\ne0}w_h\sum_{l\ge2}(l-1)(w_{l-1/2}+w_l)<.082$.
Together with $K_\infty<1.39$ this gives $\sigma>1/6$.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=.92\linewidth]{figures/parallel_interfaces.pdf}
\caption{Complementary half rows on two different parallel lines.
Left, the two-interface coefficient at three relative registries, with
$\beta=\phi_1-\phi_2$. The limit at zero is from distinct lines.
Right, the finite-period energy at $\tau=1/4$, $\chi=\beta=0$,
its leading term and the uniform lower bound in Theorem~\ref{B:tw:walls}.}
\label{B:fig:twwalls}
\end{figure}

This family supplies a direct test of a possible coercivity argument
for \eqref{B:tw:criterionineq}. Normalize each half-row packet to mass two.
Its energy tends to $2D$; $F$ and $G$ tend to zero by the row counts.
The left side of \eqref{B:tw:criterionineq} then tends to $2D$, although
the separation and the two mass fractions may remain fixed. For three
or more transverse lines, terms with three different lines can also
survive. For example the transverse characters $0,\tau,2\tau$
satisfy $0+2\tau=\tau+\tau$. Pairwise comparison alone does not
control this additional quartic term.

\section{An improved unrestricted half-coupling bound}\label{B:sec:halfrefined}

\begin{AbrThm}\label{B:tw:bulk}
For the mass-two two-band LLL ensemble of Sections~\ref{B:sec:coupledsquare}
and \ref{B:sec:squarestability},
\[
 0\le D_{\rm sq}(1/2)-D_*(1/2)<1.068\,10^{-30}.
\]
For any periodic or stationary competitor of energy at most the square
and normalized mean mass, $M_2+M_3<1.069\,10^{-27}$, with the finite
fourth moments used in \eqref{B:sphere:jets}.
\end{AbrThm}
\begin{proof}
Use \eqref{B:sphere:cert} and its stationary extension. The file
\texttt{half\_coupling\_refinement.json} specifies 54 nonnegative
rational rows of degree at most 35: three channels of nonnegative
polynomial factors and a channel of nonnegative Laguerre moment
coefficients. Beyond the original contacts we allow repeated zeros
at further square reciprocal shells, their positions rounded to
rational numbers. In particular the trial cone contains factors
with contacts close to $2\pi\cdot32$, $2\pi\cdot37$ and
$2\pi\cdot30.5$ in the three channels. Rounding preserves global
positivity of the squared factors. The independent rational verifier
expands every factor and recomputes the residual in \eqref{B:sphere:aux}.
It gives $E<8.76\,10^{-109}$. With $d=P_+(0)/(1+E)$, the theta
bounds at the square yield
\[
 1.06730925620\,10^{-30}<D_{\rm sq}-d<1.06730925623\,10^{-30}.
\]
The two normalized moment coefficients exceed $.000999$ and their
quotient bound is checked directly. The former coefficients on population
imbalance and overlap still exceed $.64$ and $.05$. This proof applies
to every cell flux, shape and allowed pair of complex fields, and then
to stationary laws by the periodization argument following
\eqref{B:sphere:cert}. On a torus a pair of energy at most $D$ thus has
$|t_i-1|<1.30\,10^{-15}$ and
$|\langle u_1,u_2\rangle|<4.63\,10^{-15}$.
\end{proof}

\begin{AbrProp}\label{B:tw:finiteobstruction}
No single certificate of the finite-polynomial form \eqref{B:sphere:cert}
with a positive constant lower bound $P_+(0)/(1+E)$ attains $D_{\rm sq}$
at half coupling.
\end{AbrProp}
\begin{proof}
In deriving \eqref{B:sphere:cert}, the nonzero-frequency contributions
of $gP_+(X+Y)/2$ were discarded. On a primitive interlaced square,
the two normalized residues coincide for every primitive reciprocal
vector with even coordinate sum. At $(2j,0)$, $j=1,2,\ldots$, the
weight in this channel is strictly positive. An exact certificate
would require $P_+(2\pi(2j)^2)=0$ for all these $j$. A nonzero polynomial
has finitely many roots, whereas $P_+(0)>0$. The bound on the discarded
residual was already taken in the adverse direction, so it cannot
cancel this strictly positive remainder.
\end{proof}

Theorems~\ref{B:tw:coprime} and \ref{B:tw:split} give the square comparison
on their full specified sectors. Corollary~\ref{B:tw:many} extends the comparison to any number of lines with
signed difference families disjoint between unordered pairs.
Theorem~\ref{B:tw:walls} treats explicit
long-period two-line competitors with both bands present on both lines.
Sections~\ref{B:sec:transwidth}--\ref{B:sec:allshared} determine
the sign in \eqref{B:tw:criterionineq} for additional shared tangent
cycles, including unbounded orders at sufficiently small separation. In the unrestricted plane the certified interval
still includes exact equality with the square and a strictly lower
value. Proposition~\ref{B:tw:finiteobstruction} concerns the specified
finite certificate proof; a sequence with remainders tending to zero
would suffice. By contrast the Bravais optimization in
\cite{B:luowei} ranges over the cell parameter and the relative
displacement. The arbitrary coherent occupations here introduce
further quartic terms. In a free axial prism with uniform imposed field, the
slice lower bounds transfer by homogeneity at slice mass, Jensen at
mean mass two and constant extension, as in
Section~\ref{B:sec:crossedresonance}.

\section{A transverse interval uniform in all tangent periods}\label{B:sec:transwidth}

Fix $\alpha=1/2$, total mass two and $D=D_{\rm sq}=b+J/2$.
The transverse coordinate of a diagonal circle is $k_1-k_2$ modulo
one in the Bloch torus. Let its occupied values have lifts $t_a$
in a real interval of length $\rho$. For more than two values assume
that all ordered differences $t_b-t_a$, $a\ne b$, are distinct modulo
one. Each circle admits arbitrary tangent positions, periods, commensurate
registries and complex amplitudes in both components. In particular
a nonzero \emph{full} Bloch difference can have arbitrarily many
representations inside one ordered pair of lines.

\begin{AbrThm}\label{B:wd:main}
If $\rho\le1/500$, every such periodic pair satisfies $Q_{1/2}\ge D$.
The only equality states are balanced squares at one common label.
The width is independent of the number of lines, tangent orders,
and the separation of any two tangent labels. For two parallel
lines the assertion applies at every transverse separation at most
$1/500$, including arbitrarily large equal tangent orders.
\end{AbrThm}

Let $Q(\mathbf t)$ denote the energy with the same complex rows at
the displayed transverse offsets and let $Q(-\mathbf t)$ reverse
all the offsets. The transverse reference may be translated to zero.

\begin{AbrCor}\label{B:wd:mirror}
For $\rho\le1/25$, $\big[Q(\mathbf t)+Q(-\mathbf t)\big]/2\ge D$,
with the same equality classification for the average. In particular
this bounds the energy itself when every row is even in $n$.
\end{AbrCor}

We give the quantitative comparison. Write $s=\sqrt2$,
$w_x=\exp(-\pi x^2/2)$ and $u_{ia,n}$ for the rows in
\eqref{B:diag:waves} with the guiding indices shifted to $n+t_a$.
The chirp and alternating band factor use $n$. An arbitrary tangent
registration is included in $u$. All rows can be taken on a common
even period. Give every color $a$ an independent uniform circle
phase $\theta_a$. In this proof the color is just the index of a
transverse circle. Collapse the centres to the unshifted guiding row
and set $c_i(\theta,n)=\sum_a e^{i\theta_a}u_{ia,n}$. Set
\[
 E=s\int [Q(c(\theta))-Dm(c(\theta))+D]\,d\theta
   =s\bigg[\int Q(c(\theta))\,d\theta-D\bigg].
\]
The second equality uses only the averaged mass. Define
\[
 \mathcal M_{ab}=\mathbb E_n |u_{1a,n}|^2 |u_{2b,n}|^2,\qquad
 R_t=R((t/2,-t/2)).
\]
Here $R_t$ is the intensity overlap of the displaced primitive squares
in the two bands with an additional shift normal to the diagonal. In
particular $R_0=J$, $R_t=R_{-t}$ and $R_t>J$ for $0<|t|\le1/2$.
Changing the sign of the normal interchanges the primitive axes.
Our bounds are
\begin{align}
 s[Q(\mathbf t)-D]&\ge (1-487\rho)E
       +\tfrac{s}{2}\sum_{a\ne b}(R_{t_b-t_a}-J)\mathcal M_{ab},
           &&0\le\rho\le1/500,                                  \label{B:wd:energy}\\
 s\left[\tfrac12(Q(\mathbf t)+Q(-\mathbf t))-D\right]&\ge
       (1-582\rho^2)E+\tfrac{s}{2}\sum_{a\ne b}
                 (R_{t_b-t_a}-J)\mathcal M_{ab},
           &&0\le\rho\le1/25.                                  \label{B:wd:even}
\end{align}

\paragraph{Coercivity after averaging the row phases.}
Use $x_{ia,n}=|u_{ia,n}|^2$, $s_{i,n}=\sum_a x_{ia,n}$ and
$\partial=T-I$ on rows. In the following formulas single-row
subscripts on norms are suppressed. Define
\[
 S_i=\mathbb E(s_i-1)^2,\qquad
 B_i=\mathbb E\sum_{a\ne b}x_{ia}x_{ib},\qquad
 X_i=\int\|\partial(\bar c_i T c_i)\|^2\,d\theta,\qquad
 Z=\int\|\partial(\bar c_1 c_2)\|^2\,d\theta .
\]
Write $S,B,X$ for the corresponding sums over the two bands.
Resolving the independent phase characters gives
$\int\sum_i\mathbb E(|c_i|^2-1)^2\,d\theta=S+B$.
The supporting form \eqref{B:ex:amplitude} at $r=0$ and the positive
first-product and relative-row terms in \eqref{B:ex:grand} give
\begin{equation}
 E\ge(S+B)/12+X/55+Z/20.                                  \label{B:wd:budget}
\end{equation}
Indeed $(p_\pi-W)/4-L_0>1/12$, $\Gamma>1/55$, and the relative
coefficient $(2vp_\pi-p_0H_e)/4>1/20$. The rational check below
uses the same one-dimensional theta sums as Section~\ref{B:sec:diagstrip}.

\paragraph{Different colors on two adjacent rows.}
For each band drop $i$ temporarily and let
$N_l=\mathbb E\sum_{a\ne b}x_{a,n}x_{b,n+l}$. Subtraction gives
\[
 N_l=B_i+\tfrac12\left[\sum_a\|(T^l-I)x_a\|^2-
                                  \|(T^l-I)s_i\|^2\right].
\]
Consequently $N_l\le B_i+l^2(N_1-B_i+2S_i)$.
For $p_{ab,n}=\bar u_{a,n}u_{b,n+1}$, $a\ne b$, character
orthogonality gives $\sum_{a\ne b}\|\partial p_{ab}\|^2\le X_i$.
Pairing the products at $n$ and $n-1$ and applying Cauchy--Schwarz
at their common site gives
$\sum_{a\ne b}|\mathbb E p_{ab,n}\bar p_{ab,n-1}|
\le\sqrt{B_i N_2}$. Indeed the squared factors are $x_{a,n}x_{b,n}$
and $x_{a,n-1}x_{b,n+1}$. Thus
$N_1\le X_i/2+\sqrt{B_iN_2}\le X_i/2+2B_i+N_2/8$.
Substituting the preceding estimate for $N_2$ yields, on summing
over the bands,
\begin{align}
 \sum_i N_{i,l}&\le L_l,\qquad N=X+13B/4+2S,\nonumber\\
 L_l&=\begin{cases}
 N,& |l|=1,\\
 B+l^2(X+9B/4+4S),& |l|\ne1 .
 \end{cases}                                                \label{B:wd:colors}
\end{align}
This step allows arbitrarily many coincident tangent differences.

\paragraph{Transporting a color vector.}
Let $v_i(n)=u_i(n)/\sqrt{s_i(n)}$ be a unit vector of colors, with
an arbitrary unit vector at an empty site. For a product at two sites,
replacing both vectors by their unit versions changes its tensor
by a vector of Frobenius norm $|\sqrt{s_i(n)s_j(n+l)}-1|$.
This is bounded by the larger of $|s_i(n)-1|$ and $|s_j(n+l)-1|$,
also at empty sites. Let $\widehat N_i$ be $N_{i,1}$ for the unit
vectors. Applying this estimate to the off-diagonal tensor entries
and then summing in the band norm gives
\[
 (\widehat N_1+\widehat N_2)^{1/2}\le T_0:=\sqrt N+\sqrt{2S}.
\]
Here subscripts on $\widehat N_i$ are band indices.

For a shift $l$ write $M_{ab,l}=\mathbb E x_{1a,n}x_{2b,n+l}$.
Put $D_0'=0$ and $D_l'=(\sqrt{|l|}\,T_0+\sqrt S)^2$ for $l\ne0$.
Then
\begin{equation}
 \sum_{a\ne b}|M_{ab,l}-M_{ab,0}|\le D_l'.                 \label{B:wd:density}
\end{equation}
To see this take $\pi_{ia,n}=|v_{ia,n}|^2$ and
$e_{ia,n}=x_{ia,n}-\pi_{ia,n}$. One has
$\|e_i(n)\|_{\ell^1}=|s_i(n)-1|$. For probability vectors
$p,q$ the bound $\|p-q\|_1\le2(1-\sum_a p_a q_a)$ follows from
$\min(p_a,q_a)\ge p_aq_a$. Telescoping gives
$\mathbb E\|(T^l-I)\pi_i\|_1\le2|l|\widehat N_i$ and the mean
square is at most $4|l|\widehat N_i$. Expand both factors of $M$.
The two probability factors cost at most
$2|l|\min(\widehat N_1,\widehat N_2)$, using summation by parts
for the alternative bound. The two terms with one $e$ cost together
at most $2\sqrt{|l|S}\,T_0$, and the last costs
$2\sqrt{S_1S_2}\le S$. This proves \eqref{B:wd:density}.

Set $z_{ab,l,n}=\bar u_{1a,n}u_{2b,n+l}$ and take the tensor norm
over $a\ne b$ and mean space. For integers $h,l$ define
\[
 H_{h,l}=\begin{cases}
 0,&h=0,\\
 h^2 Z,&l=0,\\
 [\,2\sqrt S+2|l|T_0+
     |h|(\sqrt Z+2\sqrt S+|l|(\sqrt X+2\sqrt{2S})/\sqrt2)\,]^2,
     &hl\ne0 .
 \end{cases}
\]
We claim $\|(T^h-I)z_l\|^2\le H_{h,l}$. For $l=0$ the off-diagonal
characters of $\bar c_1c_2$ give the assertion directly. For $l\ne0$
write $\gamma_{i,n}=\sum_a\bar v_{ia,n}v_{ia,n+1}$. The residual
$v_i(n+1)-\gamma_{i,n}v_i(n)$ has mean square
$\mathbb E(1-|\gamma_i|^2)\le2\widehat N_i$ by the complex Lagrange
identity. The derivative of $\gamma_i$ has norm at most
$\sqrt{X_i}+2\sqrt{2S_i}$ because its unnormalized counterpart
is the zero phase character of $\bar c_i T c_i$.
Transport from $n$ to $n+l$ by multiplying $|l|$ consecutive
$\gamma_i$ (conjugated on a backward path). Since $|\gamma_i|\le1$,
the norm of the accumulated vector error is at most
$|l|\sqrt{2\widehat N_i}$, and the first difference of this product
has norm at most $|l|\|\partial\gamma_i\|$.

Replace both vectors in $z_l$ by their unit versions at cost at most
$\sqrt S$ in norm. Transport the second vector back as above.
The unit version of $z_0$ has norm at most one at each site and its
first difference has norm at most $\sqrt Z+2\sqrt S$. The product
rule, telescoping and $\|T^h-I\|\le2$ now give a bound on
$\|(T^h-I)z_l\|$ of
\[
 2\sqrt S+2|l|\sqrt{2\widehat N_2}
       +|h|(\sqrt Z+2\sqrt S+|l|\|\partial\gamma_2\|).
\]
Shifting $n$ and conjugating gives the same bound with band one
transported instead. Average the two bounds and use
$(\sum_i\|\partial\gamma_i\|^2)^{1/2}\le\sqrt X+2\sqrt{2S}$.
The resulting square is $H_{h,l}$. All unit vectors introduced at
zeros disappear from the original energy.

\paragraph{The shifted Fourier rectangles.}
For $a<b$ write the physical fields on the two lines as $U,V$.
The selection rule for the transverse characters retains only their
unmixed terms and $F$ of Proposition~\ref{B:tw:criterion}. It gives
exactly the same list of contractions as the independent phase average
at zero separation. In fact $t_b-t_a=t_d-t_c\ne0\bmod1$ forces
$(a,b)=(c,d)$ by hypothesis. Zero differences retain all contractions
of the internal densities. Repetitions within the tangent direction
remain in each physical product. Each mixed term changes $w_l$
to $w_{l+t_b-t_a}$ in the Gaussian rectangle, with the same factor
$w_h(-1)^{hl}$ as in \eqref{B:diag:row}. This follows by matching the
integer harmonic $h$ within the two lines and integrating in the
normal coordinate as in Section~\ref{B:sec:splitparallel}.

To bound the two same-band terms in $F$, use
\[
 \mathbb E|u_{ia,n}u_{ia,n+h}u_{ib,n+l}u_{ib,n+h+l}|
       \le \mathbb E x_{ia,n}x_{ib,n+l}.
\]
The exchanged product of the two band densities is bounded in the
same way by half the sum of the two same-band occupations. Its
coefficient in $F$ is $2\alpha=1$. With the two same-band terms
of coefficient $2$, this costs at most $5/2$ times the indicated
sum over $a<b$ and $i$. For any envelope even in $l$, summing in
$l$ replaces the sum over $a<b$ by half the sum over ordered
$a\ne b$ by translation. This gives the coefficient $5/4$ on $L_l$.

It remains to compare the opposite-band density products. Orient each
from band one on $a$ to band two on $b\ne a$. Before its coefficient
$\alpha(-1)^h$, each rectangle is
\[
 \AbrRea\mathbb E\,\bar z_{ab,l,n} z_{ab,l,n+h}
      =M_{ab,l}-\tfrac12\|(T^h-I)z_{ab,l}\|^2 .
\]
Replacement by $M_{ab,0}=\mathcal M_{ab}$ thus costs at most
$D_l'+H_{h,l}/2$ summed over oriented pairs. The retained constant
has the primitive coefficient
\[
 \sum_{h,l} w_h(w_{l+t}-w_l)(-1)^{h(l+1)}=s(R_t-J).
\]
This is also the direct overlap of two primitive rows with constant
coefficients, one shifted normally by $t/s$ and with the alternating
band character. This positive term keeps the split-band regions
where a same-band overlap can vanish.

For the general comparison an even envelope on the changed weight
is $\rho\,d_l$, where
$d_l=\pi(|l|+r)\exp[-\pi(|l|-r)_+^2/2]$ and $r=1/500$.
For the reflection average use $\rho^2 d_l$ with $r=1/25$ and
$d_l=\tfrac12\sup_{|x-|l||\le r}|w''_x|$. The retained primitive
coefficient is unchanged by reflection. In either case the error
before the factor $\rho$ or $\rho^2$ is at most
\[
 \sum_{h,l} w_h d_l\, [\,5L_l/4+D_l'/2+H_{h,l}/4\,].
                                                               \label{B:wd:sum}
\]

\paragraph{Rational verification of the widths.}
The right side of \eqref{B:wd:sum} is bounded by a positive linear
form in $(S,B,X,Z)$. To verify the constants, write each square of a
sum of square roots in terms of the four forms $S,N,X,Z$.
For nonnegative coefficients $a_j$ use
\[
 (\sum_j a_j\sqrt{L_j})^2
 \le(\sum_j a_j r_j)(\sum_j a_j L_j/r_j),\quad
 (r_1,r_2,r_3,r_4)=(3.23,5.28,2.63,.245).
\]
For example the coefficients for $D_l'$ are
$(1+\sqrt{2|l|},\sqrt{|l|},0,0)$ when $l\ne0$.
For the last case of $H_{h,l}$ they are
$(2+2|h|+2\sqrt2|l|+2|hl|,\,2|l|,\,|hl|/\sqrt2,\,|h|)$.
The largest coefficient of the resulting linear form relative to
\eqref{B:wd:budget} is below $487$ in the first calculation and $582$
in the reflection calculation. The code uses rational square-root and
exponential bounds. For $|l|=1$, $w''$ on the reflection interval
is positive with maximum at most $2\pi e^{-3/2}$. For $|l|\ge2$ it
is positive and decreasing to the right of $|l|-r$.
For either test, including signed multiplicities after folding to the
nonnegative quadrant, the omitted contribution beyond $h,l\le8$ is
bounded in each scaled coefficient by
$10^{10}\sum (1+h)^4(1+l)^6e^{-h^2-(l-.04)_+^2}<10^{-15}$,
where the sum is over the exterior of that box. The bound follows
from the displayed coefficients, and a geometric tail at each edge
is evaluated by the verifier. This proves \eqref{B:wd:energy} and
\eqref{B:wd:even}.

At equality $E=0$. In each band the site mass is one and $B_i=0$
fixes one occupied color at each site. The $l=1$ inequality
\eqref{B:wd:colors} makes that color constant along the row.
If the two bands were to choose different colors then their
$\mathcal M_{ab}=1$ would have strictly positive cost. On the same
line Theorem~\ref{B:ex:main} gives the balanced square at one common
label. Even rows satisfy $Q(\mathbf t)=Q(-\mathbf t)$ by the
physical inversion $(x,y)\mapsto(-x,-y)$ and reindexing $n\mapsto-n$
in the chirp. These observations finish both proofs. Taking an
infimum over compatible cell periods preserves the comparisons.
On a free prism with these slice restrictions and uniform axial
field, homogeneity on each slice and Jensen give the same minimum
density, attained by the constant axial extension.

\paragraph{Independent line phases and three equally spaced lines.}
For any finite set of offsets in the stated interval let
$\overline Q(\mathbf t)$ denote the physical energy additionally
averaged over independent constant phases on the lines, applying the
same phase to both bands on a line. Then \eqref{B:wd:energy} holds with
$\overline Q$ for \emph{any} transverse difference multiplicities.
The same replacement applies to \eqref{B:wd:even}.
Indeed the additional phase integral selects exactly the contractions
estimated in the proof, even when the physical translation average
by itself would retain others. It does not change $E$ or
$\mathcal M_{ab}$.

More generally the physical energy equals this independent phase
average if there is no quartet of occupied full Bloch labels whose
two label sums agree modulo the primitive torus but whose two
unordered multisets of line indices differ. This follows by applying
the full magnetic character to each physical quartic. It permits
repeated transverse differences while keeping every allowed
tangent repetition inside a matching pair of lines.

There is a physical sector with repeated transverse differences for
which this gives a pointwise conclusion. Take three circles at
$-t,0,t$ with $0<t<1/4$ and packets $U,V,W$ in that order.
The only additional character in the quartic is the one with
exponent $2\phi_V-\phi_U-\phi_W$ and its negative. Its coefficient is
\[
 \Lambda=\sum_{i=1}^2\Abrav{\bar U_i\bar W_i V_i^2}
    +\tfrac12\Abrav{(\bar U_1\bar W_2+\bar W_1\bar U_2)V_1V_2}.
\]
Consequently the exact minimum over the three constant phases, for
fixed physical packets, is $\overline Q(\mathbf t)-2|\Lambda|$.
In particular take $V$ supported only in band one and let either outer
packet be supported only in band two. The other outer packet can have
arbitrary complex rows in both bands. Here $\Lambda=0$ identically,
and Theorem~\ref{B:wd:main} and its equality classification hold for
$2t\le1/500$ despite the repeated transverse difference. Exchanging
band names gives the other choice. If the supports are
$d_-+H_p,d_0+H_p,d_++H_p$ with
$2d_0-d_--d_+\notin H_p$, full magnetic character orthogonality
gives $\Lambda=0$ even with arbitrary amplitudes in both bands on
all three complete cosets. Indeed the middle pair-sum set and the
outer pair-sum set are then disjoint. At nonzero $\Lambda$, the bound
\eqref{B:wd:energy} less $2s|\Lambda|$ is a lower bound valid at
the most adverse physical phase. The zero test on $\Lambda$ above
is a sufficient condition for transferring the phase-averaged result.

\section{Arbitrary binary interfaces, including half-turn resonance}
\label{B:sec:anywalls}

A second comparison holds up to maximal transverse separation. Use two
distinct lines at $0$ and $\tau$, $0<|\tau|\le1/2$, with any common
even row period $P$. On each row both bands choose the same one of
the two lines, with unit absolute value. The choice can change
arbitrarily from row to row. Each occupied site in each band has its
own arbitrary phase. Thus the two fields have total mass two and their
Fourier supports in the tangent direction can be complete. Write
$f_n\in\{0,1\}$ for the first line mask, $g=1-f$, and
$2m=\#\{n:f_n\ne f_{n+1}\}$. Here $m$ counts pairs of interfaces
on the periodic row.

\begin{AbrThm}\label{B:jw:main}
Every such field satisfies
\[
             \sqrt2\,P(Q_{1/2}-D)\ \ge\ m/9 .
\]
This includes arbitrary run lengths, rapidly varying phases in both
bands, any relative phase of the packets and the exact half-turn
resonance. For $m=0$ the one-line classification applies.
\end{AbrThm}
\begin{proof}
First consider the two unmixed packet energies. Their occupation
vectors are $(f,f)$ and $(g,g)$, so only the plus occupation
multiplier $G_+$ in \eqref{B:ex:amplitude} occurs. At $r=0$ the argument
of Section~\ref{B:sec:exchangediagonal} gives, for either packet $U$ on mask
$f$, the bound
\[
 sQ(U)\ge 2\langle f,G_+(T)f\rangle+
            c_z\|\partial(\bar u_1u_2)\|^2+\Gamma X_1,\qquad
 c_z=(2vp_\pi-p_0H_e)/4 .
\]
Here the supporting first-product multiplier retains the positive tangent $\Gamma X_1$.
The same bound holds for $g$. Put $g_j^+$ for the Laurent coefficient
of $e^{ijq}$ in $G_+(q)$, where $2G_+(0)=sD$. Summing the two masks,
their combined occupation correlations at shift $j$ equal
$1-P^{-1}\#\{n:f_n\ne f_{n+j}\}$. The count is at most $2m|j|$.
In each packet $\bar u_1u_2$ has unit modulus on the mask and vanishes
off it. The squared difference norm is at least $2m/P$ for each mask. Let $R$ be the number of constant-color runs of length at least two.
At shift two the exact count is $2R$, since a length-two interval
with a change at both steps has identical endpoints and there are
$2m-R$ such singleton runs. This saves $8g_2^+(2m-R)$ against the bound
$2m|j|$ for the two indices $j=\pm2$, with $g_2^+>0$.
Also $X_1$ summed over both packets is at least $4R/P$, since the
modulus of the nearest product has two jumps on each long run in
each band. Thus the combined saving is at least
$m\min(16g_2^+,8\Gamma)$. In total the unmixed energies satisfy
\begin{equation}
 sP[Q(U)+Q(V)-D]\ge -m
       \left[4\sum_{j\ne0}|j|(g_j^+)_+-4c_z-\min(16g_2^+,8\Gamma)\right]>-1.519\,m
                                                               \label{B:jw:self}
\end{equation}
for $m>0$. For clarity put $P_j=p_\pi$ at odd indices, $p_0$ at
even ones, $c_j=(1+(-1)^j/2)/2$, and $\ell_j=a_-$ at odd indices,
$-a_+$ at even ones. At $j\ne0$ the coefficient used here is
\[
 g_j^+=w_j(3/4+P_j/2)+2w_jc_j\ell_j
       -\mathbf1_{|j|=1}\sum_{k\ne0}w_kc_k\ell_k .
\]
For example, the $|k|=1$ correction cancels the $2w_1c_1\ell_1$
contribution at $j=1$. The rational moment program verifies
\eqref{B:jw:self} with the signed coefficients.

Write $A(h,l)=\#\{n:f_nf_{n+h}g_{n+l}g_{n+h+l}=1\}$.
Matching the integer density harmonics gives the mixed terms $F$
of Proposition~\ref{B:tw:criterion}. At $h=0$, the two same-band
densities give $4$ and the two opposite-band products give $1$
in each rectangle. The exchanged product can cost at most $1$
in absolute value, whatever the phases. Since $A(0,\pm1)=m$,
the $h=0$ part of $sPF$ is at least $4m(w_{1-\tau}+w_{1+\tau})$.
For any $l$, the number of residues with $f_n=1$ and $g_{n+l}=1$
is at most $m|l|$, by counting crossings in the specified direction.
Also $A(h,l)=0$ for $|h|=|l|=1$ because two incompatible choices
meet at one site. Hence all other mixed density harmonics together
lose at most $m B(t)$ for $t=|\tau|$, where
\[
 B(t)=6\left[\sum_{h\ne0}w_h\sum_{l\ge2}l(w_{l-t}+w_l)
                 +\sum_{|h|\ge2}w_h(w_{1-t}+w_1)\right].
\]
This bound uses all complex products before taking absolute values
on the nonzero harmonics.

If $t=1/2$, the two same-color pairs in $G$ must have the same
sum of shifted guiding indices. With respective separations $h,r$,
this requires opposite parity and gives two opposite-color endpoints
at integer displacement $\big(\big||h|-|r|\big|-1\big)/2$.
Their number of allowed residues is at most $m$ times this
displacement, by the same directional crossing bound. Taking the
three quartics in $2G$ in absolute value therefore costs at most
\[
 m\,3\sum_{h-r\ {\rm odd}}e^{-\pi(h^2+r^2)/4}
                  \frac{\big||h|-|r|\big|-1}{2}<.012m
\]
in the scaled energy. This includes the most adverse global relative phase.
For $t<1/2$ this term vanishes by its transverse character.

Finally $w_{1-t}+w_{1+t}=2v e^{-\pi t^2/2}\cosh(\pi t)$ is increasing
for $0\le t\le1/2$, since $\tanh(\pi t)\ge t$ there by concavity
and its endpoint values. $B(t)$ is also increasing. On each of the
sixteen intervals $[j/32,(j+1)/32]$, the program uses the left
endpoint for the gain and the right endpoint for the loss. The
difference after subtracting $1.519$ exceeds $1/9$, also after
subtracting $.012$ on the final interval. This proves the assertion.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{figures/transverse_width.pdf}
\caption{At left, four complete order-nine supports in the transverse
interval of Theorem~\ref{B:wd:main}. Tangent offsets may differ. At right,
the lower interface estimate before replacing it by $1/9$. The marked
half-turn value includes the coherent loss. The curves use the expressions
in the proof of Theorem~\ref{B:jw:main}.}
\label{B:fig:transwidth}
\end{figure}

The complementary half rows in Theorem~\ref{B:tw:walls} have $m=1$.
Their explicit energies show that the order $1/P$ in
Theorem~\ref{B:jw:main} persists at fixed nonzero separation. Conversely
a number of transitions proportional to $P$ now has a strictly
positive energy density cost, for arbitrary phases in this class.

\paragraph{A transverse resonance in the narrow interval.}
The independent phase average in Section~\ref{B:sec:transwidth}
has a precise limitation even when the offsets are very small.
Take three lines $-t,0,t$ with $0<t<1/4$, and in each band take the
three constant row coefficients $(i\varepsilon,1,i\varepsilon)/
\sqrt{1+2\varepsilon^2}$, $\varepsilon>0$. After collapsing the
guiding centres, the transverse character average on this progression
has row coefficient
\[
 c(\theta)=\frac{1+2i\varepsilon\cos\theta}{\sqrt{1+2\varepsilon^2}}.
\]
The physical average over turns in a common tangential cell has the
same quartic contraction rule because the first four harmonics
do not wrap around at these separations. Per band one obtains
\[
 \int (|c|^2-1)^2\,d\theta
 =\frac{2\varepsilon^4}{(1+2\varepsilon^2)^2},\qquad
 \sum_{a\ne b}|u_a|^2|u_b|^2
 =\frac{4\varepsilon^2+2\varepsilon^4}{(1+2\varepsilon^2)^2}.
\]
The ratio tends to zero. Both first differences of the collapsed
products vanish because the rows are constant in $n$. Thus no
positive universal coefficient controls this occupation mismatch by
the collapsed defects used in \eqref{B:wd:budget} when the three-term
transverse resonance is admitted. The coherent cancellation comes
from $(-t)+t=0+0$. This exhibits a limitation of the proof and makes
no claim of an energy improvement over the square. The next section handles arbitrary amplitudes on two shared tangent cycles
through order fourteen, using their internal mixed moments.

\section{Two shared tangent cycles at every transverse separation}
\label{B:sec:allshared}

Put $D=b+J/2$ and take $\alpha=1/2$. We use $H_p$ for the order-$p$
subgroup of one diagonal circle, as in Section~\ref{B:sec:sharedperiod}.
Packet masses below are squared $L^2$ norms with cell-average measure.

\begin{AbrThm}\label{B:as:main}
Let $2\le p\le14$. On any compatible magnetic cell, let both fields have
relative Bloch support in $(d_A+H_p)\cup(d_B+H_p)$. Allow the two translates
to have any tangent displacement and any transverse separation
$0\le\tau\le1/2$. At total mass two, every pair of complex coefficient
vectors satisfies $Q_{1/2}\ge D$. Equality occurs precisely when the
bands have unit mass at one common relative label, up to their constant
phases. Both directions of the square diagonal are allowed.
For $0<\tau<1/2$ the same result holds with two different orders
$p_A,p_B\le14$. It also holds at $\tau=1/2$ for those different orders
if $2(d_B-d_A)\notin H_{p_A}+H_{p_B}$.
\end{AbrThm}

\begin{AbrLem}\label{B:as:split}
Let $U,V$ be the two line packets of any tangent periods on two distinct
parallel circles. Write $t_{iA},t_{iB}$ for their respective masses in
band $i$, and put
\[
 r=\tfrac12\min(t_{1A}+t_{2B},t_{1B}+t_{2A}),\qquad
 g(\tau)=\tfrac{3}{200\sqrt2}\sin^2(\pi\tau).
\]
At total mass two,
\[
 Q_{1/2}(U+V)\ge Q_{1/2}(U_1,V_2)+Q_{1/2}(V_1,U_2)
 \ge [D+g(\tau)]\big[(1-r)^2+r^2\big].
\]
In particular the competitor has energy strictly above $D$ whenever
$2r(1-r)<g(\tau)/(D+g(\tau))$.
\end{AbrLem}
\begin{proof}
The selection rule of Proposition~\ref{B:tw:criterion} removes terms
with an odd number of factors from $V$. Expand its $F$ and $2\AbrRea G$,
with the actual packet masses. Set $a=|U_1V_1|$ and $c=|U_2V_2|$
pointwise. After subtracting the two split energies the terms
$2(a^2+c^2)$ remain. The exchange term in $F$ is bounded below by
$-ac$ and the resonant terms in $2\AbrRea G$ by $-(a^2+c^2)-ac$ after
integration. Thus $(a-c)^2$ and the two nonnegative within-line
opposite-band products are retained. This proof includes the exact
half-turn. Theorem~\ref{B:tw:split} on each split field, scaled by
the square of its mass divided by four, gives the second inequality,
including zero masses by continuity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B:as:main}]
At zero transverse separation use the single-line result. For
$0<\tau\le1/500$ use Theorem~\ref{B:wd:main}. Assume now $\tau\ge1/500$
and $Q_{1/2}\le D$. At the half-turn with common order, the complete
coherent comparisons of Theorems~\ref{B:rep:main} and~\ref{B:ext:main}
already give the conclusion, including the equality case. In all
remaining cases in the statement the three pair-sum sets $A+A,A+B,B+B$
are disjoint, where $A,B$ denote the two tangent cosets. Below the
half-turn their transverse coordinates are distinct. At the half-turn,
the condition on $2(d_B-d_A)$ keeps the two internal sums disjoint.
Thus each internal packet moment is bounded by the same nonnegative
moment of the entire pair, regardless of repetitions within that packet.

Two degree-35 rational certificates give, for the whole pair,
\begin{align}
 C&=M_2+M_3+M_7 <1.069\,10^{-27},\nonumber\\
 H&=C+M_{11}+M_{15}+M_{26}<5.854\,10^{-15}.              \label{B:as:moments}
\end{align}
For $C$ take the certificate of Theorem~\ref{B:tw:bulk}, retaining the
degree-seven coefficient. For $H$ the additional rational certificate
in the source has 55 rows and a positive coefficient at order 26.
Expand the squared factors as in \eqref{B:sphere:cert}. For either file,
if $L$ is its certified floor and $c$ is the smallest of the indicated
moment coefficients after division by $1+E$, the corresponding sum
is at most $(D-L)/c$. In the second certificate $c>1.8294\,10^{-16}$
and $D-L<1.071\,10^{-30}$. The exact quotient bounds in
\eqref{B:as:moments} use unrounded rational coefficients and an upper
theta enclosure of $D$. In particular no estimate for a general high
moment is inferred from a bound on $M_2+M_3$ alone.

Let $q=10^{-7}$. The band masses satisfy $|t_i-1|<1.30\,10^{-15}$
by Theorem~\ref{B:tw:bulk}. If neither packet has mass at least $q$ in
both bands, the two deficient populations are in opposite bands,
so $r<q$ in Lemma~\ref{B:as:split}. Since $D<8/5$ and
$\sin(\pi\tau)\ge\sin(\pi/500)>3/500$, we have
$[D+g(\tau)](1-q)^2>D$. This contradicts the assumed energy.

Otherwise choose a packet $U$ with band masses $s_1,s_2\ge q$ and
$\max(s_1,s_2)\ge1/2$. If both qualify choose one of mass at least
one. If just one qualifies, use the population of the band deficient
in the other. Hence $s_1s_2\ge q/2$. Lemma~\ref{B:rep:product} and
the internal bounds in the proof of Theorem~\ref{B:ext:main} apply on
each individual line of order at most fourteen, irrespective of
the displacement between the lines. For the six-order and three-order
matrices these give
\[
 H(U)\ge Z_{\rm mis}/25000,\qquad
 \|W_C\|<13,\qquad W_C|_{(a,b),(b,a)}\ge (7/100)I\quad(a\ne b),
\]
where $Z_{\rm mis}=\sum_{a\ne b}|u_{1a}|^2|u_{2b}|^2$. Order one
embeds into order two. The normalized mismatch $Z_{\rm mis}/(s_1s_2)$
is less than $.003$ by \eqref{B:as:moments}. Select a label $a$
of largest band-one mass. Its normalized probability is at least
one minus the mismatch. The off-label fractions $u,v$ in bands
one and two therefore obey $u<.003$ and $v<.003/(1-.003)<1/300$.

Let $U_0$ be the two-band carrier at $a$, $U'=U-U_0$ and
$\ell=u(1-v)+v(1-u)$. Decompose the mixed product as in
\eqref{B:rep:refine}. The carrier column has zero output, the columns
with one off-label index lie in the two-column blocks and the remaining
columns have normalized squared norm $uv\le\ell/(2\cdot299)$. Thus
\[
 C(U)\ge s_1s_2\ell\left(\sqrt{7/100}-\sqrt{13/598}\right)^2
        \ge s_1s_2\ell/80 .
\]
Using $s_i\ge q$ and $1-u,1-v\ge299/300$ gives
\[
 h=\|U'\|_2^2=s_1u+s_2v\le\frac{80 C(U)}{q(299/300)}
 <9\,10^{-19}.
\]
The carrier mass exceeds $.49$. The primitive wave bound gives
$\|U_0\|_\infty<2$ and $\|U'\|_\infty\le(4/3)\sqrt{13h}<5\,10^{-9}$.

For the isolated carrier every ordered difference to the other packet
$V$ occurs once, and its reverse is distinct under the present pair-sum
condition. Formula~\eqref{B:ex:groupsineq} retains
$Z_{ab}/4+r_{ab}W_{ab}$ for each edge, with $r_{ab}=(R(b-a)-J)/2$.
Corollary~\ref{B:tw:many} gives
$r_{ab}\ge2(39/500)\sin^2(\pi\tau/2)$ by its theta estimate.
Concavity yields $\sin(\pi\tau/2)\ge\tau$. Since
$Z_{ab}+W_{ab}$ is the product of the two label masses, the surplus
over the cross term of $B$ in \eqref{B:ex:pop} exceeds
$3.0\,10^{-7} m_V$ whenever $m_V>0$. Perturbing the carrier in
\eqref{B:share:cross} costs at most
$(6\|U_0\|_\infty\|U'\|_\infty+bh)m_V<6.1\,10^{-8}m_V$,
including the change in $B$. Indeed the squared norm of the bilinear
map in that formula is pointwise bounded by
$(2+1/2)|U|^2|V|^2$, and the carrier is orthogonal to its remainder
in each band. The surplus is strictly positive. Applying
\eqref{B:ex:pop} inside both packets now contradicts $Q_{1/2}\le D$
if $m_V>0$. When $V=0$ the single-line equality classification
finishes the proof.
\end{proof}

\begin{AbrCor}[The fifteenth tangent order]\label{B:as:fifteen}
Theorem~\ref{B:as:main} continues to hold with the upper order limit
raised to fifteen, including the complete half-turn resonance.
\end{AbrCor}
\begin{proof}
Write $K=H+M_{19}+M_{23}+M_{31}$ and
$Y=K+M_6+M_{10}+M_{14}+M_{18}+M_{22}+M_{35}$. At energy at most $D$,
three nonnegative degree-35 certificates give
\[
 K<2.1\,10^{-14},\qquad Y<2.9\,10^{-9}.
\]
For $K$, combine \eqref{B:as:moments} with the three indicated odd
coefficients from Theorem~\ref{B:tw:bulk}. For $Y$, the $M_{35}$ bound
comes from that same original certificate. An additional 59-row
rational witness retains all five added even coefficients
simultaneously. For each disjoint set of orders use $(D-L)/c$
as above and add the bounds.

On $H_{15}$ the two-copy compression of \eqref{B:rep:lift} gives
$K\ge .003 Z_{\rm mis}$. For $W_C$ its norm is below $14$ and
each unequal-label two-column compression exceeds $.055 I$.
In the disjoint-sum proof of Theorem~\ref{B:as:main}, if the chosen
packet has order fifteen, its normalized mismatch divided by one
minus that mismatch is below $1/6000$. Thus $u,v<1/6000$.
The square of $\sqrt{.055}-\sqrt{14/(2\cdot5999)}$ is greater than
$1/26$. The same argument gives
$h\le26C/[q(5999/6000)]$ and $(4/3)\sqrt{14h}<5\,10^{-9}$.
The isolated-carrier comparison finishes this case. The split-packet
inequality applies at the remaining mass allocations. This also
proves the asserted different-order extension whenever the internal
sum classes are distinct.

At a true half-turn resonance the group is $G_{15,m}$ of order thirty.
The two choices of $m$ are related by the odd-order diagonal reflection
of Section~\ref{B:sec:tensorrows}. Using the actual complex magnetic
phases in that section, the two-copy compression on the full group
gives $Y\ge Z_{\rm mis}/5000$. Here the mismatch includes all labels
of both lines. The norm of $W_C$ is below 24 and its two-column
compression for any distinct labels exceeds $.055 I$. To reproduce
these finite bounds, use \eqref{B:share:gram} on the $27$ by $27$
reciprocal box of Lemma~\ref{B:rep:product}. The absolute weight is
bounded by $16$ in the fifteen-order sum. Including the outer magnetic
phase, the error per real or imaginary entry is less than 160 units
of $2^{-50}$. The Gaussian exterior is bounded by
$15\cdot5^{35}\,32\,4^{-169}<10^{-60}$. After compression, subtract
twice the entry allowance times the group order in the symmetric
occupation metric. Rounded triangular factors followed by integer
row-sum inequalities verify positivity on every total-label block.
For $K$ on a single line the real unrotated entry allowance is
32 units. The group Hessian test of
Section~\ref{B:sec:tensorrows} gives a lower bound $10^{-6}$ on
each of its two symbols at every nonzero label, with coupling $1/2$.

The normalized group mismatch is at most $5000Y/(t_1t_2)$ with
$t_1t_2>1-10^{-14}$, so both off-label fractions are below $1/60000$.
The squared surplus in the two-column argument now exceeds $1/22$,
using $\sqrt{.055}-\sqrt{24/(2\cdot59999)}$.
It follows that $u,v<3\,10^{-26}$ from the original bound on $C$.
Aligning the independent phases at the common carrier gives distance
$d_2<10^{-12}$ from the balanced square by the distance formula in
Section~\ref{B:sec:tensorrows} and $|t_i-1|<1.30\,10^{-15}$.
The mass-centred quadratic energy gains at least $10^{-6}d_2^2$
(the two radial carrier directions also satisfy this bound).
The cubic error is at most $3(4/3)^2\sqrt{30}\,d_2^3<32d_2^3$
for nonzero $d_2$, and the quartic is nonnegative. Hence $d_2=0$.
This treats the repeated forward and backward differences without
decomposing their internal moments.
\end{proof}

\begin{AbrProp}\label{B:as:longer}
At either common order $p=16,17$ the square comparison and equality
classification hold at any separation with disjoint internal and
cross sum classes if some line carries at least $1/20$ of a mass unit
in each band. At $p=16$ they also hold for arbitrary populations on
both exact half-turn groups $2(d_B-d_A)\in H_{16}$ with
$\tau=1/2$.
\end{AbrProp}
\begin{proof}
Keep $K,Y$ from Corollary~\ref{B:as:fifteen}. In the first assertion
the internal two-copy test gives $K\ge2\,10^{-10}Z_{\rm mis}$ at
both orders. The norm of $W_C$ is below $15$ and its two-column
lower bound exceeds $.033I$. These are fixed finite matrices
of at most two indicated periods. At energy at most $D$ one may
choose a qualifying packet with $s_1s_2\ge1/40$, by the band-mass
argument in the proof of Theorem~\ref{B:as:main}. Since
$K<2.1\,10^{-14}$, the two off-label fractions are below $1/236$.
The squared surplus $(\sqrt{.033}-\sqrt{15/470})^2$ exceeds
$1/130000$. Hence
$h\le130000C/[(1/20)(235/236)]$ and
$(4/3)\sqrt{16h}<5\,10^{-9}$. For $\tau\ge1/500$ the same
isolated-carrier gain absorbs this error. The smaller spacings are
covered by Theorem~\ref{B:wd:main}.

For the second assertion reduce the order-35 weight in $Y$ to
$1/1000$, keeping all other moment weights equal to one, and denote
the resulting sum by $Y'$. The three rational certificates give
$Y'<2.76\,10^{-12}$. On each of $G_{16,0}$ and $G_{16,1}$,
a two-copy compression with all thirty-two labels gives
$Y'\ge2\,10^{-9}Z_{\rm mis}$. The three-order norm is below
$25$ and its two-column lower bound exceeds $.042I$. The normalized
mismatch divided by one minus itself is less than $1/700$.
With $u,v<1/700$, the squared surplus
$(\sqrt{.042}-\sqrt{25/1398})^2$ exceeds $1/210$.
The bound on $C$ now gives $u,v<2.3\,10^{-25}$, hence
$d_2<10^{-12}$. Both Hessian symbols exceed $10^{-6}$ at all
nonzero labels of both groups. The cubic coefficient at this order
is less than $32$. The distance argument in Corollary~\ref{B:as:fifteen}
proves the equality classification.

For the small internal eigenvalues, a real triangular-factor proposal
rounded to $2^{-48}$ is tested by arbitrary-precision integer matrix
multiplication. For the two complex groups, form the weighted Gram by
adding one-thousandth of the order-35 matrix to the fourteen-order
matrix, retaining Hermitian symmetry under rounding. A component
error of 164 units at scale $2^{-50}$ covers the sum and truncation.
After the group lift, round a complex triangular-factor proposal to
$2^{-49}$. Split each real and imaginary integer into three digits in
base $2^{16}$. Dot products of digit arrays and all partial sums
are exact integers within the $53$-bit significand, with the bound
checked separately on each block. Three integer divisions per
component to return the product to scale $2^{-50}$ cost less than
three units. The Hermitian diagonal-dominance test includes the
rounding error in every row. No uniform lower eigenvalue over
unbounded groups enters either argument.
\end{proof}

For example, at $p=16$ and $\tau=1/8$ a strict improvement would
require the smaller split-mass fraction $r$ of Lemma~\ref{B:as:split}
to satisfy
\[
  r_0<r<1/20,\qquad r_0=\tfrac12\big[1-\sqrt{1-2g/(D+g)}\big],
  \qquad g=3(\sqrt2-1)/800 .
\]
Here $0.00048588320<r_0<0.00048588321$. Indeed Proposition~\ref{B:as:longer}
forces the two deficient band populations onto opposite lines, giving
the upper bound. The split inequality gives the lower bound, with
strictness because the proposed energy is strictly below $D$.
These preceding bounds alone leave this window undecided.
Theorem~\ref{B:hi:finite} below excludes it in its entirety.

In particular, with a uniform axial field, a free prism whose slices
have the stated Bloch support has planar minimum density $D$ at mean
mass two. Homogeneity, Jensen's inequality and a constant axial
extension prove this for every height. Equality in the axial kinetic
term makes the minimizing fields constant along the axis in axial
gauge. The all-separation assertion refers to the tangent subgroup
order. The magnetic supercell containing a given pair of cosets can
have much larger flux. The following sections address intermediate
spacings and higher resonances and sharpen the unrestricted interval.

\section{Mixed Taylor coefficients and the unrestricted energy}
\label{B:sec:smalldef}
Write $D=D_{\rm sq}(1/2)$ and let $Q=Q_{1/2}$ at mean mass two.
For an integer $d$ put $S_d=\sum_{2\le j\le d,\ j\bmod4\in\{2,3\}}M_j$.
The orders in $S_d$ vanish on every aligned primitive square pair.
They are nonnegative on every competing pair.

\begin{AbrThm}\label{B:hi:bulk}
The unrestricted thermodynamic coefficient of the two-band LLL model satisfies
\[
      0\le D-D_*(1/2)< 2.485\,10^{-77}.
\]
For any periodic field, or stationary law in the class of
Theorem~\ref{B:tw:bulk}, with $Q\le D$, the following estimates hold
simultaneously. Set $C=M_2+M_3+M_7$ and
$K=C+M_{11}+M_{15}+M_{19}+M_{23}+M_{26}+M_{31}$. Then
\[
 \begin{gathered}
 C<2.78\,10^{-74},\quad K<1.56\,10^{-60},\quad S_{47}<8.13\,10^{-50},\\
 S_{55}<5.91\,10^{-45},\quad S_{59}<2.45\,10^{-42},\quad S_{63}<1.09\,10^{-39},\\
 S_{71}<1.98\,10^{-32},\qquad S_{79}<4.05\,10^{-25}.
 \end{gathered}
\]
\end{AbrThm}
\begin{proof}
Use the normalized inequality \eqref{B:sphere:cert}. In each of its
three polynomial channels the certificate is a sum of exact rational
terms $w t^k\prod_j(1-t/a_j)^2$ with $w\ge0$ and rational $a_j>0$.
An additional channel records nonnegative Laguerre moment weights.
The search objective is the slack of those factors on the square's
actual reciprocal shells. It can be evaluated to high precision
without subtracting two energies of order one. A rational number
near a shell is only a proposed contact. The proof expands the
factors, computes their residual $E$ from \eqref{B:sphere:aux}, and
uses the exact origin value divided by $1+E$. No precision claim
about the search is needed.

The first file has degree 79 with 120 nonnegative rows and gives
$2.4845588707\,10^{-77}<D-d_0<2.4845588708\,10^{-77}$, and in particular $D_+-d_0<2.485\,10^{-77}$. A second degree-79 witness with 145 rows retains
every order $j=2,3\bmod4$ through 79 with strictly positive weight.
The two residuals are below $10^{-112}$ and $10^{-115}$, respectively.
For the square value we enclose $\pi$ by Machin's alternating series,
$e^{-\pi}$ by a positive Taylor sum for $e^\pi$ and reciprocal
enclosures, and the two theta sums through index twelve. The one-sided
Gaussian tail is bounded by $2q^{169}/(1-q)$ for $q=e^{-\pi}$.
Directed rounding for these scalar enclosures uses $520$ binary places.

To retain many moment orders at once, start from a positive square
basis $Ax=b$ of the Laguerre equations. Here the $40$ even self
equations and $80$ exchange equations give a $120$ by $120$ basis.
The extra unit column $e_j$ for moment $j$ may receive any weight
$h_j$ while the old coordinates are shifted by $-h_jA^{-1}e_j$.
For $k$ additions allocate less than $1/k$ of the positive step
to the first active boundary in each direction. Summing the
directions then leaves each old coordinate positive. The enriched
file contains the resulting rows and the rational checker measures
the residual after all weights have been rounded.

For any retained set $I$, let $c_I$ be the smallest of its exact
moment weights, including the force at orders 2 and 3. If $D_+$ is
the upper theta enclosure and $d_0=P_+(0)/(1+E)$, then
$\sum_{j\in I} M_j\le(D_+-d_0)(1+E)/c_I$. All entries of the
display follow by this test with outward rounding. The upper
comparison $D_*\le D$ is the square trial. The same certificate
applies at arbitrary cell shape and flux and then to stationary
laws by the periodization argument after \eqref{B:sphere:cert}.
\end{proof}

\section{Two arbitrary tangent packets and full two-dimensional cells}
\label{B:sec:cohcells}
Set $H_p=\langle(1,1)/p\rangle$ in the relative Bloch torus.
For the tables write
\[
 G_{p,r,j}=H_p+\langle(1/r+j/(pr),\ j/(pr))\rangle,\qquad
 R_{a,b}= (a^{-1}\AbrZ/\AbrZ)\times(b^{-1}\AbrZ/\AbrZ).
\]
A group can be translated as a whole. Both directions of the square
diagonal are equivalent. The tangent order $p$ is the order on one
line and may be much smaller than the flux of the ambient cell.

\begin{AbrThm}\label{B:hi:finite}
At any transverse and tangent displacement, on two cosets of the
same $H_p$ with $1\le p\le 23$, arbitrary complex amplitudes in
both bands obey $Q\ge D$. For distinct tangent orders at most 23
the same conclusion holds at $0\le\tau<1/2$ and at $\tau=1/2$ if
$2(d_B-d_A)\notin H_{p_A}+H_{p_B}$. In all cases equality at mass
two consists of the two unit-mass square waves at one common
relative label, with independent phases.

The same minimum and equality statement hold on the entire groups
$G_{16,3,j}$, $j=0,1,2$, and $R_{6,8},R_{6,10},R_{6,12}$.
The three lines in $G_{16,3,j}$ have the exact transverse resonance
$0+2/3=1/3+1/3$. Both bands may occupy all 48 labels with arbitrary
amplitudes. The rectangles allow all $48,60,72$ sections,
respectively, in each band on the corresponding aligned magnetic
cell. The common boundary phases may be translated. In each
rectangle $d=(1/2,1/2)$ belongs to its character group since both
side lengths are even.
\end{AbrThm}

\begin{proof}
For a group of labels write $x,y$ for the two coefficient vectors
and $Z=\sum_{a\ne b}|x_a|^2|y_b|^2$. The two-copy test
\eqref{B:rep:lift}, with all physical magnetic phases, gives
$S_d\ge\lambda Z$ with the following bounds. On disjoint sums the
test in the first rows is applied to one internal packet only.
Translations and square reflection identify the two half-turn
registries at odd $p$ as in Section~\ref{B:sec:tensorrows}.

\begin{center}\small
\begin{tabular}{lrr}
Group & Largest order $d$ & Certified $\lambda$\\ \hline
$H_{18},H_{19}$ & 47 & $10^{-6}$\\
$H_{20},H_{21}$ & 59 & $10^{-6}$\\
$H_{22},H_{23}$ & 71 & $10^{-8}$\\
$G_{17,2,0}$ & 55 & $1/10$\\
$G_{18,2,0},G_{18,2,1}$ & 55 & $1/1000$\\
$G_{19,2,0}$ & 59 & $1/4000$\\
$G_{20,2,0},G_{20,2,1}$ & 59 & $10^{-8}$\\
$G_{21,2,0}$ & 63 & $10^{-10}$\\
$G_{22,2,0},G_{22,2,1}$ & 71 & $2\,10^{-10}$\\
$G_{23,2,0}$ & 79 & $2\,10^{-10}$\\
$G_{16,3,j}$, $j=0,1,2$ & 55 & $1/20$\\
$R_{6,8}, R_{6,10}$ & 47 & $1/20$\\
$R_{6,12}$ & 55 & $1/20$\\
\end{tabular}
\end{center}
In every listed group $\|W_C\|<600$, its two-column compression on
any unequal pair is at least $10^{-4}I$, and both constrained square
Hessian symbols exceed $10^{-8}$ at every nonzero group label.
For $H_{16},H_{17}$ use the previous $K\ge2\,10^{-10} Z$,
$\|W_C\|<15$ and two-column bound $.033I$ of
Proposition~\ref{B:as:longer}. The pre-existing smaller groups also
satisfy the weaker constants used below, with their corresponding
internal Taylor tests from Section~\ref{B:sec:allshared}.

First suppose $\tau\ge1/500$ and the three pair-sum sets are
disjoint. If $Q\le D$, Lemma~\ref{B:as:split} and the mass argument
in Theorem~\ref{B:as:main} supply an internal packet $U$ with
$s_i\ge q=10^{-7}$ and $s_1s_2\ge q/2$. Its internal moment sum
is bounded by the corresponding full sum. In every internal row
of the table Theorem~\ref{B:hi:bulk} gives
$z=Z/(s_1s_2)< 1/(10^7+1)$. The same estimate holds at orders
sixteen and seventeen using $K$ and below them using the enriched
bounds on the subsets of $S_{47}$. Take a label of largest mass in
the first band and let $u,v$ be the off-label fractions in the two
bands. Since $1-z$ is the scalar product of the two normalized
probability vectors, $u\le z$ and $v\le z/(1-z)$. Both fractions
are less than $10^{-7}$.

Set $\ell=u(1-v)+v(1-u)$. The mixed tensor with one off-label
index has squared norm $s_1s_2\ell$ and uses at most two columns
per fixed sum. The tensor with two off-label indices has squared
norm $s_1s_2uv$ with $uv\le\ell/[2(10^7-1)]$.
The aligned carrier column has zero output. The triangle inequality
for the square root of the positive Gram gives
\[
 C(U)\ge s_1s_2\ell
 \left(\sqrt{10^{-4}}-\sqrt{600/[2(10^7-1)]}\right)^2
 >s_1s_2\ell/62500
\]
when $\ell>0$. Thus $h=s_1u+s_2v\le63000C(U)/q$.
Write $U=U_0+U'$ at this carrier. Using the primitive wave supremum,
$\|U_0\|_\infty<2$ and $\|U'\|_\infty\le(4/3)\sqrt{(p-1)h}$.
These errors are smaller than the bounds in the proof of
Theorem~\ref{B:as:main}. That isolated-carrier comparison excludes
$m_V>0$. For smaller spacings use Theorem~\ref{B:wd:main}; for
$\tau=0$ use the complete single-line comparison.

In a complete group from the table one instead bounds the
\emph{whole} product by $S_d$. Now $s_i=t_i$ and
$t_1t_2>1-10^{-14}$ by Theorem~\ref{B:tw:bulk}. Again
$Z/(t_1t_2)<1/(10^7+1)$, with the row-specific moment and
$\lambda$. The same two-column estimate gives
$u,v\le63000C/(t_1t_2)$. Align both constant phases at the carrier.
The squared distance to the balanced square is bounded by
$2(1+\delta)f+2(\delta+2f)^2$, where $f=\max(u,v)$ and
$\delta=1.30\,10^{-15}$. This follows by comparing the carrier
amplitudes $\sqrt{t_i(1-f_i)}$ with one. Thus $d_2<10^{-12}$.
The mass-centred Hessian controls $10^{-8}d_2^2$, including the
radial carrier directions. The cubic has absolute value at most
$3(4/3)^2\sqrt{|G|}\,d_2^3<50d_2^3$, and the quartic is
nonnegative. This forces $d_2=0$. The previous half-turn theorems
supply the groups up to order sixteen. At the half turn for equal
orders, the two possible registries exhaust $2(d_B-d_A)\in H_p$.
This proves the classification, including the entire formerly
undecided $p=16$, $\tau=1/8$ split-mass window.
\end{proof}

\paragraph{Enclosures of the coherent matrices.}
In \eqref{B:share:gram}, let $L$ be an even common denominator and
$w_d(q)=e^{-\pi |q|^2}\sum_{m\in I}L_m(2\pi |q|^2)$ for the chosen
orders. Write each index difference $(a-c)/L$ as a representative
in $[0,1)^2$ plus $h\in\AbrZ^2$. Shifting the Gaussian sum multiplies
it by $e^{-2\pi i h\wedge v/L}$, $v=(a+c-S)\bmod L$ where $S$ is
the physical pair sum in grid units. All label-dependent phases
in \eqref{B:share:gram} are included before the lift. For
$|q|^2\ge192$ use $|e^{-t/2}L_m(t)|\le5^m e^{-t/4}$.
The omitted absolute sum is at most
$9|I|5^{\max I} e^{-3\pi\,192/8}<2^{-102}$ for the listed orders.
Indeed the remaining Gaussian $e^{-\pi |q|^2/8}$ has translated
two-dimensional sum below $9$. The square reciprocal box of radius
17 includes all the retained points.

The program encloses the weighted Laguerre recurrence directly on a
$2^{-900}$ lattice, rounds its final sum to $2^{-60}$ and checks
its width there. The trigonometric intervals have component error
below $2\cdot2^{-60}$. With $k$ moment orders, the accumulated
component error at the matrix scale $2^{-50}$ is at most
$2[2+4(k+1)]35^2/1024+3<512$. It subtracts $2\cdot512|G|$
units in the symmetric tensor metric. The norm bound for the
positive three-moment Gram follows from its trace, and the
two-column bounds use exact two-by-two minors. The small eigenvalue
certificates use integer digits of base $2^{12}$ in rounded
triangular factors of precision $2^{-49}$. All partial sums in
the digit dot products fit into the exact binary64 integer range,
as checked on each block. Integer residual diagonal dominance
after the rounding allowances certifies the inequalities. The
Hessian uses the separate theta-symbol test of
Section~\ref{B:sec:tensorrows}. None of the tabulated eigenvalues
is used for other periods.

\begin{AbrCor}\label{B:hi:onebounded}
Suppose one packet has tangent order $p\le23$ and its two band masses
satisfy $s_1s_2\ge10^{-16}$. The other packet may have arbitrary
tangent order and arbitrary complex amplitudes. For every
$0\le\tau<1/2$, and at the half turn when the internal pair-sum
classes are disjoint, $Q\ge D$ with the same equality statement.
\end{AbrCor}
\begin{proof}
It suffices to consider disjoint sums and $\tau\ge1/500$. Apply the
internal estimate to the specified packet with $s_1s_2\ge10^{-16}$.
The estimates for $K,S_{47},S_{59},S_{71}$ in Theorem~\ref{B:hi:bulk}
still give $Z/(s_1s_2)<1/(10^7+1)$ at its order. The preceding
argument gives $h\le63000C/(5\,10^{-17})$, since $s_i\le2$. The carrier mass exceeds
$10^{-8}$ by $s_1+s_2\ge2\sqrt{s_1s_2}$. Its cross gain against the arbitrary other packet is
at least $2(39/500)(1/500)^2\,10^{-8}m_V$. The perturbation costs
at most $(6\|U_0\|_\infty\|U'\|_\infty+bh)m_V$, strictly
smaller by the bounds just obtained. If the other packet vanishes
use the single-line equality classification.
\end{proof}

\section{One slowly varying row phase and an arbitrary second line}
\label{B:sec:softpair}
Fix two distinct transverse offsets $0,\tau$ with $0<\tau\le1/2$.
Let $u_n,v_n\in\AbrC^2$ be the row coefficients of the two lines in
\eqref{B:diag:waves}, with the fixed chirp and the alternating band
sign already in the basis. Include all tangent registrations in the
coefficients and pass to a common period $P$. Write
$m_U=\AbrE_n|u_n|^2$, $m_V=\AbrE_n|v_n|^2$ and $m=m_U+m_V$.
Empty lines are covered by the single-line theorem. The following
bound tests an occupied line against a second line of any tangent
order. It controls winding through the changes of the row phase
increment.

\begin{AbrThm}\label{B:soft:pair}
Choose $a=(a_1,a_2)$ with $|a_i|^2=\AbrE_n|u_{i,n}|^2$ and a periodic
unit-modulus sequence $e^{i\Phi(n)}$. Write
$e_n=e^{-i\Phi(n)}u_n-a$ and
$\epsilon_r=\|e\|_{L^r_n}/\sqrt{m_U}$ for $r=4,\infty$.
Take real lifts $\theta_n$ of the successive phase increments,
choosing successive differences in $[-\pi,\pi]$ consistently over a
period. Put $k_r=\|\theta_n-\theta_{n-1}\|_{L^r_n}$ for $r=2,\infty$
and $R_V=(\AbrE_n|v_n|^4)^{1/2}/m_V$. Set
\[
 T=\min\{2\epsilon_\infty+\epsilon_\infty^2+k_\infty,\;
          R_V(2\epsilon_4+\epsilon_4^2+k_2)\},\qquad
 g_0(\tau)=
 \begin{cases}
 (78/500)\sin^2(\pi\tau/2),&0<\tau<1/2,\\
 37/2000,&\tau=1/2 .
 \end{cases}
\]
For arbitrary complex rows $v_n$ and relative phase of the two lines,
\begin{equation}
 Q_{1/2}(U+V)-Dm^2/4\ \ge\ [g_0(\tau)-100 T]m_Um_V .
 \label{B:soft:bound}
\end{equation}
In particular $100T<g_0(\tau)$ excludes two nonempty lines at or
below the square. The constants are independent of both periods.
\end{AbrThm}

\begin{proof}
Extend $\Phi$ piecewise linearly by $\Phi(n+1)-\Phi(n)=\theta_n$,
with its chosen initial phase, and compare the mixed quartic
$F+2\AbrRea G$ of Proposition~\ref{B:tw:criterion} to the same
quartic for the constant row $a$ and the rows
$\widetilde v_n=e^{-i\Phi(n+\tau)}v_n$.
If $\theta_{n+P}=\theta_n+2\pi w$, the new rows have multiplier
$e^{-2\pi i w\tau}$ over $P$. On a compatible magnetic cell
$\tau$ is rational. A finite cover makes them periodic and preserves
the original cell averages. Constant band phases can be absorbed in
$a$. Each comparison preserves the four line populations.

Here is the phase estimate for the mixed quartic. In each monomial,
integration in the tangential coordinate equates the real sums of
the two incoming and the two outgoing guiding indices. Call the
common midpoint $c$ and the two pair separations $h,r$. For fixed
$h,r$ the remaining average runs through integer translates of $c$.
Integration of the four normal Gaussians gives the factor
\[
 s^{-1}\exp[-\pi(h^2+r^2)/4],\qquad s=\sqrt{2}.
\]
Indeed the four centres are $(c\pm h/2)/s,(c\pm r/2)/s$.
The integral of the common Gaussian in the mean coordinate is
$s\int_\AbrR e^{-4\pi x^2}\,dx=1/s$. The fixed chirps and band
characters have modulus one. For each monomial $h,r$ range in
fixed translates of $\AbrZ$, with a possible parity restriction.

Write $A_d(c)=\Phi(c+d/2)+\Phi(c-d/2)-2\Phi(c)$.
At $c+x,c-x$ the two slopes differ by at most $2x+1$ successive
increments in the sense of summing at most $\lfloor 2x\rfloor+1$
translated first differences of $\theta$. The triangle inequality in
the integer-translate $L^r$ norm, for $r=2,\infty$, gives
\[
 \|A_d\|_r\le k_r(d^2/4+|d|/2).
\]
The net phase of a monomial is $A_h-A_r$. Linear phase increments,
including a constant nonzero slope, cancel exactly. First replace
the two occurrences of $a+e$ by $a$, then remove this net phase.
The two remaining factors are translates of entries of
$\widetilde v$. Their mean absolute product is at most $m_V$ by
Cauchy--Schwarz. This bounds the amplitude error per site average by
$(2\epsilon_\infty+\epsilon_\infty^2)m_Um_V$. Using H\"older with four
exponents $4$ gives the alternative
$R_V(2\epsilon_4+\epsilon_4^2)m_Um_V$. For the phase error use
$|e^{it}-1|\le |t|$, with either the supremum estimate or H\"older
with exponents $2,4,4$. Thus in the two estimates the multiplicative
curvature factors are $k_\infty$ and $R_V k_2$, respectively.

The sum of the absolute scalar coefficients in $F$ is $6$ and that in
$2\AbrRea G$ is $3$. In each translate of $\AbrZ$ the sum of
$e^{-\pi x^2/4}$ is below $3$, and the sum with the extra weight
$x^2+2|x|$ is below $9$. For the second estimate use
$(x^2+2|x|)e^{-\pi x^2/8}<3$ and Poisson summation. The translated
sum of $e^{-\pi x^2/8}$ is maximal at zero and less than $3$ by its
geometric Fourier tail. Summation of the phase and amplitude errors
therefore gives a bound $100 T m_Um_V$, since
$9\max(9,2\cdot3\cdot9/4)/\sqrt2<100$.

It remains to compare the flattening to $D$. Use the fixed-population
baseline $B(t_1,t_2)$ of \eqref{B:ex:pop} for each of the two original
unmixed lines. For $\tau<1/2$ every oriented edge from the flat
carrier is distinct and does not meet its reverse. Its surplus over
the cross term of $B$ is at least
$Z_{ab}/4+2(39/500)\sin^2(\pi\tau/2)W_{ab}$ by
\eqref{B:ex:groupsineq} and Corollary~\ref{B:tw:many}. Summing the edges
gives $g_0m_Um_V$. At the half turn an isolated carrier and the other
tangent group have coprime orders. For a reverse collision the
retained surplus is $-c_0 Z+h_0 W$ by \eqref{B:tw:halfgram}, where
$c_0=19/500$ and $h_0=3/40$. A noncolliding half-turn pair has at
least this surplus as well, by the two preceding bounds. Put
$X_A=t_{1A}-t_{2A}$ and $X_B=t_{1B}-t_{2B}$.
Then $Z+W=m_Um_V$, $Z-W=X_AX_B$, and the total baseline also
contributes $L(X_A+X_B)^2/4$, $L=b-J/2>3/4$. If $X_AX_B>0$
this last term is at least $LX_AX_B$, and if $X_AX_B\le0$ it is
nonnegative. In both cases the combined surplus is at least
$(h_0-c_0)m_Um_V/2=(37/2000)m_Um_V$.
This proves \eqref{B:soft:bound}.
\end{proof}

For example take $u_n=a\exp[i\pi j n(n-1)/P+i\lambda n]$, choosing
$\lambda$ for periodicity and $2|j|<P$. Its bond increment winds $j$
times and $k_\infty=2\pi|j|/P$. For $\gcd(j,P)=1$ every tangent
Fourier coefficient of this chirp has the same modulus. Indeed its
periodic autocorrelation at shift $h$ is a constant times
$\sum_{n=0}^{P-1}e^{2\pi ijhn/P}$, which vanishes unless $P\mid h$.
Thus the comparison holds even for a fully occupied tangent line
against arbitrary rows on the other line when
$200\pi|j|/P<g_0(\tau)$. At fixed spacing and bounded $R_V$, the
mean-square estimate also permits a vanishing fraction of phase slips
of bounded size. This includes rows with a large pointwise change of
increment on that exceptional set.

\begin{AbrCor}\label{B:soft:many}
Let finitely many occupied parallel lines have distinct transverse
coordinates with no antipodal pair. Suppose the full signed
difference sets associated to distinct unordered pairs of lines
are disjoint. For each pair choose either member as the first line
in Theorem~\ref{B:soft:pair}, and define $T_{ij}$ accordingly. Then
\[
 Q_{1/2}-Dm^2/4\ \ge\sum_{i<j}
 [g_0(\tau_{ij})-100T_{ij}]m_im_j .
\]
In particular all but one line may have slowly varying phase, with
unbounded and mutually noncoprime periods. If every bracket is
strictly positive, equality with the square requires concentration
on a single line and hence a balanced common label.
\end{AbrCor}
\begin{proof}
Nonzero transverse differences cannot meet internal differences.
The stated disjointness leaves only the individual line energies and
the pairwise $F$ terms. The nonantipodal part of the preceding proof
bounds each $F$ above its population cross baseline from below,
using only the chosen pair. Adding the single-line lower bounds
gives $B(t_1,t_2)\ge Dm^2/4$. A transverse progression with
$t_1+t_3=2t_2$ can have a genuine three-line contribution, as in
Section~\ref{B:sec:anywalls}. Such a contribution is retained in the
finite groups of Section~\ref{B:sec:cohcells}.
\end{proof}

For a free prism in a uniform axial field the same lower comparison
applies if almost every transverse slice belongs to one of the
square-minimizing classes proved here and straight square columns
are admissible. Integrate the homogeneous bound $Dm(z)^2/4$, use
Jensen at prescribed mean mass, and extend a planar minimizer
constantly for the reverse inequality. At equality the axial
covariant derivative vanishes, hence the field is independent of
height in axial gauge.

\section{A thermodynamic comparison from one locally affine line}
\label{B:sec:localrows}
The first line in Theorem~\ref{B:soft:pair} is compared with a single
amplitude vector. A thermodynamic comparison survives when this
vector varies by order one across a long period and can even vanish
on macroscopic intervals. The second line can be arbitrary.

\begin{AbrThm}\label{B:win:local}
Use two distinct parallel lines on any compatible cell, with separation
$0<\tau\le1/2$, even row period $P$ and arbitrary joint period after
a cover. Suppose $|u_n|,|v_n|\le A$ for the two band vectors on
each respective line. For any unit complex numbers $z_n$ of period
$P$ set
\[
 e=A^{-1}\AbrE_n|u_{n+1}-z_nu_n|,\qquad
 d=\AbrE_n|z_{n+1}-z_n|.
\]
The zero-amplitude case is immediate. For any even integer $l\ge2$
define $b_n^{(l)}=|u_n|^2+l^{-1}\sum_{i=0}^{l-1}|v_{n+i}|^2$.
At mean mass $m$ one has
\begin{align}
 Q_{1/2}(U+V)-Dm^2/4\ \ge {}&
  \tfrac D4\operatorname{Var}_n(b_n^{(l)})
  +g_0(\tau)\AbrE_n |u_n|^2|v_n|^2 \nonumber\\
 &-10^4 A^4(l^{-1}+le+l^2d).                     \label{B:win:main}
\end{align}
In particular, along any sequence with bounded $A$, normalized mass
two and $e,d\to0$, $\liminf Q_{1/2}\ge D$. No convergence or
regularity is required on the second line. If additionally
$\inf\tau>0$ and $Q_{1/2}\to D$, the same-site overlap
$\AbrE_n |u_n|^2|v_n|^2$ tends to zero. The result includes varying
spacings and exact half turns.
\end{AbrThm}

\begin{proof}
Choose a starting row $n$ uniformly. On its length-$l$ window, apply
the common affine phase $z_n^{-(j+t)}$ at real guiding index $j+t$,
choosing any argument of $z_n$ consistently. Each contributing
quartet has equal real pair sums, so its product is unchanged.
Freeze the first line at the constant vector $z_n^{-n}u_n$, keep
the gauged second line as it is, and repeat these two finite words
with period $l$. Evenness preserves both the original chirp and band
sign. A further transverse cover implements the rational offset.
The repeated pair is an admissible competitor with first line flat.
The $T=0$ case of \eqref{B:soft:bound} gives
\[
 Q^{(l)}_n\ge D(b_n^{(l)})^2/4
       +g_0(\tau)|u_n|^2 l^{-1}\sum_{i=0}^{l-1}|v_{n+i}|^2 .
\]

For clarity, compare this periodized energy directly with the full
row energy, averaged over $n$. Use the Gaussian equal-midpoint
formula in the proof of Theorem~\ref{B:soft:pair} for every monomial,
including the two unmixed quartics. Its total absolute coefficient
over all band and line assignments is at most
$3\cdot16/2=24$. For fixed $h,r$ pin the first row in the window.
All integer indices of the quartet differ from it by at most
$2+|h|+|r|$. At most $2(2+|h|+|r|)$ positions can leave the
window, and the error of replacing a wrapped monomial by the original
is at most $2A^4$ there. This estimate also works for separations
longer than the window. At other positions, telescoping gives
\[
 \AbrE_n |u_{n+i}-z_n^i u_n|
  \le A\,[i e+i(i-1)d/2],\qquad 0\le i<l.
\]
Indeed the local errors are $u_{j+1}-z_j u_j$ and each frozen-slope
error is at most $A|z_j-z_n|$. Replacing up to four factors costs
at most $4A^4(le+l^2d/2)$ after the start-point average. The
unchanged local energy, averaged over the window position and the
starting row, is exactly $Q$ by periodicity. The Gaussian sums used
above are bounded by $3$ unweighted and by $9/2$ with the extra
factor $|h|$, uniformly over translates.

Finally $\AbrE b_n^{(l)}=m$. The averaged overlap in the block bound
differs from the same-site overlap by at most $2A^4 l e$, since
$\big||u_{j+1}|^2-|u_j|^2\big|\le2A|u_{j+1}-z_j u_j|$.
The boundary coefficient is at most
$(24/\sqrt2)4(2\cdot9+2\cdot3\cdot9/2)$ and the interior
coefficient at most $(24/\sqrt2)4\cdot9$, each below $10^4$,
including the overlap correction for $g_0<1$. This proves
\eqref{B:win:main}. For the limit let even $l\to\infty$ with
$le+l^2d\to0$ (or first take the lower limit at fixed $l$).
When $\inf\tau>0$, $g_0$ has a positive lower bound.
\end{proof}

The common pointwise bound can be replaced in the lower-limit
statement by uniform integrability of the fourth powers
$|u_n|^4+|v_n|^4$ across the sequence, together with
$\AbrE|u_{n+1}-z_nu_n|\to0$ and $d\to0$.
Project each vector radially onto the complex Euclidean ball of
radius $A$. This projection is nonexpansive and commutes with the
unit phases, so the first-line transport error can only decrease.
For a uniformly bounded fourth moment, the change of the energy is
bounded by a constant times the sum of the $L^4$ truncation errors:
apply H\"older to each telescoped four-factor difference and sum its
absolutely summable Gaussian coefficients. The mass and the same-site
overlap converge uniformly under this truncation by Cauchy--Schwarz.
Take the sequence limit at fixed $A$ and then $A\to\infty$ in
\eqref{B:win:main}, dropping the nonnegative variance. In particular an
energy-improving thermodynamic sequence with a strict limiting
deficit cannot have a locally affine first line under these tail
bounds. This argument does not exclude sequences with a nonvanishing
transport defect on both lines.

For a concrete sequence take the first row to be
\[
 u_n=e^{i\pi jn(n-P)/P}\big(\cos(2\pi n/P),\sin(2\pi n/P)\big)
\]
on even periods, with integer $j=o(P)$. Choose $z_n$ as the bond
phase of the chirp. The first-line transport error before division
by $A$ is $2|\sin(\pi/P)|$ and $d=2|\sin(\pi j/P)|$. A single
constant band vector cannot describe this row over its whole period.
Here $|u_n|^2=1$. Against any uniformly bounded second row of mean
mass one, at fixed nonzero spacing the conclusion strengthens to
$\liminf Q\ge D+g_0(\tau)$. This example allows both components
of the first packet to change their populations substantially along
the same period.

\begin{AbrThm}[Removal of the amplitude and tail assumptions]\label{B:win:free}
Consider any sequence of normalized two-line cells, with arbitrary
row amplitudes and $0<\tau_j\le1/2$. If there are unit row phases
$z_n$ such that along the sequence
\[
   \AbrE_n|u_{n+1}-z_nu_n|\longrightarrow0,\qquad
   \AbrE_n|z_{n+1}-z_n|\longrightarrow0 ,
\]
then $\liminf Q_j\ge D$. If $\inf_j\tau_j>0$ and $Q_j\to D$,
then $\AbrE_n|u_n|^2|v_n|^2\to0$. The periods, registries and
occupations of the second line are unrestricted.
\end{AbrThm}

\begin{proof}
Take a subsequence realizing a finite lower limit of the energies.
Root the rows at a uniformly chosen index $n$, remembering its
parity to evaluate the two fixed chirps. In the normal slab
$|x-n/s|\le1/(2s)$ let $X_j$ be the nonnegative physical energy
density $(\rho_1^2+\rho_2^2+\rho_1\rho_2)/2$, sampled uniformly
in the slab and in one full tangential period. Its mean is $Q_j$.
For fixed $x$, the coefficient of each individual harmonic $n+t$
can be extracted by integrating the complex field over that period.
The frequencies of the two distinct lines do not coincide.
Jensen for its fourth power bounds the coefficient to the fourth
power by the average of $|\psi_i|^4$. The Gaussian at guiding
index $n+t$ has fourth power at least $e^{-2\pi}$ throughout this
slab for $t=0,\tau_j$. Therefore
\[
 |u_n|^4+|v_n|^4\le 8e^{2\pi}\AbrE[X_j\mid n].             \label{B:win:fourth}
\]
The numerical factor includes $|w|^4\le2\sum_i |w_i|^4$.
In particular the row fourth moments are bounded and their second
powers are uniformly integrable.

By tightness of every finite block, pass to a weak limit of the
entire rooted sequences of the two rows, the phases and the parity.
Tightness on the countable product follows by choosing compact
bounds in each coordinate with summable error probabilities.
Call the limiting stationary law $\mu$. Its mean mass is two, it
has finite fourth moments and, almost surely at all indices,
$u_{n+1}=z_n u_n$ and $z_{n+1}=z_n$. These last conclusions
follow by testing the nonnegative truncated transport errors.

For the energy lower limit, take a further subsequence with
$\tau_j\to\tau$ and one resonance type. In a unit tangential period
the extra cell turns multiply the second line by one common root of
unity. For $0<\tau_j<1/2$ its order is at least three. Every
quartic has relative phase harmonics of orders at most two, so its
average equals the average with an independent Haar circle phase.
At $\tau_j=1/2$ use the two equally likely signs. Use these
representations for $X_j$; they preserve its conditional mean in
\eqref{B:win:fourth}. The normal slab coordinate relative to $n$
and the unit tangential coordinate are uniform and independent.
After the common plane wave is removed, each physical field there
is a sum over translated rows. The localized coefficients for rows
at distance $|k|>K$ have $L^2$ norm of their total contribution
bounded by $C\sum_{|k|>K}e^{-c k^2}$, by the mass bound and
Minkowski. The finite sum depends continuously on the local
coefficients and on $\tau_j$. Thus the fields converge in law,
and so does $X_j$ to $X$ with the limiting offset and the same
phase average. Positivity gives $\AbrE X\le\liminf Q_j$. This
argument also treats a nonresonant sequence tending to a half
turn or to zero; its limiting phase average is kept throughout.

To bound $\AbrE X$, project each row of the \emph{limiting law}
radially onto the ball of radius $A$. This preserves its zero
transport errors. The block proof of \eqref{B:win:main} applies
verbatim with a stationary start-point law: the artificially
periodized block is an ordinary finite competitor and all row
translations have the same joint law with the shifted parity.
Apply it first at each rational $\tau_j$ with its fixed resonance
type and let $l\to\infty$. For these bounded rows the mean
energy converges continuously with $\tau_j$ by the summable
Gaussian bound, using the same phase average. Finally send
$A\to\infty$ in the limiting law. Its own fourth moments are
integrable, so the previous H\"older truncation estimate applies.
Writing $g=\lim_j g_0(\tau_j)$, this gives
\[
       \AbrE X\ge D+g\,\AbrE_\mu |u_0|^2|v_0|^2 .
\]
In particular $\liminf Q_j\ge D$ without any uniform integrability
hypothesis on the original fourth powers.

If $Q_j\to D$ and the spacings stay away from zero, then $g>0$,
$\AbrE X=D$ and the limiting overlap is zero. Furthermore
$X_j\ge0$, $X_j\Rightarrow X$ and $\AbrE X_j\to\AbrE X$. Truncation
at a fixed level and convergence of its expectation now give uniform
integrability of $X_j$ along the subsequence. Conditional means
inherit it: for $Y=\AbrE[X_j\mid n]$ one has
$\AbrE[Y\mathbf1_{Y>K}]\le2\AbrE[X_j\mathbf1_{X_j>K/2}]$.
By \eqref{B:win:fourth} the row fourth powers and hence their local
overlap are uniformly integrable there. Convergence of the
overlap expectation follows. Applying this to a subsequence
witnessing any putative positive limiting overlap proves the
assertion for the full sequence.
\end{proof}

\section{Necessary conditions on an infinite square certificate}
\label{B:sec:dualscreen}
A sequence of increasingly accurate finite lower bounds leaves open
whether its errors tend to zero. We give a direct test for an exact
infinite-degree candidate. Write $g(q)=e^{-\pi |q|^2}$ and
$t=2\pi |q|^2$. For a radial profile $f$ let
$f_j=\int_0^\infty e^{-t}L_j(t)f(t)\,dt$.
In the notation of \eqref{B:sphere:aux}, an exact exchange-channel
decomposition with zero exchange residual requires
\[
 f=\tfrac12-\tfrac12(P_+-P_-),\qquad
 f_j=(-1)^jR_j+c_j,\qquad R(t)\ge0,\quad c_j\ge0 .
\]
Here we test regular profiles for which the displayed integrals
exist. For the statement at the origin we assume absolute summability
of the moment coefficients and the usual Gaussian integrability of
$R$ and $f$ sufficient for evaluating the radial Fourier transform.
The examples below have polynomial growth.

\begin{AbrProp}\label{B:du:binomial}
The binomial transforms $b_n=\sum_{j=0}^n\binom nj f_j$ obey
\[
 b_n=\frac1{n!}\int_0^\infty t^n e^{-t}R(t)\,dt+
            \sum_{j=0}^n\binom nj c_j\ \ge0 .
\]
In particular $2 f(0)\ge f_0\ge0$. A finite sum
$f(t)=\sum_{\omega}p_\omega(t)e^{i\omega t}$ with polynomial
$p_\omega$ and distinct real frequencies cannot have this
decomposition if any nonzero frequency occurs with a nonzero
coefficient.
\end{AbrProp}
\begin{proof}
The finite binomial identity
$\sum_{j=0}^n(-1)^j\binom nj L_j(t)=t^n/n!$
gives the formula without an interchange of infinite sums.
At zero, the radial Fourier transform gives
$f(0)=\frac12\int e^{-t/2}R(t)\,dt+\sum c_j$, whereas
$f_0=\int e^{-t}R(t)\,dt+c_0$. This proves the origin tests.

For the final assertion consider $B(y)=\sum b_n y^n$. For small
$|y|$ the Laguerre generating function gives
\[
 B(y)=\frac1{1-2y}\int_0^\infty
       e^{-t(1-y)/(1-2y)} f(t)\,dt .
\]
For $e^{i\omega t}$ this is
$[1-i\omega-(1-2i\omega)y]^{-1}$. Polynomial factors give higher
order poles at the same location, as follows by integrating each
monomial or differentiating in $\omega$. The leading pole cannot
cancel within a nonzero polynomial since its location is different
from $1/2$. Distinct real frequencies give distinct poles. Every
nonzero frequency contributes a nonreal pole of modulus
$\sqrt{(1+\omega^2)/(1+4\omega^2)}<1$. The only possible real
pole from the frequencies is at $1$. This is impossible for a
rational function with nonnegative Taylor coefficients: at its first
radius $r$ of convergence a singularity must occur at the real
point $r$. Indeed, if the function were analytic there, monotone
convergence from below gives all Taylor derivatives as sums at $r$.
Expanding at $r$ and using nonnegative terms would then give
convergence of the original series at $r+h$ for small $h>0$.
\end{proof}

\paragraph{An explicit contact construction that fails the origin test.}
Let
\[
 \Psi(t)=2+\tfrac3{10}L_1(t)-\tfrac1{20}L_3(t)
 =\tfrac94-\tfrac3{20}t-\tfrac3{40}t^2+t^3/120 .
\]
Its minimum on $[0,\infty)$ is $(162-30\sqrt{15})/120>0$.
Put $a=4D/9$, $\operatorname{sinc}(x)=\sin(x)/x$ with value one at
zero, and for $\lambda\ge0$ set
\[
 h_\lambda(t)=\sin^2(t/4)+a e^{-\lambda t}\operatorname{sinc}^2(t/2),
 \qquad P_+=\Psi h_\lambda,\quad P_-=\Psi(1-h_\lambda).
\]
These are globally nonnegative since
$1-h_\lambda=\cos^2(t/4)[1-a e^{-\lambda t}\operatorname{sinc}^2(t/4)]$
and $a<1$. They attain $P_+(0)=D$, $P_+(4\pi n)=0$ for every
integer $n\ge1$, and $P_-(2\pi(2n+1))=0$ for $n\ge0$.
The self channel $1-\Psi/2$ contains only odd Laguerre orders,
which vanish identically on physical self products. This satisfies
all the primal square shell contacts in these two channels.

Nevertheless the exchange profile is
$f_\lambda=1/2+(\Psi/2)\cos(t/2)
       -a\Psi e^{-\lambda t}\operatorname{sinc}^2(t/2)$, with
$f_\lambda(0)=13/8-D$. Its zeroth Laguerre coefficient increases
with $\lambda$. To evaluate it at $\lambda=0$ use
\[
 \int_0^\infty e^{-xt}\operatorname{sinc}^2(t/2)\,dt
       =2\arctan(1/x)-x\log(1+x^{-2}) \quad(x>0),
\]
obtained by integration by parts or differentiating the Laplace
transform of $(1-\cos t)/t$. Its first three derivatives at $x=1$
give $\int e^{-t}\Psi(t)\operatorname{sinc}^2(t/2)\,dt
=9\pi/8-(12/5)\log2-7/120$. With $v=(4+2i)/5$, the other integral
is
$\int e^{-t}\Psi(t)\cos(t/2)\,dt
=\AbrRea(9v/4-3v^2/20-3v^3/20+v^4/20)$.
The rational enclosures in the source give
\[
 (f_\lambda)_0\ge (f_{\lambda=0})_0>0.0629,
 \qquad 2 f_\lambda(0)<0.0547 .
\]
Thus no choice of the remaining positive profile or moment weights
can complete this construction. This excludes a candidate for an
exact lower bound while leaving the physical energy comparison open.
For the unrestricted problem it is necessary either to control a
whole family of vanishing residuals or to prove a direct lower
bound on the remaining coherent occupations.

\section{Higher shared orders and the unrestricted interval}
\label{B:sec:morecycles}
Let $S_d$ and the groups $H_p,G_{p,2,j}$ have the meanings of
Sections~\ref{B:sec:smalldef} and \ref{B:sec:cohcells}.

\begin{AbrThm}\label{B:ins:finite}
At half coupling the unrestricted thermodynamic deficit satisfies
\[
                0\le D-D_*(1/2)<7.45\,10^{-108} .
\]
At every transverse separation and registration the square minimizes
on two cosets of a common tangent group of order at most 26, with all
complex amplitudes in both bands. When the three pair-sum classes
are disjoint, both orders may range independently up to 27.
The zero-spacing case is the single-line theorem. At mass two the
only finite-cell equalities in these two-line classes are the
balanced primitive square at a common relative label, up to the
two constant phases and the common symmetries.
\end{AbrThm}

\begin{proof}
The degree-103 rational sum of nonnegative rows supplied with the paper
has 156 rows. The verifier of \eqref{B:sphere:cert} expands every factor
as a rational polynomial, computes its residual $E$, and encloses
$D-P_+(0)/(1+E)$ between $7.44\,10^{-108}$ and $7.45\,10^{-108}$. The resulting interval for
$D_*$ applies to every flux and cell shape and then to stationary
laws by Theorem~\ref{B:pair:period}. An independently enriched degree-103
certificate retains every forbidden moment through order 103.
At energy at most $D$, the verified bounds used here are
\[
 \begin{gathered}
       C<7.75\,10^{-103},\qquad S_{83}<2.87\,10^{-51},\qquad S_{87}<6.72\,10^{-49},\\
       S_{95}<1.45\,10^{-41},\qquad S_{103}<4.1\,10^{-35} .
 \end{gathered}
\]
Here $C=M_2+M_3+M_7$. These are finite certificates with positive
residual allowance. An exact zero deficit does not follow by
extrapolation in the degree.

For the two-copy inequality $S_d\ge\lambda Z$ the new product
blocks have the following certified margins. All phases in repeated
difference classes enter before the product lift.
\begin{center}\small
\begin{tabular}{lrr}
Group & Largest order $d$ & Certified $\lambda$\\ \hline
$H_{24}$ & 83 & $10^{-10}$\\
$H_{25}$ & 83 & $5\,10^{-11}$\\
$G_{24,2,0},G_{24,2,1}$ & 87 & $2\,10^{-10}$\\
$G_{25,2,0}$ & 95 & $5\,10^{-11}$\\
$H_{26},H_{27}$ & 103 & $10^{-9}$\\
$G_{26,2,0},G_{26,2,1}$ & 103 & $10^{-11}$\\
\end{tabular}
\end{center}
The retained disk for $d>79$ has $|q|^2<256$, still contained
in the reciprocal box of radius 17. The tail allowance follows
from $9|I|5^d e^{-3\pi\,256/8}<2^{-102}$. For $d=103$ the
trigonometric unit is $2^{-64}$ and each final Gram-entry component
has error below $64\cdot2^{-50}$. All other cases use the allowances
in Section~\ref{B:sec:cohcells}. The integer verifier checks the
two-column margin $10^{-4}$, the norm bound $600$, and the
nonzero square Hessian margin $10^{-8}$ separately on each group.

For disjoint sums use the internal packet in Theorem~\ref{B:hi:finite}
with product of band masses at least $10^{-7}/2$. The corresponding
$S_d$ bound is strictly less than $\lambda\,10^{-7}/[2(10^7+1)]$.
In a resonant group the full normalized mass product exceeds
$1-10^{-14}$ and the threshold is instead
$\lambda(1-10^{-14})/(10^7+1)$. Thus the off-label fractions are
below $10^{-7}$ in both cases. The two-column argument of
Theorem~\ref{B:hi:finite} applies with the same constants; the verifier
also tests the supremum estimates at these larger group sizes.
It yields exactly one carrier at equality. At small transverse
spacing apply Theorem~\ref{B:wd:main}. The two registered even-order
groups at the half turn exhaust the possible common pair-sum
collisions, and one group suffices for odd order by reflection.
\end{proof}

\begin{AbrCor}\label{B:ins:bounded}
In Corollary~\ref{B:hi:onebounded} the tangent order of the specified
line may be as large as 27. Its two band masses must still have
product at least $10^{-16}$. The other tangent order is arbitrary
when the three pair-sum classes are disjoint.
\end{AbrCor}
\begin{proof}
For every new internal packet the corresponding moment bound is
less than $\lambda\,10^{-16}/(10^7+1)$. The two-column estimate
gives total off-carrier mass at most $63000C/(5\,10^{-17})$.
The contribution to the supremum error uses at most 26 off-carrier
modes. The rational checks give a strict margin in precisely the
isolated-carrier comparison of Corollary~\ref{B:hi:onebounded}.
\end{proof}

\section{Energy per added mass and finite row defects}\label{B:sec:insertion}
Fix half coupling, mass two, and a rational transverse separation
$0<\tau\le 1/2$. On the two diagonals with offsets $0,\tau$ allow all
tangent periods, registrations and complex coefficients. Denote the
two rows by $U,V$ as in Section~\ref{B:sec:softpair}. Let
$e_\tau(m)$ be the infimum of $Q(U+V)$ with $\AbrE|v_n|^2=m$,
$\AbrE|u_n|^2=2-m$. The tangent period may change when taking the infimum.

A finite row defect consists of two complex band vectors per row,
with $u_n=(1,1)$ and $v_n=0$ outside a finite integer interval.
It need not have mass two within this interval. The corresponding
magnetic waves have Gaussian tails in the normal direction and
remain periodic in the tangential direction. Insert one copy in an
even period $P$ and pad with the square background. Write $b_P$ for
its total mean mass, $Q_P$ for its quartic energy before normalization,
and $M=\sum_n |v_n|^2$ for its added mass on the second line. Define
\[
       \mathcal A=\lim_{P\to\infty}P(Q_P-Db_P+D).
\]

\begin{AbrThm}[Exact insertion criterion]\label{B:ins:slope}
The function $e_\tau$ is convex and symmetric about $1$, with
$e_\tau(0)=e_\tau(2)=D$. Its minimum can be approached with mass
$1/2$ in each of the four band and line positions. The one-sided
response obeys
\begin{equation}
 -D\le e_\tau'(0+)
   =\inf_{0<m\le2}\frac{e_\tau(m)-D}{m}
   =\inf_{\text{finite row defects},\ M>0}\frac{\mathcal A}{M}
   \le0 .                                                   \label{B:ins:eq}
\end{equation}
Consequently the comparison at every tangent period and this spacing
is equivalent both to $e_\tau'(0+)=0$ and to $\mathcal A\ge0$ for
every finite row defect. A strictly negative defect produces an
ordinary finite-cell strict counterexample after mass normalization.
\end{AbrThm}

\begin{proof}
For a fixed finite list of transverse offsets and bounded periodic
words, the row expansion in Section~\ref{B:sec:softpair} is absolutely
summable with a finite first moment of the diameter of a contributing
quartet. Indeed its coefficient at real pair separations $h,r$ is a
fixed phase times $s^{-1}\exp[-\pi(h^2+r^2)/4]$, $s=\sqrt2$.
Only equal real pair sums contribute. At a join of two words, at
most $2(2+|h|+|r|)$ translates of that quartet cross the join.
This gives a bounded total error per join for these fixed words.
At an isolated finite defect the grand-energy difference vanishes
on quartets entirely in the background. The number that can meet
the defect is bounded by its length plus twice the quartet diameter
plus four. Dominated convergence proves existence of $\mathcal A$
along even periods. All half-turn phase terms are included.

Take the infimum at a specified vector of four populations. Concatenate
long runs of any two fixed competitors, each of length a multiple of
its even word period. The four masses average exactly with weights
equal to the two length fractions and the energy has error $O(P^{-1})$.
Arbitrary real positive length fractions are obtained by approximation.
If necessary multiply each of the four resulting rows by a constant
to restore its target mass exactly. For a positive target the factor
tends to one, and a zero target has identically zero contributing
rows. The competitors used in this argument are fixed before sending
their run lengths to infinity. Their row coefficients are bounded,
so the rescaling changes the energy by $o(1)$. This proves joint
convexity in the populations, hence also convexity of $e_\tau$.
Swapping the physical bands permutes the populations. Inversion of
both physical coordinates followed by magnetic translation sending
guiding index $t+n$ to $\tau-t-n$ interchanges the two lines. The
row chirp and the band sign are even in the integer index. These
operations preserve the energy, after a cover if required.
Averaging the four images makes every population $1/2$. In particular,
if the original energy was strictly below $D$, long equal-length
runs give a finite strict example with these four populations.

Both endpoints follow from Theorem~\ref{B:ex:main}. The term quadratic
in each line in the expansion of Proposition~\ref{B:tw:criterion} is
nonnegative. Indeed the part of $2\AbrRea G$ that can decrease $F$ is
at most $\sum|z_i|^2+|z_1z_2|$ before averaging, with
$z_i=\bar U_iV_i$, whereas $F$ contains $2\sum|z_i|^2$.
Thus $e_\tau(m)\ge D(2-m)^2/4$. The first infimum and the bounds
in \eqref{B:ins:eq} now follow from convexity.

For a fixed defect $b_P=2+O(P^{-1})$. Normalize the two fields by
$\sqrt{2/b_P}$. The ratio of its excess to its second-line mass is
\[
 \frac{P(Q_P-Db_P+D)-DP(b_P-2)^2/4}{(b_P/2)M}
     \longrightarrow\frac{\mathcal A}{M}.
\]
Conversely, insert $L$ repetitions of any fixed mass-two periodic
competitor in a square background. The join estimate gives
$\mathcal A=LP_0(Q-D)+O(1)$ and $M=LP_0 m$, where $P_0$ is its
even period. Let $L\to\infty$ and take infima. This proves the
second equality.
\end{proof}

The sign criterion by finite row defects also applies to the
unrestricted $D_*(1/2)$ if the defect is allowed any finite
collection of rational transverse offsets. To see this, use
Theorem~\ref{B:pair:period} along square boxes of even integer side.
A strict bulk improvement survives on one of these boxes. A common
magnetic translation first aligns its holonomies, so that square
Bloch labels are rational. A further rational translation can place
every occupied line off the background diagonal, using a larger
compatible box. Insert long runs of this fixed word as above. The
join bound still holds for its finite list of transverse offsets,
with all exact resonances. Conversely a negative defect gives a
normalized periodic trial below $D$ on a sufficiently long repeat,
hence $D_*<D$. This equivalence is a sign test on arbitrarily long
finite defects. It supplies no upper bound on their lengths.

\section{A finite-mass comparison and sharp dilute coefficients}
\label{B:sec:dilution}
Keep the mass-two normalization and take $m=\AbrE|v_n|^2>0$ on the
second line. Write $q=Q(V)$, $S=(\AbrE|v_n|^4)^{1/2}$, and
\[
            h=Q(U)-D(2-m)+D\ge0 .
\]
If the two label sets are contained in cosets of $H_p,H_{p'}$,
respectively, put $g=\gcd(p,p')$. Tangent registration is arbitrary.
Here $p,p'$ describe the original packets, before passing to a
common cover. For a real transverse offset $t$ write
$L_t=\{k\in\AbrR^2/\AbrZ^2:k_1-k_2=t\bmod1\}$.

\begin{AbrThm}\label{B:ins:twoline}
For every finite two-line competitor one has
\begin{equation}
 Q(U+V)-D\ \ge\ h+q+\gamma_\tau m
       -40000\sqrt h\,\min\{S,\sqrt g\,m\}.                  \label{B:ins:two}
\end{equation}
The optimal diffuse coefficients for a free tangent period are
\[
 \gamma_t=
 \begin{cases}
 \displaystyle\min_{k\in L_t,\,\sigma=\pm1} A_\sigma(k),
       &0<t<1/2,\\
 \displaystyle\min_{k\in L_{1/2},\,\sigma=\pm1}
       (A_\sigma(k)-|B_\sigma(k)|), &t=1/2 ,
 \end{cases}
\]
where the blocks are those of \eqref{B:bl:symbol} at half coupling.
They satisfy
\begin{equation}
 \inf_{0<t<1/2}\gamma_t=(3J-b)/2
      =0.6617699630030\ldots,\qquad
        0.045240<\gamma_{1/2}<0.045241 .                     \label{B:ins:numbers}
\end{equation}
In particular $Q>D$ whenever $gm\le1.13\,10^{-10}$, at any distinct
spacing. Away from the exact half turn the sufficient interval is
$gm\le1.65\,10^{-9}$. Either line can be designated as the second.
For $m_j\downarrow0$ at a fixed spacing, the infimum of achievable
lower limits of $(Q-D)/m_j$ under $S_j^2=o(m_j)$ is exactly
$\gamma_\tau$. Along arbitrary varying spacings any sequence at or
below $D$ must satisfy
\begin{equation}
       \min\{S^2/m,gm\}\ge 4\gamma_\tau/(40000)^2,
       \qquad q\le Dm .
                                                               \label{B:ins:conc}
\end{equation}
\end{AbrThm}

\begin{proof}
The single-line coercivity \eqref{B:wd:budget} applied before averaging
says $s h\ge A/12+X_1/55+\|\partial(\bar u_1u_2)\|_2^2/20$.
Choose phases $p_{i,n}=u_{i,n}/|u_{i,n}|$ wherever possible, and
choose unit phases respecting the tangent multiplier at zeros.
Put $r_n=\bar p_{1,n}p_{2,n}$ and $b_n=\bar p_{1,n}p_{1,n+1}$.
For any two major amplitudes with squared moduli $x,y$,
$|\sqrt{xy}-1|\le |x-1|+|y-1|$. Hence
\[
 \||u_{i}|^2-1\|_2\le\sqrt{12s h},\qquad
 \|\partial b\|_2\le30\sqrt h,\quad
 \|\partial r\|_2\le25\sqrt h .
\]
For example the bond estimate is bounded by
$(\sqrt{55s}+4\sqrt{12s})\sqrt h$; the relative phase uses
$\sqrt{20s}$ in place of $\sqrt{55s}$. Lift the arguments $\theta_n$
of $b_n$ with $|\theta_{n+1}-\theta_n|\le\pi$. Then
$\|\partial\theta\|_2\le(\pi/2)\|\partial b\|_2<50\sqrt h$
when $h>0$, and the non-strict bound holds also at zero. Let $\Phi$
be piecewise affine with $e^{i\Phi(n)}=p_{1,n}$ and slope $\theta_n$
on $[n,n+1]$. In the second line put
\[
 \widetilde v_{i,n}
   =e^{-i\Phi(n+\tau)}\bar r_n^{\,i-1}v_{i,n}.
\]
This preserves both squared moduli. The rational offsets give an
admissible period after a cover, as in Section~\ref{B:sec:softpair}.

Compare the mixed quadratic expression $J_2(U,V)=F+2\AbrRea G$ with
$J_2(U_0,\widetilde V)$ for the flat row $U_0=(1,1)$.
For a fixed scalar monomial, first replace the product of the two
major moduli by one. Its unweighted $L^2$ error is at most
$2\sqrt{12s h}$. In the residual phase, the four real guiding
indices have the same incoming and outgoing midpoint. With incoming
and outgoing separations $a,d$, respectively, the common phase error
is bounded in $L^2$ by
\[
  50\sqrt h\big[(a^2+d^2)/4+(|a|+|d|)/2\big].
\]
This is the piecewise-affine second-difference estimate of
Section~\ref{B:sec:softpair}, obtained by integrating differences of
slopes. For the band phase, match each incoming band-two slot to an
outgoing band-two slot, at most twice. Their integer row indices
differ by at most $1+(|a|+|d|)/2$. Telescoping $r$ bounds this
additional error by $50\sqrt h[1+(|a|+|d|)/2]$.
These bounds are also valid for conjugated monomials. A nonnegative
majorant for their combined error is a sum of absolute occupation
defects and of translates of $|\partial r|,|\partial\theta|$ with
nonnegative weights. Its $L^2$ norm is at most
\[
 \sqrt h\,[110+75(|a|+|d|)+13(a^2+d^2)] .
\]
The two remaining minor moduli have product with $L^2$ norm at most
$S$. Alternatively the majorant is $p$-periodic and the product of
minor moduli is $p'$-periodic, of mean at most $m$. Condition on the
row modulo $g$. The two residues are independent on each such class
by the Chinese remainder theorem. Every conditional mean of the
majorant is at most $\sqrt g$ times its global $L^2$ norm. The same
argument covers tangent multipliers because it uses absolute errors.
This proves the factor $\min(S,\sqrt g\,m)$ for each monomial.

Sum with weight $s^{-1}e^{-\pi(a^2+d^2)/4}$. The total scalar
coefficient is $9$ including the half-turn terms. On each translated
integer lattice the zeroth, first absolute, and second moments of
$e^{-\pi x^2/4}$ are bounded by $3,9/2,9$, respectively, as in
Section~\ref{B:sec:softpair}. The error multiplier is therefore below
$9(110\cdot9+75\cdot27+13\cdot54)/s<40000$.

For the flat square $J_2(U_0,\widetilde V)=Dm+H(\widetilde V)$,
where $H$ is the constrained quadratic energy coefficient. On a
nonantipodal line its opposite line is absent, eliminating the
off-diagonal $B_\sigma$ term. At the half turn both orientations
belong to the same line and the full Hermitian block applies,
including at a self-opposite character. A transverse character of
nonzero offset eliminates the cubic with three minor factors and
the term with just one. Adding $Q(U)+Q(V)$ gives \eqref{B:ins:two}.
Minimizing $h-C\sqrt h\,T$ gives $-C^2T^2/4$ for $T\ge0$.
Positivity of $J_2$ and $Q(U)\ge D-Dm$ give $q\le Dm$ at $Q\le D$.
This proves the finite-mass and concentration statements once
\eqref{B:ins:numbers} is shown.

If $S^2=o(m)$, completing the same square gives the lower diffuse
coefficient. Conversely take a normalized finite Bloch vector $W$
of mass one near a minimizer of the indicated block and use
$U=\sqrt{1-m/2}\,U_0$, $V=\sqrt m\,W$. The first energy coefficient
is $H(W)$ and the rest is $O_W(m^2)$. Rational tangent momenta are
dense. At the half turn both $k,-k$ can be put on one compatible
cell, with the minimizing conjugate coordinates; a self-opposite
point can also be approached by distinct momenta. Taking $m$ small
after selecting $W$ ensures $S^2=o(m)$ and proves sharpness.
\end{proof}

\paragraph{Sharp common constant off the half turn.}
Let $p(x)=\sum_n e^{-\pi(n-x)^2}$, $p_0=p(0)$,
$p_h=p(1/2)$, $q_0=e^{-\pi}$, so $b=p_0^2$ and $J=p_h^2$.
Use $X=|\cos(\pi k_1)|$, $Y=|\cos(\pi k_2)|$, and put
\[
 a=4\Big(q_0-\sum_{j\ge2,\ j\ {\rm even}}j^2q_0^{j^2}\Big),\quad
 A=4\sum_{j\ge1}j^2q_0^{j^2},\quad
 c=2\sum_{j\ge0}(2j+1)q_0^{(j+1/2)^2}.
\]
Poisson summation and $1-\cos(jt)\le j^2(1-\cos t)$ give
$p(k_1)\ge p_h+aX^2$ and $p_0-p(k_1+1/2)\le AX^2$.
The one-dimensional alternating Gaussian has modulus at most $cX$,
using $|\cos((2j+1)t)|\le(2j+1)|\cos t|$. Multiplying the two
coordinates gives $|T(k)|\le c^2XY$. Thus the smaller diagonal
of the two normal blocks satisfies
\[
 2P(k)+R(k)/2-D-|T(k)|/2
 \ge (3J-b)/2+
    [2p_h a-p_0 A/2-c^2/4](X^2+Y^2).
\]
The bracket is greater than $1/100$ by rational Gaussian sums.
Equality with the constant occurs at $(1/2,1/2)$, approached from
distinct nonantipodal lines. This proves the first part of
\eqref{B:ins:numbers}. In particular the infimum over those lines is
strictly larger than the half-turn value.

\paragraph{Certified half-turn minimum.}
Along $k=(x,x-1/2)$ one has $R=P$. Set $u=n_1-x$, $v=n_2-x+1/2$.
The second derivative of the Gaussian times the magnetic phase
is bounded in modulus by
$[4\pi+4\pi^2((u+v)^2+(u-v+1/2)^2)]e^{-\pi(u^2+v^2)}$.
It is at most $73e^{-\pi(u^2+v^2)/2}$, since
$z e^{-\pi z/2}<1/4$. The same bound holds without the phase.
The sum of the last Gaussian is below $9$. Thus $|A_\sigma''|<2000$,
$|B_\sigma''|<1000$ and the operator-norm interpolation error
between adjacent mesh points is at most $3000/(8N^2)$.
At $N=32768$ each of the two Hermitian matrices at each vertex
is tested by integer two-by-two minors after subtracting this
error and the specified lower bound. An upper test uses the
opposite determinant sign at one rational vertex. The sums are
separated into one-dimensional factors with $|n|\le8$ and enclosed
on the $2^{-40}$ scale. The omitted tail in each factor is below
$4(1/20)^{64}$. The supplied verifier records both endpoint tests.

\section{Dilute two-dimensional occupations with arbitrary resonances}
\label{B:sec:fullsat}
On a compatible repetition of the square decompose an arbitrary pair
as $U+V$ by projecting onto one affine diagonal and its complement.
Translate that diagonal to offset zero. Let $v_{t,n}$ be the two band
rows at offset $t\in(-1/2,1/2]\setminus\{0\}$ and put
\[
   m_t=\AbrE|v_{t,n}|^2,\quad m=\sum_t m_t,\qquad q=Q(V),\qquad
   s_n=\sum_t |v_{t,n}|^2,\quad S=\|s_n\|_2 .
\]
Here $q$ is the physical quartic of the sum of all complementary
fields. In particular it includes interference between them. Write
$h=Q(U)-D(2-m)+D$. Set $c_0=(3J-b)/2$ and
$w_t=3t^4/16$ for $0<t<1/2$. Missing line populations are zero.

\begin{AbrThm}\label{B:ins:plane}
An absolute constant $C$ independent of flux, number of occupied
lines and all spacings satisfies
\begin{align}
 Q(U+V)-D\ \ge{}& \tfrac12 h+\gamma_{1/2}m_{1/2}
       -C(\sqrt{m q}+q) \nonumber\\
 &+\sum_{0<t<1/2}\big[
          w_t(m_t+m_{-t})
        +(c_0-w_t)(\sqrt{m_t}-\sqrt{m_{-t}})^2\big] .       \label{B:ins:planeeq}
\end{align}
The sum runs once over each occupied pair of transverse offsets.
In particular every sequence with $m\downarrow0$ and $q=o(m)$
has $\liminf (Q-D)/m\ge0$. If $(Q-D)/m\to0$ as well, then
$h=o(m)$, $m_{1/2}=o(m)$, and
\[
 \sum_{0<t<1/2} t^4(m_t+m_{-t})=o(m),\qquad
 \sum_{0<t<1/2}(\sqrt{m_t}-\sqrt{m_{-t}})^2=o(m).
\]
Thus any diffuse perturbation of zero first-order cost must
concentrate in transverse momentum near the original diagonal
and balance the masses on opposite lines. On an unpaired collection
of nonantipodal lines the lower first-order cost is at least $c_0$.
\end{AbrThm}

\begin{proof}
Let $U_0$ be the unit square pair and rephase each complementary row
by $e^{-i\Phi(n+t)}\bar r_n^{\,i-1}$ as in
Theorem~\ref{B:ins:twoline}. Denote the resulting field by $\widetilde V$.
Rational offsets allow a common cover; no use is made of its size.
We first prove two uniform estimates:
\begin{equation}
 S^2\le C q,\qquad I:=\Abrav{|U|^2|V|^2}\le C(m+\sqrt h\,S).
                                                               \label{B:ins:means}
\end{equation}
Here $|W|^2=|W_1|^2+|W_2|^2$ for physical waves. At fixed $x$ the
harmonics at distinct real indices $n+t$ are orthogonal over the
full $y$ period. On $|sx-n|\le1/2$ the mean of $|V|^2$ over $y$
is therefore at least $e^{-\pi}s_n$. Jensen's inequality and
$q\ge(3/8)\Abrav{|V|^4}$ prove the first bound after averaging over
the slabs. Cauchy--Schwarz in the defining Gaussian series gives
$|U(x,y)|^2\le C\sum_j |u_j|^2 e^{-\pi(x-j/s)^2}$.
Use the exact $y$ mean of $|V|^2$ in the product with this envelope.
After integration in $x$ the coefficient at integer row difference
$l$ is bounded uniformly in $t$ by $Ce^{-c(|l|-1)_+^2}$.
Use $\||u_n|^2-2\|_2\le 2\sqrt{12s h}$ and sum over $l$.
This proves \eqref{B:ins:means}.

In the physical expansion the term with one complementary factor
vanishes by transverse character. The term $J_3$ with three such
factors can be nonzero, including at repeated pair sums and at
unequal but additively related offsets. Its explicit formula is
$\sum_i\Abrav{2\AbrRea(\bar U_iV_i)(|V_i|^2+|V_{3-i}|^2/2)}$.
Hence $|J_3|\le4\sqrt{I q}$. For the term with two factors we claim
\begin{equation}
 |J_2(U,V)-J_2(U_0,\widetilde V)|\le C\sqrt h\,S .         \label{B:ins:mixed}
\end{equation}
This bound needs a summation uniform in the number of distinct
offsets. The two complementary slots in any quadratic monomial
are on the same offset if one is conjugated, and on opposite
offsets if both are on the same side. In either case the second
offset is determined by the first. This retains the off-diagonal
magnetic phase on every opposite pair, including the half turn.

Here are details of the summation. Write the four real guiding
indices as integers $n,n+k,n+j,n+k-j+e$, plus their four offsets
$t_1,t_2,t_3,t_4$, respectively, with $e=t_1+t_2-t_3-t_4\in\AbrZ$.
There are finitely many possibilities for $e$, uniformly bounded.
Put $l=k-2j$. The Gaussian of the monomial is bounded by
\[
 W_{kl}=\exp\{-\pi[(|k|-1)_+^2+(|l|-2)_+^2]/4\}.
\]
All its row indices are within $M=5+|k|+|l|$ of $n$. There is a
single nonnegative error majorant independent of the particular
offsets, with $L^2$ norm at most $C(M+2)^2\sqrt h$. For instance
sum, over $|i|\le M+2$, the quantities
\[
  2\sum_b\big||u_{b,n+i}|^2-1\big|
 +4|\partial r_{n+i}|+4(M+2)|\partial\theta_{n+i}| .
\]
The first term accounts for clipping two moduli. The second follows
by matching equal band counts. For the last subtract from each
$\Phi$ its affine tangent at $n$. It cancels by equality of real
pair sums, and the remainder at any of the four indices is bounded
by $(M+2)$ times the sum of slope differences in the indicated
interval. For fixed $k,j,e$ the two complementary integer indices
$n+i,n+i'$ are fixed. Cauchy--Schwarz over matched offsets bounds
the sum of their absolute products by $\sqrt{s_{n+i}s_{n+i'}}$,
of $L^2$ norm at most $S$. Summing
$C\sum_{k,l}(M+2)^2W_{kl}<\infty$ proves \eqref{B:ins:mixed}.
All terms with four complementary factors are left in $q$.

Now $J_2(U_0,\widetilde V)-Dm=H(\widetilde V)$. Equations
\eqref{B:ins:means}--\eqref{B:ins:mixed} and the cubic estimate imply
\[
 Q-D\ge h+H(\widetilde V)+q
           -C[\sqrt{hq}+\sqrt{m q}+h^{1/4}q^{3/4}].
\]
Young's inequality absorbs the first and last mixed powers into
$h/2+C'q$. For offsets $t,-t$ and Bloch momentum $k$ in the
corresponding block, $|k|\ge |t|/\sqrt2$ for a shortest square
representative. Both branches of \eqref{B:bl:half} imply
$A_\sigma-|B_\sigma|\ge w_t$;
also $A_\sigma\ge c_0$ by the normal-block calculation above.
For the two eigenbasis coefficients before the $k,-k$ coupling,
with moduli $a,b'$, the block is at least
$w_t(a^2+b'^2)+(c_0-w_t)(a-b')^2$ by $2ab'\le a^2+b'^2$.
Upon summing, the reverse triangle inequality bounds the last
sum of squared differences below by
$(\sqrt{m_t}-\sqrt{m_{-t}})^2$. Transverse masses are unchanged
by the row rephasing. At the half turn use the full coherent
minimum from \eqref{B:ins:numbers}. This proves \eqref{B:ins:planeeq}
and its consequences.
\end{proof}

For a straight prism with a uniform axial field, free ends, and the
same admissible planar class on almost every slice, the nonnegative
longitudinal terms allow any established slice lower bound to be
integrated, with the slice mass normalization kept in the bound.
A constant axial extension gives the matching upper bound whenever
the planar minimum is attained. The unresolved two-dimensional bulk
identification therefore persists in its unrestricted three-dimensional
axial product version; the reduction in Section~\ref{B:sec:product}
does not require a period-independent spectral gap.

\section{Concentrated defects on separated groups of normal rows}\label{B:sec:clusters}
The dilute estimate leaves open defects whose physical amplitudes
stay of order one on a small fraction of sites. The following
finite-amplitude comparison treats some of these directly.
Relative to a flat square on the first line, write the two complex
increments there and the two complex coefficients on the second
line as one real vector $x_n\in\AbrR^8$. Put
$E_n=|x_n|^2+|x_n|^4$. The flat square may be given arbitrary
constant band phases and a common affine row phase. A common
translation and rephasing reduce it to $(1,1)$. An active site
means $x_n\ne0$ on the lifted integer row axis. In a periodic
configuration the entire active set is lifted periodically.

\begin{AbrThm}[Separated clusters at arbitrary amplitude]\label{B:ins:clusters}
On two parallel diagonals at any rational $0<\tau\le1/2$, join
consecutive active sites whose integer separation is at most five.
If each resulting connected set contains at most two sites, every
even period $P$ and all complex amplitudes satisfy
\begin{equation}
  2sP\,[Q-D b_P+D]\ \ge\ \frac1{11000}\sum_{n=1}^P E_n ,
       \qquad s=\sqrt2.                                      \label{B:ins:clustersineq}
\end{equation}
At total mass $b_P=2$ the inequality is strict above the square
whenever a defect is present. For an isolated finite configuration
the same bound holds with $2s\mathcal A$ and the total sum of $E_n$.
If every two active sites are at least five rows apart, the
coefficient improves to $1/500$. Any compact negative two-line
defect in Theorem~\ref{B:ins:slope} must thus contain three consecutive
active sites with each of their two successive gaps at most five.
Furthermore, clusters consisting of exactly three successive integer
rows can be admitted as well if $1/11000$ is replaced by $1/41000$.
A negative compact defect must contain a cluster of four or more
active sites, or a three-site cluster whose two gaps are not both one.
\end{AbrThm}

\begin{proof}
For one active row let $z$ consist of its eight real variables and
the $36$ quadratic monomials $x_i x_j$, $i\le j$. For two active
rows at $0,d$, $1\le d\le5$, use all 16 real variables and their
136 quadratic monomials. In either case $\|z\|^2$ is at least half
the sum of $E_n$ on the specified sites. For the one-site grand
energy our enclosures give $2s\mathcal A\ge\|z\|^2/200$. For
two sites they give $2s\mathcal A\ge\|z\|^2/5000$. Three
consecutive sites have 24 real variables and 300 quadratic
monomials, and satisfy $2s\mathcal A\ge\|z\|^2/20000$, at all
spacings including the resonant endpoint. We detail the certificates
since their signs enter the periodic estimate.

Expand the quartic in two incoming and two outgoing factors.
Each factor is the background or one of the designated increments.
The constant grand term vanishes and the linear term cancels by
stationarity. Subtract $2sD$ times the sum of all variable squares.
The remaining quartic expansion with at least two perturbation
factors has coefficients equal to integer linear combinations of
\[
 g(t)=\exp[-\pi((a+bt)^2+(c+et)^2)/4],\quad
                a,c\in\AbrZ,\quad b,e\in\{-1,0,1\}.
\]
Here $t$ denotes the transverse spacing. Integer guiding indices
of background slots are summed subject to real pair-sum equality.
The magnetic chirp at integer index $n$ and physical band index
$i=1,2$ is $i_0^{n^2}(-1)^{(i-1)n}$, $i_0=\sqrt{-1}$.
These phases are multiplied before the real monomials are
collected. With two background slots there is at most one free
integer. For a one-site defect truncate this free index at 12.
For the two-site defect use 20. An omitted $|n|$ forces at least
one separation above $|n|-2$ for one site and $|n|-7$ for all
five two-site separations and for three consecutive sites. The summed scalar tails are at most
$4e^{-121\pi/4}$ and $4e^{-196\pi/4}$, respectively. Even after
all assignments, real expansions and matrix row sums their errors
are below $10^{-30}$. The nonresonant formula extends smoothly to
the endpoints of the parameter interval. A separate polynomial
uses the extra quartets at exactly $t=1/2$.

For clarity, let $N_\nu$ be the number of ordered entries of
$zz^{\mathsf T}$ equal to a real monomial $x^\nu$. Coefficient
errors $d_\nu$ define a symmetric correction with entries
$d_\nu/N_\nu$ in the corresponding positions. Its operator norm
is at most its largest absolute row sum. At each test point the
program rounds a proposed real Gram to integers of scale $2^{29}$.
A triangular factor rounded at $2^{24}$ gives an integer
outer product. Subtract it from the scaled Gram and test the
residual by strict diagonal dominance with the specified margin.
The row norm of the coefficient correction is below $10^{-5}$.
The Gaussian and $2sD$ enclosures enter this correction. All
acceptance comparisons after proposing the factors are integer or
rational. A direct physical-wave integral separately checks the
polynomial normalization and the extra half-turn monomials.

For one site the grid step is $1/256$. The canonical coefficient
matrix of the second derivative has row norm at most 923, using
$|g''|\le3(b^2+e^2)$. Linear interpolation loses at most
$923/(8\cdot256^2)$ from the vertex margin $1/125$.
For two sites use intervals of length $l=1/32$ and the cubic
Hermite interpolant of the truncated coefficient vector $f$.
Its four Bernstein control vectors are
$f(a),f(a)+lf'(a)/3,f(a+l)-lf'(a+l)/3,f(a+l)$.
All their Grams have vertex margin $1/2500$ before coefficient
correction. The scalar Gaussian satisfies
$|g^{(4)}|\le 8(b^2+e^2)^2$: after completing the square its
fourth derivative is bounded by the fourth Fourier moment of
the one-dimensional Gaussian, $12[\pi(b^2+e^2)/4]^2$.
The canonical fourth derivative has row norm below $30000$ by
summing with absolute integer coefficients. The Hermite remainder
costs at most $30000l^4/384$. The nonnegative Bernstein weights
preserve the certified lower margin throughout each subinterval.
For three consecutive sites the step is $1/64$, with 97 distinct
control vectors and a separate half-turn test. The certified vertex
margin is $7/50000$, the canonical fourth-derivative row bound is
$100000$, and the coefficient correction is again below $10^{-5}$.
The 324-dimensional matrices give the stated three-site margin.
Translating the active rows can multiply their coefficients by
unit phases: $i_0^{(n+j)^2}=i_0^{n^2}(-1)^{nj}i_0^{j^2}$.
The common affine part cancels at equal real pair sums, leaving
band and offset phase factors that are absorbed into the variables.
The radial estimates in $E_n$ therefore hold at every placement.

Finally split the grand expansion into the isolated-cluster
polynomials and monomials using at least two distinct clusters.
This splitting is by actual integer translates on the covering
axis, also when the clusters repeat with period $P$. If the two
clusters are at distance at least $R$ in row indices, at least
one real pair separation $h,r$ is at least $R-1/2$ in modulus:
the quartet has one common midpoint and its real diameter is
$\max(|h|,|r|)$. A term with $j$ defect factors, $2\le j\le4$,
has product bounded by their average of $|x_n|^j$, hence by
their average of $E_n$. At fixed $h,r$ its sum over integer
translates is at most $\sum E_n$. There are at most $3\cdot3^4$
band and factor assignments in $2s$ times the energy.
For $a=R-1/2$ the Gaussian tail in one shifted integer variable
is at most $2e^{-\pi a^2/4}/(1-e^{-\pi(2a+1)/4})$. The full
sum in its partner is below three. Thus the total inter-cluster
coefficient is at most
\[
 2916 e^{-\pi a^2/4}/(1-e^{-\pi(2a+1)/4}).
\]
It is less than $1/2000$ at $R=5$ and $1/5000000$ at $R=6$.
Use the first bound against the single-site radial margin $1/400$
and the second against $1/10000$ for clusters of at most two sites.
For successive triples the isolated radial margin is $1/40000$, so
the second tail bound leaves more than $1/41000$. This proves all
the assertions.
\end{proof}

\paragraph{Direct tests of dense defects.}
We also searched the finite-defect grand energy including configurations beyond the
separated-cluster theorem. The pairs (number of consecutive
active rows, transverse offset) were $(3,1/2),(5,1/4),(8,1/2)$.
For each, two initial conditions at each of two fixed second-line
masses were optimized in all complex band and row coordinates.
Reevaluation on a longer cell and a finer physical grid gave
$0.03759<\mathcal A_P/M<0.14372$ for the twelve returned trials.
Ten runs reached their iteration cap. These outcomes neither bound
the infimum in the dense sector nor furnish a counterexample.
Here $\mathcal A_P=P(Q_P-Db_P+D)$ is the padded finite-cell action.

\section{Two full lines of unbounded orders with common divisor two}
\label{B:sec:gcdtwo}
Let $H_p=\{(j/p,j/p):j\in\AbrZ\}$ in the torus of relative square
labels, $d=(1/2,1/2)$, and let $\pi_T(k)=k_1-k_2\bmod 1$ denote
the transverse coordinate. All populations below use total mass two.

\begin{AbrThm}\label{B:gcd:two}
Suppose the two parallel supports are contained in
$a+H_p,b+H_q$, where $\gcd(p,q)\le2$. For every registration,
every compatible period, every transverse spacing, and every
choice of complex coefficients in both bands,
\[
                         Q_{1/2}\ge D_{\rm sq}(1/2).
\]
Equality requires the balanced square at a single common relative
label, up to the common symmetries and the two constant phases.
Neither tangent order has an upper bound.
\end{AbrThm}

\begin{proof}
The single line, the region of transverse distance at most $1/500$,
and the coprime case follow from Theorems~\ref{B:ex:main},
\ref{B:wd:main}, and~\ref{B:tw:coprime}, respectively. Suppose
$\gcd(p,q)=2$. Denote the supports by $A,B$. The mixed physical
total-label sector $(A+B)+d$ is disjoint from $2a+H_p+d$
and $2b+H_q+d$ by transverse character. This remains true at the
half turn even when the two internal sectors coincide. Fix one
mixed total. If a pair $(a_0,b_0)\in A\times B$ realizes
it, then all forward pairs are $(a_0+h,b_0-h)$ with
$h\in H_p\cap H_q=\{0,d\}$. The reverse ordering has the same
two origins on the other line. Missing coefficients are zero.
Translate the first carrier to zero, set $k=b_0-a_0$, and use
one physical primitive basis for both bands. After absorbing
unit phases the four band-one origins are
\[
                  0,\quad d,\quad k,\quad k+d,
        \qquad S=k+d
\]
in the lift $(a,S-a)$ of \eqref{B:share:gram}. In particular distinct
coset pairs cannot interfere outside this four-column matrix.

We claim that the Gram for $S_7=M_2+M_3+M_6+M_7$ in every such
sector exceeds $10^{-11}I$ when the transverse distance is at least
$1/500$. Here is a simultaneous reduction of the full complex Gram.
For $f=\sum_{m\in\{2,3,6,7\}}f_m$ write $\widehat f_m=(-1)^m f_m$
for the Fourier transform in the $2\pi$ convention. This identity
follows by Fourier transforming the Laguerre generating Gaussian.
The simultaneous exchange $a\mapsto S-a$ reverses the four origins
and preserves the Gram. All diagonals are equal, say $A$. Both
opposite-corner entries are the same real number $F$, since their
Gaussian shifts differ by $2d\in\AbrZ^2$. In either exchange parity
the block diagonals are $A+\epsilon F$, $\epsilon=\pm1$.
The entries in the first row at $d$ and $k$ share the phase
$e^{2\pi i(k_1-k_2)/4}$. To see this, in the former entry recenter $n-d$ in
\eqref{B:share:gram}; in the latter the character $e^{-2\pi i n\wedge d}$
is real. After removing that phase, write the two real entries as
$B,C$. The four eigenvalues are $A+\epsilon F+\sigma(B+\epsilon C)$,
$\sigma=\pm1$. Specifically
\[
\begin{aligned}
 A&=\sum_{n\in\AbrZ^2}(-1)^{n_1+n_2} f(n)\cos(2\pi n\cdot k),&
 F&=\sum_{n\in\AbrZ^2}(-1)^{n_1+n_2}\widehat f(n)\cos(2\pi n\cdot k),\\
 B&=\sum_{n\in\AbrZ^2+d} f(n)\cos(2\pi n\cdot k),&
 C&=\sum_{n\in\AbrZ^2+d}\widehat f(n)\cos(2\pi n\cdot k).
\end{aligned}
\]
For $F,C$ use Poisson summation on the shifted Gaussian and on the
Gaussian with alternating sign. A quarter rotation changes a wedge
into a dot product while preserving both summation grids and the
integer parity. Thus, putting $f_+=f_2+f_6$ and $f_-=f_3+f_7$,
the eigenvalues become
\begin{equation}
 2\sum_{n\in\AbrZ^2}(-1)^{n_1+n_2} f_\epsilon(n)\cos(2\pi n\cdot k)
 +2\sigma\sum_{n\in\AbrZ^2+d} f_\epsilon(n)\cos(2\pi n\cdot k).
                                                               \label{B:gcd:scalar}
\end{equation}

To verify the numerical margin on a continuum, let
$u_i=\Abrdist(k_i,\AbrZ)\in[0,1/2]$. At least one $u_i\ge1/1000$,
and at least one $1/2-u_i\ge1/1000$, by the transverse separation.
Coordinate reflection changes at most the overall sign of the
second sum after taking absolute cosines. Order the two numbers
$|\cos(\pi k_i)|$ as $X\le Y$. Concavity of sine gives
$X\le1-1/500000$ and $Y\ge1/500$. On the resulting rectangle
take $|2n_i|\le16$. Reflection in each coordinate replaces the
cosine of a sum by the product of the two cosines, hence each
term is a multiple of $T_{|2n_1|}(X)T_{|2n_2|}(Y)$, with $T_j$
the Chebyshev polynomial. Both values of $\sigma$ are tested.
The per-coordinate omitted tail starts at $8.5$ or above. Using
$|f_m(z)|\le5^m e^{-\pi|z|^2/2}$, a one-dimensional geometric
tail and a bound of three on the full partner sum, the combined
truncation error is less than $8\cdot32\cdot5^7 2^{-160}$.
Each retained radial value is enclosed within two units of
$2^{-140}$. The sum of both errors is below $10^{-33}$.

The verifier converts the truncated polynomials to bidegree
$(16,16)$ Bernstein form on the entire rectangle by rational
arithmetic. It rounds the controls down at scale $2^{182}$.
Bisecting with downward-rounded de Casteljau averages retains lower
controls. The minimum control on every accepted box exceeds
$10^{-11}+10^{-33}$. Three eigenvalue polynomials pass on the
original rectangle and the fourth uses eleven boxes. This proves
the claim including all tangential displacements. At $k\to0$ a
square carrier gives a vanishing mixed moment, so the positive
constant in this calculation uses its stated separation range.

Let $t_{iA},t_{iB}$ denote band populations and put
$W=t_{1A}t_{2B}+t_{1B}t_{2A}$. Summing the four-column lower
bound over all totals gives $S_7\ge10^{-11}W$. At energy at most
$D$, Theorem~\ref{B:ins:finite} gives $S_7\le S_{83}<2.87\,10^{-51}$,
and each band mass exceeds $0.99$ by Theorem~\ref{B:tw:bulk}.
Choose $A$ to contain at least half the first band. Then
$t_{2B}\le3W$, $t_{2A}>1/2$, and $t_{1B}\le2W$. If
$m=t_{1B}+t_{2B}>0$, we have $2m\le10W<1.13\,10^{-10}$.
Theorem~\ref{B:ins:twoline} gives $Q>D$, a contradiction. If $m=0$,
the one-line theorem gives precisely the stated equality case.
\end{proof}

The inequality also holds for finite tangent orders and an arbitrary
real relative displacement if the energy is defined by the spatial
mean on expanding squares. To see this, fix the coefficients on each
line. The products of a finite set of Bloch waves are characters
times smooth periodic factors. Averaging over primitive translates
keeps precisely the zero total characters, with an absolutely
convergent Fourier series for the periodic factor. With unequal
transverse coordinates the only change of resonance pattern under
variation of the displacement $k$ can occur when
$2k\in H_p+H_q$: the two pure pair-sum classes can then coincide.
Every such point is already rational. At any other point approximate
$k$ by rational displacements outside this finite set, keeping the
lines distinct. On a fixed pattern the retained integrals vary
continuously with the translations of the smooth primitive waves,
and the orthonormal coefficient masses stay fixed. Taking the limit
proves the lower bound. This argument concerns finite tangent
orders even when the pair has no common physical period.

\begin{AbrCor}[Several complete lines]\label{B:gcd:many}
Let all pairwise tangent-order gcds be at most two. Suppose distinct
transverse offsets have circular distance at least $1/500$, and
each sum of two different offsets determines its unordered pair
uniquely among \emph{all} unordered pairs, including doubles. Two
doubles may coincide. Then arbitrary occupancy on these complete
lines has $Q\ge D$ with the same equality classification.
\end{AbrCor}
\begin{proof}
Each mixed total-label sector used above is disjoint from all other
sector types. A gcd-one fiber embeds in the four-column Gram by
zero padding. Thus $\sum_{i\ne j}t_{1i}t_{2j}\le10^{11}S_7=:\delta$.
For the two normalized probability vectors the total off-diagonal
product is at most $2\delta$. Take a largest first-band coordinate.
It is at least $1-2\delta$ since it bounds the dot product from
above. The off-carrier fraction in the second band is at most
$2\delta/(1-2\delta)$. The total mass $m$ off this one line is
at most $10\delta$. Call the major field $U$. No term with one
major and three complementary factors survives the sum hypothesis.
The terms quadratic in each sector separate by complementary line:
an opposite pair of distinct complementary offsets about $U$ would
give a forbidden mixed sum equal to a double. Each individual
half-turn pairing is retained. Apply the mixed-form comparison in
the proof of Theorem~\ref{B:ins:twoline} to each line, with the same
$h=Q(U)-D(2-m)+D\ge0$. Its CRT error is at most
$40000\sqrt{2h}\,m_i$ before summation. The exact complementary
quartic is nonnegative. Hence
\[
 Q-D\ge h+(9/200)m-40000\sqrt{2h}\,m
      \ge (9/200)m-800000000m^2.
\]
The upper bound on $m$ excludes every $m>0$ at $Q\le D$.
\end{proof}

\section{Higher resonant cells and the orientations on several lines}
\label{B:sec:localcycles}
\begin{AbrThm}\label{B:loc:finite}
At half coupling,
\[
                0\le D_{\rm sq}(1/2)-D_*(1/2)<8.95\,10^{-136}.
\]
At every transverse spacing the arbitrary-amplitude comparison and
single-carrier equality classification hold for two cosets of a
common $H_p$ through $p=28$. With disjoint internal and mixed
pair-sum classes the two orders may range independently through 29.
In that disjoint case just one bounded order through 29 also
suffices if its two band masses have product at least $10^{-16}$.
\end{AbrThm}

\begin{proof}
A degree-123 sum of 186 nonnegative rational rows in
\eqref{B:sphere:cert} has quadrature-independent loss between
$8.9492\,10^{-136}$ and $8.9493\,10^{-136}$ from the square
value and $E<1.19\,10^{-175}$. These enclose the loss of the
certificate. The actual deficit has lower endpoint zero. A separate
degree-123 witness with 230 rows bounds
\[
 C<2.49\,10^{-132},\qquad S_{115}<2.14\,10^{-56},\qquad
 S_{119}<4.60\,10^{-53},\qquad S_{123}<1.01\,10^{-46}
\]
at energy at most $D$. For reproducibility the verifier expands
each contact product at $-t$, where all coefficients are positive.
Both ends of each coefficient are rounded outwards at scale
$2^{2304}$. Restoring signs and converting to Laguerre coefficients
uses interval addition and exact integer binomial and factorial
multipliers. The value $P_+(0)$ is the exact rational sum of the
constant rows. The square interval, the coefficient residual and
the smallest enforced coefficient of each moment sum give these
bounds. Each witness also admits the direct rational expansion of
Section~\ref{B:sec:smalldef}.

For the product lift the two internal groups $H_{28},H_{29}$ give
$S_{119}\ge10^{-11}Z$ in their packet. The full half-turn
$G_{27,2,0}$ gives $S_{115}\ge 2\,10^{-10}Z$, and both
$G_{28,2,j}$ give $S_{123}\ge10^{-11}Z$. Each integer test
uses trigonometric unit $2^{-64}$ and entry allowance
$64\cdot2^{-50}$. At the highest degree
$9|I|5^{123}2^{102}<2^{400}$, so the previous Gaussian disk cutoff
$|q|^2<256$ still gives the stated tail. The same calculation
verifies the three-moment compression of $10^{-4}$, norm bound 600
and nonzero-label Hessian bound $10^{-8}$. In a disjoint internal
sector take mass product at least $10^{-7}/2$, or $10^{-16}$ for
the last assertion. In a full group it exceeds $1-10^{-14}$.
In every row the moment upper bound is less than the product
margin times the relevant mass product divided by $10^7+1$.
The two-column and small-amplitude estimates of
Theorem~\ref{B:hi:finite} now apply; the new estimates also cover
its supremum factors for orders through 29. Odd-order reflection
takes care of the second registration at order 27.
\end{proof}

\begin{AbrProp}\label{B:loc:orient}
Write a commensurate square rotation as in Proposition~\ref{B:rot:support},
with coprime Gaussian numerator $u=a+ib$ and denominator, and put
$s=a^2+b^2$. Its occupied labels meet exactly $s$ parallel
diagonals, at evenly spaced transverse coordinates, with one
label per line in each band. Up to a common carrier, its support
is contained in $G_{p,m,j}$ if and only if
\begin{equation}
                   s\mid m,\qquad p b\equiv j(a-b)\pmod s .
                                                               \label{B:loc:registry}
\end{equation}
In particular any commensurate rotated square differing from the
aligned orientation occupies at least five diagonals.
\end{AbrProp}
\begin{proof}
The coincidence group $K_s=(1/\bar u)\AbrZ[i]/\AbrZ[i]$ has size $s$
and the element $(a/s,b/s)$ has additive order $s$ by coprimality
of $a,b$. Since $s$ is odd, a prime dividing both $s$ and $a-b$
would divide $2b^2$ and then both $a,b$. Hence transverse
projection of that generator has order $s$. A label $(x,y)$ lies in
$G_{p,m,j}$ exactly when $m(x-y)$ and $p y-j(x-y)$ are integers.
Applying these two tests to the generator proves the criterion.
The smallest nontrivial coincidence index is five by
Proposition~\ref{B:rot:support}.
\end{proof}

\begin{AbrThm}\label{B:loc:multicells}
The square minimizes on all $G_{18,3,j}$, $G_{12,4,j}$,
$G_{10,5,j}$ and $G_{12,6,j}$, as well as on $G_{20,3,0}$
and $G_{12,5,j}$ for $j=0,3,4$. All labels in both bands may be
occupied. In these groups equality is at one aligned carrier,
except that $G_{10,5,0}$ also admits the rotated square
orientations $(3\pm4i)/5$.
\end{AbrThm}
\begin{proof}
The three-line groups in the statement and the six-line groups
use $S_{103}\ge Z/1000$, the four-line groups $S_{91}\ge Z/1000$,
and the listed five-line groups other than $G_{10,5,0}$ use
$S_{99}\ge Z/1000$. The integer product tests also establish the
same three-moment two-column and Hessian estimates as above. The
old degree-103 budgets already suffice at these margins. The
largest group contains 72 labels per band, so the cubic estimate
$3(4/3)^2\sqrt{72}<50$ remains applicable. This proves
the assertion for all the tested groups.
For $G_{10,5,0}$ the labels belong to the full side-ten square.
Theorem~\ref{B:cent:main} gives the lower bound and classifies
equality there. Criterion~\eqref{B:loc:registry} puts both index-five
orientations into the indicated group.

At $p=12,m=5$, $u=2+i$ gives $j=2$ and $u=2-i$ gives $j=1$.
Each of these two remaining groups therefore contains an explicit
five-label state with energy exactly $D$. Its $Z$ is $4/5$,
while every $M_{4l+2}$ and $M_{4l+3}$ vanishes by
\eqref{B:cent:selection} and rotation invariance of the radial
moments. Thus no product inequality $S_d\ge\lambda Z$ with
$\lambda>0$ holds on either group at any degree. Their global
minimum is left open here.
\end{proof}

On a free prism in a uniform axial field each new planar minimum
above gives the same three-dimensional minimum in the corresponding
slice class, by the mass-rescaled slice bound $Db(z)^2/4$, Jensen's
inequality and a constant axial extension. The unrestricted bulk
deficit on that product geometry inherits the same interval.

\section{Four-row windows and all three-site clusters}\label{B:sec:irregularrows}
Retain the grand action, active real increments $x_n$ and radial weights
$E_n=|x_n|^2+|x_n|^4$ of Section~\ref{B:sec:clusters}. Here the phase
of the background square is fixed on the complement of all active
sites; a common affine phase and two constant band phases are allowed.

\begin{AbrThm}\label{B:loc:triples}
Join successive active sites at gaps of at most five on the covering
integer axis. If each connected component has at most three sites
at arbitrary internal spacings, or consists of four successive
integer sites, then at every spacing and every period
\[
  2sP[Q-D b_P+D]\ \ge\ \frac1{170000}\sum_{n=1}^P E_n.
\]
The same estimate holds for an isolated finite defect with $P$ times
the grand energy replaced by its extensive action. In particular a
negative defect must contain a component of at least five sites or
a four-site component with a missing integer between its endpoints.
\end{AbrThm}

\begin{proof}
Expand $2s$ times the isolated action for each site set just as in
Section~\ref{B:sec:clusters}. In the satellite slots use
$v=(1+i)z$ with real and imaginary parts of $z$ as variables. This
makes each monomial even in the total number of satellite variables
and even in the total number of imaginary variables. Indeed the
integer pair-sum difference vanishes in the nonresonant case and
equals $\pm1$ in an anomalous half-turn quartet. In the latter
case the chirp is purely imaginary and the two satellite factors
on the same side supply $(1\pm i)^2$. The program also verifies
these symmetries directly in the integer coefficient array.

The Gram vector lists the linear monomials and all unordered
quadratic monomials in these real variables $y$. Split it according
to the two parities. For four sites the full length is 560.
A permitted coefficient is distributed over \emph{all} of its
ordered realizations across the four diagonal blocks. Every
forbidden coefficient vanishes. The integer table retains every
quartet up to a cutoff $\max(20,\max n+17)$ on the one free
background index when the first site is zero. Its omitted tail
has a separation at least $|j|-\max n-2\ge16$ for $|j|$ beyond
the cutoff. More precisely, for backgrounds on opposite sides one
of their pair partners is a defect site; for backgrounds on the
same side their pair separation is at least
$2|j|-2\max n-1$. Summing the free Gaussian tail and multiplying
by fewer than $3\cdot9^4\cdot 16\cdot 4$ scalar coefficients
and 560 Gram entries costs less than $10^{-30}$ in row norm.

For spacing between zero and a half turn partition into four
intervals of length $l=1/8$. Interpolate each truncated coefficient
by the degree-seven Hermite polynomial matching the first three
derivatives and the value at both ends. Its Bernstein controls
nearest the left endpoint $a$ are
\[
 \sum_{h=0}^j {j\choose h}\frac{l^h f^{(h)}(a)}{(7)_h},
      \quad 0\le j\le3,\qquad (7)_h=7\cdot6\cdots(8-h).
\]
At the other end reverse the order and the sign of $l$. Shared
vertices leave 29 distinct controls. At exactly a half turn test
the separate resonant polynomial. For a Gaussian $g$ as in
Section~\ref{B:sec:clusters}, the eighth derivative is bounded by
$1680[\pi(b^2+e^2)/4]^4\le650(b^2+e^2)^4$, by its one-dimensional
Fourier moment. The scalar Hermite remainder is bounded by this
derivative times $l^8/(256\cdot 8!)$. The verifier sums its
canonical Gram row bounds with absolute coefficients. The total
loss from interpolation, coefficient rounding, and Gaussian tails
is strictly below $3\cdot10^{-5}$. At every control the rational
Gram has margin $8\cdot10^{-5}$ before these deductions.
The proposed Grams and their triangular factors are rounded at
scales $2^{32}$ and $2^{25}$. The final residual row tests use
integer arithmetic. Independent physical quadratures check both
the change of variables and the half-turn phase. The nonnegative
Bernstein weights give the lower bound $\|z(y)\|^2/20000$, where
$z(y)$ now denotes the full linear and quadratic monomial vector.

Only 23 distinct templates are needed: the four consecutive sites
contain both orders of the gaps $1,2$ and the consecutive triple.
The other 22 ordered triples have gaps $1\le a,b\le5$ and
$a+b>3$. Both orders are tested even when unequal. Singletons and
pairs are also included by zeroing sites or by
Theorem~\ref{B:ins:clusters}. Since the satellite coordinate change
squares lengths by a factor two, $\|z(y)\|^2\ge
 |y|^2+|y|^4/2\ge\sum E_n/8$. The isolated radial coefficient
is therefore at least $1/160000$. Distinct clusters are separated
by at least six; the inter-cluster error established in
Section~\ref{B:sec:clusters} is less than $1/5000000$ times the same
radial sum. The difference exceeds $1/170000$.
\end{proof}

The comparison survives a tail on arbitrarily many additional sites.
Let $A=\sum_n E_n>0$, choose any set of core sites whose occupied
components satisfy the theorem, and put
$r=A^{-1}\sum_{n\ \mathrm{outside\ the\ core}}E_n$.
Then
\[
   2sP[Q-Db_P+D]\ge
     A\left[(1-r)/170000-9000r^{1/4}\right].                 \label{B:loc:tailmass}
\]
In particular $r\le10^{-38}$ gives strictly positive grand action for every nonempty defect. To verify the estimate, delete the off-core
increments and subtract the two expansions. Linear terms vanish
since the background solves the projected equation. For each
degree $2\le j\le4$ telescope the $j$ factors. H\"older bounds
the row sum of each term by
$(rA)^{1/j}A^{(j-1)/j}\le r^{1/4}A$ because
$|x_n|^j\le E_n$. In $2s$ units there are at most
$3\cdot3^4$ assignments, at most four changes of factor, and a
sum of Gaussian weights at most nine per assignment. The quadratic
mass term costs at most $2sD rA$. Together the coefficient is
less than 9000. This check does not restrict the phases on the tail.

\section{A local comparison for complete lines and a bound on concentrated rows}
\label{B:sec:locrows}
We continue at half coupling and write $D=D_{\rm sq}(1/2)$. Choose
one full tangent line as the reference and move it to offset zero.
Write $U$ for this line and $V$ for its complement. The Gaussian
series, its chirp, and the mass convention are those of
Section~\ref{B:sec:fullsat}. For a finite set $T$ of occupied nonzero
offsets write $s_n=\sum_{t\in T}|v_{t,n}|^2$, $m=\AbrE s_n$,
$b_U=\AbrE |u_n|^2$, and $h=Q(U)-Db_U+D\ge0$. The averages here
and below are taken over a common row period, which may be enlarged.

Choose the unit phases $p_{i,n}$, common bond $b_n$, and relative
phase $r_n$ as in Theorem~\ref{B:ins:twoline}. Define
\[
 d_n=\sum_i\big||u_{i,n}|^2-1\big|
       +|b_{n+1}-b_n|+|r_{n+1}-r_n|,\qquad
 A_n=\sum_{j\in\AbrZ}e^{-c j^2}d_{n+j}.
\]
The positive absolute constants $c,C$ below are common to all
periods and offsets. For a two-line configuration let
$\gamma(T)=\gamma_t$ at its nonzero offset, using inversion for a
negative offset. More generally use the minimum of the following
bounds on the occupied sectors: $c_0=(3J-b)/2$ on an unpaired
nonantipodal offset, $3t^4/16$ on an opposite pair $\{t,-t\}$,
$0<t<1/2$, and $\gamma_{1/2}$ on the half turn.

\begin{AbrThm}\label{B:loc:comparison}
Suppose $(T+T)\cap T=\varnothing$ in $\AbrR/\AbrZ$. For all amplitudes
and registrations one has
\begin{equation}
 Q(U+V)-D(b_U+m)+D
 \ \ge\ h+Q(V)+\AbrE[(\gamma(T)-C A_n)s_n].                 \label{B:loc:weighted}
\end{equation}
In particular if $CA_n\le\gamma(T)$ wherever $s_n>0$, the square
comparison holds at mass two, strictly for $V\ne0$. The number
of complementary lines and the multiplicities of their internal
differences are unrestricted. A single complementary line always
satisfies the additive condition, including at the half turn.
\end{AbrThm}

\begin{proof}
Rephase each complementary coefficient by the common piecewise
affine phase and $r_n$ as in \eqref{B:ins:mixed}. For clarity,
keep the error local before the last application of Cauchy--Schwarz
in that estimate. With the integer shifts $k,l$ used there,
$M=5+|k|+|l|$ bounds all four row displacements and the Gaussian
weight is at most $W_{kl}$ from Section~\ref{B:sec:fullsat}.
Comparing the moduli costs at most the sum of the two occupation
defects. The common affine phase cancels at equal real pair sums.
The error in its piecewise affine extension on these four indices
is bounded by $C(M+2)\sum_{|i|\le M+2}|b_{n+i+1}-b_{n+i}|$,
since successive slope lifts differ by at most $\pi/2$ times the
bond difference. Matching the two occurrences of each band phase
adds a sum of relative-phase differences on the same interval.
Use these estimates after replacing the major moduli by one.
They give $C(M+2)\sum_{|i|\le M+2}d_{n+i}$ for the scalar error.

For each quadratic monomial one complementary offset determines
the other. Cauchy--Schwarz over this matching and $2xy\le x^2+y^2$
bound the sum of the remaining products by
$(s_{n+i_1}+s_{n+i_2})/2$. Shift each term so that this last
index is $n$. The coefficient of $d_{n+j}s_n$ is bounded by
\[
 C\sum_{2M+4\ge |j|}(M+2)^3
    \exp[-\pi((|k|-1)_+^2+(|l|-2)_+^2)/4]\le C'e^{-cj^2}.
\]
Here the sum runs over all $k,l\in\AbrZ$; the two choices of sign and
the bounded integer pair-sum carries only change $C$. The last
inequality follows by retaining half the Gaussian for summation
and using $|k|+|l|\ge (|j|-14)/2$ on the remaining half.
Consequently the quadratic form differs from the rephased flat one
by at most $C\AbrE A_n s_n$, for every test vector on these lines.
The flat quadratic exceeds $(D+\gamma(T))m$ by the coherent
block estimates of Sections~\ref{B:sec:dilution} and~\ref{B:sec:fullsat}.
The term linear in $V$ vanishes by character. A cubic term would
require two offsets of $T$ to sum to a third one. The remaining
pure quartic is exactly $Q(V)$, including all its repeated
differences and their phases. This proves \eqref{B:loc:weighted}.
\end{proof}

\begin{AbrProp}[Uniform local moments for stationary fields]\label{B:loc:bound}
For a finite-cell mass-two minimizer on two complete lines,
with energy at most $D$, the row occupations
$|u_n|^2+|v_n|^2$ are bounded by an absolute constant $B$,
uniformly in period and spacing. This remains true on minimizing
at prescribed total mass on each line when the constrained
minimum is at most $D$. For a minimizer on the full two-dimensional
LLL with energy at most $D$ there is an absolute pointwise bound
on the physical two-band intensity, independent of cell shape and
flux.
\end{AbrProp}

\begin{proof}
Write $W=U+V$, $\rho_i=|W_i|^2$, $\rho=\rho_1+\rho_2$,
and $N_i=(\rho_i+\rho_{3-i}/2)W_i$. For the unconstrained allocation
the Euler equation has common chemical potential $Q(W)$ at mass two.
For prescribed line populations $2-m,m$, relabel to have
$0<m\le1$. The linear and cubic transverse terms vanish. Writing
$J_2$ for the mixed quadratic and $q=Q(V)$, independent dilations
give
\[
 \mu_U=(2Q(U)+J_2)/(2-m),\qquad \mu_V=(2q+J_2)/m .
\]
As in Theorem~\ref{B:ins:slope}, $J_2\ge0$ and $Q(U)\ge D-Dm$.
Thus $q+J_2\le Dm$ and both multipliers lie in $[0,2D]$.
The endpoint uses the one occupied sector alone.

Here is a local estimate for any such stationary equation with all
multipliers in $[0,\Lambda]$. Let $P$ denote the full magnetic LLL
projection, acting separately in the bands. In our units the modulus
of its plane kernel is $e^{-\pi|x-y|^2/2}$. This follows by integrating
the rank-one kernels of
$2^{1/4}e^{-\pi(x_1-k)^2}e^{2\pi ikx_2}$ over $k$, as in Fournais and Helffer~\cite[eq.~(3.13)]{B:fh}.
Periodizing with magnetic phases gives the torus kernel, by unfolding
the reproducing identity. Equivalently, in Landau gauge the Fourier
series in the periodic direction projects each frequency onto its
normalized Gaussian. The absolute kernel bound is the periodization
of the plane Gaussian. If a positive periodic weight $w$ has
$\log w$ Lipschitz with constant $\epsilon\le1/32$, weighted Young's
inequality gives
\[
 \|w^{-3/4}[P,w]W\|_4\le 8\epsilon\|w^{1/4}W\|_4 .
\]
Indeed the kernel majorant after conjugation is the periodization of
$\epsilon |z|e^{3|z|/4-\pi|z|^2/2}$. Its integral divided by
$\epsilon$ is below eight, by completing a square and integrating
$|z|e^{-\pi |z|^2/4}$. This argument also works for the vector
norm of the two bands. Take $w=w(x_1)$ in a union of complete lines.
Multiplication and $P$ then preserve the transverse character of each
line. In the full LLL any such spatial weight is admissible, including
weights depending on both coordinates. Test the Euler equation by
$P(wW)$. Distinct line characters are orthogonal for the normal
weight. Since $|N|\le\rho^{3/2}$ and
$\AbrRea\sum_i\bar N_i W_i\ge3\rho^2/4$, the commutator estimate gives
\begin{equation}
 \tfrac12\int w\rho^2\le\Lambda\int w\rho,\qquad
             \int w\rho^2\le 4\Lambda^2\int w .             \label{B:loc:moment}
\end{equation}

Set $\epsilon=1/32$ and take $w=e^{-\epsilon\Abrdist(x_1,n/s)}$
on the normal circle, $s=\sqrt2$. Its normal integral is at most
$2/\epsilon$. On $|sx_1-n|\le1/2$, tangential orthogonality gives
$\Abrav{\rho}_{x_2}\ge e^{-\pi}(|u_n|^2+|v_n|^2)$, by the two squared
Gaussians. Normal integration on that slab and Jensen therefore give
\[
 |u_n|^2+|v_n|^2
 \le \Lambda\sqrt{8s\,e^{2\pi+\epsilon/(2s)}/\epsilon}.
\]
For the full plane-periodic class take $w=e^{-\epsilon\Abrdist(x,x_0)}$
on the torus. Its integral is at most $2\pi/\epsilon^2$, by using
a nearest-point fundamental cell. One may take a larger cover to
give every unit disk an injective image. The full projected equation
lifts to it: projection of the old equivariant nonlinear term on
the cover agrees with projection on the old cell, by the unfolded
kernel. In a magnetic gauge centred at $x_0$ the ordinary
holomorphic mean-value inequality bounds $\rho(x_0)^2$ by an
absolute multiple of $\int_{B_1(x_0)}\rho^2$. Estimate
\eqref{B:loc:moment} bounds this integral uniformly.
\end{proof}

\begin{AbrCor}\label{B:loc:dilute}
Put $a=4\gamma_\tau/40000^2$. A two-line minimizer of the prescribed
line masses with $Q\le D$ and $0<m\le1$ satisfies
\[
 \AbrE[|v_n|^2\,\mathbf1_{\{|v_n|^2\ge a/2\}}]\ge am/(2B).
\]
Indeed Theorem~\ref{B:ins:twoline} gives $\AbrE|v_n|^4\ge am$.
Splitting the fourth moment at $a/2$ and using the row bound proves
the assertion. Thus a positive fraction of the minority mass must
lie on rows of nonvanishing size even on arbitrarily long periods.
\end{AbrCor}

\section{Localization of a hypothetical two-line improvement}
\label{B:sec:localgrand}
\begin{AbrThm}\label{B:loc:agmon}
Fix any rational $0<\tau\le1/2$. A finite-period strict improvement
at mass two exists if and only if, on some common period and for
some $-D<\eta<0$, the minimum of
\[
       Q(U+V)-D b_U-(D+\eta)m+D
\]
is negative. Every minimizer of such a negative problem occupies
both lines. There are universal $c_*,C_*,a_*>0$ and an integer $R$
such that, for $\mathcal B=\{n:d_n\ge a_*\}$, it satisfies
\begin{equation}
 \sum_{\Abrdist(n,\mathcal B)>R+k}|v_n|^2
  \ \le C_*e^{-c_* k}\!
      \sum_{\Abrdist(n,\mathcal B)\le R}|v_n|^2,\qquad k\ge0 .
                                                               \label{B:loc:agmonestimate}
\end{equation}
Distances are on the row circle. In particular $\mathcal B$ is nonempty.
The constants do not depend on the size of the improvement.
\end{AbrThm}

\begin{proof}
A strict mass-two trial with both lines occupied survives a small
negative tilt $\eta$. Conversely
$Q-D(b_U+m)+D<0$ implies $Q<D(b_U+m)^2/4$ by completing the square.
The finite-dimensional minimum exists by the quartic mass lower bound.
A pure first line has nonnegative grand energy by the one-line
theorem. A pure second line has grand energy at least
$D-(D+\eta)^2/D>0$. The two Euler multipliers are exactly $D,D+\eta$.
Consequently \eqref{B:loc:moment} gives a uniform bound on both rows.

Use the real Hilbert space of two complex satellite coefficients per
row. Write $K_U$ for the symmetric operator with quadratic form
$J_2(U,\xi)$ and $T_V$ for the positive operator with quadratic form
$\sum_i\Abrav{(|V_i|^2+|V_{3-i}|^2/2)|\xi_i|^2}$, using the
physical waves of the test coefficients. Polarization of the
stationarity equation in the second line gives
$(K_U+T_V)v=(D+\eta)v$. Real polarization includes the conjugate
pairing at the half turn. Put $L=K_U+T_V$. By the proof of
Theorem~\ref{B:loc:comparison}, applied to \emph{each} test vector,
\[
  \Abrav{\xi,L\xi}\ge
       \AbrE[(D+\gamma_*-CA_n)|\xi_n|^2],\qquad \gamma_*=9/200 .
\]
Moreover in real row coordinates
$\|L_{nj}\|\le C_1\sum_{h\in\AbrZ} e^{-c_1|j-n+hP|^2}$.
Indeed two bounded coefficients fill the other slots of a quartet.
For fixed test rows the real-index diameter bounds their
separation up to one. Retain half of the Gaussian in both pair
separations to bound this diameter, then sum the remaining
Gaussian over the free integer; if the test slots are on the same
side their separation is already fixed. The number of band and
two-line assignments is bounded. Periodic copies give the stated
sum, with twists of modulus one.

Let $E=\{n:CA_n\ge\gamma_*/2\}$. If $E$ were empty, the quadratic
estimate would contradict the eigenvalue equation. Put
$z_n=e^{\beta\Abrdist(n,E)}$ with $0<\beta\le1$. Symmetry and the
eigenvalue equation yield
\[
 \left|\Abrav{zv,L(zv)}-(D+\eta)\|zv\|^2\right|
 \le \frac1{2P}\sum_{n,j}\|L_{nj}\|\,|v_n||v_j|(z_n-z_j)^2
 \le C_2\beta^2\|zv\|^2 .
\]
For the last step use $(z_n-z_j)^2/(z_nz_j)
\le \beta^2\Abrdist(n,j)^2e^{\beta\Abrdist(n,j)}$ and sum the Gaussian.
On $E$ the weight is one and $A_n$ is uniformly bounded.
On its complement the potential exceeds $D+\gamma_*/2$. Choosing
$C_2\beta^2<\gamma_*/4$ gives
$\|zv\|^2\le C_3\AbrE[\mathbf1_E|v_n|^2]$.
Finally $d_n$ is uniformly bounded. Choose $R$ to make the weighted
tail $C\sum_{|j|>R}e^{-cj^2}\|d\|_\infty<\gamma_*/4$, then choose
$a_*$ such that $Ca_*\sum_j e^{-cj^2}<\gamma_*/4$.
Each site in $E$ lies within $R$ of $\mathcal B$, proving
\eqref{B:loc:agmonestimate}. Only the complementary-line quadratic
gap at the flat square enters the proof. The common displacement
and long-wave shear modes keep their original dispersion.
\end{proof}

\begin{AbrCor}[Size of a finite test for a specified deficit]\label{B:loc:window}
There is an absolute $C_4$ such that any two-line competitor of
mass two and energy at most $D-\delta$, $\delta>0$, produces a
negative isolated row defect supported in an interval of any
integer length $L>C_4/\delta$. The constant is uniform in the
spacing and the original period.
\end{AbrCor}
\begin{proof}
On the complete lines of a common period minimize the mass-two
energy first. Its rows are uniformly bounded by
Proposition~\ref{B:loc:bound}. Cut out the $L$ successive rows
starting at $j$ and set everything outside to the flat background.
Compare the isolated action with the sum of the $L$ local
periodic grand energy densities, anchoring every quartet at its
first integer index. Only quartets crossing an endpoint can give
a discrepancy. For given pair separations $a,d$ there are at most
$C(1+|a|+|d|)$ such translates, also when $L$ exceeds the old
period. The bounded row coefficients and the Gaussian make the
total error at most an absolute $C_4$. The background carries
zero grand energy per anchor: its quartic density is $D$ for
every anchor, since the chirp translation changes only constant
and affine phases in a conserving quartet. Average over $j$ in
the old period. The average action is at most $-L\delta+C_4<0$.
\end{proof}

\section{Two parallel lines with tangent orders of gcd three or four}
\label{B:sec:twofour}
Write $D=D_{\rm sq}(1/2)$, $H_p=\{(j/p,j/p)\}$ modulo $\AbrZ^2$ and
$d=(1/2,1/2)$. Put $S_n=\sum_{m\le n,\,m\bmod4\in\{2,3\}}M_m$.
A superscript $\times$ restricts the Taylor output to products with
one label from each line, with both orderings added before taking the
squared norm. For distinct lines these total-label sectors are disjoint
from the two internal sectors, even at a half turn. Set
$W=t_{1A}t_{2B}+t_{1B}t_{2A}$ for the two lines $A,B$.

\begin{AbrThm}\label{B:four:energy}
At total mass two, arbitrary complex occupations of $a+H_p$ and $b+H_q$
satisfy $Q_{1/2}\ge D$ whenever $\gcd(p,q)\le4$. All spacings and
registrations are allowed. Equality requires an equal-mass square pair
at one common relative label, up to the common symmetries and component
phases. The orders $p$ and $q$ have no individual upper bound.
\end{AbrThm}

For $g=\gcd(p,q)$, partition each line into cosets of $H_g$. Once a
mixed total is fixed, the forward pairs form exactly one fiber of the
addition map for one pair of these cosets. Indeed any two solutions
differ by $(h,-h)$ with $h\in H_p\cap H_q=H_g$. Different coset pairs
therefore have disjoint sets of totals. Within each coset pair there
are $g$ totals. With the two band-two carriers shifted by $d$, the
physical coefficients across these totals form two matrices of rank
at most one,
\[
             F_{ij}=x_{Ai}y_{Bj},\qquad B_{ji}=x_{Bj}y_{Ai}.
\]
Unit phases associated with a choice of lifts preserve the absolute
values in each matrix. We use rank one only in the physical basis, or
in identities involving these absolute values. A common translation
by $h\in H_g$ changes the total by $2h$ and preserves the spectrum of
its mixed Gram. In any one total choose the forward representative
$(0,k+d)$ after common translation, put $S=k+d$, and take the origins
$H_g$ and $k+H_g$ for the two orderings in \eqref{B:share:gram}.
Write $k=(x,x-t)$ with $0<t\le1/2$ after the square symmetries.

\paragraph{An exact null vector of the relaxed Gram.}
Let $R$ act on the relative holomorphic coordinate by $w\mapsto iw$.
For a displaced primitive square pair with first origin $c$, second
origin $b$ and $b-c=d\bmod\AbrZ^2$, the relative Taylor degrees belong
to $0,1\bmod4$ by \eqref{B:cent:selection}. Relative magnetic
translation $T_v\otimes T_{-v}$ acts on its entire product as
$P_z(w)\mapsto e^{2\pi\bar v w-\pi|v|^2}P_z(w-v)$. Summing this
operator over $v,iv,-v,-iv$ commutes with $R$. The resulting four
columns therefore annihilate every forbidden Taylor order. This gives
an exact family for arbitrary $0<t\le1/2$. Put $k=(0,-t)$,
$h=(1-t)/2$, $c=(k+(1,0))/2$, $b=S-c$ and $v=-c$. In the order
\[
             0,\quad(h,h),\quad k,\quad k+(1-h,1-h)
\]
the coefficients, after division by the first, are
\begin{equation}
     1,\qquad e^{2\pi i h/2},\qquad e^{2\pi i(1/2-t/4)},\qquad -i .
                                                        \label{B:four:orbit}
\end{equation}
Indeed the translation contributes $e^{\pi i v\wedge(c-b)}$ with $v$
replaced by its successive rotations. Replacing a raw origin $a+n$
by $a$ contributes $e^{\pi i(S-2a)\wedge n}$. The four $n$ are
$(0,0),(0,-1),(1,0),(0,0)$ in the displayed order. In particular
these nulls occur at $t=1/g$ for every odd $g\ge3$. At $g=3$, $t=1/3$
the six-column unit vector at the reference total is
\[
 v=\tfrac12(1,e^{\pi i/3},0,e^{5\pi i/6},0,-i).
\]

\paragraph{The product restriction at one third.}
All three totals are common translates since $2H_3=H_3$. Within
each ordering the missing forward or reverse entry has a fixed
difference $i-j$ across the totals. At any total $s$, take the other
two entries $u_s,v_s$ of one ordering in its $3$ by $3$ product
matrix. They have distinct rows and columns. Swapping their column
indices gives two entries in the missing difference class. Their
product has the same absolute value as $u_sv_s$. Over the three
totals each missing entry occurs twice. If $F_0$ denotes the squared
mass in the missing class and $F_1$ the rest, then
\[
 \sum_s(|u_s|+|v_s|)^2\le F_1+\min(F_1,2F_0)
                         \le\tfrac43(F_0+F_1).
\]
Applying this to both orderings and using the four moduli $1/2$ in
\eqref{B:four:orbit} shows that the sum of the squared projections onto
the three proposed unit vectors is at most $2W/3$ within the coset
pair. The proof permits arbitrary phases on the four slots in each
vector. This observation will also be used at nearby registrations.

\paragraph{Continuous determinant certificates.}
Use the eight degrees $2,3,6,7,10,11,14,15$. For $g=3$ use their full
six-column Gram. For $g=4$ the map $a\mapsto S-a$ interchanges the
two ordered sets since $d\in H_4$. A column at $S-a$ equals $(-1)^m$
times the column at $a$ for Taylor degree $m$, in these paired lifts.
Symmetric and antisymmetric combinations thus reduce the full Gram
to twice each of two forward four-column matrices, one for the even
orders and one for the odd orders.

Here are the formulas and bounds used to verify the determinants.
Label two origins by $(u,h)$ and $(v,h')$, meaning $uk+(h,h)$
and $vk+(h',h')$ with $u,v=0,1$ and tangent indices in
$\{0,1/g,\ldots,(g-1)/g\}$. Write $w_{0h}=-h/2$ and
$w_{1h}=h/2-1/4$. Conjugating away the entry phase
$e^{2\pi i(w_{vh'}-w_{uh})t}$ gives an integer-frequency Laurent
matrix $H(x,t)$. Let $f$ denote the sum of the selected $f_m$ in
\eqref{B:share:gram}, and $\widehat f=\sum_m(-1)^m f_m$. Its entries
are sums of terms $A e^{2\pi i(Fx+Tt)}$ over $i,j\in\AbrZ$,
\begin{align*}
 u=v:\quad &A=f(i+h-h',j+h-h')e^{2\pi i(i-j)(h+h'-1/2)},\\
 &F=(2u-1)(i-j),\qquad T=-(2u-1)i,\\
 u=0,\ v=1:\quad &A=\widehat f(i-\nu,j+\nu)e^{2\pi i(i+j)(h-h')},\\
 &\nu=h+h'-1/2,\qquad F=-i-j,\qquad T=j .
\end{align*}
The second identity follows by Poisson summation on $n+a-c$ in
\eqref{B:share:gram}, using $\widehat f_m=(-1)^m f_m$; conjugation
fills the lower triangle. All entries have modulus $<128$. The
determinants are invariant under central inversion of $k$ and under
interchange of its two coordinates, by the covariance of
\eqref{B:share:gram} (reflection conjugates the phases). The period
in $x$ includes $1/l$ with $l=g/\gcd(2,g)$: shifting $k$ by
$2h_0$, $h_0\in H_g$, relabels the second coset and changes the total
by the common translation $h_0$. This applies also to the forward
exchange blocks. The determinants are consequently even in $2x-t$
and $t$ separately. They admit polynomial approximants in
\[
                   X=\cos(l\pi(2x-t)),\qquad Y=\cos(\pi t).
\]

Take $|i|,|j|\le10$. The omitted per-coordinate Gaussian begins at
absolute value at least $10$ for the matrices used here. The bound
$|f_m(y)|\le 5^m e^{-\pi|y|^2/2}$, summing the partner coordinate
and the decreasing geometric tail, gives at most $16\cdot8\cdot
5^{15}2^{-220}$ for the omitted entries. The cutoff at $|y|^2\ge192$
inside the retained rectangle costs at most $441\cdot8\cdot5^{15}
2^{-425}$. The Laguerre recurrence and roots of unity are enclosed
on integer scales as in Section~\ref{B:sec:cohcells}. At coefficient
scale $2^{150}$ the entry error including both components and
rounding is below $10^{-40}$. The absolute coefficient sum of every
rounded entry is below $126$, using the sum of the absolute real and
imaginary parts. The determinant error of a matrix of size $n\le6$
is bounded by $n!n128^{n-1}$ times the entry error.

The truncated determinant is computed exactly by transforms on a
$256$ by $128$ frequency grid modulo primes with $256\mid p-1$.
All integer coefficients satisfy the product bound $n!C^n$ with
$C$ the maximum absolute entry coefficient sum in integer units.
The Chinese remainder modulus exceeds twice this bound. There is no
aliasing since $|F|\le20n$, $|T|\le10n$ for determinant terms.
Averaging the polynomial over the exact determinant symmetries sends
a term $(F,T)$ to zero unless $l\mid F$, and otherwise to
$T_{|F|/l}(X)T_{|F+2T|}(Y)$, with $T_j$ the Chebyshev polynomial.
After a checked coefficient tail is removed, the uniform error is
less than $10^{-25}$. The verifier converts to tensor Bernstein
form on each rectangle with outward error bounds and bisects with
downward-rounded coefficients. This proves the following lower bounds
throughout $0\le Y\le1-1/125000$, which includes $1/500\le t\le1/2$.
Here $X_*=-1+10^{-10}$ and the inequalities defining a hole may
include its boundary.
\begin{center}\small
\begin{tabular}{lccc}
Matrix & bidegree & lower bound & excluded rectangle\\\hline
Full, $g=3$ &(10,33)&$10^{-21}$&$X\le X_*,\ |Y-1/2|\le10^{-6}$\\
Even and odd, $g=4$ &(11,22)&$10^{-23}$&$X\le X_*,\ Y\le10^{-6}$
\end{tabular}
\end{center}
The three rectangle tests for $g=3$ take $26,1,1$ accepted boxes.
Both rectangles for each $g=4$ determinant pass before bisection.
Positivity of the exact Grams and the upper norm bound $128n$ turn
these determinant bounds into lower eigenvalue bounds $10^{-36}$
and $10^{-32}$, respectively.

\paragraph{Restoring the excluded rectangles.}
At $g=3$, $k_0=(0,-1/3)$, integer positive pivots verify
$G(k_0)+8vv^*>7I$. Formula~\eqref{B:four:orbit} then gives
$G(k_0)\ge7(I-vv^*)$ and a simple null. The certificate also checks
the null independently by Poisson summation and cyclotomic arithmetic,
as documented in the source. In its rectangle, $|t-1/3|<5\cdot10^{-7}$
and $2x-t$ is within $1/400000$ of an odd multiple of $1/3$. These
follow from the mean value theorem and $1-\cos(\pi u)\ge2u^2$ for
$|u|\le1$. After a period shift $x$ is correspondingly close to zero.
For the phased matrix $H$, variation is bounded by
\begin{equation}
       2n10^{-40}+2\pi n\,126(20|\delta x|+10|\delta t|).
                                                        \label{B:four:variation}
\end{equation}
This is $<1/3$. The product projection estimate, summed over its
three translated totals, gives $S_{15}^{\times}\ge 2W$ for a coset
pair whose totals lie in this rectangle.

At $g=4$ translate an exceptional total to the centre
$k_0=(0,-1/2)$ up to a shift of $x$ by $1/2$. The other parity of
totals then has centre $k_0+(1/4,1/4)$. Each parity comprises two
common translates. At the latter centre the full Gram exceeds $7I$.
At the former centre each four-column compression selecting indices
of one parity on the forward side and one arbitrary parity on the
reverse side exceeds $2I$. All five assertions are checked by exact
positive pivots after a rounding allowance. Here $|t-1/2|<5\cdot
10^{-7}$ and $2x-t$ is within $1/280000$ of a half-integer with odd
numerator over two. Formula~\eqref{B:four:variation} with $n=8$ costs
less than $1/2$ in both parities.

Normalize $W=1$ within the coset pair and let $e$ be the mass in the
complementary, coercive total parity. If $e\ge1/4096$, that parity
alone gives at least $6e>1/2048$. Otherwise, in each ordering let
$a,b$ be its two contributions from parity rectangles of exceptional
total parity. The two crossed parity masses have product $ab$ by rank
one, so $\min(a,b)$ is at most half their sum. Retain the larger
rectangle in each ordering. The exceptional-parity discarded mass
is at most $e/2$. The retained compression exceeds $I$, and the full
Gram has norm below $1024$. The triangle inequality in its square root
gives a lower bound $(\sqrt{1-3e/2}-\sqrt{1024e/2})^2>1/4$ here.
Thus $S_{15}^{\times}\ge W/2048$ in the exceptional region. If one
parity falls there, its partner is treated in this same argument. If
neither does, both use the determinant estimate.

\begin{proof}[Completion of Theorem~\ref{B:four:energy}]
For $1/500\le t\le1/2$ the mixed-sector estimates summed over all
coset pairs give $S_{15}^{\times}\ge\lambda_g W$ with
$\lambda_3=10^{-36}$ and $\lambda_4=10^{-32}$. At $Q\le D$,
$S_{15}^{\times}\le S_{83}<2.87\,10^{-51}$ by
Theorem~\ref{B:ins:finite}. Both band populations exceed $0.99$.
Use as major line the one containing at least half the first band.
As in Theorem~\ref{B:gcd:two}, the minor line has mass $m\le5W$.
Then $gm<1.13\,10^{-10}$. Theorem~\ref{B:ins:twoline} excludes
$m>0$, and Theorem~\ref{B:ex:main} classifies equality. Theorem~\ref{B:wd:main}
covers the smaller spacings and Theorem~\ref{B:gcd:two} covers the
previous gcds.
\end{proof}

\begin{AbrCor}\label{B:four:many}
In Corollary~\ref{B:gcd:many} the pairwise gcd allowance increases to
four, with the same separation, mixed-sum uniqueness and equality
conditions. Both this comparison and Theorem~\ref{B:four:energy}
transfer to free axial prisms at uniform imposed field when the
admissible horizontal slices satisfy the corresponding support
condition.
\end{AbrCor}
\begin{proof}
Each distinct pair contributes at least $10^{-36}$ times its off-line
product mass. In the proof of Corollary~\ref{B:gcd:many} this gives
$m\le 10\cdot 2.87\,10^{-15}$. The CRT error after summing is at most
$80000\sqrt h\,m$, so $Q-D\ge (9/200)m-1600000000m^2$. For the
prism, quartic homogeneity gives the planar lower bound $D(s/2)^2$
at slice mass $s$. Jensen at mean slice mass two and the nonnegative
longitudinal terms give the bound; a constant axial extension attains it.
\end{proof}

\section{A rotation estimate on any two lines and its observation scale}
\label{B:sec:relativeangular}
The following estimate concerns the spatial mean in the relative
coordinate as well as the centre coordinate. It applies to every
finite pair of tangent orders. Write $A_i,B_i$ for the two line
packets in component $i$, in one physical primitive basis, and set
\[
 P(z,w)=A_1(z+w)B_2(z-w)+B_1(z+w)A_2(z-w).
\]
Use symmetric gauge. The norm below is the normalized mean of the
squared modulus over both planar variables. Equivalently one can
average the two particle coordinates independently; for periodic
fields the change of variables is a finite covering after enlargement
of the period. The columns with distinct ordered physical labels are
orthonormal in this norm. In fact they are products of normalized
primitive waves at independent points, and distinct one-particle
characters are orthogonal. Thus $\|P\|^2=W$. Square-periodic covers
suffice for rational registrations. For finite magnetic-character
sums with real registrations the same means follow by expanding
absolute products into their convergent Gaussian Fourier series and
averaging each character. All rotations below act on $w$ alone.

Let $\Pi$ be the orthogonal projector onto degrees $2,3\bmod4$ of a
relative entire factor. Writing $RP(z,w)=P(z,iw)$, this is
\begin{equation}
 \Pi=\tfrac12 I+\tfrac{-1+i}{4}R+\tfrac{-1-i}{4}R^{-1}.
                                                       \label{B:ang:project}
\end{equation}
The symmetric-gauge Gaussian $e^{-\pi(|z|^2+|w|^2)}$ commutes with
$R$. Define $M_m^\times$ by \eqref{B:sphere:jets} on $P$, with both
mixed orderings included. It equals the sum of their fixed-total
Gram forms, with no cross-total contribution.

\begin{AbrThm}\label{B:ang:global}
For arbitrary finite coherent occupations on two parallel diagonal
lines at circular spacing $0<t\le1/2$,
\begin{align}
 \|\Pi P\|^2&\ge c_t W,&
 c_t&=\begin{cases}1/160,&0<t<1/2,\\1/76,&t=1/2.\end{cases}
                                                        \label{B:ang:gap}\\
 \|\Pi P\|^2&=\lim_{r\uparrow1}(1-r)
       \sum_{m\bmod4\in\{2,3\}} r^m M_m^\times .       \label{B:ang:abel}
\end{align}
In particular, simultaneous vanishing of all forbidden mixed moments
forces $W=0$ for every tangent period. For each fixed $g$ and compact
spacing interval in $(0,1/2]$, some finite cutoff and some strictly
positive mixed-product lower bound work for all pairs of tangent
orders with gcd $g$, independently of the two larger orders.
\end{AbrThm}

\begin{proof}
Fix a total $S$ whenever taking a rotation. Relative translation by
$n\in\AbrZ^2$ is $T_n\otimes T_{-n}$. A product with physical labels
$a,b$ has relative character $r_0=a-b$ through
$e^{2\pi i n\wedge r_0}$; the two primitive boundary multipliers
cancel. The commuting translations separate these characters, and
$R$ permutes their spaces by quarter rotation. Different totals and
different relative character orbits are orthogonal in the joint
mean. Repeated occurrences of one $(S,r_0)$ are still orthogonal
before applying $\Pi$ by the independent-particle norm calculation.
These facts allow squared coefficient masses to be counted even when
the relative character has several representations.

Suppose first $0<t<1/2$. The available relative characters have
transverse coordinate $t$ or $-t$. For $(u,v)$ on these two lines,
a quarter rotation has transverse coordinate $\pm(u+v)$. Both belong
to the permitted transverse set only at the two orbits
\[
 {\cal O}=\{(0,\pm t),(\pm t,0)\},\qquad {\cal O}+d.
\]
Indeed addition and subtraction give $2u=0$ or $2v=0$ in $\AbrR/\AbrZ$.
These two four-cycles are disjoint. On all other character orbits
the quarter-rotated support is disjoint from the original one, so
\eqref{B:ang:project} gives precisely half the mass. Write $E=\|\Pi P\|^2$
and denote this off-orbit mass by $e$. Then $e\le2E$.

In one ordering the possible characters on the two exceptional
orbits fall into two classes modulo $K=\{0,d\}$. For the ordering
of transverse coordinate $-t$ the classes are $(0,t)+K$ and
$(-t,0)+K$; the other ordering is obtained by negation. At one total
let $m_1,m_2$ be the squared masses of the two classes in one
ordering. Choose an ordered pair of its entries $(a,b),(a',b')$,
one from each class. Their crossed entries $(a,b'),(a',b)$ have the
same relative character $u=a-b'=a'-b$, and $2u=(a-b)+(a'-b')$.
The two original classes are distinct modulo $K$. If $u$ belonged
to either class, this equation in the quotient by $K$ would identify
the two classes. Thus both crossed entries contribute to $e$.
Rank one gives equality of the absolute products of the two original
and the two crossed entries. Furthermore, for a fixed crossed entry
in its first role, specifying its first origin leaves at most two
choices for the original second label, one for each character in
the first class. The total determines the fourth label. There are
at most two further choices when the entry is in its second role.
Consequently, summing over totals and orderings and using
$2|uv|\le|u|^2+|v|^2$ yields the conservative bound
\[
 \sum\min(m_1,m_2)\le\sum\sqrt{m_1m_2}
 \le\sum_{\text{pairs across classes}}|P_{ab}P_{a'b'}|\le4e.
\]
Discard the off-orbit entries and the smaller class in each such
choice. This removes squared norm at most $5e$. In each remaining
four-cycle and total there is at most one character per ordering:
each class meets a given orbit at just one character. On at most
two character spaces in a four-cycle the compression of $\Pi$ is
at least $(2-\sqrt2)I/4>I/8$. For opposite spaces the two rotation
terms have zero compression. For adjacent spaces exactly one unitary
map and its adjoint couple them, with coefficient of modulus
$\sqrt2/4$. This bound retains all multiplicities inside a space.
The triangle inequality for $\Pi$ gives
\[
        (W-10E)/8\le(1+\sqrt{10})^2E<18E\quad(E>0),
\]
and $E=0$ forces $W=0$ by the same argument. This proves the first
constant.

At the half turn the two transverse lines of relative characters
coincide. Only $(0,1/2),(1/2,0)$ have their quarter rotations on
that line. These two form one orbit, and again their complementary
mass $e$ is at most $2E$. In each ordering the good pairs match one
coset of $K$ on the first side to one on the second, with a fixed
shift. Normalize a nonempty ordering to unit mass and let $p_i,q_i$
be its two matched coset probability distributions. If their missed
mass is $\delta=1-\sum p_iq_i$, a largest $p_j$ has $p_j\ge1-\delta$
and $p_jq_j\ge p_j-\delta\ge1-2\delta$. Retain a single such matched
rectangle in each ordering. The removed squared norm is at most $2e$.

For the retained product $P'$ each ordering at a fixed total has only
one relative character, since its first origins differ by elements
of $K$ and $r_0=2a-S$. If the two orderings have disjoint totals,
\eqref{B:ang:project} gives $\|\Pi P'\|^2=\|P'\|^2/2$, including
one nonempty ordering alone. If they share a total, take a forward
physical pair $(a,b+d)$ and a reverse one $(b',a'+d)$ at this total.
Then $2(b'-b)$ belongs to $K$, by adding their two special relative
characters and using $2d=0$. Since $b'-b$ is tangent, it lies in
$H_4$ and $a'-a$ lies there too. Thus the retained rectangles embed
in one pair of $H_4$ cosets. Their registration, modulo $K$, is
$(1/2,0)$, because the forward relative character is special. 

The retained four-column compressions can be evaluated directly in the
joint mean. We derive the required formula for arbitrary planar labels.
For $a_r=2(1-r)/r$, polar integration of the Taylor series gives
\begin{equation}
 A_P(r):=(1-r)\sum_{m\bmod4\in\{2,3\}}r^m M_m^\times
 =\AbrE_z\int_{\AbrR^2}a_r e^{-\pi a_r|w|^2}|\Pi P(z,w)|^2\,dw .
                                                        \label{B:ang:heat}
\end{equation}
The angular integral removes cross terms. Integrating the remaining
powers of $2\pi|w|^2$ gives $m!r^{m+1}$. The centred holomorphic factors
of the two components have cancelling linear centre phases. The broad
Gaussian converges to the spatial mean, first for each Fourier character
and then by uniform approximation. This proves \eqref{B:ang:abel}.

For one total $S$ choose the pair lifts $(a,S-a)$, with distinct first
labels modulo $\AbrZ^2$. The exact matrix of the joint forbidden projection
on these columns is
\begin{align}
 G_\infty&=\tfrac12 I-\tfrac14(C+C^*),\nonumber\\
 C_{ac}&=e^{2\pi i(a-S/2)\wedge(c-S/2)-\pi i|h|^2}
       \mathbf1_{\ell-h+d\in\AbrZ^2},\qquad h=a-c,                    \label{B:ang:closed}\\
 \ell&=((a+c-S)_2,-(a+c-S)_1).\nonumber
\end{align}
Indeed set $G(z)=\sum_{m\ge0}z^m K_m$ in \eqref{B:share:gram} for
$|z|<1$. The Laguerre generating Gaussian has prefactor $(1-z)^{-1}$
and exponent $-\pi(1+z)|n+h|^2/(1-z)$. For $z=r\uparrow1$ the
only surviving term in $(1-r)G(r)$ has $a=c,n=0$, giving $I$. For
$z=ir$ take out $e^{-\pi i|n+h|^2}$. The remaining Gaussian parameter
is $v=(1+ir)/(1-ir)-i$. Its reciprocal is
$(1+r)/(2(1-r))+i/2$, and $(1-r)/[(1-ir)v]=(1+i)/2$.
The integer chirp supplies $e^{2\pi i n\cdot d}$, giving frequency
$p=\ell-h+d$. Poisson summation leaves a surviving term exactly when
$p\in\AbrZ^2$, at reciprocal index $p$. Its residual shift phase is one,
and the phase $e^{-\pi i|h|^2}$ stays outside the sum. Thus
$(1-r)G(ir)\to(1+i)C/2$. The fourth-root filter
\eqref{B:ang:project} gives \eqref{B:ang:closed} since $G(-ir)=G(ir)^*$.
This formula permits arbitrary repeated Fourier differences at a fixed
total and has no Gaussian tail.

In the coupled half-turn rectangles, put $k=(0,-1/2)$ and
$S_s=k+d+(s/4,s/4)$, $0\le s<4$. Select either parity $p$ among the
four forward origins and either parity $q$ among the four reverse
origins. Denote these four columns by $J$. Direct arithmetic in
\eqref{B:ang:closed} gives
\[
 \big[(C+C^*)_{J,J}\big]^2=
 \begin{cases}2I,&s\text{ even and }p\ne q,\\0,&\text{otherwise}.
 \end{cases}
\]
For reproducibility multiply the coordinates of $a,c,S_s$ by four,
denoting the resulting integers by $A,B,T$. For an admitted entry the
exponent of $e^{2\pi i/64}$ in $C_{ac}$ is
$(2A-T)\wedge(2B-T)-2|A-B|^2$. Multiplying the four-column matrices,
reducing powers by $X^{32}=-1$, gives four copies of the first case
and twelve of the second; the source carries out these integer products.
The compression of $G_\infty$ is consequently at least
$(2-\sqrt2)I/4>I/8$ in every case. The disjoint-total case already
had coefficient $1/2$. Thus $\|\Pi P'\|^2\ge q_0\|P'\|^2$ with
$q_0=1/8$. As $\|P-P'\|^2\le2e\le4E$, one has
$q_0(W-4E)\le9E$. This gives $E\ge W/76$.

Finally, in one pair of $H_g$ cosets normalize the two rank-one
arrays by $W=1$. They form a compact set, including either zero
array. Together with the compact registration and separated spacing
parameters, this gives a compact family in finitely many local
choices of lifts. Each finite mixed moment sum is continuous by
\eqref{B:share:gram}. These sums increase with the cutoff and at every
point at least one is positive by \eqref{B:ang:abel} and \eqref{B:ang:gap}.
A finite subcover gives the asserted cutoff and margin. The CRT
partition in Section~\ref{B:sec:twofour} transfers it to the larger
orders. This argument supplies no rate in $g$.
\end{proof}

\begin{AbrCor}[Explicit observation on a rational square cover]\label{B:ang:scale}
Suppose the mixed relative characters have common square denominator
$L$, meaning that each is in $L^{-1}\AbrZ^2/\AbrZ^2$ in primitive square
coordinates. This also holds after quarter rotation. For
$r=2L^2/(2L^2+1)$,
\[
       (1-r)\sum_{\substack{m\le48L^2\\m\bmod4\in\{2,3\}}}
                 r^m M_m^\times\ \ge\ \tfrac12 c_t W .
\]
\end{AbrCor}
\begin{proof}
For $aL^2\le1$ the periodization of $a e^{-\pi a|w|^2}$ on the
$L$-square, relative to normalized area, differs from one by at most
$\sum_{n\ne0}e^{-\pi|n|^2}<1/4$ by Poisson summation. Equation
\eqref{B:ang:heat} gives $A_P(r)\ge3c_tW/4$. At $r'=(1+r)/2$ the
same upper bound, before applying $\Pi$, yields at most $5W/4$ for
the Abel mean of all orders. The tail above $N$ at $r$ is at most
$(5/2)W\exp[-(N+1)(1-r)/2]$, since $r/r'\le e^{-(1-r)/2}$.
For $N=48L^2$ this is below $(5/2)e^{-8}W<W/640\le c_tW/4$.
\end{proof}

\begin{AbrProp}[A finite set of moments misses separated domains]\label{B:ang:wall}
Fix a nonzero rational separation and a rational registration in the
complementary half-row family of Theorem~\ref{B:tw:walls}. Along compatible
even periods $P_0\to\infty$, both lines carry half of each band. Thus
$W=1/2$ and $Q-D$ is positive of order $1/P_0$. For all $0<r<1$,
\begin{equation}
                   A_P(r)\le \frac{C}{P_0}\big(1+a_r^{-1/2}\big).
                                                        \label{B:ang:wallheat}
\end{equation}
In particular the averaged finite sum $S_N^\times/(N+1)$ tends to
zero whenever $N=o(P_0^2)$. For a fixed rational registry one may
take $L=O(P_0)$ along a common multiple sequence. Thus the quadratic
order of the observation scale in Corollary~\ref{B:ang:scale} cannot be
reduced in power uniformly over these almost minimizing fields.
\end{AbrProp}
\begin{proof}
Write $s=\sqrt2$ and use the two complementary masks in
\eqref{B:diag:waves}. The squared modulus of either masked wave is
bounded by $C\sum_{n\text{ in its mask}}e^{-c(x-(n+t_a)/s)^2}$,
by Cauchy--Schwarz and the uniform bound on the full translated
Gaussian sum. At relative displacement $w$ let $w_x$ denote its
normal coordinate in this frame. Integrating the product of the two
envelopes over a centre period gives at most
\[
 \frac{C}{P_0}\sum_{j\in\AbrZ}|j|e^{-c'(j+t-2s w_x)^2}
                 \le \frac{C'}{P_0}(1+|w|).
\]
Indeed at displacement $j$ at most $|j|$ starting rows in one
half-mask have their partner in the opposite half-mask (the same
bound holds on reversing the masks). The elementary product inequality
$|u+v|^2\le2|u|^2+2|v|^2$ includes the two mixed orderings. The
Gaussian norm in \eqref{B:ang:heat} makes $\Pi$ a contraction, proving
\eqref{B:ang:wallheat}. For $N\ge1$ take $r=N/(N+1)$ and use
$r^N\ge e^{-1}$. The stated upper bound on the averaged finite sum
is $C(1+\sqrt N)/P_0$. The energies follow from Theorem~\ref{B:tw:walls}.
\end{proof}

\begin{AbrCor}[An orbital mass test for arbitrary planar occupations]\label{B:ang:plane}
Take arbitrary finite coherent Bloch supports in both components. Use
the full product $P(z,w)=\psi_1(z+w)\psi_2(z-w)$, with the physical
band displacement absorbed in the labels. At a fixed total $S$ and a
relative-character four-cycle, label the successive spaces by
$j=0,1,2,3$. Let $w_j$ be the sum of $|x_a y_b|^2$ over all ordered
pairs at that total and relative character, including every repeated
representation. If $E_{S,O}$ denotes the contribution to the joint
mean $\|\Pi P\|^2$, then
\begin{equation}
 E_{S,O}\ \ge\ \tfrac12\big(\sqrt{w_0+w_2}-\sqrt{w_1+w_3}\big)^2 .
                                                       \label{B:ang:imbalance}
\end{equation}
If $w_0=0$, one also has
\[
 E_{S,O}\ge\tfrac12\left[w_1+w_2+w_3-
  \left(\tfrac12\sqrt{w_1}+\tfrac1{\sqrt2}\sqrt{w_2}
                            +\tfrac12\sqrt{w_3}\right)^2\right].
\]
Thus a nonempty three-character orbit with zero forbidden output has
squared masses in ratio $1:2:1$ in consecutive order. An orbit with
at most two occupied characters contributes at least
$(2-\sqrt2)\sum w_j/4$. The bounds add over all totals and four-cycles,
including totals shared among different planar directions.
\end{AbrCor}
\begin{proof}
Distinct ordered pairs are orthogonal before projection in the joint
mean. Multiplication by $(-1)^j$ on the $j$th character space defines
an involution $J$ with $JR=-RJ$. It interchanges the two angular
subspaces. For the orbit vector $V$ with mass $M=\sum w_j$, this gives
$|\langle V,JV\rangle|\le2\sqrt{E_{S,O}(M-E_{S,O})}$ and hence
\eqref{B:ang:imbalance}. With three consecutive spaces, use powers of
$R$ to identify them unitarily. The compression of \eqref{B:ang:project}
has diagonal $1/2$ and, up to a diagonal phase, adjacent entries
$\sqrt2/4$. Its eigenvalues are $0,1/2,1$, with normalized null
vector of component moduli $1/2,1/\sqrt2,1/2$. Cauchy--Schwarz
bounds the norm of the projection on its kernel by the weighted sum
of the three component norms. The two-space estimate was proved in
Theorem~\ref{B:ang:global}. No independent-phase assumption is needed.
\end{proof}

For arbitrary two-dimensional occupation Theorem~\ref{B:loc:finite} gives
$0\le D-D_*<8.95\,10^{-136}$. Whether the difference vanishes remains open
in this manuscript. The positive-projection
estimate concerns a mean over all particle separations. To establish
the energy sign for unrestricted periods one still needs a comparison
that also prices the spatial interfaces or controls the high orders
on the period-dependent scale above. A strict counterexample requires
a physical state with a certified negative energy difference.

\section{Two complete lines with a common tangent divisor through eight}
\label{B:sec:eightfiber}
Work at half coupling and total mass two. Let $D=D_{\rm sq}(1/2)$ and
retain $H_p,d,W,S_{15}^{\times}$ from Section~\ref{B:sec:twofour}.
The following theorem permits each of the two components to occupy
both lines with independent complex amplitudes.
\begin{AbrThm}\label{B:eight:main}
For two parallel Bloch diagonals of tangent orders $p,q$ with
$\gcd(p,q)\le8$, the minimum at every transverse spacing and tangent
registration equals $D$. At positive spacing every finite-cell
equality pair occupies a single common relative label and is a balanced
displaced square. Neither individual period has an upper bound.
For spacings $1/500\le t\le1/2$ the physical mixed products satisfy
\begin{equation}
                   S_{15}^{\times}\ge10^{-52}W .             \label{B:eight:gap}
\end{equation}
\end{AbrThm}

\paragraph{Bounds on the continuous parameter domain.}
Write $g=\gcd(p,q)$ and consider one pair of $H_g$ cosets as in
Section~\ref{B:sec:twofour}. It suffices to treat $g=5,6,7,8$. We use the
same eight relative degrees and write $l=g/\gcd(g,2)$. At odd $g$
we use all $2g$ columns at a fixed total. At even $g$ the two
positive blocks are twice the forward Grams of the four even and
the four odd degrees. The following determinant estimates concern
the forward Grams before this factor of two. In the variables
$X=\cos(l\pi(2x-t))$, $Y=\cos(\pi t)$, use the rectangle
$[-1,1]\times[0,1-19\cdot10^{-6}]$. It contains the stated spacings
by $1-\cos z\ge z^2/2-z^4/24$ for $0\le z\le\pi/500$ applied at
$z=\pi/500$. Delete the boxes
\[
 |X-(-1)^j|\le10^{-14},\qquad |Y-y_j|\le10^{-9},
 \qquad 1\le j\le\lfloor l/2\rfloor .
\]
Here $y_j$ is the cosine $\cos(\pi j/l)$ rounded onto a decimal grid
of step $10^{-16}$ after a $2^{-200}$ interval evaluation. The error
is less than $2\cdot10^{-16}$. The table gives strict determinant
lower bounds on the complement, including its box boundaries.
\begin{center}\small
\begin{tabular}{clccc}
$g$ & Gram & Chebyshev bidegree & lower bound & accepted rectangles\\\hline
5 & full & $(10,51)$ & $10^{-26}$ & 25\\
6 & even, odd & $(10,32),(11,33)$ & $10^{-36}$ & 46, 3\\
7 & full & $(8,60)$ & $10^{-33}$ & 7\\
8 & even, odd & $(8,34),(9,36)$ & $10^{-41}$ & 4, 20
\end{tabular}
\end{center}

We detail the error estimates used to establish the table.
In the phased matrix of Section~\ref{B:sec:twofour} take Cartesian
variables $k_1=x$, $k_2=x-t$. For origins $(u,h),(v,h')$ the
integer frequency of the $(i,j)$ term is
$(-(2u-1)j,(2u-1)i)$ when $u=v$ and $(-i,-j)$ when $(u,v)=(0,1)$.
The constant phases and radial Gaussians are those displayed there.
Use $|i|,|j|\le11$ and cut retained Laurent frequencies at
$|f_1|,|f_2|\le9$, summing the absolute coefficients discarded
at this second step. The first omitted coordinate has magnitude at
least $10.5$ in the shifted Gaussian. The bound
$|f_m(z)|\le5^m e^{-\pi|z|^2/2}$ and the geometric tail give
$16\cdot8\cdot5^{15}2^{-247}$ for the outer omission. Discarding
$|z|^2\ge192$ inside the rectangle costs at most
$23^2\cdot8\cdot5^{15}2^{-425}$. The radial recurrence and the
root-of-unity Taylor intervals are rounded at $2^{-200}$. Allowing
$100$ such units per retained site, including Hermitian symmetrization,
bounds the total entry error by $3.4\cdot10^{-56}$. The entry
coefficient sums are below 32 and the exact diagonals are below 24.

For an exact positive Gram of size $n$ every $k$-minor has absolute
value at most $24^k$. Indeed it is an inner product of two exterior
products and each squared norm is bounded by Hadamard's inequality.
Expansion in complementary minors therefore bounds the determinant
error for entry error $\epsilon$ by
\[
       \sum_{j=1}^{n}\binom nj^2j!\,\epsilon^j24^{n-j}.
\]
The integer Laurent determinant is recovered by modular elimination
on a square Fourier grid of side greater than $18n$ and by Chinese
remaindering past twice its coefficient bound. If $C$ bounds the
integer coefficient sum per entry, $n!C^n$ bounds the sum for the
determinant. Its symmetry average sends a frequency $(f_1,f_2)$ to
zero unless $l\mid f_1+f_2$. Otherwise it sends it to
$T_{|f_1+f_2|/l}(X)T_{|f_1-f_2|}(Y)$. Conjugate coefficients combine
to a real number. The symmetry average is a contraction in the
uniform norm. Dropping small coefficients by their total absolute
sum and rounding the rest to $2^{-220}$ gives total errors respectively
below $9\cdot10^{-42}$, $10^{-47}$, $6\cdot10^{-36}$ and $10^{-44}$
for the four rows of the table. Outward Bernstein subdivision then
proves the displayed margins. The source also compares the recovered
polynomials to direct Hermitian determinants at two nonsymmetric
rational registrations. If the table gives $d_n$ then positivity,
the trace bound $24n$ and arithmetic--geometric mean give a least
eigenvalue exceeding $d_n(24n/(n-1))^{1-n}>10^{-52}$.

\paragraph{The odd resonances.}
At the $j$th centre use $k=(0,-j/g)$, $S=k+d$,
$c=(k+(j\bmod2,0))/2$, $b=S-c$ and $v_0=-c$.
The four-rotation construction of Section~\ref{B:sec:twofour} applies
because $b-c=d\bmod\AbrZ^2$. To recover the phases in the Laurent
matrix, let $a$ denote the chosen representative of $c+i^r v_0$,
$n_r=c+i^rv_0-a\in\AbrZ^2$ and let $w_a$ be the phase coefficient used
in that section. The entry of the unit null vector on this column is
\[
 \tfrac12\exp\!\left(2\pi i\left[
 \tfrac12(i^r v_0\wedge(c-b)+(S-2a)\wedge n_r)+w_a j/g\right]\right).
\]
All four positions are distinct, two in each ordering. Directly,
writing $e=j\bmod2$, the four raw origins have coordinates
$0$, $((e-j/g)/2,-(e+j/g)/2)$, $(e,-j/g)$ and
$((e+j/g)/2,(e-j/g)/2)$. The second and fourth are on the two
specified cosets because $eg\pm j$ is even. The exact rotation
annihilates every forbidden degree. Fraction-free Hermitian pivots
with a $10^{-8}$ diagonal reserve verify $H+8zz^*>\rho I$ at the
centre, where $z$ denotes this unit vector, $\rho=1$ for $g=5$ and $\rho=1/64$ for $g=7$.
Thus the null is simple and $H\ge\rho(I-zz^*)$.

To see what this null costs for physical products, in one ordering
write its two row indices at total zero as $a,b$ modulo $g$. The
column indices are $-a,-b$. At all totals the two entries are
joint translates by $(h,h)$, $h\in H_g$, since $g$ is odd. Their
two row-minus-column differences are $2a,2b$. Exchanging the
column indices gives difference $a+b$, distinct from both.
As $h$ varies, each such exchanged cell occurs twice. The equality
of the two absolute products in every $2$ by $2$ rectangle now
gives the bound of Section~\ref{B:sec:twofour} on the two retained
entries. Explicitly, if $F_1$ is their total squared mass and $F_0$
the remaining mass, the sum of squared sums of moduli is at most
$F_1+\min(F_1,2F_0)\le4(F_1+F_0)/3$. Combining both orderings
bounds the sum of squared null projections by $2W/3$, including
arbitrary phase changes from translations. Hence the odd centres
give at least $\rho W/3$.

In a deleted box, $|t-j/l|<2\cdot10^{-9}$. For this estimate
$t>1/8$ follows from the cosine interval and $j/l\ge1/7$, and
$\pi\sin(\pi/8)>1$. Modulo the $1/l$ period of $x$ there is a
centre for which $|2\delta x-\delta t|<71\cdot10^{-9}/l$ by
$1-\cos(\pi u)\ge2u^2$ for $|u|\le1$. With the checked entry
coefficient cap $K$ for the full matrix the operator variation is
bounded by
\[
 2g\left(2\epsilon+2\pi\,9K
          \max(|2\delta x-\delta t|,|\delta t|)\right).
\]
This uses $|\delta k_1|+|\delta k_2|=\max(|2\delta x-\delta t|,|\delta t|)$.
In the odd cases it leaves more than $W/256$ across the totals.

\paragraph{The even resonances.}
At $g=6,8$, the totals come in two parities. If one is in a deleted
box at $k_0=(0,-j/l)$, its partner has centre $k_0+(1/g,1/g)$.
The full partner Gram at the centre exceeds $cI$. At the exceptional
centre select a fixed parity of forward row indices and a fixed parity
of reverse row indices. The table records the compressions proved
greater than $I$ there. The indicated remaining cases use physical
products on smaller cosets.
\begin{center}\small
\begin{tabular}{cccll}
$g$ & $t_0$ & $c$ & compressed parities above $I$ & remaining products\\\hline
6 & $1/3$ & $1$ & opposite & two $H_3$ cosets\\
8 & $1/4$ & $1/2400$ & all four & none\\
8 & $1/2$ & $1/2$ & opposite & two $H_4$ cosets
\end{tabular}
\end{center}
All pivot tests include the same rounding reserve. The variation
bound with $K<17$ for $g=8$ and $K<20$ for $g=6$ leaves a partner
bound $1/8192$ and a bound $1/2$ on the tested compressions.
Normalize the mass in the pair of cosets to $W=1$. Let $e$ be the
mass on the partner parity. Within each ordering the exceptional
parity consists of two parity rectangles. The product of their masses
equals the product of the two crossed masses by rank one. Discard
the smaller exceptional rectangle in each ordering. The discarded
total mass is at most $e/2$. When the two retained row parities
coincide, both bands are supported on the same parity subcoset of
each original line in the retained product. Their allowed pairs
fill all the $g/2$ totals of these smaller cosets, with their actual
physical phases. Translating both subcosets by the same parity shift
leaves the registration $k$ unchanged. At $t_0=1/3$ or $1/2$ the
registered smaller pair lies in the third- or half-turn neighborhood
of Section~\ref{B:sec:twofour}. Its widths $10^{-10}$ in $X$ and
$10^{-6}$ in $Y$ contain the present perturbation, since its new
frequency is $l/\gcd(l,2)$ and $1-\cos u\le u^2/2$.
The smaller-pair estimate gives at least $1/2048$ times the retained
mass. The same lower bound follows from the tested compressions for
the other parities.

If $e\ge10^{-9}$ the partner gives more than $10^{-13}$. Otherwise
the reverse triangle inequality in the positive square root on all
exceptional totals gives at least
\[
   \left(\sqrt{(1-3e/2)/2048}-\sqrt{1024 e/2}\right)^2>10^{-13},
\]
using the trace bound on the full Gram. In particular the estimates
remain valid if either ordering has zero mass. Together with the
determinant table and the lower common orders in
Section~\ref{B:sec:twofour}, this proves \eqref{B:eight:gap}.

\begin{proof}[Completion of Theorem~\ref{B:eight:main}]
At $Q\le D$ the degree-123 witness of Theorem~\ref{B:loc:finite}
gives $S_{15}^{\times}\le S_{91}<8.5\cdot10^{-81}$. Take the line
carrying at least half the first band as reference. Both band masses
are greater than $0.99$ and the mass $m$ on the other line satisfies
$m\le5W<4.25\cdot10^{-28}$ by the two-band mass calculation in
Section~\ref{B:sec:twofour}. Thus $gm<1.13\cdot10^{-10}$.
Theorem~\ref{B:ins:twoline} forces $m=0$. The one-line equality
classification and Theorem~\ref{B:wd:main} for $t\le1/500$ complete
the proof. For real registrations and finite tangent orders, take
spatial means and use the fixed-resonance approximation following
Theorem~\ref{B:gcd:two}.
\end{proof}

\subsection{The registered half turn and common orders 29 and 30}
\label{B:sec:precisehalf}
\begin{AbrThm}\label{B:eight:thirty}
The all-spacing comparison and finite-cell equality classification hold
for two cosets of a common $H_p$ for every $p\le30$.
When the two internal and the mixed pair-sum classes are disjoint,
the orders may vary independently through 31. In the disjoint case
one order through 31 suffices against an arbitrary order if the
two masses on the bounded line have product at least $10^{-16}$.
\end{AbrThm}
\begin{proof}
There are two separate estimates. For disjoint total classes on
the internal groups $H_{30},H_{31}$, the symmetric-square lift
\eqref{B:rep:lift} gives $S_{123}\ge10^{-22}Z$ in the internal packet,
where $Z=\sum_{a\ne b}|x_a y_b|^2$. For the three-moment matrix
of $C=M_2+M_3+M_7$, the norm is below 600 and each unequal-label
two-column compression exceeds $10^{-4}I$. Every nonzero group
label has square Hessian greater than $10^{-8}$. The product
threshold used in Theorem~\ref{B:hi:finite} follows from
\[
 (10^7+1)\,1.01\cdot10^{-46}<10^{-22}\,10^{-16}.
\]
The small-amplitude bounds in Theorem~\ref{B:loc:finite} still hold
with $p-1\le30$, since $C<2.49\cdot10^{-132}$. Thus the
isolated-carrier proof there applies throughout the disjoint case.

For a common order $p$ and distinct lines the remaining possibility
is $t=1/2$ with $2k\in H_p$. After reindexing there are two relative
registrations, represented by the groups $G_{p,2,j}$, $j=0,1$, of
Section~\ref{B:sec:cohcells}. For a mixed total use the original full
$2p$-column Gram of all forbidden degrees through 123. Translation
by $H_p$ adds $2H_p$ to the total, giving one class at odd $p$ and
two at even $p$. The strict enclosures below apply separately to
every total class in the row.
\begin{center}\small
\begin{tabular}{cccc}
$p$ & $j$ & classes tested & least eigenvalue of the full mixed Gram\\\hline
29 & 0, 1 & one per registration & $(5.89,5.90)\cdot10^{-33}$\\
30 & 0 & two & $(3.88,3.90)\cdot10^{-33}$\\
30 & 1 & two & $(1.75,1.76)\cdot10^{-33}$\\
31 & 0 & one & $(5.8,6.1)\cdot10^{-50}$
\end{tabular}
\end{center}
For the first three rows $Q\le D$ gives
$S_{123}^{\times}\le S_{123}<1.01\cdot10^{-46}$.
Hence $p m\le5pW<9\cdot10^{-12}$ after choosing the major line
as above. Theorem~\ref{B:ins:twoline} excludes positive minority
mass. This completes orders 29 and 30 including the registered
half turn. At order 31 the scalar estimate from the last row and
this same budget allows $W$ larger than one. It gives a precise
obstruction to this particular comparison.
\end{proof}

\paragraph{Checking signs below double precision.}
The verifier forms \eqref{B:share:gram} on the group itself. For each
ordered column pair, reduce the displacement modulo $\AbrZ^2$ and
use its integer carry in the phase of the reciprocal Gaussian.
An internal product lift also keeps the phase of the second factor
when a representative is changed. For a fixed-total eigenvalue test
that latter diagonal conjugation can be omitted. The grid has
$|i|,|j|\le18$. With $k$ selected orders and largest order $d=123$
the entry error is at most
\[
 16k5^d2^{-720}+37^2 k5^d2^{-570}
                       +20\cdot37^2(k+2)2^{-200}.
\]
The two tails start at coordinate magnitude 18 and squared radius
256, respectively. The last term covers all Gaussian and phase
rounding, with two phase factors per term. The Laguerre intervals
use a $2^{1400}$ working scale and a rational Machin enclosure of
$\pi$. The returned entries use scale $B=2^{200}$.
For the three short orders the radial cutoff is 192 and their tail
is smaller than the displayed high-order allowance. Multiplying
the entry bound by the matrix size yields the norm reserve in the
fixed-total test. The lower endpoints are certified by positive
leading Hermitian pivots above the claimed threshold plus the
reserve. A negative pivot below the upper threshold minus the
reserve proves the upper endpoints.

For the internal lifts the unnormalized symmetric-square blocks
have dimensions $462,465,465$ at order 30 and $495$ at order 31,
after removal of the common-carrier columns. Subtract $10^{-22}$
times the diagonal multinomial metric and an additional scalar
reserve of approximately $10^{-46}$. We describe the exact
factor test because ordinary floating-point signs can fail here.
For the shifted Hermitian integer matrix $A$ in units of $B^{-1}$,
construct integer lower triangular $L$ one column at a time
to approximate $BA$. On the diagonal put
\[
  L_{jj}=\left\lfloor\sqrt{BA_{jj}-\sum_{k<j}|L_{jk}|^2}
                                                    \right\rfloor .
\]
Every radicand and pivot is positive. Round the real and imaginary
parts of
$(BA_{ij}-\sum_{k<j}L_{ik}\overline{L_{jk}})/L_{jj}$ to the
nearest integers for $i>j$. The diagonal residual in $BA-LL^*$
is nonnegative, and each off-diagonal component has absolute
value at most $L_{jj}/2$ in column $j$. Consequently the possible
negative part in physical units is bounded by
$2n\max_j L_{jj}/B^2<10^{-50}$. The lift adds at most two copies
of the raw entry error per slot. Both errors fit within the
subtracted reserve. These integer checks prove the internal
product bound used in Theorem~\ref{B:eight:thirty}.

\section{A comparison using the Fourier differences of the occupied sets}
\label{B:sec:actualsupport}
Keep $\alpha=1/2$ and $D=D_{\rm sq}(1/2)$. On each of two distinct
parallel lines take the union $A$ or $B$ of the relative labels
occupied by either band. Write $\Delta A=A-A$ and
$2\Delta A=\Delta A+\Delta A$, with addition on the Bloch torus.
These differences are tangent, so we identify them with their circle
coordinate. All Fourier coefficients below use normalized averages
over a common row period. We first give a necessary condition for
\emph{any} two-line counterexample, including ones with large
repeated differences.

\begin{AbrProp}\label{B:act:weighted}
Designate the line $A$ as the major field $U$, and $B$ as $V$.
Let $s_n=|v_{1,n}|^2+|v_{2,n}|^2$, $m=\AbrE s_n>0$,
$q=Q(V)$ and $h=Q(U)-D(2-m)+D$ as in
Theorem~\ref{B:ins:twoline}. Put
\[
 L_A(V)=\sum_{\xi\in 2\Delta A}|\widehat s(\xi)|,\qquad
  m\le L_A(V)\le m\,|2\Delta A\cap\Delta B|.
\]
Then at every spacing and registration,
\begin{equation}
 Q(U+V)-D\ge h+q+\gamma_t m-40000\sqrt{h\,m L_A(V)} .
                                                        \label{B:act:bound}
\end{equation}
In particular $Q\le D$ requires
$L_A(V)\ge\gamma_t/(4\cdot10^8)$, in either designation.
\end{AbrProp}
\begin{proof}
For any row polynomial $f$ with frequencies in $\Delta A$, any
two integer shifts $a,b$ and either component indices $i,j$, one has
\begin{align*}
 \AbrE\,|f(n)|\,|v_{i,n+a}|\,|v_{j,n+b}|
 &\le \big(\AbrE |f(n)|^2 s_{n+a}\big)^{1/2}\sqrt m\\
 &\le \|f\|_2\sqrt{mL_A(V)}.
\end{align*}
Indeed $|f|^2$ has frequencies in $2\Delta A$ and each of its
Fourier coefficients has magnitude at most $\|f\|_2^2$. Every
coefficient of $s$ has magnitude at most $m$ and belongs to
$\Delta B$. No coefficient in the repeated-difference expansion of
$s$ is separated into incoherent summands.

It remains to justify using this estimate on the phase errors.
In the proof of Theorem~\ref{B:ins:twoline} use the following
polynomials and their translates:
\[
 D_{i,n}=|u_{i,n}|^2-1,\qquad
 E_n=\partial(\bar u_{1,n}u_{1,n+1}),\qquad
 F_n=\partial(\bar u_{1,n}u_{2,n}).
\]
They all have frequencies in $\Delta A$. The row chirp and the
alternating physical band sign are already in the reference waves.
For the unit bond $b_n$ and relative phase $r_n$ of that proof,
including at zero amplitudes, the occupation inequality
$|\sqrt{xy}-1|\le |x-1|+|y-1|$ gives pointwise
\begin{align*}
 |\partial b_n|&\le |E_n|+|D_{1,n}|+2|D_{1,n+1}|+|D_{1,n+2}|,\\
 |\partial r_n|&\le |F_n|+
 \sum_{i=1}^2(|D_{i,n}|+|D_{i,n+1}|).
\end{align*}
The sums of the respective $L^2$ norms are at most
$(\sqrt{55s_0}+4\sqrt{12s_0})\sqrt h<30\sqrt h$ and
$(\sqrt{20s_0}+4\sqrt{12s_0})\sqrt h<25\sqrt h$ for $h>0$,
where $s_0=\sqrt2$. At $h=0$ both vanish. Slope lifts satisfy
$|\partial\theta_n|\le(\pi/2)|\partial b_n|$. Consequently the
same telescoping and Gaussian summation that gave $40000$ in
Theorem~\ref{B:ins:twoline} can be carried out on positive sums of
absolute values of the displayed polynomials. Apply the preceding
weighted Cauchy--Schwarz estimate to each translated polynomial
before summation. This replaces the minor factor there by
$\sqrt{mL_A(V)}$, with the same constant and the same flat quadratic
coefficient, also at the exact half turn. Minimizing the two terms involving $h$ gives the stated necessary condition.
\end{proof}

\begin{AbrThm}\label{B:act:two}
Suppose for some $1\le a\le8$ the actual supports obey
\begin{equation}
                   \Delta A\cap\Delta B\subset H_a .        \label{B:act:shared}
\end{equation}
At every spacing $0<t<1/2$, all amplitudes satisfy $Q\ge D$.
At $t=1/2$ the same conclusion holds under either condition below.
\begin{enumerate}
\item The common pair sums $(A+A)\cap(B+B)$ lie in one coset of
$H_a$, including when this intersection is empty.
\item Both $|2\Delta A\cap\Delta B|$ and $|2\Delta B\cap\Delta A|$
are at most $10^{17}$. It also suffices for the actual field that
$L_A(V)<\gamma_t/(4\cdot10^8)$ when the $A$ line carries at least
half the first band, with labels interchanged if needed and $m>0$.
\end{enumerate}
All finite-cell equalities are the balanced displaced square at a
single relative label. The orders generated by either support and
their greatest common divisor may all be arbitrarily large.
\end{AbrThm}

\begin{proof}
For $t\ge1/500$ partition $A,B$ by their $H_a$ cosets. If
$a_1+b_1=a_2+b_2$ with $a_i\in A$, $b_i\in B$, then
$a_1-a_2=b_2-b_1\in H_a$. Hence only one pair of cosets can
contribute nonzero entries to a mixed total, across both orderings.
Fill missing entries in that pair of cosets by zero and apply
\eqref{B:eight:gap}. Although the completed sets of totals of different
pairs may overlap, each total has nonzero input from at most one
pair. Every full pair of product arrays still has rank at most one.
This proves $S_{15}^{\times}\ge10^{-52}W$ on the actual supports.
Thus $Q\le D$ again gives a choice of major line for which
$m<4.25\cdot10^{-28}$. Under the cardinality condition
$4\cdot10^8 L_A(V)\le4\cdot10^8\,10^{17}m<9/200\le\gamma_t$.
Proposition~\ref{B:act:weighted} excludes positive $m$.

For $t<1/2$, or under the first condition at a half turn, we
can obtain the sharper minor factor $\sqrt a\,m$ in
\eqref{B:ins:two} without counting $2\Delta A$. Translate the major
rows alone through $u_{i,n}\mapsto u_{i,n+ra}$ and average over all
such shifts in a common period divisible by $a$. This multiplies each
major Bloch amplitude by its row character at $ra$. The pure major
energy is unchanged. Indeed every surviving pure quartet has matching
sums. Normal mixed quartets have one major label on each side with
difference in $\Delta A\cap\Delta B$ and hence acquire factor one.
The only further mixed quartets would have two major labels on one
side and two minor labels on the other. They require $2t=0$ on the
transverse circle. At the half turn their major pair sums range over
$(A+A)\cap(B+B)$: the fixed physical band shifts cancel between
the two sides. If these sums are in one coset of $H_a$, they
all acquire the same unit factor. A common constant phase on the
shifted major band amplitudes cancels it, since they contribute
quadratically. Thus the full energy is invariant for every shift
used here. The common tangent frequency convention for the major
line is the one in \eqref{B:diag:waves}, after translating it to
transverse offset zero.

For each shift use the pointwise monomial majorants in the proof
of Theorem~\ref{B:ins:twoline}. Choose the phases at zero sites by
shifting the original choices. The translated majorants are sums
of translates of absolute values, unaffected by the common phase.
At fixed $n$ the shift average of any such nonnegative majorant
is at most $\sqrt a$ times its global $L^2$ bound, by
Cauchy--Schwarz on a residue class modulo $a$. Each pair of remaining
minor moduli has mean at most $m$. The rephased flat quadratic
comparison holds for each shift, independently of its phases.
The resulting estimate is $Q-D\ge h+q+\gamma_t m-40000\sqrt{a h}\,m$.
It excludes $m>0$ in the above range. Theorem~\ref{B:wd:main} covers
$t<1/500$ for unrestricted supports. The one-line result classifies
equality. The same reasoning with finite character means or with
fixed-resonance approximation applies to finite tangent orders and
real relative registrations.
\end{proof}

\paragraph{Arbitrarily large common prime period and repeated differences.}
Let $N\ge2$, choose a prime $P>4N^2$ and $1\le a\le8$ coprime
to $P$. Write $e(v)=(v,v)$. On the two lines take
\[
 A=H_a+\{e(r/P):0\le r<N\},\qquad
 B=k+H_a+\{e(Nr/P):0\le r<N\}.
\]
Both difference groups have order $aP$. In the $P$-factor the
ordinary difference lists intersect only at zero, since a nonzero
multiple of $N$ has magnitude at least $N$. For the doubled
difference lists the two intersections have sizes at most three
and one, respectively. The choice of $P$ excludes wraparound in
these comparisons. The $H_a$ factor multiplies the counts by $a$.
Theorem~\ref{B:act:two} thus covers every registration, including a
half turn where several pure sums coincide. An internal difference
has at least $N-1$ representations on each line. The period, the
occupancy on both lines, and this multiplicity can all diverge
simultaneously.

\begin{AbrCor}[Several lines and free axial prisms]\label{B:act:many}
Let $A_i$ be finite actual supports on parallel diagonals whose
distinct transverse coordinates have circular distance at least
$1/500$. Suppose that each $A_i+A_j$ with $i\ne j$ is disjoint
from the sumsets of all other unordered pairs, including doubles.
Two double sumsets may intersect. For every pair suppose
\eqref{B:act:shared} holds with some $a_{ij}\le8$. At a half-turn
pair assume one of the two set conditions of Theorem~\ref{B:act:two}.
Then $Q\ge D$ for every two-dimensional occupation on these lines,
with the same finite-cell equality classification. All the planar
comparisons of this and the preceding section carry over to the
reduced model on a product prism with uniform axial field, free
ends and mean mass two, when the horizontal slices satisfy the
corresponding support hypotheses.
\end{AbrCor}
\begin{proof}
All mixed total sectors used in \eqref{B:eight:gap} are disjoint.
Therefore at $Q\le D$ we have
$\delta=\sum_{i\ne j}t_{1i}t_{2j}<8.5\cdot10^{-29}$.
The mass calculation in Corollary~\ref{B:gcd:many} gives one major
line with total complementary mass $m<10\delta$. No term cubic in
the complementary field and linear in the major field can survive.
The terms quadratic in both separate by complementary line,
including an anomalous term whenever two double sumsets coincide.
For each complementary line of mass $m_i$, the majorant in the
two proofs just given costs at most $40000\sqrt{hK_i}\,m_i$,
where $K_i\le8$ in the shift case and $K_i\le10^{17}$ in the
cardinality case. The pure complementary quartic is nonnegative.
Putting $K=\max_i K_i$ yields
\[
 Q-D\ge (9/200)m-4\cdot10^8 K m^2 .
\]
For $K=10^{17}$ the upper bound $m<8.5\cdot10^{-28}$ gives
$4\cdot10^8 K m<0.034<9/200$. Thus positive $m$ is excluded.
A spatially axial constant extension attains the slice minimum.
Conversely the planar bound at slice mass $s$ is $D(s/2)^2$ by
homogeneity. Jensen and the nonnegative longitudinal terms give
the prism comparison.
\end{proof}

For instance three transverse offsets $0,1/6,1/3$ have a mixed sum
equal to a double in the transverse coordinate. Choose $P>4N^3$
prime, tangent step numerators $1,N,N^2$ on the three lines,
and $N$ consecutive multiples of each step in units of $1/P$.
Set the first coordinates of the three origins to $0,0,1/(2P)$.
The mixed first and third sum and the middle double then have
different first coordinates modulo $P^{-1}\AbrZ$, and all other
distinct pairs already have different transverse sums. The pairwise
ordinary differences meet only at zero. The corollary gives the
square comparison on these planar supports for arbitrary $N$ and
all band amplitudes.

\paragraph{A quantitative test when mixed sums coincide.}
There is also a comparison that allows actual coincidences between
different line pairs. Keep the separated offsets and pairwise
difference condition of Corollary~\ref{B:act:many}. Write $z_{i,a}$
for a physical band amplitude at relative label $a$ and
$W_{\rm off}=\sum_{i\ne j} t_{1i}t_{2j}$, where the latter indices
denote lines. Call a relative total $s$ contested if it is produced
by at least one mixed unordered line pair and a second, different
unordered line pair, allowing a double. For a mixed line pair
$P=\{i,j\}$ let
\[
 u_{P,s}=\sum_{a+b=s,\,\{\mathrm{line}(a),\mathrm{line}(b)\}=P}
                        |z_{1,a}z_{2,b}|,\qquad
 C_{\rm mix}=\sum_{s\ {\rm contested}}\ \sum_{P\ {\rm mixed}}u_{P,s}^2 .
\]
For any such supports, even when all their phases are chosen to
maximize cancellation, we have
\begin{equation}
 10^{-52}W_{\rm off}\le S_{15}+24 C_{\rm mix}.             \label{B:act:coll}
\end{equation}
To prove it, compute the mixed moment for each line pair in
isolation using \eqref{B:eight:gap} and the zero-padding argument.
Uncontested mixed outputs are part of the physical $S_{15}$. At
a contested total the squared norm of the isolated output is at
most $24u_{P,s}^2$ by the triangle inequality. Indeed the squared
norm of one column is bounded by the absolute radial sum
$\sum_{n\in\AbrZ^2}|\sum_{m\in I}f_m(n)|<24$ for the eight degrees
$I$. This follows also from the $(0,0)$ diagonal Laurent
coefficient bound in Section~\ref{B:sec:eightfiber}, where the
constant phase at that site has real sign. Summing proves
\eqref{B:act:coll}. The true contested output has nonnegative
squared norm with all of its cross terms present.

For a candidate major line $A$ let $m$ be the mass outside it.
Define $J_A$ by expanding
$(|\psi_1|^4+|\psi_2|^4+|\psi_1\psi_2|^2)/2$ into ordered
Bloch quartets. Retain the amplitude products with equal incoming
and outgoing relative sums that meet $A$ and at least two
\emph{distinct} complementary lines. Sum the absolute values of
these products with their expansion weights, omitting the
wave-overlap factors. H\"older bounds each overlap by the common
single-wave fourth moment $b_\square$.
Suppose
\[
   24C_{\rm mix}\le 10^{-52} W_{\rm off}/2,\qquad
   b_\square J_A\le m/40 .
\]
In the second test take a line carrying the largest first-band
population. For each complementary line $B$ require either that
the independent-shift proof applies to $(A,B)$ or that
$|2\Delta A\cap\Delta B|\le10^{16}$. Then $Q\ge D$.
Indeed if $Q\le D$, \eqref{B:act:coll} gives
$W_{\rm off}<1.7\cdot10^{-28}$ and $m<1.7\cdot10^{-27}$.
Terms on the major line alone, the full complementary quartic,
and all quadratic insertion terms on $(A,B)$ have already been
estimated. A surviving term with three factors on one line and
one on a different line would violate transverse character
conservation. The remaining terms involving $A$ are exactly of
the types included in $J_A$. Applying the insertion estimate to
the quadratics and retaining the worst sign of those remaining
terms gives
\[
 Q-D\ge m\big(9/200-1/40-4\cdot10^8\,10^{16}m\big)>0
                         \qquad(m>0).
\]
The same single-carrier classification follows. These tests
involve only the occupied labels and moduli and allow nonzero
interference. The constants specify how small the contested mass
must be for this comparison.

For a family with genuine contested sums and unbounded tangent order,
take the preceding three progressions with all first-coordinate
origins zero. Now the first and third mixed sum actually meets the
middle double at the origin in the tangent coordinate. The only
contested mixed pair consists of the first and third lines. Fix
positive coefficient moduli on both of the first two lines and any
positive moduli on the third. Scale all third-line coefficients by
$\varepsilon>0$ and normalize the total mass. At fixed $N$ we have
$C_{\rm mix}=O(\varepsilon^2)$ and $J_A=O(\varepsilon)$ for either
of the first two choices of major line. Every quartet counted by
$J_A$ contains a third-line amplitude. The off-line product mass and
the mass outside the chosen major line have positive limits. The two
tests thus hold for sufficiently small positive $\varepsilon$, for
all phases and arbitrarily many occupied labels on every line.

\paragraph{The outstanding case.}
On two fully occupied lines of large common order, $L_A(V)$ can
see every Fourier coefficient of the minority row density. Also,
at one total each individual Taylor map takes values in a
two-dimensional charge-two theta space. The eight maps used above
therefore have total rank at most sixteen. For $g\ge9$ the full
$2g$-column determinant vanishes identically at every registration.
Theorem~\ref{B:eight:thirty} covers common orders through 30 using additional information. A lower-energy example would need compatible products
at all totals and the visible density concentration in
Proposition~\ref{B:act:weighted}. Extending \eqref{B:eight:gap} with
one fixed moment cutoff and constant to all periods is precluded
by the complementary-row states in Section~\ref{B:sec:relativeangular}.
These results leave the unrestricted interval of
Theorem~\ref{B:loc:finite} in force.

\paragraph{Additional checks.} The certificates for Sections~\ref{B:sec:eightfiber} and~\ref{B:sec:actualsupport} include six continuous determinant bounds, the centre pivots, sixteen independent evaluations of the polarized Gaussian Gram, and explicit examples with coincident full sums. 
The three- and four-divisor certificates reconstruct Laurent determinants
using modular arithmetic and verify their continuous bounds in Bernstein
form. An independent check compares twelve matrices with the original
polarized Laguerre sums. The archive also checks the third-turn orbit
identity by a rational cyclotomic computation and enumerates the crossed
entries used in Theorem~\ref{B:ang:global}.
The high-degree verifier expands the two rational certificates and
checks all row-specific concentration thresholds. The coherent-cell
verifier builds the full magnetic Gram blocks, including the
three-line progression, with integer enclosures. Independent physical
quadrature checks the equal-midpoint contraction against the original
magnetic waves at offsets $1/8,1/3,1/2$ and verifies a nonzero
coherent term at the half turn. The shell construction and its failed
necessary inequality have a separate rational check.

As an exploratory counterexample search, two initial conditions per
cell were optimized in the complete pair of row spaces at
$(P,\tau)=(26,1/8),(26,1/2),(30,1/3)$ and evaluated on a finer
physical grid. The six final energy excesses were between $.0080$
and $.0597$. All runs reached the iteration cap. Their precision
does not resolve the unrestricted interval. A strict counterexample
would require a signed enclosure of the original energy below $D$.

\paragraph{Reproducibility.}
The transverse-width program checks the Gaussian tails, transport coefficients
and interface counts of Sections~\ref{B:sec:transwidth}
and~\ref{B:sec:anywalls}. Direct integration of the magnetic waves
tests repeated differences, the signed three-line resonance, and all
254 nonconstant masks at period eight. The shared-spacing program
validates the order-26 weight and the constants of Theorem~\ref{B:as:main}.
The order-fifteen program checks the further rational moments, the
internal and full-group product compressions, the two-column blocks and the
coherent square Hessians of Corollary~\ref{B:as:fifteen} and
Proposition~\ref{B:as:longer}.
Figure~\ref{B:fig:transwidth} is reproduced by the accompanying plotting
script. 
The parallel-symbol verifier encloses the two continuous theta matrices
and all constants in the finite and limiting interface bounds. The
unrestricted verifier reads the 54 rational rows in the refinement
file. A third program independently integrates the physical fields at
shifted and unshifted row offsets and at resonant and nonresonant
spacings. It also compares all twelve four-dimensional resonant Gram
spectra at orders three and four with direct physical products. Figure~\ref{B:fig:twwalls} is reconstructed from the row counts.
An exploratory search, separate from the proofs, allows independent
complex coefficients in both bands on both full lines. Two initial
states at each of $(P,|\tau|)=(16,1/16),(18,1/3),(20,1/2),(24,1/8)$
were followed by finer two-dimensional quadrature. None yielded a
candidate below the square. Its floating-point resolution exceeds
the interval in Theorem~\ref{B:tw:bulk}.
For Sections~\ref{B:sec:ellipticwinding}--\ref{B:sec:crossedresonance}
the rational winding program evaluates the elliptic and Gaussian
series with tails, checks the turning-point boxes, and encloses the
first finite-period correction between homogeneous states. A separate
elliptic trial gives the one-sided finite-period shift at the first
change, checked against discrete rectangles and physical-field integrals.
The crossed-diagonal program tests the full complex matrices at
eighteen resonant placements. A separate wave program checks the
elliptic energy, finite-period crossings, second variations and
mixed Hermite moments by direct field evaluation.
Figure~\ref{B:fig:staircase} uses the limiting formulas.
The winding verifier evaluates both bounds at the first crossing with
outward rational intervals and compares the limiting energy with
finite rows through period 192. The same program checks the retained
spectral remainders on physical waves with independent amplitudes
and relative phases. Figure~\ref{B:fig:windingchange} uses
the analytic comparisons in Theorem~\ref{B:on:winding}.
The finite-period onset verifier encloses the three-cycle coercivity
constants, the relaxed quartic and the first angular term at periods four
through twenty-four. A separate program integrates both physical LLL
waves, comparing quartic coefficients at seven periods and angular
coefficients through degree ten at five periods. Figure~\ref{B:fig:onset}
uses the certified Gaussian-sum formulas.
The period-threshold verifier recomputes the even and odd Gaussian
sums and compares the matching second variation with direct two-dimensional
quadrature at ten periods. The longer-packet scripts check both coupling endpoints and both
resonance classes at fourteen. Separate tests enclose the shear
coefficient and the limiting modulus, and compare rotated Hermite
integrals with reciprocal-lattice sums at five periods.
The source archive contains the integer-interval calculation for
\eqref{B:branch:series}, an independent cell calculation, and symbolic and
finite-cell checks for the transport and reconstruction formulas. The
new check recomputes the five Gaussian gap margins and the Fourier
decay gaps with rational arithmetic. It also verifies the signed exchange
and endpoint identities exactly on polynomial examples with nonconstant
induction. The norm estimate for the interpolation inverse and the
underlying finite interval certificate are taken from \cite{B:atomic}. The analytic proof of the fixed-field comparison is in
Sections~\ref{B:sec:lll}--\ref{B:sec:comparison}. The spatial checks
verify the pointwise energy splitting and axial gauge, the field change,
the mode minimization and scalar residual, the determinant scaling and the pinned-disk energy
expansion. Figure~\ref{B:fig:flux} can be regenerated from its source.
The archive includes the all-angle edge coefficients and their integer
interval certificate. An additional check encloses the two-band
example, checks the angular mean with rational arithmetic, and
verifies the magnetic scaling and quartic splittings. Direct quadrature
of independent two-flux sections checks the three Pauli weights and
their minimizing overlaps. The local limit and curvature estimates
are proved analytically. The integer certificates for Theorems~\ref{B:ff:four} and~\ref{B:ff:six}
cover both coupling endpoints. The archive includes its verifier, optional
generator and the modular cover figure. The five-flux cover, the scalar
derivative bounds, the positivity obstruction and the radial rank bound
each have an arithmetic verifier. Direct Landau-gauge quadrature tests
arbitrary pairs at fluxes three through six and reconstructs the physical
five-flux minimizer in Figure~\ref{B:fig:five}. The positive relative-density
extension, the rank-dependent endpoint enclosures, the global square
comparison and the mixed wave-function derivatives are reproducible from
the archive. The effective-rank proof uses the all-parameter Gaussian
minorant of \cite{B:atomic}. For the square stability interval the program
\emph{check\_square\_stability.py} computes both endpoints, every
Bernstein lower bound and the loss in the Fourier interference estimate.
The independent program \emph{check\_square\_waves.py} integrates explicit
wave functions to test the block phases, including the half periods, the
shear coefficients and several finite-amplitude comparisons. For
Sections~\ref{B:sec:par}--\ref{B:sec:squarerot} the archive supplies two
integer verifiers for continuum box inequalities and finite Fourier
certificates. An independent quadrature checks the phase in
\eqref{B:par:phase}, the four-label bound and both components of the
explicitly rotated state. It also compares direct integrals and finite
Fourier energies for arbitrary full spinors on the four squares. The hundred-flux checker verifies the
transverse inverse and every residual, with independent quadrature for
a full physical pair. The packet check verifies the exchange of two
differences symbolically and tests folded and separated energies in a
Landau gauge. A separate interval script verifies the constants in the axial lower bound
and encloses the action of the trial paths. For the strip the archive includes a rational theta and action
verifier. The diagonal checker certifies its Fourier and amplitude
bounds. Separate two-dimensional wave integrations check the two row
energies, chirped trials and spreading translations. The diagonal
transition verifier bounds the supporting multipliers and encloses the
critical energy coefficient using rational arithmetic. A separate
quadrature compares the rectangular exchange, optimal commensurate shear,
coprime parallel packets and the order-two isolated wave. Four further
programs certify the Taylor blocks on continuous tangent and transverse
coordinates, the spin and amplitude margins, and the endpoint value.
Independent quadrature checks the polarized Taylor sums and unitary
endpoint pairs. Five further programs verify the symmetric compressions,
continuous ordered matrices, exact half-period groups, large-period
coefficient and independent Hermite evaluations. The figures are accompanied by their generation scripts.

\clearpage\endgroup